\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,tabularx,array,longtable,calc,needspace}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={Arithmetic of Hypergeometric Galois Representations},
  pdfauthor={Devendra Tiwari},bookmarksopen=true,bookmarksopenlevel=0}

\usepackage{bookmark}
\allowdisplaybreaks[2]
\newtheorem{introtheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Frob}{\operatorname{Frob}}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\OO}{\mathcal O}

\newcommand{\eps}{\varepsilon}
\newcommand{\del}{\delta}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title[Arithmetic of Hypergeometric Galois Representations]{Arithmetic of Hypergeometric Galois Representations}
\author{Devendra Tiwari}
\address{Statistics and Mathematics Department, Indian Statistical Institute, Bangalore 560059, India}
\email{devendra9.dev@gmail.com}
\newcommand{\cO}{\mathcal O}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Res}{\operatorname{Res}}
\begin{document}
\begin{abstract}
We study the integral and residual arithmetic of hypergeometric abelian varieties with real multiplication. For every odd prime order $r$ we construct a rank-two arithmetic system over a finite two-variable trace ring. Its cyclic evaluations give connected quotient Tate lattices; its two axes recover the minus Dickson pencil, with precise scalar characters and coefficient markings at every odd Tate prime. The elliptic transfer accounts for an index $r^2$ defect, and the integral system yields higher trace differences and localized monodromy pairings.

At order five, for $h_b=-b^{-5}$ with $b>0$, $b\equiv2\pmod{302499}$, two first-order mod-five deformation classes are independent. At $b=2$, a component generator and an abelian logarithm obstruct ordinarity. With the prescribed conditions away from five, the ordinary and finite-flat conditions over $\mathbf Q_5(\sqrt5)$ cut out zero inside the marked two-dimensional arithmetic plane, while the fixed quartic potentially Barsotti--Tate tangent condition cuts out a line. These intersections persist on a smaller infinite subprogression. On the entire progression the nine marked constituents have full equal-determinant joint image at eleven and at every split coefficient prime $\ell>241$ (for the four axis constituents, $\ell>61$). The geometric endomorphism ring of the product is $\mathbf Z\times\mathcal O_{\mathbf Q(\sqrt5)}^4$.

For the minus pencil at general prime order $r\ge5$, local maximality criteria give simultaneous individual maximality on a height-density-one set. We restrict exceptional characters and realize their small factors by one marked torsion module. At order five the level-eleven exceptional representations are compared with the half fibre, yielding maximal images on primitive untwisted Fermat specializations. Arithmetic of the marked quotients, auxiliary division fields and the two complementary residual modular comparisons give explicit restrictions for exponent-five Fermat-type equations, including at exponent thirty-one.
\end{abstract}
\maketitle
\section{Introduction and principal results}\label{sec:intro}

\subsection{Integral congruences and exceptional images}\label{intro:question}

Hypergeometric abelian varieties provide a natural setting for two arithmetic questions. When several compatible systems have the same residual representation at a ramified coefficient prime, what distinguishes their integral lifts? And when a residual representation has exceptional image at an auxiliary prime, what constraints does that impose on the parameter? The common integral construction and the exceptional-image arithmetic meet in a precise way: the two trace axes of the former recover the minus pencil of the latter on the actual marked Tate lattices.

The residual comparison of \cite[Theorem 4.1]{Dar99}, and its application in \cite[Theorem 2.6]{Darmon}, motivate the first question. The second belongs to the uniform image problem in \cite[\S4]{Darmon}. A stable line in the residual representation of an abelian variety with real multiplication gives an isogeny. An unordered pair of lines can be stable even when neither line is: in that case the action on the two possible orderings gives a quadratic character. These are the two exceptional structures in the uniform image problem posed in \cite[Conjecture 4.3]{Darmon}. Fixed-variety image results allow the exceptional primes to depend on the variety \cite{Ribet,Lombardo}. The question for a family is what survives uniformly as both the parameter and the coefficient prime vary.

The integral part of this work grew out of the problem of recovering Ihara's cocycle from deformations of the Legendre representation. Stewart's deformation-theoretic construction \cite{Stewart} relates the one-variable specialization to the Ihara cocycle; the integral reconstruction in \cite{TiwariIhara} uses the two free inertia traces and the homology of a Kummer tower. Here we use the related finite trace-ring construction to study the arithmetic of the connected quotient lattices and their specializations at number-field points. The deformation conditions at finite places considered below are distinct from fixing a geometric inertia class at a puncture.

For the general residual-image theory of the minus hypergeometric pencil fix an odd prime \(r\ge5\), let \(D_r\) be the monic Dickson polynomial satisfying \(D_r(z+z^{-1})=z^r+z^{-r}\), and put
\[
 C_{r,t}^{-}:y^2=D_r(x)+2-4t,\qquad
 J_t=\operatorname{Jac}(C_{r,t}^{-}),\qquad U=\mathbf P^1-\{0,1,\infty\}.
\]
We take \(t\in U(\mathbf Q)\) and use the smooth projective curve of the displayed equation. Its Jacobian has genus \(g=(r-1)/2\) and the prescribed integral real multiplication by \(\mathcal O_K\), for \(K=\mathbf Q(\zeta_r+\zeta_r^{-1})\) \cite[Theorem 1 and Proposition 3]{TTVorig}, \cite[\S1.3]{Darmon}. In particular, at a coefficient prime \(\lambda\mid\ell\), \(\ell\ne r\), the space \(J_t[\lambda]\) is two-dimensional over \(k_\lambda=\mathcal O_K/\lambda\); we write \(\bar\rho_{t,\lambda}\) for the action of \(G_K=\operatorname{Gal}(\overline K/K)\) on this space (with \(r\) fixed). The specified action of \(\mathcal O_K\) is part of the construction. It lets us distinguish the torsion at different primes above the same \(\ell\).

The two conjectures in \cite[\S4]{Darmon} ask for different group conclusions. Conjecture 4.1 seeks special-linear containment for varieties of \(\mathrm{GL}_2\)-type with fixed fields and with endomorphism algebras over the base and over its algebraic closure both equal to the prescribed real field. Conjecture 4.3 is introduced as a special case: for the two hypergeometric pencils the printed statement asks for exclusion of Borels and Cartan normalizers above a bound on \(N\lambda\), independent of the rational parameter. It does not restate the endomorphism hypothesis. We use the qualified interpretation, in which the prescribed real multiplication is the full geometric endomorphism algebra. At a nonprime residue field the subgroup exclusions are weaker than special-linear containment: they do not, for example, exclude images over proper subfields.

The qualification can be seen in a smooth fibre. At \(t=1/2\) the right-hand side is odd, and \((x,y)\mapsto(-x,iy)\) induces an endomorphism commuting with the prescribed real multiplication (Section~\ref{sec:examples}). Its square is \([-1]\). The resulting action of \(K(i)\) gives two eigenlines after extending the coefficient field as needed. Arithmetic Galois preserves their unordered pair, so normalizer images occur at arbitrarily large coefficient primes. One cannot expect the unrestricted statement on every smooth fibre.

Our aim is to describe what the common integral geometry and an exceptional image force arithmetically. Local reduction first gives an explicit domain of maximality. Outside that domain, a stable line leads to a restricted character and then to actual torsion on one abelian variety; an unordered pair leads to a finite list of quadratic sectors. For the quintic pencil the coefficient-place analysis and the classification of the exceptional representation at eleven lead to a maximal-image theorem on the primitive untwisted Frey locus. At exponent five we also use small auxiliary division fields to test a particular residual CM comparison on that locus.

\paragraph{Parameters and conventions.} When discussing both families we write $J_T$ for the minus Dickson Jacobian and use $h=t/(t-1)$ for the Legendre coordinate of the common system. In arguments confined to the minus pencil we retain the usual notation $J_t$ for its own parameter; the relation between the two axes and that pencil is $T=h,1/h$, not an identification of the two parameter lines. The degree-$r$ Dickson polynomial is denoted $D_r(X)$ (also $C_r(X)$ in the cyclic-cover recurrence); $D_j$ without an argument denotes a connected RM quotient when the common system is under discussion. We write $\eta_r$ for the quadratic action on $\mu_r$ over $K_r$, also denoted $\chi_r$ in the minus-pencil character arguments. The $r$-adic cyclotomic character in the common integral system is denoted $\chi_{r,\mathrm{cyc}}$. Coefficient places and base places are distinct, and all Frobenius elements are arithmetic. A scalar quadratic twist preserves projective image and determinant but can change the marked local torsion condition.

\subsection{General integral comparison}
Let $r$ be an odd prime, $d=(r-1)/2$, $K_r=\Q(\zeta_r)^+$ and $O=\Z_r[\zeta_r+\zeta_r^{-1}]$. The parameter line is $U=\mathbf P^1-\{0,1,\infty\}$ with coordinate $h=t/(t-1)$. Write $E_h$ for the Legendre elliptic curve $y^2=x(x-1)(x-h)$ and $D_j$ for the connected RM quotients defined in Section~\ref{id:sec:integral}, with $1\le j\le r-2$, $j$ odd. Theorem~\ref{id:thm:integral} constructs a free rank-two system over a finite two-variable integral trace ring $C_r$ on $U_{K_r}$, with determinant the $r$-adic cyclotomic character. The augmentation recovers $T_rE_h$ and the corresponding nonzero evaluations recover $T_rD_j$ with their specified RM embeddings. For $\delta=\zeta_r+\zeta_r^{-1}-2$, Proposition~\ref{id:prop:gluing} shows that the augmentation-zero complement maps onto $\delta T_rD_j$, of index $r^2$ in $T_rD_j$. Equivalently, the sum of the old transfer lattice and the complement has index $r^2$ in the signed reciprocal cyclic lattice. Theorem~\ref{id:thm:traces} gives canonical first differences and integral distinct-node divided differences, including the mixed-characteristic comparison at $r=3$.

At a collision $e=v_{\mathfrak q}(h-1)>0$ over the real cyclotomic base, of residue characteristic prime to $2r$, Theorem~\ref{id:thm:mono} computes the unpolarized quotient valuation map $2e I_d$, the normalized localized polarized pairing
\[
 2e(r I_d-2J_d),
\]
where $J_d$ is the all-ones matrix, and the geometric $r$-primary component group $O/eO$. The two matrices serve different purposes. In particular the polarized matrix is not the component-group presentation. These assertions are general in the monodromy prime $r$.

Theorem~\ref{thm:reflection-general} identifies both axes for every odd $r$ with the principally polarized minus Jacobians at parameters $h$ and $1/h$, on every odd Tate lattice, up to the scalar signs $\eta_r$ and $\eta_r[h]$. This integral comparison, including the ramified prime and the prescribed RM marking, is stronger than a rational complementary-factor isogeny. The different period lattices and polarizations in the two constructions remain distinct.

\subsection{Arithmetic planes and a local obstruction}
For the arithmetic assertions write $K=\Q(\sqrt5)$ and take $r=5$. Define
\begin{equation}\label{id:eq:progression}
 \mathcal B=\{b\in\Z_{>0}: b\equiv2\pmod{302499}\},\qquad
 t_b=(1+b^5)^{-1},\quad h_b=-b^{-5},
\end{equation}
where $302499=9\cdot19\cdot29\cdot61$. Reduction of the integral system to the dual numbers in each trace coordinate gives classes $c_{u,b},c_{v,b}$ in the adjoint cohomology of $V_b=E_{h_b}[5]$. Their independence on every fibre of \eqref{id:eq:progression} is proved in Theorem~\ref{id:thm:plane}, using marked Frobenius traces at 29 and 61 rather than just generic geometric independence. Denote their span by $W_b$. The actual $D_1,D_3$ tangent directions are $d_1=c_u+4c_v$ and $d_3=4c_u+4c_v$, suppressing the fibre index.

The local calculation is first made at $b=2$ (thus $h=-1/32$, $t=1/33$). Put $F=\Q_5(\sqrt5)$, $M=\ad^0V_2$. At 3 require the full local class to vanish, and at 2 and both places above 11 require inertia to be fixed up to strict conjugacy. These conditions cut out $\langle c_v\rangle$ in $W_2$. For a local class at 5 let $\beta$ be its obstruction to a free ordinary line with unramified quotient and fixed cyclotomic determinant. The decisive calculation in Theorem~\ref{id:thm:obstruction} is $\beta(c_v)\ne0$. An integral reflection correspondence gives the smaller Jacobian
\[
 J=\Jac(y^2=x^5-5x^3+5x+130)
\]
with a ramified quadratic character in the comparison. For $\pi=\sqrt5$ and $b_0=\sqrt{26}\equiv1\pmod5$, a component generator $D_0=[(0,\pi b_0)-\infty]$ satisfies
\[
 \pi^{-1}\langle\log(5D_0),x\,dx/(2y)\rangle\equiv3\pmod\pi .
\]
A torsion lift would force logarithmic depth at least three, not one. The equality is established on the N\'eron differential lattice, not by a calculation of an unmarked crystalline isocrystal.

Theorem~\ref{id:thm:intersection} consequently proves the following exact intersections, with the above conditions away from 5 and with the named condition over the original field $F$:
\begin{center}
\begin{tabular}{@{}lc@{}}\toprule
Condition at 5 & Intersection inside $W_2$\\\midrule
Ordinary with unramified quotient & $0$\\
Finite-flat torsion & $0$\\
Fixed quartic potentially Barsotti--Tate tangent & $\langle c_v\rangle$\\\bottomrule
\end{tabular}
\end{center}
The last condition refers to the tangent of the integral characteristic-zero fixed-type quotient, not to an assertion of characteristic-zero liftability of every tangent vector. The rank of $\beta$ on the localized plane at 5 alone is still one or two; the whole adjoint Selmer group is not computed. Corollary~\ref{id:cor:constancy} gives the same three intersections on an infinite subprogression of $\mathcal B$ by simultaneous finite \'etale specialization.

\subsection{Auxiliary images and their independence}
Let $A_u,A_v$ denote the connected quotients on the two trace axes, and set
\[
 \mathcal A_b=E_{h_b}\times D_{1,b}\times D_{3,b}\times A_{u,b}\times A_{v,b}.
\]
This is a nine-dimensional abelian variety over $K$. For a split prime $\ell\ne5$ there are nine ordered two-dimensional RM or elliptic constituents. Put
\[
 \mathcal G(\ell)=\{(g_i)\in\GL_2(\F_\ell)^9:\det g_1=\cdots=\det g_9\}.
\]
Theorem~\ref{id:thm:joint} proves that the image on $\mathcal A_b[11]$ is $\mathcal G(11)$ for every $b\in\mathcal B$. Over $K(\mu_{11})$, and even over $L_{5,b}(\mu_{11})$ where $L_{5,b}$ is the joint field of the two marked first-order representations at 5, it is $\SL_2(\F_{11})^9$. The three ordered trace columns used to separate all 36 pairs are recovered as algebraic integers; a further conjugate base place at 29 gives the last irreducibility witness. No rational-point theorem on a level-eleven Borel cover is needed for the proof.

On $\mathcal B$, Theorem~\ref{thm:uniform-product} gives the full equal-determinant joint image for the four marked axis constituents at every split prime $\ell>61$ and for all nine constituents at every split prime $\ell>241$. Over $K(\mu_\ell)$ and $L_{5,b}(\mu_\ell)$ the corresponding groups are the full special-linear products. The proof combines local character restrictions with exact compatible traces, not a uniform isogeny bound. The mod-11 product and the integral RM correspondences also give $\End_K(\mathcal A_b)=\Z\times\cO_K^4$, and Theorem~\ref{thm:geometric-product} proves equality over $\overline K$. Corollary~\ref{id:cor:large} gives a separate proof of eventual nine-factor maximality for each fixed fibre, using the Masser--W\"ustholz endomorphism and semisimplicity theorem \cite{MW} in the formulation of \cite[Theorem 2.4]{Zyw}. The uniform bounds concern $\mathcal B$ and split coefficient primes, not the unrestricted parameter-independent quantifiers of Conjectures 4.1 and 4.3 of \cite{Darmon}.

\subsection{Two local tests for maximal image}\label{intro:local}

Reducing \(t\) to \(0\) or \(1\) gives a nodal curve and a toric monodromy pairing. At a prime where the approach has depth \(m\), the parabolic monodromy acts with a factor \(m\); if \(\ell\nmid m\) it contributes a residual transvection. Reduction near \(\infty\) has a different effect. A pole of depth \(n\) with \(r\nmid n\) contributes a projective rotation of order \(r\). Its eigenspaces either fail to be defined over the coefficient field or, at suitable base places, are interchanged by Frobenius. The two local elements therefore test different kinds of exceptional subgroup.

For the image criteria, call \(\ell\) permitted when it is odd, \(\ell\ne r\), and \((r,\ell)\ne(5,3)\). Write \(k=k_\lambda=\mathbf F_{\ell^f}\), \(Q=|k|\), and \(Nv=|\kappa(v)|\) for the norm of a base place. Use \(t=A/C\) in lowest terms with \(C>0\), and \(B=C-A\); thus \(A,B,C\) are pairwise coprime. The largest linear image allowed by the cyclotomic determinant is
\begin{equation}\label{eq:maxgroup}
 G_{\max}(k)=\{h\in\mathrm{GL}_2(k):\det h\in\mathbf F_\ell^\times\}.
\end{equation}

\begin{introtheorem}[Two local places and simultaneous maximality]\label{intro:thm:maximal}
Suppose \(\lambda\mid\ell\) is permitted. Take rational primes \(q_0,q_\infty\) not dividing \(2r\ell\) with
\[
\begin{gathered}
 v_{q_0}(t)=m>0\ \text{or}\ v_{q_0}(1-t)=m>0,\qquad \ell\nmid m,\\
 v_{q_\infty}(t)=-n<0,\qquad r\nmid n.
\end{gathered}
\]
If \(Nv_\infty\equiv-1\pmod r\) for a place \(v_\infty\mid q_\infty\) of \(K\), or if \(Q\equiv-1\pmod r\), then the residual image on \(J_t[\lambda]\) is \(G_{\max}(k)\).

In particular, suppose two distinct primes outside \(2r\) divide \(AB\) exactly once, and two distinct primes outside \(2r\), congruent to \(-1\bmod r\), divide \(C\) exactly once. Then the image is maximal for every permitted \(\lambda\) simultaneously. These conditions hold on a height-density-one set; even with \(A\) in place of \(AB\), the number failing the test at height at most \(H=\max(|A|,C)\) is \(O_r(H^2/\log\log H)\).
\end{introtheorem}

The proof of the two-place assertion is Theorem~\ref{thm:two}. The order-\(r\) rotation also excludes a proper subfield image: the least \(f\) with \(\ell^f\equiv\pm1\bmod r\) is the coefficient residue degree. To obtain the simultaneous assertion (Theorem~\ref{thm:density}), keep two candidates of each kind because \(\ell\) can disqualify at most one of them. Elementary counting of valuation-one primes gives the quoted estimate for failure of this sufficient condition. An abstract density-one assertion also follows from general specialization theory \cite[Theorem 1.1]{Zywina}; the local test identifies the parameters directly and treats the residual projections individually.

The Fermat parametrization puts both local tests out of reach at the coefficient characteristic of interest. For a primitive nonzero triple \(a^p+b^p=c^r\), put \(t=a^p/c^r\), so \(1-t=b^p/c^r\). At a prime \(q\nmid 2rp\) dividing \(a\) or \(b\), the approach to \(0\) or \(1\) has depth \(p\,v_q(a)\) or \(p\,v_q(b)\), respectively. At a prime \(q\nmid 2rp\) dividing \(c\), the pole has depth \(r\,v_q(c)\). Coprimality gives these valuations without cancellation.

For a permitted coefficient characteristic \(\ell=p\), the parabolic depth is therefore zero modulo \(\ell\) and the pole depth is zero modulo \(r\) at the respective ordinary places. Neither place supplies the primitive inertia element used in Theorem~\ref{intro:thm:maximal}. The density-one statement is about a set of rational parameters that \emph{do} supply those elements for every permitted coefficient prime. On the Fermat locus we need a different question: if a stable line exists, what must its two diagonal characters satisfy?

\subsection{What a reducible image forces}\label{intro:borel}

In a reducible rank-two representation the character of the stable line and the character of its quotient multiply to the residual cyclotomic character \(\bar\chi_\ell\). A character of uniformly bounded order on one of these two factors is useful only once its ramification is understood: even quadratic characters have infinitely many possible kernels if their ramification may move with \(t\). For \(s\in K^\times\) let \(\epsilon_s\) be the quadratic character of \(K(\sqrt s)/K\), and let \(\chi_r\) be that of \(M_r/K\), where \(M_r=\mathbf Q(\zeta_r)\).

\begin{introtheorem}[The small isogeny character]\label{intro:thm:character}
Outside an effective finite set of coefficient characteristics depending only on \(r\), if \(J_t[\lambda]\) is reducible then its semisimplification is \(\xi\oplus\bar\chi_\ell\xi^{-1}\) with
\[
 \xi^{2r}=1,\qquad
 (\epsilon_C\xi)^r=\chi_r\epsilon_d,\qquad
 d\in
 \begin{cases}
 \{\pm1,\pm2\},& r\equiv1\pmod4,\\
 \{\pm1,\pm2,\pm r,\pm2r\},& r\equiv3\pmod4 .
 \end{cases}
\]
On the denominator locus
\[
 \mathcal D_r=\{t\in U(\mathbf Q):r\mid v_q(C)\ \text{for every }q\nmid2r\}
\]
one has \(\xi^2=1\). The condition on \(C\) includes the coefficient characteristic.
\end{introtheorem}

The first step is to bound the tame signature at the coefficient places. A quadratic scalar twist removes the parity of the pole depth, so the semistable reduction extension has odd ramification index, \(1\) or \(r\). This excludes the intermediate weight of the general associated-character classification \cite[Corollary 5.18]{LV}. There is also a direct route: reciprocity on positive units eliminates nonconstant signatures, and a comparison with the possible Frobenius weights at a fixed auxiliary prime leaves the two endpoints (Proposition~\ref{prop:bounded}). The endpoints let us select a factor of bounded order, with zero signature after the local correction. The elementary construction is effective without GRH.

In the second step, \(\epsilon_C\) corrects the scalar at the poles, and taking an \(r\)-th power removes the surviving moving inertia there. The corrected power therefore belongs to a fixed ray class list. At each of a finite set of Frobenius tests, a bounded character forces toric reduction once \(\ell\) is large enough; a good fibre could not support the resulting fixed torsion over a residue extension of bounded degree. The toric sign then selects quadratic characters and forces Galois invariance. Invariance alone does not give descent to \(\mathbf Q\): the obstruction at even residue degree is precisely the one accounted for by \(\chi_r\). This yields the four or eight classes in Theorem~\ref{thm:sharp}. They describe the corrected character power, not every kernel of \(\xi\) on the unrestricted parameter line.

\subsection{One torsion module at the coefficient prime}\label{intro:torsion}

The next step is to realize the small factors by actual torsion points. A trivial character on a quotient line does not supply a fixed point in the torsion above it: the extension by the stable subline need not split. We use the rationality of \(t\) and the equivariance of the integral marking to transport the same subline or quotient orientation to every coefficient prime above \(\ell\). The common quadratic correction \(\kappa=\epsilon_C\vartheta\), where \(\vartheta=(\epsilon_C\xi)^r\), leaves a character of order dividing \(r\) at each marking. On \(\mathcal D_r\) the corrected characters are trivial.

\begin{introtheorem}[Simultaneous torsion and a coefficient-prime obstruction]\label{intro:thm:torsion}
Under the hypotheses of Theorem~\ref{intro:thm:character}, one common scalar twist and one isogeny of degree \(1\) or \(\ell^g\), compatible with real multiplication, give a principally polarized variety \(S/K\) with
\[
 W\subset S[\ell],\qquad W\simeq\mathcal O_K/\ell\mathcal O_K .
\]
Galois acts on each rank-one coefficient factor of \(W\) through a character of order dividing \(r\). All of \(W\) is rational over \(K\) if \(t\in\mathcal D_r\) or \(r\nmid |k^\times|\).

If moreover \(\ell\) is completely split in \(K\), \(\ell\ge7\) and \(\ell-1>r\), reducibility on \(\mathcal D_r\) implies \(\ell\mid AB\). For \(\ell\equiv-1\bmod r\) the same implication holds without the denominator condition.
\end{introtheorem}

If stable sublines already afford the corrected small factors, take their sum in \(J_t^{(\kappa)}[\ell]\). If the small factors occur only as quotients, let \(\mathscr H\) be the sum of their kernels, and set \(S=J_t^{(\kappa)}/\mathscr H\) over \(K\). The isogeny gives
\[
 0\longrightarrow\mathscr H\longrightarrow J_t^{(\kappa)}[\ell]
 \longrightarrow W\longrightarrow0,\qquad W\subseteq S[\ell].
\]
Each kernel line is isotropic, and distinct markings are orthogonal by self-adjointness of the real multiplication. Thus \(\mathscr H\) is maximal isotropic and \(\ell\) times the source polarization descends to a principal polarization on \(S\). This realizes the full rank-one RM module on a single abelian variety. In the quadratic case the rational scalar twist and isogeny of Theorem~\ref{thm:module} also realize the module over the fixed field \(M_r\). The single-coefficient construction on the reducible Fermat branch has a precedent in \cite[Proposition 2.4]{JaswalClass}.

Why does the simultaneous module exclude a good fibre at the coefficient prime? Choose one base place over a completely split \(\ell\). If \(\ell\nmid AB\), the twisted model has good reduction, including a good binomial model at a pole after the prescribed total ramification. The formal logarithm gives injective specialization of the rational \(\ell\)-torsion here. On the special fibre, Frobenius \(F\) and Verschiebung \(V\) satisfy \(F+V=[a_v]\) for one \(a_v\in\mathcal O_K\). On the reduced \(W\), \(F=1\) and \(V=0\). Thus \(a_v\equiv1\) modulo \emph{all} primes over \(\ell\), at this single base place. The norm and Weil bounds over \(\mathbf F_\ell\) force \(a_v=1\).

The resulting polynomial has only order-three roots modulo two. Yet the branch permutations of both the smooth Dickson fibre and the binomial pole fibre have order dividing \(2r\), and their two-torsion is unchanged by the scalar twist or the odd-degree isogeny. This contradicts the forced polynomial and proves the obstruction of Theorem~\ref{thm:coeffob}. The contradiction uses both an arithmetic statement at \(\ell\) and the geometric description of the full two-torsion. Over a larger residue field the same norm comparison need not force \(a_v=1\); at a parabolic coefficient place the lattice quotient can already supply a local generator.

\subsection{The ordering of a Cartan pair}\label{intro:cartan}

The second exceptional structure is a stable unordered pair of distinct coefficient lines, either rational or conjugate over the quadratic extension of the coefficient field. Its ordering character \(\eta\) records the permutation of the two lines. Here there is no choice of a small diagonal factor. The question is how \(\eta\) can ramify, and what an actual rational point of the corresponding normalizer curve must satisfy.

\begin{introtheorem}[Normalizer signs and ordered twists]\label{intro:thm:normalizer}
Suppose the projective image is contained in a split or nonsplit Cartan normalizer and \(\ell>2r+1\). Its ordering character \(\eta\) is unramified at all finite places outside \(2r\) and hence belongs to a finite list depending only on \(r\). A \(K\)-rational point on the marked normalizer curve above \(t\in U(\mathbf Q)\) lifts to a \(K\)-point on the ordered curve twisted by its ordering character.

At every \(v\mid q\) with \(q\mid AB\) and \(q\nmid 2r\ell\), the depth \(v_q(AB)\) is a multiple of \(\ell\), and
\[
 \eta(\Frob_v)=-1\ \Longrightarrow\ Nv\equiv-1\pmod\ell.
\]
For a nonsplit normalizer, \(Nv\equiv\eta(\Frob_v)\pmod\ell\).
\end{introtheorem}

At a coefficient place, projective inertia which reverses a Cartan pair would supply two tame characters of ratio \(-1\). Restriction across the odd ramification index preserves a nontrivial quadratic ratio, but the tame-weight interval is too short to admit it at the stated cutoff (Theorem~\ref{thm:characters}). At an ordinary parabolic place the toric eigenvalues of a Frobenius lift are \(u_v,u_vNv\), with \(u_v\) determined by the branch slopes. An element reversing the pair has trace zero; an element of a nonsplit Cartan which has both eigenvalues in the coefficient field is projectively scalar. This gives the two sign restrictions even when inertia has become trivial (Proposition~\ref{prop:toricsign}).

The arithmetic covers in Sections~\ref{sec:covers}--\ref{sec:ordering} use the actual integral torsion marking. The ordered-to-unordered map is an étale double cover of compact curves, since the boundary inertia orders are odd. Its fibre at a rational point is the ordering torsor; the indicated twist trivializes this torsor (Theorem~\ref{thm:ordering}). There is a separate descent question over the parameter line. In even coefficient residue degree the untwisted nonsplit ordered form need not descend, although its unordered form does. A finite list of ordering characters still indexes twists of curves that vary with \(\lambda\).

Level eleven at \(r=5\) illustrates what additional arithmetic can do. The known rational-value theorem for the genus-one quotient \cite[Propositions 7.9--7.10]{Jaswal11} rules out Borel structures above smooth rational parameters at both markings (Corollary~\ref{cor:level11}). Appendix~\ref{app:mark} compares the two marked equations, including the change of origin. It is the rational-value calculation, not the geometric monodromy or the branch partitions alone, that excludes the points.

\subsection{Auxiliary primes for the exponent-five CM comparison}\label{intro:division}

We now take \(r=5\). For a primitive odd \(5\)-unit solution of \(a^p+b^p=c^5\), the modular comparison gives vanishing modulo \(p\) of the full trace at good primes inert in \(M_5/K\) \cite[\S\S9.3--10]{CK}, \cite[Theorem 6.7]{Jaswal11}. The comparisons at all coefficient primes above \(p\) are needed to obtain a congruence for the full four-dimensional trace. A good prime where the integral trace is demonstrably nonzero therefore bounds \(p\) by the Weil bound. This concerns a specified CM comparison, independently of the general Borel character theorem.

On two-torsion, a five-cycle on the branch points forces the full trace to be odd. To use this test we need Frobenius elements which are both five-cycles and CM-inert. The joint two-division and cyclotomic field gives such elements exactly when \(-ab\) is not a square. In the square case every CM-inert permutation is a reflection: parity no longer distinguishes the trace from zero. A reflection has just one fixed branch point, and the square character of the branch derivative there distinguishes the two even traces modulo four. This explains why the derivative radicals, rather than the whole four-division field, suffice.

\begin{introtheorem}[Two detecting fields and effective witnesses]\label{intro:thm:fields}
Let \(a,b,c\) be pairwise coprime nonzero signed integers with \(a^p+b^p=c^5\), \((ab,10)=1\), and \(p\ge11\) prime, \(p\ne19\). On the two branches there are detecting fields \(H/\mathbf Q\) and Frobenius classes giving the following tests on the full integral trace \(A_{\mathfrak q}\):
\[
\begin{array}{lccc}
 \text{Square class of }-ab &[H:\mathbf Q] & A_{\mathfrak q} & \text{Density over }K,\mathbf Q\\
 \text{nonsquare}&40& p\bmod 2p &1/5,\ 1/10\\
 \text{square}&320& 2p\bmod 4p &1/4,\ 1/8 .
\end{array}
\]
In the square case the two-division field is \(M_5(\sqrt[5]{2})\), and \(H\) is its degree-sixteen derivative extension. An admissible rational witness \(q\nmid10abcp\) has \(q\equiv-1\bmod5\) and \(N\mathfrak q=q\). Put
\[
 R_4=10\!\!\prod_{\substack{q\nmid10\\4\nmid v_q(ab)}}q.
\]
Both \(p\) and an admissible \(q\) have absolute effective power bounds in \(2R_4\). Under GRH for \(\zeta_H\) and, if the prime-avoidance step is needed, for \(\zeta_{H(\sqrt p)}\), one can take \(q\ll\log^2(2R_4)\) and \(p\ll\log(2R_4)\), with absolute effective constants.
\end{introtheorem}

The field calculations are in Sections~\ref{sec:twofields} and \ref{derivative-radicals-and-the-trace-test}; the trace identity is Lemma~\ref{lem:reflection-trace}. On the square branch the derivative field is a proper subfield of the four-division field. Its signed reflections form one rational conjugacy class. Ramification and local sign tests already exclude primes dividing \(10abc\); we separately avoid the coefficient prime in the least-prime argument (Theorem~\ref{thm:effective}). The ramification calculation gives the dependence on fourth-power support; the exact discriminant refines the numerical bounds. The bounds can restrict any one hypothetical solution, while the support itself varies with the solution.

\subsection{What the coefficient prime can divide}\label{intro:applications}

At the coefficient prime the integral Frey equation is essential. A parameter pole at \(p\mid c\) can still give good binomial reduction, whereas \(p\mid ab\) gives toric reduction. The prior comparison on \(10\mid ab\) gives a quadratic small factor at each marking; on the odd \(5\)-unit branch it gives a specified CM model. These are distinct inputs \cite[Proposition 2.4 and Propositions 3.9--3.10]{JaswalClass}, \cite[Theorem 6.7]{Jaswal11}.

\begin{introtheorem}[Complementary Fermat restrictions]\label{intro:thm:fermat}
Let \(a,b,c\) be pairwise coprime nonzero signed integers satisfying \(a^p+b^p=c^5\), where \(p\ge31\) is prime and \(p\equiv1\bmod5\). Then
\[
 10\mid ab\ \Longrightarrow\ p\mid ab,\qquad
 (ab,10)=1\ \Longrightarrow\ p\nmid ab.
\]
On the odd \(5\)-unit branch, if \(p\equiv11\bmod20\) then \(5\mid c\); at \(p=31\) one has \(310\mid c\).
\end{introtheorem}

On the reducible branch the two coefficient markings at one good base place force the same relative trace to reduce to two signs. If the signs agree, the trace is that sign by the norm bound, and the two-torsion test contradicts it. Opposite signs force trace zero over \(\mathbf Q\); the remaining possibility is ruled out using the integral trace lattice of \(\mathbf Q(\sqrt5)\) and \(p\equiv1\bmod5\). This extends the comparison at a smooth finite residue to the good pole fibre when \(p\mid c\) (Theorem~\ref{thm:evenbranch}).

On the CM branch a coefficient-parabolic fibre would give the same unramified toric sign at both marks. The comparison instead prescribes the reductions of a nonrational CM relative trace. Equality with that sign at both coefficient primes would force equality in \(K\), again by a norm bound. Thus the parabolic reduction is impossible on this branch. For \(p=31\) an additional comparison of the good polynomials excludes the finite smooth residues. Some pole residues still match the CM polynomials, so the calculation yields a divisibility condition on \(c\) and not nonexistence (Theorem~\ref{thm:oddbranch}).

\subsection{Exact geometric endomorphisms and the coefficient place}\label{intro:quintic-endo}
For $r=5$ the geometric endomorphism hypothesis is accessible on a large part of the arithmetic locus. Irreducibility of the quintic guarantees a geometric field of endomorphisms. A potentially totally toric place then bounds the dimension of this field by the rank of the torus. This gives the following specialization theorem.
\begin{introtheorem}[Exact geometric real multiplication]\label{intro:thm:exactrm}
Let $r=5$. If $f_t=D_5+2-4t$ is irreducible over $K$ and $J_t$ has potentially totally toric reduction, then $\End_{\overline\Q}(J_t)=\End_K(J_t)=\OO_K$. In particular, for any primitive nonzero signed triple $a^n+b^n=c^5$ with $n$ positive and odd and $c$ even, the equality holds for the normalized pencil and its integral Frey twist.
\end{introtheorem}
An ordinary binomial pole can also supply geometric simplicity without the irreducibility hypothesis. Section~\ref{sec:exactrm} proves these statements, including the distinction between shallow and deep contact at five and the rational-root equations on the remaining branch. The result verifies the endomorphism hypothesis of the uniform image conjecture on these loci; it is not a large-image theorem by itself.

At good reduction over a completion above a split prime $\ell\equiv1\pmod5$, the integral RM idempotents give $\ell$-divisible groups of height two and dimension one. At an ordinary finite value, a parabolic value, or a pole, the local characters of the marked torsion produce large split eigenvalue ratios. If both factors are connected at good reduction, the local formal groups instead give the full nonsplit normalizer. This distinction gives Theorem~\ref{thm:coeff-quintic} for the whole split progression, with a separate argument at eleven. At eleven and thirty-one the common nonordinary residue is exactly the half residue.

\subsection{The exceptional representations at eleven}\label{intro:quintic-eleven}
At eleven the arithmetic exclusion of Borels and split normalizers and the coefficient-place calculation leave the full linear group and the full nonsplit normalizer. In the latter case the local projective Cartan has order twelve, and the ordering character identifies the field over which the projective representation is cyclic. The local characters and a ray class calculation identify this representation with that of the half fibre at the same marking. Dyadic stable reduction then forces $v_2(t)=-1$ for every exceptional parameter. A primitive untwisted Frey parameter cannot have this valuation, so its image at eleven is full.
\begin{introtheorem}[Maximal image and the exceptional representation at eleven]\label{intro:thm:eleven}
At either of the two markings, every smooth rational parameter $t$ has image $\GL_2(\F_{11})$ unless
\[
 t=\frac{x^{11}}{2z^5},\qquad x^{11}+y^{11}=2z^5,
\]
where $x,y,z$ are primitive nonzero odd signed integers, $z>0$ and $5\nmid xy$. In the nonsplit-normalizer case the projective representation is that of $t=1/2$ at each marking, and the two linear representations differ from those of the half fibre by a common quadratic twist. The known exceptional half fibre has geometric endomorphism algebra $M_2(\Q(\sqrt{-5}))$.

In particular, for every primitive nonzero signed solution of $a^n+b^n=c^5$ with positive odd $n$, the normalized and integral Frey models have full mod-eleven image at both markings over $K$ and over $M$.
\end{introtheorem}
The coefficient-two equation is a necessary condition, not a converse. Sections~\ref{sec:projective11} and \ref{sec:dyadic11} prove the image statement by a finite ray-character calculation and dyadic stable reduction; the latter distinguishes depths two and three from the half fibre on odd Tate modules. Corollary~\ref{cor:frey11} completes the maximal-image theorem on the untwisted Frey locus. Part~\ref{part:quotient-arithmetic} studies the separate, still open problem of classifying all exceptional rational parameters.

\subsection{The line covers at thirty-one}\label{intro:quintic-thirtyone}
The same coefficient-place method excludes exceptional polyhedral groups throughout the rational pencil at thirty-one and precludes a stable line over $M$ in the half residue disc. The marked Hecke quotient of the line cover has genus four, and exact Frobenius traces distinguish the Jacobians for its two markings even over $M$ (Theorem~\ref{thm:line31}). This smaller quotient realizes the line condition occurring in the two distinct modular branches.
\begin{introtheorem}[Complementary restrictions at exponent thirty-one]\label{intro:thm:thirtyone}
If $a^{31}+b^{31}=c^5$ is a primitive nonzero signed solution, the remaining branches after the mixed-case exclusions satisfy
\[
 10\mid ab\ \Longrightarrow\ 71610\mid ab,\qquad
 (ab,10)=1\ \Longrightarrow\ 2076690\mid c.
\]
The reducible branch has one common small quadratic character at both marks. The CM branch has the two pairs of conjugate $M$-lines prescribed by the same CM comparator. These conditions are necessary without a height restriction.
\end{introtheorem}
The proof is in Section~\ref{sec:fermat31}, using the marked coefficient-place and auxiliary trace comparisons. The same section determines the minus $5$-primary class group of $\Q(\zeta_{155})$. Neither the full rational-value classification at level thirty-one nor a nonexistence theorem for the signature is asserted.

\subsection{Fixed level curves and varying Jacobians}\label{intro:guide}

This article is an arithmetic counterpart to \cite{TiwariTMC}. The fixed-curve results meet the arithmetic considered here at the marked exceptional-image curves. The companion studies the Jacobians of the \emph{fixed curves}: cuspidal divisors, integral correspondences, saturated quotients, boundary--compact congruence orders and relative homology extensions. Here the Jacobian \emph{varies} with \(t\); its residual representation determines whether a line or pair is an arithmetic point on one of those fixed covers. The correspondence results can help identify quotients on which to study such points. The character and torsion arguments here do not use the prime-square saturation theorem, and a rational point at prime level need not lift to prime-square level.

At \(r=5\) the explicit realization of the real multiplication surface, its integral monodromy and the marked level-eleven covers in \cite[Theorems 1.1, 1.4 and Proposition 1.2]{TiwariTTV} are the direct geometric antecedent. The results here concern arithmetic specialization and varying coefficient primes. The families of signature \((5,5,\infty)\) in \cite{TiwariDG} have two finite-order local monodromies and one parabolic value. They supply the interior equal-signature quotients of the common construction; the two trace axes instead recover the minus pencil with two parabolic values. The geometric antecedents are thus used for distinct but related arithmetic systems.

A complementary aspect of the arithmetic of specializations is the study of algebraic values of differential-equation solutions on Shimura curves. In joint work with Yifan Yang and Fang-Ting Tu \cite{TiwariYangTu} we investigate hypergeometric values; for the Heun functions associated with the Shimura curves of discriminants 14 and 15, see \cite{ReddyTiwariHeun}. The focus here is on the Galois representations of the specialized abelian varieties rather than on algebraic values of the corresponding functions.

The common foundations are Sections~\ref{sec:rm}--\ref{sec:reflection-general}. Part~\ref{part:integral} develops the marked arithmetic plane, its local obstruction and its exact intersections. Part~\ref{part:images} develops the general residual-image criteria, marked exceptional structures, joint images and endomorphism arithmetic, and culminates in the fixed-level specialization theorem. The ordinary obstruction is not a premise of the joint-image theorem; both use the common lattices and the compatible trace data. Part~\ref{part:quotient-arithmetic} passes from the varying Jacobians to the fixed curves classifying their exceptional structures. Its rank and logarithm results are independent of the already obtained Frey-locus conclusion. Part~\ref{part:fields} treats detecting fields and the two distinct Fermat comparisons; the point interpretation at thirty-one uses the marked geometry of Section~\ref{sec:line31}. The conclusion separates these results from the remaining uniformity and rational-value questions.

\setcounter{tocdepth}{1}
\pdfbookmark[1]{Contents}{contents}
\tableofcontents

\section{The hypergeometric pencil and its torsion}\label{sec:rm}

The local arguments require an integral marking of the torsion, while the Frobenius obstructions also use the action on the branch points. Both can be read from the monic equation. We write \(K=K_r\), \(M=M_r=\mathbf Q(\zeta_r)\), and \(A_{r,t}=J_t=\operatorname{Jac}(C_{r,t}^{-})\). For each base place \(v\mid q\) with \(q\nmid r\), write \(Q_v=Nv=q^{f_q}\); for a coefficient prime \(\lambda\mid\ell\), keep \(Q=|k_\lambda|=\ell^f\). A place called \emph{ordinary} in a prime-to-\(\ell\) argument means \(q\nmid2r\ell\), irrespective of the reduction type of \(J_t\). Frobenius is arithmetic throughout. The group \(\operatorname{Gal}(K/\mathbf Q)\) in the signature argument acts on the coefficient marking as well as on the base places.

\textbf{Conventions.} Use the monic recurrence \(D_0=2,\ D_1=X,\ D_{j+1}=XD_j-D_{j-1}\), which gives the required identity \(D_r(s+s^{-1})=s^r+s^{-r}\). Write \(\omega_j=\zeta_r^j+\zeta_r^{-j}\), \(1\le j\le g\), and \(P_\pm(X)=\prod_{j=1}^g(X\mp\omega_j)\). The sign convention is that \(P_+\) has roots \(+\omega_j\). Over any characteristic prime to \(2r\) one has \begin{equation}\label{eq:dickson-factor}
D_r(X)-2=(X-2)P_+(X)^2,\qquad
D_r(X)+2=(X+2)P_-(X)^2.
\end{equation} Indeed, after substituting \(X=s+s^{-1}\) the first left side is \((s^r-1)^2/s^r\). The map \(s\mapsto s+s^{-1}\) is unramified at the nontrivial \(r\)-th roots (which pair by inversion); it has index two at \(s=1\) over \(X=2\). This gives the stated multiplicities and degrees; the second formula follows from oddness. The \(g\) roots are pairwise distinct and differ from the simple root. Also \(X P_-(X^2-2)=D_r(X)\): with \(X=s+s^{-1}\), the roots of \(D_r\) have \(s^r+s^{-r}=0\), i.e. \(s^{2r}=-1\). The zero \(X=0\) comes from \(s^2=-1\); the other values of \(X^2-2=s^2+s^{-2}\) are the \(-\omega_j\). This proves the monic identity, and the displayed factorizations show the only singular finite parameters in characteristic away from \(2r\) are \(0,1\) (differentiate \(D_r(s+s^{-1})\) to see that the critical values are exactly \(\pm2\); the points \(s=\pm1\) lie above the simple roots in \eqref{eq:dickson-factor}).

This is the minus pencil of Darmon \cite[\S1.3, equations (3) and (5), Thm.~1.10]{Darmon}. Tautz--Top--Verberkmoes \cite[Thm.~1 and Prop.~3]{TTVorig} use the additive constant \(2-4t\), and Darmon--Mestre \cite[\S2, equation (3)]{DM} use \(s=2t-1\) in \(y^2=D_r(x)-2s\). These are changes of parameter without a twist. As computed in Section~\ref{sec:local}, the geometric projective boundary orders are \((\infty,\infty,r)\) in the order \((0,1,\infty)\) in characteristic zero; this is the \((r,\infty,\infty)\) pencil of the equation of signature \((p,p,r)\), and not the \((r,r,\infty)\) pencil for the interchanged signature. For the specialization \(t=a^p/c^r\), put the normalized fibre and its integral monic model side by side:
\begin{equation}\label{eq:normalized-integral}
 y^2=D_r(x)+2-4t,\qquad
 Y^2=c^r\bigl(D_r(X/c)+2-4t\bigr).
\end{equation}
Under \(X=cx,\ Y=c^g y\) the second equation becomes \(y^2=c(D_r(x)+2-4t)\). It is a scalar quadratic twist. Such twists leave projective images and determinants unchanged; whenever projective special-linear containment holds, the linear argument of Section~\ref{sec:images} applies also to the twist.

\textbf{An integral correspondence defined over \(K_r\).} For fixed \(t\) put \(b=2-4t\). Use the smooth projective curve with affine model \[
\widetilde C:\ v^2=u(u^{2r}+b u^r+1)
\] of genus \(r\). It is smooth since \(t\ne0,1\). The automorphisms \[
a:(u,v)\longmapsto(\zeta_r u,\zeta_r^{g+1}v),\qquad
j:(u,v)\longmapsto(u^{-1},v/u^{r+1})
\] satisfy \(jaj=a^{-1}\). The map \(\pi:(u,v)\mapsto(u+u^{-1},v/u^{g+1})\) is the degree-two quotient by \(j\). The correspondence \(R=\pi_*a_*\pi^*\) on \(A_{r,t}\) is an integral endomorphism. In particular, the computation of its action does not use division by two on the Tate lattice. The identity \(\pi^*\pi_*=1+j_*\) gives \(\pi^*R=(a_*+a_*^{-1})\pi^*\) and \(\pi_*a_*\pi^*=\pi_*a_*^{-1}\pi^*\). Inversion of \(\zeta_r\) therefore fixes \(R\). Pullback and norm are adjoint for the canonical principal polarizations, and \(a_*\) is a polarization-preserving automorphism, so \(R\) is Rosati self-adjoint.

For clarity, on \(\widetilde C\) the differentials \(\eta_i=u^{i-1}du/v\) for \(1\le i\le r\) satisfy \[
a^*\eta_i=\zeta_r^{i-(g+1)}\eta_i,\qquad j^*\eta_i=-\eta_{r+1-i}.
\] The pullbacks of differentials on \(C_{r,t}^-\) form the \(j\)-invariant subspace, spanned by \(\eta_i-\eta_{r+1-i}\) for \(1\le i\le g\). Thus \(R\) has the \(g\) eigenvalues \(\omega_j\), once each on holomorphic differentials, and twice each on rational Betti cohomology. For the induced endomorphism one can use either the trace of differentials or Rosati adjunction to compute it as \(a^*+a^{-*}\) there. Faithfulness of the tangent action in characteristic zero shows that the minimal polynomial of \(R\) is the minimal polynomial of \(\omega_1\). Hence \(R\) realizes \(\mathcal O_{K_r}=\mathbf Z[\omega_1]\) integrally. Replacing \(\zeta_r\) by \(\zeta_r^j\) replaces \(R\) by the image of \(\omega_j\): this follows on the invariant subspace from the same computation, or by the Dickson recurrence on the correspondences. The \(g\) conjugate endomorphisms are distinct, so the field of definition of the \textbf{specified} action is exactly \(K_r\). This does not identify the full endomorphism algebra of a smooth fibre. The construction also works over the smooth family.

\textbf{Rank and determinant on actual torsion.} For \(\ell\ne r\), \(\mathcal O_{K_r}\otimes\mathbf Z_\ell\) is a product of unramified DVRs \(\mathcal O_{K_r,\lambda}\). Each summand of \(T_\ell A_{r,t}\) is a free module of rank two over the corresponding DVR: the rank follows from the characteristic polynomial just computed and Betti--étale comparison, and torsion freeness gives freeness. At \(\ell\ne r\), reducing these summands gives exactly \[
A_{r,t}[\ell]=\bigoplus_{\lambda\mid\ell}A_{r,t}[\lambda],\qquad
\dim_{k_\lambda} A_{r,t}[\lambda]=2.
\] The involution on the coefficient ring induced by Rosati is trivial. If \(E_\ell\) is the alternating \(\mathbf Z_\ell(1)\)-valued Weil form, use the perfect trace pairing on the unramified coefficient algebra to define the coefficient-valued form \(\langle\ ,\ \rangle\) by \[
\operatorname{Tr}\!\left(d\langle x,y\rangle\right)=E_\ell(dx,y)\quad\text{for all }d.
\] Self-adjointness gives bilinearity over the coefficient algebra and alternation, and perfection follows from that of \(E_\ell\) and of the trace. On each rank-two summand the scalar similitude \(\chi_\ell\) is the determinant. Thus \(\det\bar\rho_{r,t,\lambda}=\bar\chi_\ell\) over \(K_r\), with image \(\mathbf F_\ell^\times\), because \(K_r\cap\mathbf Q(\zeta_\ell)=\mathbf Q\) for \(\ell\ne r\) (a common subfield is unramified over \(\mathbf Q\) at all finite primes). This proof also applies on the generic torsion local system. Thus the residual representation is the reduction of the geometric Tate lattice with the specified RM.

\subsection{Branch points and the two-division representation}\label{sec:branches}

The following calculation will be used in two ways. At a completely split coefficient prime it limits the possible Frobenius actions on two-torsion. At exponent five the same action detects a particular Frobenius class in a global division field.

\begin{lemma}[Branch permutations]\label{lem:branch-permutation}
Let \(C:y^2=f(x)\) with \(f\) separable of odd degree \(d=2g_C+1\ge3\) over a field of characteristic different from \(2\). If \(W_j\) are its finite ramification points, then the classes \([W_j-\infty]\) identify \(J(C)[2]\) with the permutation module on the finite roots over \(\mathbf F_2\) modulo the all-ones line. This is also the augmentation summand, and the action of permutations on it is faithful.

Suppose the characteristic is prime to \(2r\) and \(t\ne0,1\). For the Dickson polynomial \(D_r(x)+2-4t\), choose \(w+w^{-1}=4t-2,\ z^r=w\), and label the roots by \(x_j=\zeta_r^jz+\zeta_r^{-j}z^{-1}\). An automorphism sending \(\zeta_r\) to \(\zeta_r^e\) and \(z\) to \(\zeta_r^b z^\eta\), with \(\eta=\pm1\), acts by \(j\mapsto\eta(ej+b)\). Over a finite field of size \(Q_v\), \(e\) for arithmetic Frobenius is \(Q_v\bmod r\). For a binomial \(x^r-\gamma^r\) with \(\gamma^r\) nonzero in the base field, the labels \(\gamma\zeta_r^j\) instead give \(j\mapsto Q_v j+b\) for Frobenius, with \(\gamma^{Q_v}=\zeta_r^b\gamma\).
\end{lemma}

\begin{proof}
Twice \([W_j-\infty]\) vanishes by the divisor of \(x-x_j\), and the sum vanishes by the divisor of \(y\). A principal divisor belonging to a proper nonempty subset would require a function regular off \(\infty\) with pole order \(<d\) there and with simple zeros at those points. The affine coordinate ring has basis of the forms \(x^i,x^iy\) with distinct pole orders \(2i,2i+d\). Thus the function would be a polynomial in \(x\), whose zero orders at branch points are even. The relation space is exactly the all-ones line, so the quotient has dimension \(d-1\), the dimension of \(J(C)[2]\). As \(d\) is odd, the quotient identifies with the augmentation summand; the images of the coordinate vectors are distinct, which proves faithfulness. The argument works equally for a nonmonic \(f\).

For the Dickson model the identity \(D_r(s+s^{-1})=s^r+s^{-r}\) gives the asserted roots. The equality \(s+s^{-1}=s'+s'^{-1}\) forces \(s'=s\) or \(s^{-1}\). The latter identification for two labels would give \(w=w^{-1}\), which is excluded by \(t\ne0,1\). Applying the automorphism to \(s=\zeta_r^jz\) and using invariance under inversion gives the affine formula. For the binomial the affine formula follows by applying Frobenius to \(\gamma\zeta_r^j\).
\end{proof}

In particular, an overall scalar in the hyperelliptic equation does not affect two-torsion. Equivalently, the scalar quadratic twist acts on the Jacobian by \([-1]\), which is trivial at level two.

\section{Reduction at the three boundary points}\label{sec:local}

Near a node, depth multiplies the integral monodromy pairing. Near a pole, depth controls the order of the rotation left after a scalar twist. We compute both local actions and keep track of the Frobenius signs on the toric grades, which remain meaningful when the residual transvection vanishes.

\subsection{Parabolic degeneration and the integral monodromy pairing}\label{sec:nodes}

Let \(q\nmid 2r\), take any place \(v\mid q\) of \(K_r\), and work over its strictly henselian completion. The valuations of rational inputs are unchanged because \(K_r/\mathbf Q\) is unramified at \(q\). If \(v_q(t)>0\), the special fibre has equation \(y^2=(x+2)P_-(x)^2\); if \(v_q(1-t)>0\), it has \(y^2=(x-2)P_+(x)^2\). The normalization, obtained by dividing \(y\) by \(P_-\) at \(0\) and by \(P_+\) at \(1\), has equation \(y_0^2=x+2\) or \(y_0^2=x-2\) and is rational. Each double root is an ordinary node, and these are all the singularities. In the odd-degree chart at infinity the equation is \(Y^2=X(1+O(X))\), with \(X=1/x,\ Y=yX^{g+1}\), so infinity is smooth.

At a double root use the local parameter \(w=P_-(x)\sqrt{x+2}\) or \(w=P_+(x)\sqrt{x-2}\). The square root of the unit exists in the completed strict local ring, and the derivative of \(w\) is a unit at the root. The exact local equations in the total space are \[
(y-w)(y+w)=-4t\quad\text{or}\quad(y-w)(y+w)=4(1-t),
\] respectively. These are node smoothings of thickness \(m=v_q(t)\) or \(m=v_q(1-t)\). The special curve is irreducible with one rational normalized component; its graph has one vertex and \(g\) loops. Resolving a node of thickness \(m\) replaces its edge by a chain of \(m\) unit-length edges. In the integral cycle basis consisting of the \(g\) loops, the monodromy pairing on the character lattice \(X\) of the torus is therefore \textbf{\(mI_g\)}. In particular the abelian part of the special identity component is zero.

For \(\ell\ne q\), the integral toric Tate filtration, identifying the period lattice via the principal polarization, is \begin{equation}\label{eq:toric-filtration}
0\longrightarrow X^\vee\otimes\mathbf Z_\ell(1)
\longrightarrow T_\ell A_{r,t}
\longrightarrow X\otimes\mathbf Z_\ell\longrightarrow 0 .
\end{equation} Both graded pieces are free and inertia acts trivially on them. The integral monodromy formula factors \(\sigma-1\) through the quotient and the submodule by the map \(t_\ell(\sigma)\,mI_g\), where \(t_\ell\) is the \(\ell\)-component of the tame character. This is the graph-lattice form of \cite[Exp. IX, \S 12, Thm. 12.5]{SGA7}: the regular resolution gives the same length pairing, and taking the toric Tate filtration preserves integrality before reduction. Choose \(\sigma\) with tame character a unit after trivializing the Tate twist. If \(\ell\nmid m\), \(\sigma-1\) on the full residual module has square zero and rank \(g\) over \(\mathbf F_\ell\). If \(\ell\mid m\), the entire mod-\(\ell\) inertia action is trivial. These assertions include the two cusps individually, and do not require split reduction over the original residue field.

This inertia commutes with the marked \(\mathcal O_{K_r}\) action over \(K_r\). On \(A[\lambda]\) the rank of the square-zero operator is at most one over \(k_\lambda\). Its \(\mathbf F_\ell\)-rank on \(A[\ell]\) is the sum of these ranks weighted by \(f_\lambda\), and \(\sum_{\lambda\mid\ell} f_\lambda=g\). When the rank is \(g\), all factors have rank one. Each gives a nontrivial unipotent transvection of \textbf{projective order \(\ell\)}: \((1+N)^i=1+iN\) and is not a scalar for \(0<i<\ell\).

\subsection{Frobenius on the toric grades}\label{sec:toric}

\begin{lemma}[Toric Frobenius sign]\label{lem:toric-sign}
At a parabolic specialization \(v\mid q,\ q\nmid2r\), Frobenius acts on the toric character lattice \(X\) by one sign \(u_v\), given by \eqref{eq:toric-sign} below. For \(\ell\ne q,r\), on each marked constituent the residual Frobenius eigenvalues are \(u_v,Q_vu_v\), with \(Q_v=Nv\). In the integral Frey model at a parabolic place with \(c\) a unit, a scalar twist by \(c\) multiplies the sign by \(\epsilon_c(\Frob_v)\).
\end{lemma}

\begin{proof}
Write \(b=0\) or \(1\) for the parabolic value. The toric lattice is the graph lattice of the nodal fibre. For the rank and duality of its grades use \eqref{eq:toric-filtration}.
The RM acts on this sequence through endomorphisms of the semiabelian model; Rosati self-adjointness identifies the two coefficient actions by duality. The monodromy map is the pairing multiplied by the tame character; it is an isomorphism between the two untwisted graded pieces over \(\mathbf Q_\ell\). On each \(\lambda\)-factor the ranks of the two grades are thus equal, and sum to two. They are each free of rank one over the unramified coefficient ring \(\mathcal O_{K,\lambda}\), before reduction. The statement holds before reduction on the integral lattice. See \cite[Exp. IX, \S\S 10--12, in particular Thm. 12.5]{SGA7} and the pairing above.

Every node has rational \(x\)-coordinate over the residue field of \(K_v\). Frobenius can reverse the orientation of a loop only by exchanging the two points over that node on the normalization. For \(j/2\) interpreted modulo \(r\), set \(a_j=\zeta_r^{j/2}-\zeta_r^{-j/2}\); \(a_j^2=\omega_j-2\). At \(1\) the two points have \(y_0=\pm a_j\); at \(0\) they have \(y_0=\pm i a_j\). These branch points stay distinct at places away from \(2r\). Since \(Nv\equiv\pm1\bmod r\), Frobenius acts with the same sign at every node. Write \(\chi_r\) for the quadratic character of \(\mathbf Q(\zeta_r)/K\) and \(\chi_{-1}\) for that of \(K(i)/K\). Then the Frobenius action on \(X\) is scalar with sign \begin{equation}\label{eq:toric-sign}
 u_v=
 \begin{cases}
 (\chi_r\chi_{-1})(\operatorname{Frob}_v),& b=0,\\
 \chi_r(\operatorname{Frob}_v),& b=1.
 \end{cases}
\end{equation} Its action on the dual lattice is the inverse sign, which is the same, and on the Tate twist it is \(Nv\). Consequently, for \(\ell\ne q,r\), the two residual eigenvalues of a Frobenius lift, with multiplicities on each coefficient factor, are \(u_v, (Nv)u_v\) in \(k^\times\). This calculation includes nonsplit toric reduction and does not assume Frobenius semisimplicity. It uses arithmetic, not geometric, Frobenius; signs on the graph do not depend on a choice of loop orientation.
The graph description itself is independent of \(\ell\). A unit twist multiplies the slope square classes by that unit, giving the last assertion.
\end{proof}

\subsection{Odd-index reduction at a pole}\label{sec:poles}

At a place \(v\mid q\), \(q\nmid2r\), put \(F=K_v\) and fix a uniformizer \(\pi_F\). When \(t\) and \(1-t\) are units the factorization argument of Section~\ref{sec:rm} gives good reduction. At a parabolic place the preceding node calculation gives semistable reduction over \(F\), with no ramified extension needed. The pole case admits an odd-index reduction after a scalar quadratic twist. The corresponding geometric construction appears in \cite[proof of Thm.~1.10(3)]{Darmon}; the following integral scaling applies at every arithmetic pole away from $2r$, including the coefficient characteristic.

Put \(n=-v(t)>0\), choose \(\epsilon\in\{0,1\}\) with \(\epsilon\equiv n\bmod 2\), and twist to \[
 y^2=\pi_F^\epsilon(D_r(x)+2-4t).
\] If \(r\mid n\), take \(L=F\) and \(a_0=\pi_F^{n/r}\). Otherwise take \(L=F(u)\) with \(u^r=\pi_F\) and \(a_0=u^n\). The latter polynomial is Eisenstein, so the degree and ramification index are both \(r\), and the extension is tame. In both cases \(a_0^r=\pi_F^n\). With \(X=a_0x\), \(Y=\pi_F^{(n-\epsilon)/2}y\), and \(D_r(x)=x^r+\sum_{j<r}c_jx^j\), the equation becomes \[
Y^2=X^r+\sum_{j<r}c_j a_0^{r-j}X^j+\pi_F^n(2-4t).
\] All coefficients are integral. Its special fibre is \(Y^2=X^r+d_0\), \(d_0=-4\overline{\pi_F^n t}\ne0\). The affine polynomial and its derivative \(rX^{r-1}\) are coprime. At infinity \(U=1/X\), \(V=YU^{g+1}\) give \(V^2=U(1+O(U))\), smooth at \(U=V=0\). This proves good reduction after the indicated extension, of absolute ramification index \(e_v(t)\) when \(q=\ell\ne r\) (defined in \eqref{eq:odd-index}).

The indices \(1\) and \(r\) are exact for these constructions. In fact the index \(r\) is necessary for good reduction after any quadratic twist when \(r\nmid n\). Adjoin \(\mu_r\) by an unramified extension to compute inertia. A generator sends \(u\) to \(\xi u\) and gives the special-fibre rotation \(h:(X,Y)\mapsto(\xi^{\pm n}X,Y)\), with the sign depending on the descent convention. Its quotient has function field generated by \(Y\), so \(1+h+\cdots+h^{r-1}=0\) on the special Jacobian by pullback of the norm onto a genus-zero curve. On a Tate module of auxiliary characteristic different from the residue characteristic and \(r\), this implies that the inertia action has exact order \(r\). Passing from the parity twist to any other quadratic twist multiplies the Galois action by a scalar sign; squaring the element retains order \(r\). An extension giving good reduction must kill this order-\(r\) part of inertia by the good reduction criterion.

The quadratic twist uses the hyperelliptic involution, hence \([-1]\) on the Jacobian. It commutes with the marked \(\mathcal O_K\) action, which descends with the twist; the marking is still integral. On the actual \(\lambda\)-torsion the twist multiplies \(\bar\rho_{t,\lambda}\) by the scalar quadratic character. It leaves both the projective map and \(\eta_{t,\lambda}\) unchanged. For good or semistable reduction use the untwisted variety and \(L=F\). For poles use the twist just constructed. In either case \([I_F:I_L]=e(L/F)\) for the chosen embeddings into an algebraic closure: \(I_L=G_L\cap I_F\) and the inertia index is the degree after compositing with the maximal unramified extension of \(F\). This index is odd even if \(L/F\) is not Galois. In particular restriction to \(I_L\) cannot kill a nontrivial quadratic character of \(I_F\).

For \(q\ne\ell,r\) the norm relation for the rotation and the cyclotomic determinant imply that on every residual RM factor the order-\(r\) part has reciprocal primitive \(r\)-th-root eigenvalues. They are distinct and their ratio has order \(r\). Thus projective inertia at a pole is cyclic of exact order \(r\) if \(r\nmid n\) and trivial if \(r\mid n\). The geometric traits at \(0,1,\infty\) give projective inertia orders \((\ell,\ell,r)\) by the same node and pole models. In particular the scalar quadratic part of the original pole inertia is irrelevant here.

In the tame quotient a lift $\varphi$ of arithmetic Frobenius over $F$ acts on the projective rotation by
\begin{equation}\label{eq:tame}
\varphi h\varphi^{-1}=h^{Nv}.
\end{equation}
Indeed, after the unramified adjunction of $\mu_r$, one may lift Frobenius by fixing $u$; it sends $\xi$ to $\xi^{Nv}$. Wild inertia is projectively trivial by the tame good-reduction extension. The formula uses the residue cardinality of the original field $F$, not of the auxiliary field. If $Nv\equiv-1\pmod r$ and $r\nmid n$, \eqref{eq:tame} exchanges the two inertia eigenlines and proves absolute irreducibility on the decomposition group: any invariant geometric line would be one of them and could not be fixed by $\varphi$.

For any rational prime \(a\ne r\), the residue degree in \(K_r\) is the order of its class in \((\mathbf Z/r)^\times/\{\pm1\}\), since Frobenius acts as \(\zeta_r\mapsto\zeta_r^a\). Therefore \(N v\equiv\pm1\pmod r\) above \(q\), with the negative sign just for \(\operatorname{ord}_r(q)\) even. If \(Nv\equiv+1\) and \(r\nmid n\), Frobenius commutes with the rotation, preserving the two geometric eigenlines, and the entire local group preserves them (it is topologically generated by inertia and a Frobenius lift). The rotation has a \(k\)-line if and only if \(r\mid Q-1\). When \(Q\equiv-1\pmod r\), it has \textbf{no \(k\)-line} even if \(Nv\equiv+1\). This is the second Borel exclusion in Theorem~\ref{thm:two}; in that case it is a statement over \(k\), not local absolute irreducibility.

\subsection{The local alternatives}\label{sec:reduction-summary}

For the parity-corrected model the ramification index needed for semistable reduction at a place \(v\mid q\), \(q\nmid 2r\), is
\begin{equation}\label{eq:odd-index}
 e_v(t)=
 \begin{cases}
 r,&v(t)<0\text{ and }r\nmid v(t),\\
 1,&\text{otherwise}.
 \end{cases}
\end{equation}
The model and the degree of the extension are valid also at \(q=\ell\). The rightmost column of the following table concerns \emph{only} \(q\ne\ell\) and the projective representation of the original fibre (which does not depend on the scalar twist).
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lXl@{}}
\toprule
Parameter at \(v\) & Integral reduction after the indicated correction & Residual inertia \\
\midrule
\(t,1-t\) units & Good over \(K_v\) & Trivial \\
Approaches \(0\) or \(1\) & Totally toric over \(K_v\), with graph pairing \(mI_g\) & Order \(\ell\) if \(\ell\nmid m\), else \(1\) \\
Pole of depth \(n\) & Parity twist; good after total index \(1\) or \(r\), with the same residue field & Order \(r\) if \(r\nmid n\), else \(1\) \\
\bottomrule
\end{tabularx}
\end{center}

\section{The integral common arithmetic system}\label{id:sec:integral}

On a cyclic specialization, the norm column for elliptic transfer augments to $r$. The augmentation-zero complement therefore maps to $\delta T_rD_j$ in the quotient, as Proposition~\ref{id:prop:gluing} will show. Since the quotient has rank two over $O$, this accounts for the index $r^2$. To retain the difference between these lattices for all cyclic specializations at once, we compute signed homology before specializing, follow the elliptic transfer through the quotient maps and pass from the rotations to their traces by two independent inversions.

Let $r$ be an odd prime, $d=(r-1)/2$, $K_r=\Q(\zeta_r)^+$ and $O=\Z_r[\zeta_r+\zeta_r^{-1}]$. For $h=t/(t-1)$ on $U=\mathbf P^1-\{0,1,\infty\}$, set
\[
 H=\frac{x(x-1)}{x-h},\qquad G=\frac{h(x-1)}{x(x-h)}.
\]
The composite Kummer construction $w^2=H$, $A^r=H$, $B^r=G^2$ will be denoted by $\Sigma$. Write $X,Y$ for the rotations of $A,B$. With $C_n(z+z^{-1})=z^n+z^{-n}$ and $P_r(s)=s(1+\sum_{n=1}^d C_n(2+s))$, put
\[
 C_r=\Z_r[u,v]/(P_r(u),P_r(v)),\qquad
 u=X+X^{-1}-2,\quad v=Y^2+Y^{-2}-2.
\]
Let $\delta_i=\zeta_r^i+\zeta_r^{-i}-2$, $\delta=\delta_1$, and let $\chi_{r,\mathrm{cyc}}$ be the $r$-adic cyclotomic character. The connected quotient $D_j$ and the elliptic augmentation are described below.
\begin{theorem}\label{id:thm:integral}

For every odd prime $r$, the signed cover $\Sigma$ over $U$ admits a free rank-two arithmetic module $P$ over $C_r$, with continuous $C_r$-linear action of $\pi_1(U_{K_r})$ of determinant $\chi_{r,\mathrm{cyc}}$. The augmentation realizes $T_rE_h$; for odd $j$ with $1\le j\le r-2$ the evaluations $(u,v)=(\delta_{mj},\delta_{2m})$, $m\in(\Z/r)^\times$, identify $P\otimes_{C_r}O$ with the actual connected quotient Tate lattice $T_rD_j$ in the corresponding coefficient embedding. Over $\Q$ the action is semilinear through the cyclotomic powering of the deck variables.

\end{theorem}

Throughout this section let $K=K_r$, $L_r=\Q(\zeta_r)$, $O_L=\Z_r[\zeta_r]$, $C=C_r$, and use the abbreviations $u_i=\delta_i$. All curve equations denote smooth projective normalizations over the smooth parameter line. We write $J(C_0)=\Jac(C_0)$ for a curve $C_0$, and use compact homology on geometric complex fibres, identified by comparison with covariant Tate homology. The raw elliptic curve $E=E_h$ has equation $w^2=H$, or, with $y=(x-h)w$, $y^2=x(x-1)(x-h)$. The superscript minus on $V_\Sigma^-=H_1(\Sigma,\Z_r)^-$ and on $V_j=H_1(X_j^-,\Z_r)^-$ below indicates the eigenspace for the quadratic deck sign $\epsilon$; the notation refers equally to the corresponding \'etale local systems.

\subsection{Branch data and the actual quotients}

Write \(h=t/(t-1)\), \(H=x(x-1)/(x-h)\), \(G=h(x-1)/(x(x-h))\). On \(\Sigma\) adjoin \(w^2=H,A^r=H,B^r=G^2\). Order the branch points as follows.

\begin{longtable}[]{@{}lrrr@{}}
\toprule\noalign{}
Point & \(v(H)\) & \(v(G^2)\) & \(v(f_j)\) for \(f_j=G^2H^j\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0\) & 1 & -2 & \(j-2\) \\
\(1\) & 1 & 2 & \(j+2\) \\
\(h\) & -1 & -2 & \(-j-2\) \\
\(\infty\) & -1 & 2 & \(2-j\) \\
\end{longtable}

The first two rows of the odd valuation matrix have determinant four. The odd Kummer classes are independent, and the quadratic cover is branched and linearly disjoint from the odd cover. Thus \(\Sigma\) is geometrically connected of degree \(2r^2\) and genus \(2r^2-2r+1\). Each inertia group has order \(2r\) and contains \(\epsilon:w\mapsto-w\). For \(j=1,3,\ldots,r-2\), put \(s_0=A^jB\), \(e=GH^{(j-1)/2}w\). Then \(e^2=s_0^r=f_j\), and \(y=e/s_0^{(r-1)/2}\) has \(y^2=s_0\), \(y^r=e\). All maps extend across the points omitted in these expressions. With \(Z(y^2)=\zeta_r y^2\), \(Z(y^r)=y^r\), the deck homomorphism is \(X\mapsto Z^j,Y\mapsto Z\), kernel \(\langle XY^{-j}\rangle\). The morphism to \(X^-:y^{2r}=f_j\) has degree \(r\). Its maps to \(X^+:z^r=f_j\) and \(E_j:e^2=f_j\) have degrees two and \(r\). The latter elliptic curve is \(E:w^2=H\) via the displayed formula for \(e\).

At an interior index the four exponents are prime to \(2r\), giving full inertia on both cyclic odd-degree and twice-odd-degree covers. At the endpoint \(j=r-2\), the branches \(1,h\) have inertia two on \(X^-\) and disappear on \(X^+\). The other two retain full inertia. Thus \(\Sigma\to X^-\) is étale at interior indices and has index \(r\) above \(1,h\) at the endpoint. All cyclic targets are connected, by a primitive branch exponent. The involution \(\tau:(x,w,A,B)\mapsto(h/x,1/w,1/A,1/B)\) induces \((h/x,1/y)\) on \(X^-\). Direct substitution gives \(H(h/x)=1/H(x)\) and likewise for \(G\). On \(E\) a fixed point would give \(x^2=h\) and \(w^2=-1\), \(w^2=1\). Thus both double quotients \(E\to E'\) and \(X^-\to C^-\) by \(\tau\) are étale. On \(X^+\) there is one fixed point above each of the two fixed base points (inversion on a torsor of odd size). Put \(E'=E/\tau\) and \(C^\pm=X^\pm/\tau\), with \(e_j:C^-\to E'\) and \(b_j:C^-\to C^+\) the descended maps. At \(r=3\) only the endpoint row occurs.

\begin{longtable}[]{@{}lrrrrr@{}}
\toprule\noalign{}
Index & \(g(X^-)\) & \(g(X^+)\) & \(g(C^-)\) & \(g(C^+)\) & \(\dim D_j\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(j<r-2\) & \(2r-1\) & \(r-1\) & \(r\) & \((r-1)/2\) & \((r-1)/2\) \\
\(j=r-2\) & \(r\) & 0 & \((r+1)/2\) & 0 & \((r-1)/2\) \\
\end{longtable}

These entries follow by summing \(n-\gcd(n,v(f_j))\) in Riemann--Hurwitz and then taking the indicated involution quotient. In Darmon's construction \(D_j=J(C^-)/(e_j^*J(E')+b_j^*J(C^+))\), using the descended maps of degrees \(r,2\). This specifies the actual quotient abelian variety, as opposed to an isogeny class; see \cite[\S1.3, Proposition 1.12 and Theorem 1.13]{Darmon}.

\subsection{Signed homology and primitive transfer}

Remove the four branch points. Retract the base to a bouquet of positive meridians at \(0,1,h\). Let \(R_2=\mathbf Z_r[X,Y]/(X^r-1,Y^r-1)\), \(R=\mathbf Z_r[Z]/(Z^r-1)\). Apply the negative idempotent \((1-\epsilon)/2\) to the lifted cellular complex. Its boundary from \(R_2^3\) to \(R_2\) is the row \(b_i=-1-g_i\), with \[g_1=XY^{-2},\qquad g_2=XY^2,\qquad g_3=X^{-1}Y^{-2}.\] All three are unit pivots because \((1+g)(1-g+\cdots+g^{r-1})=2\). There are no two-cells on the spine. Capping the boundary adds relative degree-two disc classes whose labels and orientations are fixed by \(\epsilon\) and relative degree-one homology zero, so the signed kernel is already compact homology. This remains true for the endpoint's index-two horizontal inertia. Taking the last two edge coefficients as free coordinates identifies the kernel with \(R_2^2\); the first is \(-b_1^{-1}(b_2a_2+b_3a_3)\). Repeat after substitution in \(R\). Compatible choices of a vertex lift make pushforward coefficient substitution on each free coordinate. The pushforward kernel is \((XY^{-j}-1)R_2^2\). Transfer on a coefficient in a coset is the sum of its \(r\) distinct sheet lifts, well-defined independently of its representative. Its image is primitive (one constant vector per coset). Its composites are the kernel-subgroup norm upstairs and \(r\) downstairs. This computes compact Jacobian pullback/trace since the punctured transfer on cycles disjoint from the branch locus agrees with pullback there. In particular \(V_\Sigma^-\otimes_{R_2}R\simeq V_j\) integrally, even though the substitution need not be flat.

Apply the same calculation to \(X^-\to E\). Pushforward is augmentation in both coordinates. Transfer has image \(\nu R^2\), \(\nu=\sum Z^i\); its column in each orbit consists of ones. These two columns are primitive. Taking \(\tau\)-invariants is exact since 2 is invertible. For a degree-two quotient, pullback and half the norm identify its homology with the invariant part by the two push-pull identities, also in the branched case. The \(\epsilon\)-even part of \(T_rJ(C^-)\) is the pullback from \(C^+\). The remaining old elliptic image under this identification is \((\nu V_j)^\tau\), by the commuting diagram with \(E\to E'\). Dividing first by the even factor and then by this saturated lattice yields \[T_r D_j=(V_j/\nu V_j)^\tau.\] Here exactness for a connected quotient uses the Tate module of the \textbf{image} in the denominator. Replacing that image by a nonprimitive sublattice would give an erroneous integral formula.

For clarity, \(e_j^*\) is injective. A line bundle in its kernel has order dividing \(r\) by the norm. A nontrivial such bundle yields an étale cyclic degree-\(r\) intermediate curve, which would make \(e_j\) itself étale, contradicting the genus table over \(E'\). The identical argument for \(b_j\) uses ramification, which follows from the table by Riemann--Hurwitz (the endpoint target has zero Jacobian). The two old images have trivial intersection even away from the coefficient prime. Indeed a shared point \(P=e_j^*Q=b_j^*R'\) is killed by 2 since \(\epsilon\) acts on the two images by opposite signs. Moreover \(e_{j*} b_j^*=0\): equivariance gives its negative and the group of homomorphisms is torsion-free. Hence \(rQ=0\) and \(rP=0\). In characteristic zero these statements on geometric points suffice. The denominator is connected. On \textbf{full} Jacobians the étale cyclic map \(\Sigma\to X^-\) at an interior index has pullback kernel the order-\(r\) deck character group (line bundle descent of a trivial bundle); \(\epsilon\) centralizes the deck group so this kernel is even. At the endpoint ramification removes that kernel. The étale \(\tau\) double cover has a kernel of order two, irrelevant at \(r\).

\subsection{Integral descent and old/new gluing}

The deck inversion on \(R\) is denoted by \(\iota\). At augmentation \(\tau\) acts by identity on \(T_rE\), being a fixed-point-free elliptic involution (a translation). Lift two basis vectors and average with \(\tau\). The new vectors reduce to a basis modulo \((r,Z-1)\). Since \(R\) is local and \(V_j\) is free of rank two, they form an \(R\)-basis. In this basis the semilinear action of \(\tau\) is coefficient inversion. Evaluation at \(Z=\zeta_r\) gives \(R/(\nu)=O_L\) and \((R/(\nu))^\iota=O\). Therefore \(T_rD_j\) is free of rank two over \(O\) and the natural map \(O_L\otimes_O T_rD_j\to V_j/\nu V_j\) is an isomorphism. This is ramified descent by a specific invariant basis. Darmon's rotation \(y\mapsto\zeta_r y\) equals \(Z^2\). Its symmetric correspondence acts as \(Z^2+Z^{-2}\), generating \(O\). This distinction fixes the RM marking in the arithmetic counts.

\begin{proposition}\label{id:prop:gluing}

In the signed reciprocal cyclic lattice the sum of the old elliptic transfer lattice and the augmentation-zero complement has cokernel $T_r E_h/r$. In particular its index is $r^2$, and the connected complement maps to $\delta T_rD_j$ in the actual connected quotient.

\end{proposition}

\begin{proof}

In \(R^\iota\) use \(1,S_i=Z^i+Z^{-i}\), \(1\le i\le d\). The norm is \(1+\sum S_i\); the augmentation kernel has basis \(S_i-2\). The quotient by their sum is augmentation modulo \(r\), as augmentation of \(\nu\) is \(r\). Evaluation sends this kernel to \(\delta O\): it contains \(S_1-2\) with value \(\delta\), and every \(S_i-2\) is divisible after evaluation by \(\delta\). The two signed coordinates consequently give cokernel \((\mathbf Z/r)^2\), intrinsically \(T_rE/r\) in the raw marking. These are the lattices of the elliptic factor and the connected complement (identity component of the norm kernel), inside the signed invariant ambient lattice. In particular the complement maps to \(\delta T_rD_j\) rather than surjecting on \(T_rD_j\). The corresponding addition isogeny has \(r\)-primary kernel of order \(r^2\), separate from the trivial intersection of the elliptic and \textbf{even} factors above. The two-coordinate Smith diagonals are \((1,1,3,3)\), \((1,1,1,1,5,5)\) and \((1,1,1,1,1,1,7,7)\). Uniformly each coordinate contributes \(d\) units and one \(r\).

\end{proof}

\subsection{Two independent rational inversions}

The equation for \(x\) at fixed \(H\) is \(x^2-(1+H)x+hH=0\). Its other root is \(k(x)=h(x-1)/(x-h)=xG(x)\). Thus \(k^2=1\), \(k^*H=H\), \(k^*G=G^{-1}\). Lift it as \((k(x),w,A,B^{-1})\). It commutes with \(\tau\) (both base composites equal \((x-h)/(x-1)\)) and with \(\epsilon\). On \(E\) the invariant function field of \(k\) is generated by \(w\) and is rational, so \(k\) acts by \(-1\) on \(H_1(E)\). The sign \(\epsilon\) also acts by \(-1\). Hence \(d_Y=\epsilon k\) and \(d_X=\tau\epsilon k\) commute, invert just the indicated odd deck rotation, have product \(\tau\), and are identity on augmented homology. These automorphisms are defined over the rational parameter field.

Put \(\mathscr W=\langle d_X,d_Y\rangle\), \(P=(V_\Sigma^-)^{\mathscr W}\), \(C=R_2^{\mathscr W}\). Average lifts of an augmented basis over the four elements. Their reductions at the unique maximal ideal \((r,X-1,Y-1)\) still form a basis. They are therefore an \(R_2\)-basis and \(\mathscr W\) acts on its coefficients only. It follows that \(P\) is free of rank two and the natural multiplication map \(R_2\otimes_C P\to V_\Sigma^-\) is an isomorphism. Involutions individually need not preserve \(\langle XY^{-j}\rangle\). It is \textbf{their product} that descends to each cyclic curve. The invariant basis vectors push to a \(\tau\)-fixed cyclic basis and then evaluate to an \(O\)-basis of the connected quotient. Thus the resulting \(P\otimes_{C,(u_j,u_2)}O\to T_rD_j\) is natural and equivariant; the arbitrary basis only proves it is invertible. Other primitive embeddings apply \(\zeta\mapsto\zeta^m\).

With \(u=X+X^{-1}-2\), \(v=Y^2+Y^{-2}-2\) and \(C_i(z+z^{-1})=z^i+z^{-i}\), set \(P_r(s)=s(1+\sum_{i=1}^d C_i(2+s))\). Orbit sums and the monic recurrence give the invariant ring in one variable, of rank \(d+1\), with relation \(P_r\). Squaring \(Y\) permutes the odd deck group. Taking product orbits gives \(C=\mathbf Z_r[u,v]/(P_r(u),P_r(v))\) of rank \((d+1)^2\). Its rational geometric evaluations, including both axes, separate elements by monicity, distinct roots and integral freeness. Independent sign classes of nonzero pairs are all obtained uniquely by first solving \(2m=\pm k\) and then choosing the unique odd representative \(j\) of \(\pm i/m\) below \(r\).

Arithmetic powers both deck variables by the cyclotomic character. At level \(r\) the trace ring is fixed exactly by powers \(\pm1\bmod r\), i.e.~on constants by \(G_K\) (all of \(G_{\mathbf Q}\) for \(r=3\)). The invariant homology inherits continuous linear action of \(\pi_1(U_K)\), and semilinear action over \(\mathbf Q\). On the ordered ring \(G_{L_r}\) acts linearly. Determinant can be checked \textbf{also on the axes}: over \(\overline{\mathbf Q}_r\) restrict the alternating intersection pairing to signed \(\mathscr W\)-invariants. The projector is self-adjoint since its terms are automorphisms preserving the pairing and their inverses; the restriction is nondegenerate. Symmetric deck sums are self-adjoint. Distinct simultaneous eigenspaces are thus orthogonal, with each two-dimensional eigenspace nondegenerate. The common arithmetic multiplier on covariant Tate homology is \(\chi_{r,\mathrm{cyc}}\). Each specialization over \(K\) has determinant \(\chi_{r,\mathrm{cyc}}\); separation of evaluations proves the identity in \(C\). Quadratic twists preserve it.

This proves Theorem~\ref{id:thm:integral}, with $O=O_L^{\iota}$.

\subsection{Relation with hypergeometric interpolation}

For clarity about the parameter and scalar normalization, the old Legendre marking at $t$ is obtained by twisting the raw system by $[1-t]$. Throughout the arithmetic calculations below we keep the raw augmentation at $h$. In the hypergeometric coordinates $(1-U^{2r})(1-V^{2r})=sU^{2r}V^{2r}$ with $1-s=h^{-1}$, set $x=U^{2r}$ and $V^{2r}=k(x)$. After adjoining the indicated roots of $h$, the functions
\[
 w=h^{-1/2}U^rV^r,\qquad A=h^{-1/r}U^2V^2,\qquad B=(V/U)^4
\]
satisfy the signed composite equations. This follows by substitution and accounts for the root exchange $U\leftrightarrow V$. The integral homology tower, root exchange, semilinear arithmetic action and finite-field interpolation of \cite[Corollary 2.9, Proposition 3.9]{AO} precede this construction. Our comparison uses the rational lifts of the two inversions over the original parameter line and the saturated elliptic norm on the actual connected quotients. No new composite-conductor comparison is needed here.

The integral construction fixes the arithmetic marking and the common cyclotomic determinant. No uniqueness of an arithmetic lift from geometric traces is used.

\subsection{Trace differences}

\begin{theorem}\label{id:thm:traces}

Let $T( u,v)=\Tr(\rho_C(\gamma))$ for an arithmetic group element $\gamma$. The two coefficients $A_1,B_1$ of the class of $T-T(0,0)$ in $(u,v)/(u,v)^2$ are intrinsic in $\F_r$ in the specified marking. For every pair of evaluation nodes,
\begin{equation}\label{id:eq:firstdiff}
 T(\delta_i,\delta_k)\equiv T(0,0)+\delta(i^2 A_1+k^2 B_1)\pmod{\delta^2}.
\end{equation}
Rectangular differences are divisible by the product of the corresponding variable differences. All iterated divided differences at distinct nodes in either variable are integral and well defined. The Hasse coefficients of bidegree $(a,b)$ with $0\le a,b\le d$ are intrinsic modulo $r$. At $r=3$ the sole grid point with both entries nonzero compares the sum $A_1+B_1$ to the integral augmentation modulo $9$.

\end{theorem}

\begin{proof}

Let \(C_n(Z+Z^{-1})=Z^n+Z^{-n}\) and \(P_r(s)=s(1+\sum_{n=1}^{d}C_n(2+s))\). In the chosen marking \(C=\mathbf Z_r[u,v]/(P_r(u),P_r(v))\). Set \(I=(u,v)\). For \(T=\mathrm{tr}(\rho_C(\gamma))\), the first derivative is the class of \(T-T(0,0)\) in \(I/I^2\simeq(\mathbf F_r)^2\). The two coordinates \(A,B\) depend on the stated marking. Indeed \(P_r'(0)=1+2d=r\) and there are no other linear relations. In particular lifting \(T\) to a formal power series changes either linear coefficient only by a multiple of \(r\). The roots of \(P_r\) are \(0,u_1,\ldots,u_d\); they all reduce to zero. Thus \(P_r(s)\bmod r=s^{d+1}\), and \(C/(r,I^2)\) is a square-zero extension with a two-dimensional augmentation ideal over \(\mathbf F_r\).

Since \(u_i=(\zeta^i-1)^2/\zeta^i\) and \(C_i(2+s)-2=i^2s+O(s^2)\) integrally, we have for any arithmetic element and any grid point \[T(u_i,u_k)\equiv T(0,0)+\delta(i^2A+k^2B)\pmod {\delta^2}.\] Here the constant term is the actual \(r\)-adic trace; \(v_\delta(r)=d\). At \(r=3\), \(\delta=-3\), \(P_3=s(s+3)\) and the comparison is modulo 9, whose characteristic is nine. The two tangent homomorphisms still exist in characteristic three, but the sole grid point with both entries nonzero tests only \(A+B\). For \(r\ge5\) the quotient \(O/(\delta^2)\) has characteristic \(r\). A matrix comparison at \(r=3\) still works by subtracting the augmented \textbf{mixed-characteristic} lift before division; there is no identification of \(\mathbf Z/9\) with dual numbers over \(\mathbf F_3\).

For \(a,a',b,b'\) among the evaluation nodes, the rectangular difference \[T(a,b)-T(a',b)-T(a,b')+T(a',b')\ \in\ (a-a')(b-b')O.\] Subtract each variable in succession on a polynomial representative. For distinct nodes the normalized divided difference is a uniquely defined element of \(O\). At coincident nodes the alternating difference is zero and this argument yields no canonical derivative by division. Higher divided differences on lists of \emph{distinct} nodes in either variable are also integral and canonical: apply the ordinary complete homogeneous polynomial formula for divided differences of a monomial in each variable, then extend linearly. In particular the axes give \(T_{ik}\equiv T_{i0}+T_{0k}-T_{00}\pmod{\delta^2}\). Axis evaluations need not be members of the named set of odd Jacobians.

A precise limit on Taylor notation is available. Modulo \(r\), all Hasse coefficients \([u^av^b]\) with \(a,b\le d\) are independent of the lift, because the special-fibre ideal is \((u^{d+1},v^{d+1})\). Outside that box a coefficient can be changed arbitrarily modulo \(r\) by adding a monomial times a relation. Integrally, for each bidegree \((a,b)\) the exact ambiguity ideal of its coefficient is generated in \(\mathbf Z_r\) by the coefficients \([s^j]P_r\) for \(1\le j\le a\) or \(1\le j\le b\). This follows by coefficient extraction from the two generating relations; independent multiplier monomials attain every generator. In particular only the constant coefficient is independent of the lift as an element of \(\mathbf Z_r\), and for \(1\le\max(a,b)\le d\) the ambiguity ideal is \((r)\). Ordinary derivatives carry factorial factors. Monic normal remainders give a preferred polynomial in the chosen coordinates, but changing the lift of a formal trace can change its higher derivatives. Total evaluations at any precision are canonical. For example \([s^2](C_i(2+s)-2)=i^2(i^2-1)/12\) is an integer; terms at order \(\delta^2\) from this coefficient and all quadratic monomials must be combined with consistent integral linear coefficients before reducing modulo \(\delta^3\).

The common reduction at all grid points is an isomorphism of marked residual representations. The trace congruences above imply congruences of the characteristic polynomials to the stated orders when the traces agree, since determinants are fixed. They can be read as comparisons of two-dimensional pseudorepresentations when they hold on the whole group. An individual Frobenius equality gives only that element's characteristic polynomial. Equality of trace functions on a residually reducible fibre cannot in general recover extension classes. The cohomology test below uses only the direction from a coboundary to zero trace derivative. At \(r=5,h=3\) a degree-one Frobenius at 11 has raw traces \(6+2\delta\) and \(6+\delta\); both arithmetic normalizing signs are positive. Even the corresponding characteristic polynomials differ mod \(\delta^2\).

\end{proof}

The last example shows that unconditional congruence of all primitive traces modulo $\delta^2$ is false. Equal residual traces are only the zeroth-order consequence of the common integral realization.

\section{One-parabolic degeneration and polarized lattices}\label{id:sec:monodromy}

\begin{theorem}\label{id:thm:mono}

Let $h$ be a smooth parameter over a local field containing the chosen image of $K_r=\Q(\zeta_r)^+$, of residue characteristic prime to $2r$, and let $e=v(h-1)>0$. On the raw connected quotient $D_j$, the valuation map from periods to cocharacters, localized at $r$, is $2e I_d$ in the quotient graph coordinates described below. The localized positive polarization normalized by $r$ times the inverse of the dual-to-quotient isogeny has period pairing
\begin{equation}\label{id:eq:pol}
 2e(rI_d-2J_d).
\end{equation}
The geometric $r$-primary N\'eron component group is $O/eO$. On the rank-two RM Tate module, inertia is trivial modulo $\delta^m$ precisely when $m\le d\,v_r(e)$, for $m\ge1$. Over this real cyclotomic base, residue Frobenius acts trivially on the geometric $r$-primary components of the raw quotient; an unramified nonsplit quadratic twist negates its action.

\end{theorem}

\subsection{The signed graph}

Separate \(1,h\) on the marked line, using \(z=(x-1)/(h-1)\) on the bubble. The two reductions of \(y^{2r}=G^2H^j\) are \[
y^{2r}=x^{j-2},\qquad y^{2r}=(z/(z-1))^{j+2}.
\] The seam has trivial inertia, with labels \(y\in\mu_{2r}\) on both sides: the gluing uses the same limiting function \(y\) and no Kummer rescaling. Each node has thickness \(e\). These charts follow by tame normalization, since the remaining marked branch sections are disjoint, and the unit at the seam is 1 on reduction. Over the strictly henselian field the interior case has two rational components joined by \(2r\) edges. At the endpoint the inner normalization consists of \(r\) rational double covers, each attached by one opposite pair of edges, while the outer normalization is connected. Allow a semistable model with unstable rational components before contracting. A node of thickness \(m\) can be resolved by a chain of total length \(m\); the pairing uses this metric length.

The quotient involution \(\tau\) preserves the sides, acting on node labels by inversion. At the two fixed labels \(+1,-1\) it acts with derivative \(-1\) on \textbf{each} branch (outer \(x\mapsto1/x\), inner \(z\mapsto1-z\)). A tame involution can be linearized on the two parameters and the invariants of \(UV=\text{unit}\cdot\varpi^e\) have parameters \(U^2,V^2\), giving thickness \(2e\). All other edges are paired and retain thickness \(e\). For the interior \(C^-\) the result is two rational vertices with \(r+1\) edges. For the endpoint it is one outer vertex and \(d+1\) inner vertices each with two connecting edges, where \(d=(r-1)/2\). This graph calculation is independent of the arithmetic normal form.

Work over \(\mathbf Z_r\), where the sign projector is integral. For \(0\le i\le d\) let \(c_i\) be the positive edge at \(\zeta_r^i\) minus the negative edge at \(-\zeta_r^i\), with an inversion pair understood as a single edge in the quotient. They form a basis for the negative cycles: a signed edge chain has opposite coefficients on each pair and automatically has zero boundary. Both the period lattice and the character lattice of the signed part of \(J(C^-)\) have this basis, identified by its principal Jacobian form at the odd prime. The valuation pairing is \[
\operatorname{diag}(4e,2e,\ldots,2e).
\] The raw elliptic quotient \(E'=E/\tau\) has two edges of thickness \(2e\), and cycle \(c\) of length \(4e\). The elliptic norm pushes every \(c_i\) to \(c\): on a seam label it sends \(y\) to \(y^r\), up to the common elliptic coordinate factor with seam value one. Elliptic transfer on periods is \(c\mapsto c_0+2\sum_{i=1}^d c_i\), since pushing the original \(r\) labels through inversion gives one singleton and \(d\) pairs. Equivalently adjointness for the two metric pairings determines precisely these coefficients. Transfer on cocharacters is the all-ones vector by duality with period pushforward.

\subsection{The quotient valuation and polarization}

Write \(Y=\mathbf Z_r^{d+1}\) for the signed cycle lattice, \(l=(1,2,\ldots,2)\), \(s=(1,\ldots,1)\). The actual quotient has \(Y_D=Y/\mathbf Z_r l\) and \(X_D^*=Y^*/\mathbf Z_r s\). Both embeddings are primitive. For the quotient on toric uniformizations, first divide the torus by the old subtorus; primitive cocharacter transfer gives an embedding there integrally at \(r\). The remaining periods are the quotient of periods by the primitive old period. Equivalently the exact Tate sequences for torus and periods, with both outer transfers primitive, give the same saturated quotient by the old Tate lattice. No division by \(r\) occurs. The even factor is a direct summand at this prime. In the bases of the last \(d\) coordinates modulo the indicated vectors the valuation map is \(2eI_d\). It is the map \textbf{from periods to cocharacters}, before introducing a polarization on the quotient.

There is also polarized information. The principal signed identification at \(r\) gives the dual-to-quotient isogeny \(D^\vee\to D\) from the inclusion into the ambient Jacobian followed by its quotient. On periods the source is \(\ker(s:Y\to\mathbf Z_r)\) with basis \(c_i-c_0\). The inclusion followed by projection has matrix \(H=I_d+2J_d\), with \(J_d\) the all-ones matrix, determinant \(r\). Its inverse multiplied by \(r\) is \(rI_d-2J_d\). This specifies the normalization used here for the quotient polarization at \(r\): the positive inverse of the dual-to-quotient polarization multiplied by \(r\). It is integral in both period and character lattices at \(r\); alternatively the inverse isogeny multiplied by \(r\) exists locally since the old-intersection kernel at \(r\) is killed by \(r\) (Proposition~\ref{id:prop:gluing}). A prime-to-\(r\) scalar may be needed to extend this normalization to a chosen global quotient polarization. Via \(X_D=\ker(s)\), evaluation of the cocharacter basis on \(c_i-c_0\) is the identity. Hence the polarized period pairing on the localized lattice is \[
2e(rI_d-2J_d).
\] For \(r=5,j=1\) this is \(2e\left(\begin{smallmatrix}3&-2\\-2&3\end{smallmatrix}\right)\); the period map of the localized polarization has Smith factors \(1,5\), hence so does its \(r\)-primary polarization type. Its cocharacter dual has the transpose factors. For \(r=3,j=1\) the normalized polarized length is \(2e\) and the localized polarization is principal. At the \(r=5\) endpoint the localized type agrees with the independently established global type \((1,5)\). The component group comes from the cokernel of the unpolarized period-to-cocharacter map. \cite{TiwariTMC}

In particular \(\Phi_D[r^\infty]\simeq(\mathbf Z_r/e)^d\), equivalently \(O/eO\) (the period and cocharacter are rank-one free over the RM DVR and the primitive comparison at depth one is an isomorphism). The condition for trivial inertia on the lattice mod \(\delta^m\), \(m\ge1\), is \(m\le d\,v_r(e)\). The complementary period kernel maps by \(H\), of index \(r\), and the dual coordinates give the second factor of \(r\) in the full Tate index of Proposition~\ref{id:prop:gluing}. These indices belong to the actual maps, not to changes of trace under scalar homothety.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
coefficient prime
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
example at \(v\mid11\) in \(K_r\), with \(h=1+11^e\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(r\)-primary group
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
normalized polarized metric
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
3 & \(e=1,3,6\) respectively & \(0,\mathbf Z/3,\mathbf Z/3\) & \(2e\) \\
5, interior \(j=1\) & \(e=1,5,10\) respectively & \(0,(\mathbf Z/5)^2,(\mathbf Z/5)^2\) & \(2e(5I_2-2J_2)\) \\
\end{longtable}

The preceding signed graph and valuation calculations are geometric, over the strict henselization. Over the stated real cyclotomic base, arithmetic Frobenius raises the seam labels to the residue cardinality \(Q\). Because the residue characteristic is prime to \(2r\), \(Q\) is odd; the inclusion of the real cyclotomic field gives \(Q\equiv\pm1\bmod r\). On the quotient by inversion it fixes each edge and each side, so acts trivially on the raw localized components, even if individual ordered roots are nonsplit. An unramified nonsplit quadratic twist negates this action and preserves lengths. A ramified quadratic twist becomes semistable after the quadratic extension with the depth multiplied by its ramification index. Already over the original strict henselian field some inertia element acts by minus a unipotent; its difference from identity is invertible at odd \(r\). Thus there is no invariant geometric \(r\)-power torsion over that field and no \(r\)-primary component there: multiplication by \(r\) is surjective on the strict identity component (Hensel and divisibility on the connected special fibre), so any such component would lift to \(r\)-power torsion. This last conclusion concerns the twisted variety over the original base; it does not follow by dividing component groups after base change.

The period and torus exact sequences used here are the standard semistable Jacobian uniformization and monodromy construction; see \cite{BLR,SGA7}. The metric computation and its normalization prove Theorem~\ref{id:thm:mono}.

\section{Integral reflection and the minus pencil}\label{sec:reflection-general}

The two trace axes join the common system to the minus pencil. Here it is essential to take the quotient by the elliptic transfer, rather than simply select the rational nontrivial character spaces of the cyclic group: the latter procedure does not specify the lattice at the ramified coefficient prime. We use $T$ for the parameter of the minus pencil, reserving $h=t/(t-1)$ for the Legendre parameter of the common system.

\begin{theorem}[Integral comparison on the trace axes]\label{thm:reflection-general}
Let $r=2d+1$ be any odd prime, and work over the real cyclotomic field $K_r$ or an extension of it on the smooth parameter line. Write $[h]$ for the quadratic character of $\sqrt h$ and $\eta_r$ for the sign of the action on $\mu_r$ over $K_r$. The two axis quotients $A_u,A_v$, defined by the connected elliptic denominators below in the raw Legendre descent, satisfy
\begin{equation}\label{eq:reflection-general}
 T_\ell J_h\simeq T_\ell A_u\otimes\eta_r,\qquad
 T_\ell J_{1/h}\simeq T_\ell A_v\otimes\eta_r[h]
\end{equation}
for every odd prime $\ell$, with the prescribed RM on the minus Jacobian $J_T$. At $\ell=r$ the two raw modules are the evaluations $P\otimes_{C_r,(\delta,0)}O$ and $P\otimes_{C_r,(0,\delta)}O$ of Theorem~\ref{id:thm:integral}. The rotation marking on the two axes is respectively $X$ and $Y^2$; in particular the second compares an ordered deck embedding $Y=\zeta_r^m$ with the minus-pencil embedding $\zeta_r^{2m}+\zeta_r^{-2m}$. The comparison is integral, not just an isogeny of rational Tate modules, and does not identify the principal polarization with the localized quotient polarization.
\end{theorem}

\begin{proof}
\emph{The two cyclic curves.} Retain $w^2=H,A^r=H$ on the first axis of the signed cover of Section~\ref{id:sec:integral}. Put $z=w/A^d$, so $z^2=A$, $z^r=w$, and $q_0=z^{2r}=H$. The equation for $x$ is $x^2-(1+q_0)x+hq_0=0$. With $D=2x-(1+q_0)$ it gives the model
\[
 D^2=z^{4r}+az^{2r}+1,\qquad a=2-4h.
\]
On the second axis choose $\beta^2=h$ and put
\[
 p=B^{d+1}/G,\qquad l=\beta w/x,\qquad z=l/p^d.
\]
Then $p^2=B$, $p^r=G=l^2$, $z^2=p$, $z^r=l$, $B=z^4$, and $q_0=z^{2r}=G$. The equation is now $q_0x^2-h(1+q_0)x+h=0$; put $D=2q_0x/h-(1+q_0)$. The same displayed model results with $a=2-4/h$. Solving the quadratics back for $x$, and using the formulas for $w,A,B$, proves the function-field identifications. The polynomial on the right has distinct roots because $a\ne\pm2$; the curves have genus $2r-1$. The signed involution $\epsilon$ negates $z$, the hyperelliptic involution $\iota_0$ negates $D$, and the reciprocal involution is $\tau(z,D)=(1/z,-D/z^{2r})$. Conjugation of $\beta$ acts by $\epsilon$ on the second curve.

First take the quotient by $\epsilon\iota_0$: with $q=z^2$, $S=D/z^r$ it has equation $S^2=q^r+q^{-r}+a$. Its $2r$ simple zeros and two odd poles give genus $r$. The reciprocal action is $(q,S)\mapsto(q^{-1},-S)$. Put $T_0=q+q^{-1}$ and $Q=(q-q^{-1})S$. The two further reflections give
\begin{equation}\label{eq:reflection-models-general}
 C_a:Q^2=(T_0^2-4)(D_r(T_0)+a),\qquad
 Z_a:S^2=D_r(T_0)+a.
\end{equation}
They have genera $d+1,d$, with separability following from the critical values $\pm2$ of $D_r$. The maps from the genus-$2r-1$ curve have degree four: recover $q$ from $T_0$ and $z$ from $q$. On the second axis their ordinates change sign under $\beta\mapsto-\beta$. Thus the descent of the literal models there has the scalar character $[h]$. Multiplying $S$ by $q^{d+1}$ identifies the intermediate genus-$r$ curve with the one in Section~\ref{sec:rm} and identifies its positive reciprocal involution with the one giving $Z_a$.

\emph{The old elliptic denominator.} Define $U_{r-1}$ by $U_{r-1}(q+q^{-1})=(q^r-q^{-r})/(q-q^{-1})$. The identity $D_r^2-4=(T_0^2-4)U_{r-1}^2$ gives the degree-$r$ map
\[
 (T_0,Q)\longmapsto (D_r(T_0),U_{r-1}(T_0)Q),\qquad
 E_a:Y_0^2=(X_0^2-4)(X_0+a).
\]
The degree follows from the pole degrees of the abscissas. On the genus-$2r-1$ curve this map factors through the old quartic $D^2=l^4+al^2+1$, $l=z^r$, via $X_0=l^2+l^{-2}$ and $Y_0=(l^2-l^{-2})D/l$. The last map has degree four, again by the pole degrees. The old quartic is the raw elliptic curve in the changed coordinates (over $\beta$ on the second axis). Pullback along $e:C_a\to E_a$ is injective: a nontrivial kernel of the pullback, killed by $r$ by the norm, would give an \`etale cyclic degree-$r$ factor, forcing $e$ itself to be \`etale. Riemann--Hurwitz excludes this since $g(C_a)=d+1>1$. Define $A_u,A_v$ as the connected quotients $J(C_a)/e^*E_a$ with the descents just described.

\emph{Comparison of the odd lattices.} At $r$ write $R=\Z_r[Z]/(Z^r-1)$, where $Z$ is $X$ or $Y$, and $\nu=\sum_{i=0}^{r-1}Z^i$. On each cyclic axis the signed spine in Section~\ref{id:sec:integral} has three unit boundary entries $-1-Z^j$, and capping leaves the signed homology $R^2$ since the sign belongs to all horizontal inertia groups. The elliptic transfer has the primitive column $\nu$ in each coordinate. At augmentation $\tau$ is a translation on the old elliptic curve; averaging lifts of a basis and applying Nakayama over $R$ gives a basis in which $\tau$ acts by coefficient inversion. This is also the pushforward of the common averaged basis. Degree-four transfer identifies the two reflection lattices with $(R^+)^2$ and $(R^-)^2$ since $\iota_0$ acts by $-1$. The degree-four elliptic comparison is a unit at $r$, so the connected quotient lattice is $(R^+/\Z_r\nu)^2$.

Let $s=Z+Z^{-1}$ and $\theta=Z-Z^{-1}$. The identity
\[
 \theta U_{k-1}(s)=Z^k-Z^{-k}\qquad(1\le k\le d)
\]
shows that multiplication by $\theta$ takes the reciprocal lattice onto the anti-invariant lattice. The differences on the right are a basis of $R^-$, and the kernel on $R^+$ is $\Z_r\nu$: the equation $(Z^2-1)f=0$ forces constant coefficients around the odd cycle. Hence
\[
 R^+/\Z_r\nu\xrightarrow{\ \theta\ }R^-
\]
is an integral isomorphism. Augmentation of $\nu$ is $r$, explaining the loss of index $r$ per coordinate, or $r^2$ on the Tate lattice, if the augmentation-zero complement is used in place of the quotient. The maps from $P$ are the specialized sheetwise transfer and connected quotient maps; the common invariant basis proves their bijectivity.

For odd $\ell\ne r$, run the signed spine directly with $\Z_\ell$ coefficients. The old projector $\nu/r$ and the degree-four transfers are integral. On the primitive summand $\theta^2=s^2-4$ has absolute real norm $r$, since the full cyclotomic norm of $\zeta_r-\zeta_r^{-1}$ is $r$ in absolute value. Thus $\theta$ is a unit there, exchanging the two reflection signs even when $\ell$ is nonsplit. In either case $g\theta g^{-1}=\eta_r(g)\theta$ for $g\in G_{K_r}$. The normalized rotation $q\mapsto\zeta_rq$ is $X$ on the first axis and $Y^2$ on the second, because $B=q^2$. The symmetric correspondence of Section~\ref{sec:rm} is therefore $X+X^{-1}$ or $Y^2+Y^{-2}$. Evaluation at $X=\zeta_r$ or $Y=\zeta_r^{(r+1)/2}$ gives the claimed marking, including the character $[h]$ on the second axis. Outside the real field the rotations are powered by arithmetic Galois. This proves \eqref{eq:reflection-general}.
\end{proof}

The degree-four maps and the primitive rational factors of the genus-$2r-1$ model have antecedents in \cite[Proposition 2.1 and \S2.2]{TiwariTMC}, as well as the Dickson construction in \cite{TTVorig}. The genus-$d+1$ reflection source in \eqref{eq:reflection-models-general} is not the genus-$d$ model $Y^2=(X+2)(D_r(X)+a)$ of that reference. The distinction matters here because rational character idempotents involving $1/r$ do not give the asserted integral quotient at $r$.

For the polarizations, let $f,g$ be the degree-four maps to $C_a,Z_a$. The correspondence $g_*\theta f^*$ kills the old image and induces four times the odd-lattice comparison under pullback, hence an isogeny of the connected quotient after the specified descent twist, of possible $2$-primary degree. On $J(C_a)$ its Rosati square, pulled back by $f^*$, is $-16\theta^2f^*$: indeed $\theta^\dagger=-\theta$ and the two pullback--norm composites act by four on the respective reflection images. At a collision of depth $e=v(h-1)>0$, the principal Dickson graph pairing is $eI_d$ in the loop basis of Section~\ref{sec:local}. The localized connected quotient of Theorem~\ref{id:thm:mono} has valuation map $2eI_d$ in its period and cocharacter bases, and normalized polarized pairing $2e(rI_d-2J_d)$. The underlying period and cocharacter lattices are different. The Tate comparison transports the inertia action with the induced changes of bases on the two grades, not the polarizations used to identify those grades. The component group in Theorem~\ref{id:thm:mono} is computed from its unpolarized map.

For $r=3$ the four genera are $5,3,2,1$ in order. The target of the displayed reciprocal comparison has basis $Z-Z^{-1}$, the real field is $\Q$, and $\delta=-3$. The defect is nine, and the trace comparison modulo $\delta^2$ uses the mixed-characteristic augmentation modulo nine. The general exceptional-image results below, unlike the reflection theorem, are stated for $r\ge5$.

\part{Integral structures and arithmetic deformations}\label{part:integral}

\section{The two trace axes at monodromy order five}\label{id:sec:axes}

Theorem~\ref{thm:reflection-general} identifies the two connected axis lattices for every odd prime order. At $r=5$ and $K=\Q(\sqrt5)$, we now fix the explicit degree-four models and rotation labels used in the calculations. The signed cyclic equations give the ordered Frobenius traces in Section~\ref{id:sec:plane}; the genus-two model with its descent character gives the torsion test at five in Section~\ref{id:sec:obstruction}. Write $\delta=(\sqrt5-5)/2$, so $\delta^2+5\delta+5=0$. Setting $v=0$ or $u=0$ specializes the coefficient ring on the same geometric fibre, without changing $h$. At $(\delta,0)$ and $(0,\delta)$ reduction modulo five isolates the first-order $u$- and $v$-directions respectively.

Each axis has a signed cyclic cover. One reflection gives a genus-three model whose Jacobian has a connected elliptic image; dividing by this image gives the axis surface. The opposite reflection gives a genus-two Jacobian. Proposition~\ref{id:prop:reflection} compares their lattices in the raw Legendre marking and determines the quadratic characters needed for descent. At the reference place above five the rotation sign changes the inertia character in the ordinary lifting test.

The evaluations at order five can be arranged as follows. Here $\delta_2=-5-\delta_1$, and the superscript $c$ denotes the conjugate \emph{coefficient embedding}, not a conjugate base prime. The entries denote the corresponding rank-two constituents after scalar extension to a splitting coefficient field.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$v\backslash u$ & $0$ & $\delta_1$ & $\delta_2$\\\midrule
$0$ & $E_h$ & $A_u$ & $A_u^c$\\
$\delta_1$ & $A_v$ & $D_3^c$ & $D_1^c$\\
$\delta_2$ & $A_v^c$ & $D_1$ & $D_3$\\\bottomrule
\end{tabular}
\end{center}
The four interior entries are the evaluations $(\delta_{mj},\delta_{2m})$ for $j=1,3$ and $m=1,2$. The axes use the embeddings specified in Proposition~\ref{id:prop:reflection}. Modulo $\delta$ all nine evaluations meet at the same residual augmentation. The ordered cyclic trace labels used below must be read in the corresponding cyclic generator convention.

\subsection{Curve maps and elliptic denominator}

On the $u$-axis ($Y=1$) use $z^2=A$, $z^5=w$ and $z^{10}=H$. Set $D=2x-(1+H)$. On the $v$-axis ($X=1$), choose $\beta^2=h$ and put
\[
 p=B^3/G,\quad l=\beta w/x,\quad z=l/p^2.
\]
Then $z^2=p$, $z^5=l$, $B=z^4$, and $z^{10}=G$. Put $D=2Gx/h-(1+G)$ on this axis. The quadratic equations in $x$ give, respectively,
\begin{equation}\label{id:eq:axis-nine}
 D^2=z^{20}+a z^{10}+1,\qquad a=2-4h\ \text{or}\ 2-4/h.
\end{equation}
The inverse recovers $x$ from the quadratic formula and then $w$; hence these are birational models of the cyclic signed covers over the indicated constant extension. The twenty branch points are distinct for $h\ne0,1,\infty$. The sign $\epsilon$ sends $(z,D)$ to $(-z,D)$, $\tau$ sends $(z,D)$ to $(1/z,-D/z^{10})$, and the hyperelliptic involution $\iota_0$ negates $D$. These involutions extend to the smooth compact curves and commute. On the $v$-axis conjugation of $\beta$ induces $\epsilon$.

Put $q_2=z^2$, $S=D/z^5$, $T_0=q_2+q_2^{-1}$ and $Q=(q_2-q_2^{-1})S$. The quotient by $\epsilon\iota_0$ has equation $S^2=q_2^5+q_2^{-5}+a$ and genus five. There $\tau$ sends $(q_2,S)$ to $(q_2^{-1},-S)$, whereas $\tau\iota_0$ sends it to $(q_2^{-1},S)$. The two reflection quotients of the genus-nine curve are therefore
\begin{equation}\label{id:eq:axis-models}
 \begin{aligned}
 C_a &: Q^2=(T_0^2-4)(C_5(T_0)+a),\\
 Z_a &: S^2=C_5(T_0)+a,\qquad C_5(T_0)=T_0^5-5T_0^3+5T_0.
 \end{aligned}
\end{equation}
These are the degree-four reflection maps of Theorem~\ref{thm:reflection-general} with $r=5$. The genera are three and two. The critical values of the Dickson polynomial $C_5$ are $\pm2$, which also verifies separability. On the second axis these literal rational models are twisted by $[h]$ in the original descent: conjugating $\beta$ negates their ordinates. The genus-two equations are the Tautz--Top--Verberkmoes (TTV) pencil with parameter $h$ or $1/h$, respectively, in the convention $y^2=C_5(x)+2-4T_{\rm TTV}$ (cf. \cite{TTVorig,TiwariTTV}).

Write $U_4(T_0)=T_0^4-3T_0^2+1$. The identity $C_5(T_0)^2-4=(T_0^2-4)U_4(T_0)^2$ gives a degree-five map
\[
 (T_0,Q)\longmapsto (C_5(T_0),U_4(T_0)Q)
\]
to $E_a:Y_0^2=(X_0^2-4)(X_0+a)$. This is the degree-five map to the elliptic denominator of Theorem~\ref{thm:reflection-general}. Upstairs $X_0=l^2+l^{-2}$, $Y_0=(l^2-l^{-2})D/l$ for $l=z^5$. Thus the map factors through the old elliptic curve $D^2=l^4+a l^2+1$ (the original $E$ in the changed coordinates), followed by a degree-four elliptic map. Pullback of the elliptic denominator in $\Jac(C_a)$ is the connected old image. Define the raw $A_u$ and $A_v$ to be the corresponding connected quotients $\Jac(C_a)/\im(E_a)$, with the literal quotient twisted by $[h]$ on the $v$-axis. These are abelian surfaces.

\subsection{Integral reflection and markings}

\begin{proposition}\label{id:prop:reflection}

The raw $5$-adic Tate modules of $A_u,A_v$ are the evaluations of $P$ at $(\delta,0),(0,\delta)$ in the indicated primitive markings. The comparison with $\Jac(Z_a)$ is integral at $5$ and at every odd auxiliary prime $\ell\ne5$:
\begin{equation}\label{id:eq:reflection}
 \begin{aligned}
 T_\ell\Jac(Z_{2-4h}) &\simeq T_\ell A_u\otimes\eta_5,\\
 T_\ell\Jac(Z_{2-4/h}) &\simeq T_\ell A_v\otimes\eta_5[h],
 \end{aligned}
\end{equation}
where $\eta_5:G_K\to\{\pm1\}$ is the action on $\mu_5$. On the $v$-axis the normalized TTV rotation is $Y^2$, not $Y$.

\end{proposition}

\begin{proof}

With $R=\Z_5[Z]/(Z^5-1)$ and $\nu=\sum_{i=0}^4 Z^i$, Theorem~\ref{thm:reflection-general} identifies the connected quotient lattice with $(R^+/\Z_5\nu)^2$, where the signs refer to coefficient inversion. Multiplication by $\theta=Z-Z^{-1}$ gives the isomorphism $R^+/\Z_5\nu\simeq R^-$: the products with $1,Z+Z^{-1}$ are the basis $Z-Z^{-1},Z^2-Z^{-2}$ of $R^-$. Proposition~\ref{id:prop:gluing} gives the index $25$ of the augmentation-zero image in the quotient. The comparison commutes with the symmetric rotation. At an odd $\ell\ne5$, the primitive comparison uses the norm projector $\nu/5$ and the unit $\theta^2=s^2-4=-3-s$, of real norm five, with $s=Z+Z^{-1}$, as in Theorem~\ref{thm:reflection-general}. The covariance $g\theta g^{-1}=\eta_5(g)\theta$ and the descent of \eqref{id:eq:axis-models} give the two characters in \eqref{id:eq:reflection} at every odd Tate prime.

On the second axis $Y(B)=\zeta_5 B$ implies $Y(z)=\zeta_5^4 z$ and $Y^2(q_2)=\zeta_5q_2$. Consequently evaluating $Y$ at $\zeta_5^3$ makes $v=Y^2+Y^{-2}-2=\delta$; the other real embedding sends $\delta$ to $-5-\delta$. On the first axis evaluate $X$ at $\zeta_5$. These comparisons are the marked evaluations of the same spine and norm quotient. They give the assertion on the $5$-adic lattices, and at a split auxiliary prime the two primitive reciprocal pairs each give a rank-two summand. The symmetric correspondence is defined over the real field; conjugation outside it powers the rotation and exchanges the two real embeddings.

\end{proof}

\subsection{Raw cyclic equations and coefficient labels}
For the four surfaces we use signed covers $y^{10}=H^iG^j$ with exponent pairs
\begin{equation}\label{id:eq:exp-pairs}
 (1,2),\ (3,2),\ (1,0),\ (5,2)
\end{equation}
for $D_1,D_3,A_u,A_v$, respectively. On the second axis one may take $y=wB^3/G$, so $y^2=HB$, $y^5=w^5G$, and the normalized rotation $Z(y^2)=\zeta_5y^2$ is the original $Y$. In these cyclic equations the ordered label is $\delta_Z=Z+Z^{-1}-2$; it is not automatically the trace coordinate on the common ring. At 11 its two values are $1,5$, while $s=Z+Z^{-1}$ takes values $3,7$. The corresponding normalized TTV symmetric rotation has values $(3,7)$ on the first axis and $(7,3)$ on the second. On $D_j$ Darmon's generator is $Z^2+Z^{-2}$, giving $(7,3)$. In the reference endpoint comparison to the Kraus model $y^2=x^5+10x^3+20x+31$ the additional quadratic twist is $[5+\sqrt5]$ and the RM embedding is exchanged; the comparison of \cite{TiwariDG,TiwariTMC} (in particular \cite[\S3.7]{TiwariTMC}) is twice an isomorphism before removing the factor two. All the odd-coefficient comparisons therefore use the actual lattices. In applying the conductor formula with the swapped Kraus ordering $(2,1)$ one must also use the class $[-1]$ from the change $x\mapsto-x$.

At the reference $h=-1/32$ the two literal genus-two models are $C_5(x)+17/8$ and $C_5(x)+130$. The factor $[h]$ on the second axis is unramified at $F$ because $h\equiv2\pmod5$. The rotation sign $\eta_5$ is ramified there, and equals the residual cyclotomic character on $I_F$. This distinction is needed below.

\section{Compatible traces and independent arithmetic classes}\label{id:sec:plane}

We now work over $K$ with the parameters in \eqref{id:eq:progression}. Write $V_b=E_{h_b}[5]$, $M_b=\ad^0V_b$ and $S_b$ for the infinite places and finite places above the rational divisors of $2\cdot3\cdot5\cdot11\cdot b(1+b^5)$. Outside this set all branch sections are disjoint in good residue characteristic; tame normalization and smooth proper base change give unramified representations. In particular the first-order representations are unramified there. Here and below $G_{K,S_b}$ is the Galois group of the maximal extension of $K$ unramified outside $S_b$. All Tate modules are covariant and all Frobenius elements are arithmetic.

\begin{theorem}\label{id:thm:plane}

For each $b\in\mathcal B$ the two specializations of the common trace-ring representation given by $(u,v)=(\eps,0),(0,\eps)$ over $\F_5[\eps]/\eps^2$ define independent fixed-determinant classes
\[
 c_{u,b},c_{v,b}\in H^1(G_{K,S_b},M_b).
\]
In the ordered cyclic marking the actual $D_1,D_3$ tangent directions are
\begin{equation}\label{id:eq:directions}
 d_1=c_u+4c_v,\qquad d_3=4c_u+4c_v,
\end{equation}
where the fibre index has been suppressed.

\end{theorem}

\subsection{Preservation of the test fibres}

The factorization is \(302499=9\cdot19\cdot29\cdot61\). Positivity makes \(h_b\) distinct from \(0,1,\infty\), so all fibres are smooth. At 19,29,61 its residues are \(16,19,40\). The maps, deck action and \(\tau\) descend integrally at these primes: the branch locus is disjoint, the covering orders are units, and normalization at a tame branch is, after extracting a unit root étale locally, a power map in a uniformizer. Use the cyclic equations in \eqref{id:eq:exp-pairs} with the corresponding marked generators. The finite-field reductions include the marked operators and also agree at the conjugate place of 29. In particular the tests are insensitive to new prime factors of \(b\) or \(1+b^5\) away from the test places. At the place over 3, \[
 v(h_b-1)=v(1+b^5)=1,\qquad 1+b^5\equiv6\bmod9.
\] The parameter map is injective on positive integers, so this supplies infinitely many distinct rational fibres.

\subsection{Exact compatible trace calculation}

The first differences of these traces will detect the two independent mod-5 classes. The same exact traces will later distinguish the projective constituents at auxiliary primes. The following table gives the characteristic-zero traces. An entry $(a,c)$ means $a+c\delta$ with the first ordered coefficient evaluation. Conjugating this expression changes the coefficient embedding, not the base prime. The second column specifies the base prime by the residue of $\sqrt5$.
\begin{center}
\small
\begin{tabular}{@{}rr r rrrr@{}}\toprule
$p$ & $\sqrt5$ & $E$ & $D_1$ & $D_3$ & $u$ & $v$\\\midrule
29&18&$-6$&$(-1,-2)$&$(-6,-2)$&$(-6,0)$&$(9,3)$\\
61&26&$14$&$(-21,-4)$&$(14,4)$&$(-6,-4)$&$(-6,0)$\\
19&10&$-4$&$(-14,-5)$&$(6,4)$&$(6,3)$&$(6,2)$\\\bottomrule
\end{tabular}
\end{center}

Here is an exact derivation of the table, using polynomial quotient algebras and a Weil-bound reconstruction. We also give a separate fixed-point check to specify all normalizations.

Compute in a polynomial quotient algebra over \(\mathbf F_p\). This computation uses no enumeration of \(\mathbf F_{p^2}\). Set \(\xi=+1\) for \(p=1\bmod5\) and \(-1\) for \(p=-1\bmod5\), \(n=p-\xi\). In the split case take the roots of \(M=(x^p-x)/(x(x-1)(x-h))\). In the other case use \(M=x^{p+1}-h\): they are exactly the fixed base points of \(\tau F_p\). Neither case includes contributing branch terms; the split branch labels have sign in inertia, and in the nonsplit case the four branches are exchanged in pairs. On the \(\tau\)-fixed representation one may use \(\tau F_p\) in place of \(F_p\). This operator commutes with the rotations in the nonsplit case because the two inversions cancel.

For \(f=H^iG^j\), decompose \(f^{n/10}=\sigma\zeta^{3k}\) at each root with \(\sigma=\pm1\) and fix \(1+2(\zeta+\zeta^{-1})=\sqrt5\bmod p\). The matching condition for a lifted fixed point in the Kummer fibre \(y^{10}=f\) reads the rotation exponent \(k\) up to sign and reads \(\sigma\) for the sign projector. This follows by taking the \(n\)-th power of \(y\): in the split case it is \(F_p(y)/y\), in the nonsplit case it is \(F_p(y)y\). An additional \(Z\)-translation multiplies \(y\) by \(\zeta^3\). Sign projection and the cohomological fixed-point formula give the \emph{negative} sum of the signed character values. Inversion on the base pairs reciprocal contributions, hence the sign choice on \(k\) makes no difference. The exponents \(3,1\) of \(\sigma\zeta^{3k}\) read coefficient characters \(\pm k,\pm2k\) respectively; both retain \(\sigma\). Consequently the two coefficient embeddings of the trace reduce to \(-\mathrm{Tr}_{\mathbf F_p[x]/M}(f^{3n/10})\) and \(-\mathrm{Tr}_{\mathbf F_p[x]/M}(f^{n/10})\) in the prescribed order. This is Fourier projection on a primitive character; a reciprocal pair on the reflection invariants contributes just one copy. For square-free monic \(M\) the algebra trace of \(a\) is the coefficient of \(x^{\deg M-1}\) in \(M'a\bmod M\), by Lagrange interpolation.

Both residues determine an element modulo \(p\mathcal O_K\). Two distinct Weil-bounded candidates would differ by an element of \(p\mathcal O_K\) with absolute norm at least \(p^2\) and at most \(16p\). This is impossible for these \(p\). For reconstruction one need search only the full Weil box: if \(|a+c\delta|,|a+c\delta'|\le2\sqrt p\), then \(|c|\le4\sqrt{p/5}\) and \(|2a-5c|\le4\sqrt p\). The elliptic trace is computed from the middle Hasse coefficient and the same Weil bound. The direct genus-two point counts below check the unlabelled characteristic polynomials and the twist signs. The polynomial quotient calculation supplies the ordering.

For an independent form of the character sum take $\zeta$ as above in $\F_{p^2}$ and let $F_*=F_p$ in the split case, $F_*=\tau F_p$ otherwise. In the latter case the base points satisfy $x^{p+1}=h$. For each allowed $x$ write $f(x)^{n/10}=\sigma\zeta^{3k}$ and add $-\sigma$ to $c_{-\xi k\bmod5}$. Indeed the equations $y^{10}=f(x)$ and $y^n=\pm\zeta^{-3\xi a}$ have ten common solutions precisely for the corresponding Kummer residue. Thus $5c_a$ is half the difference of fixed-point counts for $\epsilon Z^a F_*$ and $Z^a F_*$. The degree and constant terms cancel under sign projection, and omitted branch terms cancel. Inversion gives $c_{-a}=c_a$. Fourier projection gives
\[
 a=c_0+2c_1-3c_2,\qquad c=c_1-c_2,
\]
for the trace $a+c\delta$; augmentation is $\sum c_i$. All four augmentations agree with the direct Legendre trace. Since fixed-point numbers for the indicated correspondences are geometric, the same character sums determine the traces on each prime-to-$10p$ compatible realization. The quotient and twist comparisons above retain the labels in these realizations.

The following additional check counts the three available genus-two curves over $\F_p$ and $\F_{p^2}$. The last entry records the raw quadratic twist sign at $p$; the endpoint column uses the literal Kraus model. These counts are independent of the Fourier extraction of the ordered pair.
\begin{center}
\small
\begin{tabular}{@{}rccc@{}}\toprule
$p$ & $u$ TTV & $v$ TTV & Kraus endpoint\\\midrule
29 & $(18,886;-)$ & $(27,931;+)$ & $(32,946;+)$\\
61 & $(54,3894;+)$ & $(50,3894;-)$ & $(70,3894;-)$\\
19 & $(17,411;-)$ & $(22,426;-)$ & $(12,366;-)$\\\bottomrule
\end{tabular}
\end{center}
For trace $a+c\delta$ put $s_1=2a-5c$, $n_1=a^2-5ac+5c^2$. The traces of Frobenius and of its square on the raw surface are $s_1$ and $s_1^2-2n_1-4p$, respectively. Direct counting verifies both with the displayed signs, since a quadratic twist has trivial sign on the squared Frobenius. These checks determine the unordered Euler polynomials; the marked character sum determines their order. The exact finite calculation is reproduced by the algorithm in Appendix~\ref{id:app:cert}.

\subsection{Proof of arithmetic independence}

A dual-number lift has the form $(1+\eps c(g))\bar\rho(g)$, so the determinant forces $c(g)$ to have trace zero and multiplication gives the cocycle equation. Changing the strict frame adds a coboundary. The trace derivative at $g$ is $\Tr(c(g)\bar\rho(g))$; this vanishes for a coboundary by cyclicity of trace. For $r=5$ the coefficient ring $O/(5)$ is $\F_5[\eps]/\eps^2$ with $\delta=\eps$. The first differences at $(\delta_j,\delta_2)$ have weights $(j^2,4)$ by \eqref{id:eq:firstdiff}, giving \eqref{id:eq:directions}. Subtract the actual integral augmented traces in the table, then divide by $\delta$ and reduce; multiples of 5 in the constant terms do not affect this derivative. At the selected places over 29 and 61 this gives
\[
 \begin{pmatrix}3&3\\1&4\end{pmatrix}
 =\begin{pmatrix}0&2\\1&0\end{pmatrix}
   \begin{pmatrix}1&4\\4&4\end{pmatrix}^{\!t}.
\]
The first matrix records the two actual quotient derivatives; the rightmost matrix contains the weights. The middle matrix is the pair of trace functionals on $(c_u,c_v)$ and has determinant $3$ modulo 5. Every cohomology relation would be killed by both functionals, so its coefficients vanish. The geometric test reductions are the same throughout the progression, proving Theorem~\ref{id:thm:plane}.

This is an explicit arithmetic assertion, not just existence of a full specialization. Hilbert irreducibility applied to the finite joint image could preserve detecting geometric elements on some number-field fibres. The displayed congruences select a rational fibre, explicit good places and an infinite rational progression, while fixing the actual quotient lattices.

\begin{corollary}\label{id:cor:res5}

On the reference fibre, the raw residual image on $V_2$ over $K$ is the full inverse image of $\{1,4\}$ under determinant in $\GL_2(\F_5)$, of order 240.

\end{corollary}

\begin{proof}

For this particular raw representation one can go beyond the image information needed in the proof. The trace and determinant at 61 are \(14,61\), giving discriminant \(14^2-4\cdot61\equiv2\pmod5\). Thus the residual image acts irreducibly over \(\mathbf F_5\). At each place above 11 the elliptic model has multiplicative reduction: \(h\) is a unit, \(v(1-h)=1\) and \(c_4=16(1-h+h^2)\) is a unit. The minimal discriminant has valuation two. After at most an unramified quadratic extension, the Tate parameter has valuation two; Kummer inertia contains a nontrivial transvection on \(E[5]\). An irreducible subgroup containing it also contains a conjugate fixing a different line. In bases for those lines, powers of the two transvections give every elementary upper and lower unipotent over the prime field. They generate \(\mathrm{SL}_2(\mathbf F_5)\). Since \(K\) is the real quadratic subfield of \(\mathbf Q(\mu_5)\), the determinant over \(G_K\) is exactly \(\{1,4\}\). Consequently the image is the full preimage of \(\{1,4\}\) under determinant (order 240). This conclusion is specific to the indicated fibre.

\end{proof}

\section{Local restrictions away from the coefficient place}\label{id:sec:away}

In Sections~\ref{id:sec:away}--\ref{id:sec:global} we begin with $b=2$. Let $V=V_2$, $M=M_2$, $W=W_2$, $h=-1/32$ and $S=S_2$. The primes above 2 and 3 are inert, and 11 splits. The determinant remains fixed. A fixed-inertia condition means strict conjugacy of the inertia restriction, with tangent the kernel of $H^1(G_{K_w},M)\to H^1(I_w,M)$. A rigid condition means the entire local class is zero. These conditions differ at the places above 11.

\begin{proposition}\label{id:prop:away}

The localization of $W$ at the place over 3 is zero. At either place over 11 all of $W$ satisfies fixed inertia, and the kernel of full localization on $W$ is $\langle d_1\rangle$. At the place over 2 both the fixed-inertia and the full-class kernels are $\langle c_v\rangle$.

\end{proposition}

\subsection{Primitive tame rigidity at three}

For \(v\mid3,11\), \(v(h-1)=1\). On the actual signed RM lattice the tame action is \(I+N\) with \(N\) primitive of rank one and square zero, wild inertia trivial. This follows from the two-component tame models in Theorem~\ref{id:thm:mono}. On inertia a primitive cyclic vector can be lifted from the \textbf{same} augmented residual basis, giving \(N=E_{12}\), also on reduction to dual numbers. For a residue field of size \(Q\), arithmetic Frobenius \(\Phi\) normalizes this operator by \(\Phi N=QN\Phi\). Consequently its diagonal is \((Qs,s)\) and fixed determinant gives \(s^2=1\); the remaining datum is its upper entry. The sign is \(+\) on the raw elliptic model: the two tangents to \(y^2=x(x-1)^2\) at 1 have slopes \(+1,-1\). The sign persists on each lift as 2 is a unit. Tame pro-prime-to-5 inertia is trivial in this unipotent model.

If \(Q-1\) is a unit, conjugating by a strict shear in the centralizer of \(N\) eliminates any first-order change in the upper entry, holding its augmented value fixed. This proves local rigidity of these marked primitive unipotent fixed-determinant deformations. For \(Q=9\) both \(d_j\) vanish locally and hence \(\mathrm{res}_3 W=0\). It is not a claim that the entire unrestricted local cohomology vanishes.

\subsection{Unit periods at the two places over eleven}

Here \(Q=11=1\bmod5\), so the shear has no effect on the first-order difference. The torus and period modules are split. Normalizing the tame entry to one leaves one unramified upper parameter; its cohomology class is nonzero if that parameter changes, since coboundaries fixing inertia come from the centralizer and Frobenius acts trivially on its trace-zero line. To compute the change, the valuations of the periods alone are insufficient.

Use the signed graph cycles \(b_i=[y_i]-[-y_i]\), \(y_i=\zeta^{3i}\), above the seam on the cyclic source \(X_j^-\). Denote the two rational normalization sides as outer and inner. For an exponent \(n=j-2\) or \(j+2\) prime to 5, a coordinate on that side has \(y=U^n\), base coordinate \(U^{10}\) (outer \(x\), inner \(z/(z-1)\)). Above the seam it sends the two labels of \(b_i\) to \(\pm U_i\) with \(U_i=\zeta^{3i/n}\). At the endpoint the inner sides are distinct for different \(i\). The periods on the cycles \(b_i,b_j\) have valuation \(2\,\mathbf1_{i=j}\).

For separate pairs of edges the unit residue of the multiplicative period is the product of their cross-ratios on the normalization components they have in common. Here is the reduction rule used. On each component, a cycle assigns a degree-zero signed divisor on its incident node branches. A rational function having this divisor is unique up to a constant, since the component is a projective line. To evaluate the period unit on a second edge-disjoint cycle, transport these trivializations through its nodes, taking the ratios of their values at the exits and entries. Constants telescope; no evaluation is at a zero or pole. This computes the reduction of the toric period: equivalently use the differential \(d\log f\) on each vertex tube, or the gluing characters of the generalized Jacobian. In the gluing description the vertical edge transition contributes the plumbing parameter to the product only with exponent the product of the two edge coefficients, which is zero here. One can obtain the same rule by cutting the corresponding Schottky paths on the uniformizing tree: translations with disjoint paths contribute units reducing to 1; at each common vertex the four residual tangent directions give the cross-ratio. Reversing both local divisor orientations preserves the value. \cite{Ichikawa}

For \(b_0,b_m\) a common side therefore contributes \[
R_{n,m}=\left((1-U_m)/(1+U_m)\right)^2.
\] The two signs reverse together on the other side, so its factor multiplies. A side on which the cycles lie on distinct components contributes 1. Use \(\zeta=4\bmod11\), \(\sqrt5=4\bmod11\), residue generator 2 and the corresponding fifth root \(2^{(11-1)/5}=4\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
surface
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
factors at \(m=1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
factors at \(m=2\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
logs of products mod 5
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(j=1\) & 9, 3 & 3, 9 & 4,4 \\
\(j=3\) & 9 & 3 & 1,3 \\
\end{longtable}

For precision in passing from periods to tangent directions, choose a lift of Frobenius fixing a fifth root of the uniformizer. The mod-5 Kummer cocycle of a unit on it is its discrete logarithm mod 5 with the indicated marking. Principal units give zero. A different lift adds a common multiple of the valuation operator. In the cyclic basis the off-diagonal entries give the coefficient matrix of the circulant \(a_0+a_1(Z+Z^{-1})+a_2(Z^2+Z^{-2})\). Deck translation ensures \(a_0\) is independent of the index. The toric basis dual to the cycles has inertia map \(2I\). Divide the Frobenius parameter by 2 to use \(N=E_{12}\). Projection by augmentation and by the primitive character is exactly coefficient substitution in this graph basis: it has free signed period and dual coordinates over the cyclic group ring, and their two generators at index zero are \(\tau\)-fixed. Elliptic pushforward identifies the augmentation with the elliptic system on the cycles (dually, the signed metric upstairs and on \(E\) both have diagonal 2). Thus a change in diagonal period normalization cancels on subtracting the origin. Reduction in \(O/(5)\) reads the coefficient \((a_1+4a_2)/2\). This use of the off-diagonal periods avoids choosing tangent vectors at individual nodes for the self-pairings. It also avoids extracting extension parameters from characteristic polynomials of reducible matrices.

This gives the normalized values \(d_1\mapsto0,\ d_3\mapsto4\) at this place. In the \(c_u,c_v\) basis the row is \((3,3)\). At the conjugate place choose the other primitive residue root class; the two columns \(a_1,a_2\) interchange and the first difference changes sign with a coherent transport of the coefficient label (a change of tame generator or log convention also rescales the output coordinate). Intrinsically, the rational fibre's semilinear involution acts by \(-1\) on both tangent variables; it gives an isomorphism of the two unramified upper lines and identifies the kernels. In particular each localization has rank one and kernel \(\langle d_1\rangle=\langle c_u-c_v\rangle\). Both directions satisfy fixed inertia. Only the displayed line fixes the entire local extension class. One can choose independent coordinates on the two local lines to make their rows identical.

\subsection{The dyadic place}

Here \(Q=4\). The elliptic \(j\)-valuation is \(-2\), so the residual projective inertia has a nonzero tame transvection. Its Tate splitting character has square class \(-c_6\sim2\): for the raw cubic \(c_6=32(1+h)(2h-1)(h-2)\), so \(-c_6\sim-2\cdot31\cdot17\cdot65\), and the last odd unit after factoring 2 is 1 modulo 8. Up to this scalar the residual module is the Tate extension of 1 by \(\bar\chi\) with Kummer parameter \(q_E\), \(j(q_E)=j(E_h)\) and \(v(q_E)=2\). This specifies its local isomorphism class. Wild inertia acts by the quadratic scalar. This same wild action persists in each actual lift and axis: an element of the wild group with trivial reduction lies in a pro-5 congruence kernel, so is trivial, and a lift of the scalar involution of order two with reduction \(-I\) equals \(-I\). This also applies to the odd-prime-to-5 part of tame inertia once the scalar is removed.

For the endpoint, interchange \(a,b\) to apply BCDF with \((2,1)\). Substitution \(x\mapsto-x\) contributes the class \([-1]\) to the original Kraus curve. The raw endpoint relative to that BCDF ordering is twisted by \([-(5+\pi)]\) and has the exchanged RM embedding. On the pro-5 tame generator its eigenvalues form a primitive reciprocal fifth-root pair, by Corollary 5.4 of the expanded arXiv version v5 of \cite{BCDFI}, for coefficient characteristic 5 distinct from 2. The quadratic sign does not affect that generator. Its trace differs from the elliptic trace 2 by a uniformizer, so \(d_3\) has nonzero inertia restriction. \cite{BCDFI}

\textbf{Which coordinate is detected?} On the \(u=0\) axis use the coordinate \(z\) and the quadratic constant extension of Section~\ref{id:sec:axes}. Then \(z^{10}=G\) and the birational hyperelliptic model is \[
D^2=(1+z^{10})^2-4h'z^{10},\qquad h'=1/h=-32 .
\] The sign sends \(z\mapsto-z\) and fixes \(D\), since \(D\) is the discriminant coordinate formed from \(x,G\). Killing \(X\) on signed homology is the same split spine substitution as in Section~\ref{id:sec:integral}, including compactification: \(\epsilon\) is still in the horizontal inertia. This identifies the axis arithmetic lattice with the common system before the indicated constant extension. We use potential monodromy to read the trace of its pro-5 inertia back over the original local field.

Here are the required nonzero toric cycles. Adjoin the roots \(z_0^{10}=-1\), choose one from each of five antipodal pairs, and form the discs \(z=z_0(1+2s)\). Their residue centers are distinct for different pairs. Put \(D'= (D-(1+z^{10}))/2\) and \(D'=4w'\). The integral chart has \[
(w')^2+\frac{1-(1+2s)^{10}}4\,w'=-h'z^{10}/16.
\] Its reduction has two rational branches \(w'=0\) and \(w'=s^2+s\), meeting transversely at 0 and 1. The right hand side has positive valuation and is a unit times the base uniformizer before ramified base change. Locally these crossings smooth to annuli: the coefficient of \(w'\) is a parameter near either simple zero and the constant term is a nonzero uniformizer times a unit. The dual graph thus contains two edges joining the two vertices of each chart. More formally, take the model separating the five residue discs and normalize, or resolve a common domination with a semistable model. The displayed chart has reduced components and ordinary double points; regular subdivision of their chains and attachments at other points preserve the five independent cycles. The sign interchanges the two edges and fixes their incident components; the order-five deck rotation permutes the discs transitively. The signed graph therefore contains the regular representation of the five rotations. Each primitive signed ordered two-dimensional constituent has positive monodromy rank. This establishes potential multiplicative monodromy on the axis constituents.

In a two-dimensional potentially unipotent constituent with nonzero logarithm \(N\), a pro-5 tame generator commutes with \(N\) (pass first to the scalar-wild kernel). Its two eigenvalues coincide; determinant one and pro-5 order force both to equal 1. Thus the axis has trace 2 at this generator. On this \(v\)-axis specialization \(v=\delta_2\), and \(\delta_2/\delta\equiv4\bmod\delta\), so \eqref{id:eq:firstdiff} gives zero \(v\)-derivative on it. The endpoint gives a nonzero \(u\)-derivative. This is enough to identify the whole local cohomology map. Indeed \(M^{G_v}=0\): inertia centralizes only the upper nilpotent line in \(M\), on which Frobenius acts by 4. In \(M(1)\) this becomes \(4^2=1\bmod5\). Duality and the prime-to-5 Euler characteristic give \(h^1=1\). A nonzero trace derivative on the tame element is therefore a coordinate on that line. Normalize it to give \(c_u\mapsto1\). Then \(c_v\mapsto0,\ d_1\mapsto1,\ d_3\mapsto4\); rigid and fixed-inertia kernel on \(W\) are both \(\langle c_v\rangle\).

The \(j=1\) characteristic-zero constituent also has a nonconstant tame trace modulo \(\delta^2\), hence cannot have potential unipotent monodromy with a nonzero logarithm. Its tame eigenvalues on the pro-5 group have finite order; Frobenius acts by fourth powering up to the scalar wild issue, which disappears on the pro-5 quotient after removing the common quadratic character. The preserved two-element eigenvalue set forces order 5 (the 5-part of \(4^2-1\) is five). The type after removing the wild sign is a pair of inverse fifth-order characters exchanged by Frobenius, as for the endpoint. Their traces on a common generator are conjugate since the two nonzero first differences are opposite modulo 5. For inertia the scalar untwist can be taken as \([2]\); an unramified scalar cannot be determined by inertia alone. This is a comparison at this particular fibre and coefficient marking.

These calculations prove Proposition~\ref{id:prop:away}. In particular, the first-order class at a place over 11 is not determined by the valuation of its toric period alone. With the rigid condition at 3 and fixed inertia at 2 and both places over 11, the only possible nonzero direction in $W$ is $c_v$. Imposing the full local class at even one of the places over 11 instead eliminates this remaining direction independently of the condition at 5.

\section{The original-field ordinary obstruction}\label{id:sec:obstruction}

Put $F=\Q_5(\pi)$, $\pi^2=5$, $A=O/(5)=\F_5[\eps]/\eps^2$ with $\delta=\eps$. We distinguish the base uniformizer $\pi$ from the RM coefficient uniformizer $\delta$. Write $I=I_F$ and let $\mathfrak m\subset V$ be the residual connected line. For a class $c\in H^1(F,M)$, let
\begin{equation}\label{id:eq:obstruction-map}
 \beta(c)\in H^1(I,\Hom(\mathfrak m,V))
\end{equation}
be the pullback along $\mathfrak m\hookrightarrow V$ of the inertia restriction of the corresponding marked self-extension $0\to V\to V_A\to V\to0$. For $c\in W$, $\beta(c)$ will mean $\beta(\Res_F c)$. We use $\beta$ rather than $b$ for this obstruction to distinguish it from the integer parameter.

\begin{definition}\label{id:def:local}

An ordinary point is an $A$-free rank-two lift with fixed cyclotomic determinant and a free rank-one direct summand lifting $\mathfrak m$, stable under $G_F$, whose quotient is unramified. A finite-flat torsion point is a marked $A$-module whose underlying killed-by-five generic fibre, with coefficient action, extends to a finite flat group scheme over $\cO_F$. The unramified quotient in the ordinary problem is allowed to vary on Frobenius.

\end{definition}

\subsection{The residual local module}

The discriminant of the Legendre equation is a 5-adic unit. The reduction of $h$ at 5 is 2, and direct counting gives trace \(-2\), so the elliptic curve is ordinary. On \(G_F\) its connected--étale sequence has subcharacter \(\lambda=\bar\chi\psi^{-1}\) and quotient \(\psi\), unramified with \(\psi(\mathrm{Frob}_5)=3\). Here \(\bar\chi\) is the mod-5 cyclotomic character and Frobenius is arithmetic. Inertia acts on the semisimplification by \(\bar\chi,1\), with \(\bar\chi(I_F)=\{\pm1\}\).

\textbf{The extension is nonsplit, even on wild inertia.} Work first over the completed maximal unramified extension of \(\mathbf Q_5\). The special labelled Legendre curve has canonical lift at parameter 2: translating by 1 gives \(y^2=x^3-x\), with its ordinary split-at-5 CM action. It lifts both idempotents of the ordinary 5-divisible group. The Legendre parameter is an étale deformation coordinate on the labelled 2-torsion moduli at 5: with three ordered roots, translation and scaling send two to 0 and 1; the remaining ambiguity in scaling the ordinate is étale and can be trivialized strictly locally. The residual automorphism fixing the labels is just the central sign. Thus \(h\equiv7\pmod{25}\) and 2 give different first-order lifts. By the Serre--Tate equivalence the Kummer parameter of the ordinary extension is \(q_{\rm ST}\in1+5W(\bar{\mathbf F}_5)\) with \(v_5(q_{\rm ST}-1)=1\), for either choice of generators up to units. It cannot be a fifth power there: a unit fifth root would reduce to 1 and its fifth power would be 1 modulo 25. This describes the nonzero extension up to the choice of ordinary generators. Prime-to-five restriction into the ramified quadratic \(F\) preserves this nonvanishing by restriction/corestriction. Tame inertia has no 5-cohomology, so the nonsplitting persists on wild inertia, where the residual image is the full order-five upper unipotent group. Together with the distinct tame characters this specifies the inertia action up to basis. The quotient characterization and Serre--Tate parameter specify the residual local module without a choice of Frobenius lift. \cite{DW}

In the trace-zero endomorphisms the subline of strictly upper-triangular matrices has character \(n=\bar\chi\psi^{-2}\); its Borel stabilizer \(\mathfrak b\) adds a trivial diagonal quotient; \(M/\mathfrak b\) has character \(n^{-1}\). Nonsplitting and distinct characters imply that the endomorphism centralizer consists of scalars. The three graded characters of \(M(1)\) have no invariants: the outer ones are the nontrivial unramified quadratic since \(\bar\chi^2=1\) on \(G_F\), and the middle is \(\bar\chi\). The trace pairing, local Tate duality and the local Euler characteristic formula now give \[
(h^0,h^1,h^2)(G_F,M)=(0,6,0).
\]

\subsection{The two negative obstruction coordinates}

Let $G=G_{\Q_5}$, $k=\F_5$, $\eta=\bar\chi^2$, and write $\psi$ for the unramified character with Frobenius value 3. The trace-zero Borel $\mathfrak b$ in the adapted residual basis has exact sequences
\[
 0\to n\to\mathfrak b\to k\to0,\qquad
 0\to\mathfrak b\to M\to n^{-1}\to0,
 \quad n=\bar\chi\psi^{-2}.
\]
The lower-left entry reads the last quotient. The character $\eta$ cuts out the quadratic field $F$.

For any \(G\)-module \(N\), inflation--restriction for the index-two normal subgroup, and averaging by 2, give \(H^1(G,N\eta)\simeq H^1(F,N)^-\). Choose a basis of the constant sign line for this identification. The same decomposition in degrees zero and two gives zero outer dimensions for \(M\eta\); Euler characteristic over \(\mathbf Q_5\) gives \(h^1(G,M\eta)=3\). On rational fibre cochains an arithmetic element powering the rotations by 2 or 3 sends \(u,v\) to \(-u,-v\) at first order. The change of a lifted basis contributes a coboundary. Hence both arithmetic axes restrict into this negative space.

Since \(H^0(F,n^{-1})=0\), forgetting the Borel flag is injective on its tangent image. The negative ordinary condition requires the diagonal cocycle to vanish in \(H^1(F,k)^-\): unramified homomorphisms factor through the residue Galois group, on which conjugation is trivial. Conversely a class coming from \(H^1(F,n)^-\) has unchanged diagonal. The connecting image of \(H^0(F,k)\) is positive, so \(H^1(F,n)^-\) injects. Consequently \[L_{\rm ord}^-=H^1(G,n\eta)=H^1(G,\bar\chi^3\psi^{-2}),\qquad \dim L_{\rm ord}^-=1.\] The twisted line and its Tate dual have no invariants. Thus \(Q^-_{\rm ord}\) has dimension two.

A two-stage pair of scalar tests is available. In \(G\)-cohomology, twist both sequences by \(\eta\). The first projection of a cocycle is the lower-left class in \(H^1(G,n^{-1}\eta)\); this has dimension one. It is onto: \(H^2(G,\mathfrak b\eta)=0\) by the two outer Tate-dual character checks. On its kernel use the unique Borel class (since \(H^0(G,n^{-1}\eta)=0\)), then its diagonal in \(H^1(G,\eta)\), again of dimension one and onto since \(H^2(G,n\eta)=0\). Both targets have explicit dual coordinates given by cup product/invariant with any nonzero generator in \(H^1(G,(n^{-1}\eta)^{-1}\bar\chi)\) and \(H^1(G,\eta\bar\chi)\), respectively. To make the second functional linear on the whole space, choose a lift of a basis vector of the first target and subtract the first coordinate times that lift. Equivalently choose a cochain whose lower-left entry realizes that basis class, then kill the residual lower-left coboundary before reading the diagonal. The second functional depends on this splitting off the first kernel. This description supplies tests without assigning numerical coordinates to either arithmetic surface. \cite{Serre}

\subsection{An exact inertia trace criterion}

\begin{lemma}\label{id:lem:trace-test}

Under the residual inertia structure just established, the following are equivalent for a fixed-determinant marked lift over $A$: ordinarity with unramified quotient; vanishing of $\beta(c)$; and $\Tr\rho_A(g)=1+\bar\chi(g)$ for every $g\in I$.

\end{lemma}

\begin{proof}

For an \(A\)-free rank-two self-extension with constant cyclotomic determinant on \(I\), ordinarity with unramified quotient is equivalent to the identity \(\operatorname{tr}\rho(g)=1+\bar\chi(g)\) on all \(I\). Here the residual inertia on \(\ker\bar\chi\) contains a nonidentity upper transvection. To prove sufficiency, choose \(s\) with \(\bar\chi(s)=-1\). In a residual eigenbasis ordered with \(\mathfrak m\) first, use the coprime spectral projectors to lift that basis strictly so \(\rho(s)=\operatorname{diag}(-1,1)\). For \(g\in I\cap\ker\bar\chi\) write the rows of its matrix as \((1+\varepsilon a,x+\varepsilon b),(\varepsilon c,1+\varepsilon d)\). The two traces at \(g,sg\) give \(a+d=-a+d=0\). Determinant one now gives \(xc=0\). When \(x=0\), multiply by a fixed \(t\) with nonzero upper \(x(t)\). The product has nonzero upper residual entry and its lower derivative is \(c(g)+c(t)\); hence \(c(g)=0\) too. This accounts for every element of the index-two kernel and its other coset. Inertia acts on the first line by \(\bar\chi\) and trivially on the quotient. The full inertia-\(\bar\chi\) eigenspace lies in the first eigenspace of \(s\) and equals that free line. Normality of \(I\) and conjugation invariance of \(\bar\chi\) make it \(G_F\)-stable. Necessity follows by taking triangular traces. Equivalently the pullback of the self-extension to \(\mathfrak m\) splits on inertia, which is exactly \(\beta(c)=0\).

\end{proof}

Choose a representative $L_h$ over each of the at most ten residual inertia elements $h$, using the two residual generators, and a basis of the additive congruence kernel. The congruence kernel consists of matrices \(1+\varepsilon Z\), with \(Z\) in an additive \(k\)-space. Test the representatives and \(\operatorname{tr}(Zh)=0\) for each basis vector of that space and each \(h\). Expansion of \(\operatorname{tr}((1+\varepsilon Z)L_h)\) proves completeness. Testing only the traces of group generators would discard product constraints.

\begin{theorem}\label{id:thm:obstruction}

At the reference fibre the three directions $c_u,c_v,d_3$ are nonordinary over $F$ in the sense of Definition~\ref{id:def:local}. In particular,
\[
 \beta(c_v)=2\bigl(\beta(d_1)+\beta(d_3)\bigr)\ne0.
\]
For the normalized $v$-axis Jacobian $J=\Jac(y^2=x^5-5x^3+5x+130)$ and $D_0=[(0,\pi b_0)-\infty]$, $b_0^2=26$, $b_0\equiv1\pmod5$, the component-generator calculation is
\begin{equation}\label{id:eq:logres}
 \pi^{-1}\langle\log(5D_0),x\,dx/(2y)\rangle\equiv3\pmod\pi .
\end{equation}

\end{theorem}

\subsection{Integral comparison of the \texorpdfstring{$v$}{v}-axis with torsion}

By Proposition~\ref{id:prop:reflection}, put
\[
 Z:\ y^2=x^5-5x^3+5x+130=x^5+5g(x),\qquad
 g=26+x-x^3,\quad J=\Jac(Z).
\]
An ordinary line for the $v$-axis over $A$ would have scalar inertia character $\bar\chi$, by the fixed cyclotomic determinant and the unramified quotient. Proposition~\ref{id:prop:reflection} identifies its marked lattice with that of $J$ on inertia up to the sign $\bar\chi$. A generator of the line would therefore give a point of $J[5]^I=J(F^{\rm nr})[5]$ with nonzero $\delta$-multiple, where $\delta$ acts by the specified symmetric deck correspondence minus 2. The involution $s$ of $F^{\rm nr}/\Q_5^{\rm nr}$ sends $\delta$ to $-5-\delta$, so $s\delta=-\delta s$ on 5-torsion. If there is no anti-invariant 5-torsion in this group, every inertia-fixed point is killed by $\delta$. This argument needs no choice of residual ordinary generator or its Frobenius action.

To exclude anti-invariant torsion, pass to the completion of the maximal unramified base, with algebraically closed residue field and integer ring $R_0$ over $\Q_5$; put $R=R_0[\pi]$. It suffices to obtain the exclusion over this completion, and we normalize $v_R(\pi)=1$. The resolution will give a cyclic component group of order five, generated by the anti-invariant class represented by $D_0$. The comparison of N\'eron differential lattices will show that $s$ acts trivially on the special identity component. Thus twice any anti-invariant identity-component point lies in the formal group, where the logarithm is injective and has depth at least one. Division of the logarithm by 2 preserves the bound. In particular there is no anti-invariant 5-torsion on the identity component.

An anti-invariant 5-torsion point $P$ on any other component would give an anti-invariant identity-component point $H=P-jD_0$ for some $1\le j\le4$. Then $5H=-j(5D_0)$ would have logarithmic depth at least three, since $5=\pi^2$. We compute the $\omega=x\,dx/(2y)$ coordinate of $\log(5D_0)$ from a principal divisor. The points in the resulting expression for $5D_0$ lie in one disc whose Abel images reduce to the identity on a good model. The analytic primitive and its denominator estimate give depth exactly one in this coordinate. The incompatible depths rule out the anti-invariant torsion and hence the ordinary line.

\subsection{Mixed-characteristic resolution and component specialization}

The natural compactified odd quintic model over \(R_0\) is regular. Its only possible nonsmooth finite point is the special cusp at \(x=y=0\), where \(g\) is a unit and the term \(5g\) gives regularity of the total space. Infinity is a smooth section (in coordinates \(1/x,y/x^3\)). Over \(R\) the singularity admits \(d(x)=\sqrt{g(x)}\) in its completed neighborhood, with \(b=d(0)\) satisfying \(b^2=26\) and \(b\equiv1\pmod5\). In coordinates \(u=y-\pi d(x),\ v=y+\pi d(x)\) the equation is \(uv=x^5\), with \(v-u=2\pi d(x)\). Its exceptional intersection matrix is the negative Cartan matrix of \(A_4\).

Here is an explicit resolution check valid in the mixed-characteristic ring. Blow up the closed point with parameters \(x,y,\pi\) in the regular ambient threefold. The two tangent planes give two exceptional lines. The \(x\)-chart has \(y_1=y/x,\ p_1=\pi/x\) and \(y_1^2=x^3+p_1^2g(x)\), \(xp_1=\pi\); the only singularity is the intersection of the lines at the origin. The \(\pi\)-chart has \(y_1^2=\pi^3s^5+g(\pi s)\) and is smooth along each of its special affine branches. The \(y\)-chart supplies no other tangent direction (\(y=\pm b\pi\) on the exceptional locus). Blow up the remaining origin in its regular ambient chart. The two new lines separate the old pair, forming a chain of four. In the middle chart \(y_2^2=x+p_2^2g(x)\), \(\pi=x^2p_2\); the simple \(x\) term gives regularity. The end charts are regular at the other intersections by the same unit derivative on the split tangent planes. Both centers have ambient codimension three and hypersurface multiplicity two, so both discrepancy coefficients are zero by adjunction. Each exceptional curve is a projective line of self-intersection \(-2\) by adjunction, with adjacent lines meeting once. This also proves crepancy without using a characteristic-zero classification of surface singularities.

The strict transform of the irreducible original special component has multiplicity one. Deleting it in the intersection presentation gives the cokernel of the four-exceptional matrix: projection onto the four other coordinates identifies the multiplicity-weighted degree-zero lattice with \(\mathbf Z^4\), and the omitted column is redundant by the relation from the full fibre. The cokernel is cyclic of order five. The section \((0,\pi b)\) meets an end line at a smooth point in the first \(\pi\)-chart (\(s=0\), \(y_1=b\)); infinity meets the original component. Therefore \[D_0=[(0,\pi b)-\infty]\] maps to an end generator of \(\Phi_J\). The involution \(s\) negates \(D_0\) since the conjugate point is its hyperelliptic inverse. \cite[\S5.1]{Lorenzini}

The Néron differential lattice has the same basis \(dx/(2y),x\,dx/(2y)\) before and after this base change. Indeed these are a basis of global relative dualizing sections on the compact hypersurface: the double cover differential is regular dualizing on the affine chart and the infinity chart allows both degrees zero and one. At the generic point of the irreducible reduced fibre \(x\) is transcendental in the residue field, so no linear combination with a denominator can enlarge the lattice. Crepant resolution preserves this module (normality gives pushforward of the structure sheaf). The section of the regular proper curve ensures the identification with Néron differentials by Picard--Lie duality. Consequently the canonical base-change morphism of Néron models induces an isomorphism on the two Lie lattices. Its special-fibre map on identity components is étale at the identity and is surjective there as a homomorphism onto a connected algebraic group. The involution is trivial on its source special fibre, so is trivial on the target identity component. \cite[Proposition 2.4.1]{EHN}

If \(H\) is anti-invariant in \(J^0(R)\) then \(2H\) reduces to zero. The formal logarithm carries the reduction kernel into \(\pi\operatorname{Lie}J(R)\) and is injective there: \(v_R(5)=2\) and depth one exceeds \(2/(5-1)\). This can also be seen on each integral invariant differential by integrating its power series on a radial line; degree \(n\) loses at most \(v_R(n)\), and terms of degree \(n>1\) have strictly larger valuation than depth one. In particular \(\log(H)\) is integral of depth at least one, and there is no anti-invariant 5-torsion in the identity component. It remains to test whether a nonzero component can carry such torsion.

\subsection{The component generator and its logarithm}

Write \(b_1=1/(2b)\) and \(b_2=-1/(8b^3)\) in this paragraph only, and \(B(x)=b+b_1x+b_2x^2\). The function \(y-\pi B(x)\) has pole order five at infinity and vanishes three times at \((0,\pi b)\). After canceling \(x^3\) the remaining abscissas satisfy \[x^2-\pi^2 b_2^2 x-\pi^2(1+2b_1b_2)=0.\] Put \(x_i=\pi s_i\) for the two roots and \(R_i=(x_i,\pi B(x_i))\). The reduced \(s_i\) are distinct and nonzero since \(1+2b_1b_2\equiv4\pmod5\). The divisor identity gives \(5D_0=2[(0,\pi b)]-[R_1]-[R_2]\) as a degree-zero class.

Use the Néron differential \(\omega=x\,dx/(2y)\). On the branch \(x=\pi s,y=\pi t(s)\) containing these three points, \[t(s)^2=26+\pi s-\pi^3s^3+\pi^3s^5,\quad t(0)=b,\qquad
\omega=\frac{\pi s}{2t(s)}\,ds.\] The primitive on the closed unit \(s\)-disc computes the abelian logarithm of differences. To justify the comparison here, all five roots of the quintic have valuation \(1/5\) for \(v_5(5)=1\) by Eisenstein. They have pairwise distance of valuation \(1/4\): write them as \(a\zeta^j+(a\zeta^j)^{-1}\) with \(a^5+a^{-5}=-130\). The residues of \(a^5\) satisfy \(X^2+1=0\) and are distinct from \(\pm1\), so the factor other than \(\zeta^i-\zeta^j\) in each difference is a unit. Translate by any root \(r\), scale the abscissa by an element of valuation \(1/4\) and the ordinate by its \(5/2\) power, over a finite extension. The five scaled roots are integral and pairwise distinct modulo the maximal ideal, giving a smooth odd quintic with good reduction. Over the whole disc \(v_5(x-r)=1/5<1/4\). All its points therefore reduce to the single smooth point at infinity on the good model. Their Abel images based at infinity lie in the formal group there. In particular the logarithm used here agrees on these points with the group logarithm over any finite field of definition, by functoriality; all divisor evaluations can be made in finite extensions. Its convergent logarithm gives an analytic primitive on the disc, unique up to a constant. This proves the required equality directly, even though the original curve has bad reduction.

For the precision, the constant term of \(1/t\) is \(1/b\). In the binomial expansion a monomial from \(i,j,k\) copies of \(\pi s, -\pi^3s^3, \pi^3s^5\) has degree \(m=i+3j+5k\) and coefficient of valuation at least \(w=i+3j+3k\). All binomial coefficients are 5-integral. Integration of \(s^{m+1}\) loses \(2v_5(m+2)\). For \(m>0\) one has \(w>2v_5(m+2)\): if \(m+2=5\), then \(w=3\); if \(5\mid m+2\) and \(m+2\ge10\), use \(w\ge3m/5\) (for \(v_5(m+2)\ge2\) use \(m+2\ge5^{v_5(m+2)}\)). The other denominators are units. This bound also tends to infinity after denominators, so evaluation at unit endpoints is valid. Thus \[
\frac{\langle\log(5D_0),\omega\rangle}{\pi}
\equiv -\frac{s_1^2+s_2^2}{4b}
\equiv -\frac{2(1+2b_1b_2)}{4b}
\equiv 3\pmod\pi .
\] In particular this logarithm coordinate has exact depth one.

Suppose an anti-invariant 5-torsion point \(P\) lay over a nonzero component. Write \(H=P-jD_0\) with \(1\le j\le4\) chosen to put \(H\) in the identity component. It is anti-invariant, so \(\langle\log(5H),\omega\rangle\in 5\pi R=\pi^3 R\). But \(5H=-j(5D_0)\) has logarithm of exact depth one. This contradiction, together with the identity-component argument, proves \(J(F^{\rm nr})[5]^-=0\). It follows that \(\delta J[5]^I=0\). The residual ordinary line supplies one fixed vector after twisting, and the other residual inertia character is nontrivial; thus \(J[5]^I\) consists exactly of this one residual line. There is no free \(A\)-line of fixed points. This proves \(\beta(c_v)\ne0\), equivalently \(\beta(d_1)+\beta(d_3)\ne0\).

\subsection{The other two nonordinary directions}

Keep the embedding exchange of the known isomorphism to the Kraus twist \(k=5+\pi\). Translate \(x=z-1\) in the quintic. The translated polynomial is \(z^5-5z^4+20z^3-40z^2+55z\). With \(\alpha^4=\pi,\ L=F(\alpha)\), put \(z=\alpha^2 Z,\ y=\alpha^7 Y\) in the equation with right hand side multiplied by \(k\). The good equation is \[
Y^2=(1+\alpha^4)(Z^5-\alpha^6Z^4+4\alpha^4 Z^3-8\alpha^2 Z^2+11Z).
\] The special fibre \(Y^2=Z^5+Z\) is smooth including at infinity. Its Cartier--Manin matrix has entries \([Z^{5i-j}](Z^5+Z)^2=0\) for \(1\le i,j\le2\). It has \(a\)-number two, hence geometrically superspecial, with no geometric 5-torsion points and slopes \(1/2\) four times. There are 6 and 46 points over \(\mathbf F_5,\mathbf F_{25}\): over the latter \(Z^5+Z\) is the surjective field trace and every nonzero element of \(\mathbf F_5\) is a square. Frobenius has polynomial \((X^2+5)^2\), and squares to \(-5\) in the rational endomorphism algebra by semisimplicity of Frobenius. In cohomological crystalline convention this is the characteristic polynomial of the linear Frobenius over the prime residue field.

Choose \(i\in\mathbf Z_5\) of order four. The descent generator \(\alpha\mapsto i\alpha\) acts on points of the special fibre by \((Z,Y)\mapsto(-Z,-iY)\) in the transported-point convention, inverse in the coordinate-change convention. Its square is the hyperelliptic sign. On regular differentials \(dZ/Y,ZdZ/Y\) it has the two distinct primitive fourth roots as eigenvalues. These forms also span the Hodge filtration on degree-one de Rham cohomology of the good lift. The covariant Tate convention takes \(\chi_5\) of weight \(+1\); each RM constituent has weights 0 and 1. The WD inertia of the endpoint is the pair of reciprocal primitive quartic characters, with zero monodromy: use smooth proper comparison over \(L\), the descent automorphism, and the determinant. This proves tameness of the \textbf{descent type} and minimal geometric ramification index four for good reduction. The displayed totally ramified cyclic extension suffices; one should not interpret minimal index as uniqueness of a field before unramified base change. Proposition 5.7 and Corollary 5.8 of the expanded arXiv version v5 of \cite{BCDFI} give the Kraus precedent for \(5\nmid a+b\); their inertia-image conclusion there uses coefficient primes away from 5.

The integral RM action extends to the good abelian scheme, commutes with descent, and satisfies \(\delta^2+5\delta+5=0\). On the special tangent space it preserves the two distinct descent eigenlines and is nilpotent, hence \textbf{zero}. On rational crystalline cohomology it commutes with Frobenius and the quartic descent; its coefficient field acts with the two real embeddings after splitting coefficients. On a rank-two RM factor the Frobenius polynomial is \(X^2+5\) (determinant 5 and the preceding square identity). These constraints and the differential basis do not specify an integral marked Dieudonné or Breuil lattice, or a comparison matrix from the Hodge filtration to an ordered Frobenius eigenbasis. No local cocycle is reconstructed from the Newton polygon.

For the ordinary assertion, such an ordinary representation would have a free \(A\)-subline with inertia acting by the \emph{scalar} \(\bar\chi\), since the fixed determinant reduces into \(\mathbf F_5^\times\) and the quotient is unramified. A generator gives \(P\in D_3[5]\) with \(\delta P\ne0\) and \(\sigma P=\bar\chi(\sigma)P\) on \(I_F\). This test uses both the lattice and its nilpotent coefficient action.

Pass to the unramified closure of \(L\), working in a finite unramified layer containing the point when calculating valuations. The inertia of \(L\) kills \(\bar\chi\) (the relevant tame quotient over \(F^{\rm nr}\) has order two), so \(P\) is rational there. Superspecial reduction puts \textbf{every} geometric 5-torsion point rational there into the formal kernel. Its filtration by powers of \(\alpha\) has graded pieces equal to the special tangent space tensored with \((\alpha^m)/(\alpha^{m+1})\). Descent on layer \(m\) has eigenvalues \(i^m\) times the two primitive fourth roots, up to simultaneous inversion of conventions. Thus on layer 2 both eigenvalues are primitive quartics; neither is \(\bar\chi(\sigma)=\pm1\). On layer 1 the special differential of \(\delta\) is zero, so \(\delta P\) lies at depth at least 2. It transforms under the same scalar character, hence lies at depth at least 3. At that depth a commutative smooth formal group has no 5-torsion: \(v_L(5)=8\) and \(3>8/(5-1)\). Equivalently in the formal 5-series all terms of degrees 2 through 4 have coefficients divisible by 5, since modulo 5 multiplication factors through relative Frobenius; for depth \(m>2\) the linear term has strictly smaller valuation than every higher term. This gives \(\delta P=0\), a contradiction. It also determines the inertia-\(\bar\chi\) torsion in the endpoint: it is exactly the single residual ordinary line in \(D_3[\delta]\), since the other residual inertia character is distinct.

On the \(u\)-axis use the genus-two model of \eqref{id:eq:axis-models}. Take \(\alpha^4=\pi\), center the abscissa at 1 and set \(T_0=1+\alpha^2 Z\), \(S=\alpha^5 Y\). The constant and linear coefficients before scaling are \(25/8\) and \(-5\). All intermediate coefficients are divisible by five. The good equation reduces to \(Y^2=Z^5-Z\). Its Cartier--Manin matrix is zero (inspect the square of the quintic), so every geometric 5-torsion point reduces to the formal kernel. A quartic descent generator acts on the tangent space by two distinct primitive fourth roots: the scaled abscissa changes sign and the ordinate changes by a primitive fourth root. The RM uniformizer commutes with descent over \(F\) and is nilpotent on the tangent space, hence zero there. An \(I_F\)-fixed 5-torsion point of this Jacobian is rational over the unramified closure of the good field. Its image by \(\delta\) is in formal layer at least two. Layer two has only primitive quartic characters (multiply the tangent eigencharacters by the square of the uniformizer character), so its fixed vector descends to layer three. Depth three exceeds \(8/4\) there; the formal group has no 5-torsion at that depth. Therefore \(\beta(c_u)\ne0\) as well.

This completes the proof of Theorem~\ref{id:thm:obstruction}.

\subsection{Finite-flat torsion and the fixed quartic type}

\begin{proposition}\label{id:prop:flat}

For the residual local module $V$ of the reference fibre, the ordinary and finite-flat torsion conditions of Definition~\ref{id:def:local} give the same tangent subspace.

\end{proposition}

\begin{proof}

For this comparison work with a free \(A=\mathbf F_5[\varepsilon]/\varepsilon^2\) module of rank two lifting \(V\). Its underlying group is killed by 5. By Raynaud's full faithfulness at absolute ramification \(2<5-1\), a finite-flat model has the coefficient action, its schematic residual submodule is the unique model of \(V\), and the corresponding flat quotient is the same residual model. On special fibres over the perfect residue field the étale part is exact: after passing to an algebraic closure it reads the points, and each fibre of a finite faithfully flat surjection has a point. Thus the maximal étale quotient has rank \(5^2\), and multiplication by \(\varepsilon\) has rank one on its underlying two-dimensional \(k\)-module. Lifting the étale quotient over the henselian base gives an unramified, free rank-one \(A\)-quotient. Its kernel is a direct summand of the free \(A\)-module. Determinant gives the required connected inertia character. This implication alone suffices for the vanishing theorem. \cite{Conrad}

Conversely, the ordinary underlying \(k\)-extension has unramified quotient \(U_e\) and submodule \(U_m(1)\), with \(U_e,U_m\) two-dimensional unramified modules. The Frobenius eigenvalues are respectively \(3\) and \(2\); an infinitesimal unramified variation can give a Jordan block. Over a finite unramified Galois extension splitting both modules, Kummer theory writes the extension as a matrix of multiplicative classes. Taking normalized valuations modulo five is Galois equivariant: in the matrix it gives an intertwiner \(U_e\to U_m\). The disjoint spectra force the intertwiner to vanish. Every entry is therefore represented by a unit. The corresponding group scheme can be built by taking, above each constant quotient vector, the product of fifth-root torsors of the associated products of units. With quotient coordinates represented by digits \(0,\ldots,4\), multiply the roots componentwise and divide by the corresponding units whenever an exponent carries by five. This defines the finite-flat commutative extension with multiplication by five zero and the given generic fibre. Uniqueness of extensions of generic-fibre isomorphisms provides descent data over the unramified extension, where the absolute ramification index is still two. Effective finite faithfully flat descent and full faithfulness for the coefficient endomorphism produce the marked finite-flat model over \(F\). This proves equality of the two tangent tests for this residual representation.

\end{proof}

\begin{definition}\label{id:def:quartic}

Let $L=F(\sqrt[4]{\pi})$ and let $\vartheta$ denote a primitive order-four character of its tame inertia quotient. The fixed quartic potentially Barsotti--Tate condition means the image in unframed cohomology of the special-point tangent of the reduced $5$-torsion-free integral framed potentially crystalline deformation quotient, with fixed cyclotomic determinant, parallel weights $(0,1)$ in the covariant convention and inertial type $\vartheta\oplus\vartheta^{-1}$. Its characteristic-zero points are of the specified Hodge and inertial types. The augmentation lift need not itself have that type; its residual representation is the point at which the tangent is taken.

\end{definition}

\begin{proposition}\label{id:prop:quartic}

The entire localization of $W$ satisfies the fixed quartic tangent condition. It also satisfies the pullback of the trivial-type crystalline tangent after restriction to $G_L$.

\end{proposition}

\begin{proof}

Put \(L=F(\alpha)\). The \(u\)-axis and the endpoint give independent directions in \(W\), and both characteristic-zero lifts have good reduction over \(L\) up to an unramified twist, which preserves good reduction. For the raw \(u\)-axis this follows from the integral genus-two comparison: the extra quadratic cyclotomic sign is trivial on \(I_L\), since the tame inertia degree over \(F\) is four. For either genus-two good model the square of quartic descent is the hyperelliptic involution. Hence on auxiliary-prime cohomology each eigenvalue of a descent generator is a primitive fourth root. The determinant on a two-dimensional RM summand is unramified on its WD representation (the original determinant is cyclotomic); equivalently the symplectic multiplier on auxiliary-prime inertia is one. Thus the type on each summand is the same pair \(\vartheta\oplus\vartheta^{-1}\). A quadratic inertia twist exchanges the roots and leaves this pair unchanged. Good-reduction comparison transports the type to the potentially crystalline representation at 5, with the usual parallel BT weights.

For the integral framed fixed-type quotient of Definition~\ref{id:def:quartic} over \(\mathbf Z_5\), take lifts of a common residual frame at the two integral points. Its defining ideal vanishes at each characteristic-zero lift, hence in each copy of \(O\), and therefore in \(O/(5)\). The type and weights are invariant under coefficient conjugation. The image of its relative special-point tangent in unframed cohomology is linear. Since \(c_u\) and \(d_3\) span \(W\), every class in \(W\) satisfies this fixed-quartic-type tangent condition. The same reasoning over \(L\) puts all of \(W\) in the pullback of the trivial-type crystalline tangent already over the tame quartic field. This uses the two actual good-reduction lifts, not a claim about the characteristic-zero type of every member of the tangent plane. It concerns a tangent space; the actual characteristic-zero interior surface may have its different, wild descent type.

\end{proof}

The integral quotient in Definition~\ref{id:def:quartic} is the fixed-type quotient of \cite{Kisin}. For the interior surface's different characteristic-zero descent type, see Appendix~\ref{id:app:wild}.

\section{Global intersections and their local constancy}\label{id:sec:global}

For specified local tangent spaces $\mathcal L_w\subset H^1(K_w,M_b)$ put
\[
 H^1_{\mathcal L}(G_{K,S_b},M_b)=
 \ker\left(H^1(G_{K,S_b},M_b)\to
 \bigoplus_{w\in S_b}H^1(K_w,M_b)/\mathcal L_w\right).
\]
At primes outside $S_b$ the unramified condition is implicit. At real places the degree-one group is zero since the coefficient characteristic is odd. Write $\mathcal L_{\rm ord},\mathcal L_{\rm ff},\mathcal L_{\rm qt}$ for the respective ordinary, finite-flat torsion and fixed quartic conditions at 5, with rigid class at 3 and fixed inertia at 2 and both places above 11, and unrestricted conditions at any other places in $S_b$.

\begin{theorem}\label{id:thm:intersection}

On the reference fibre $b=2$ one has
\begin{equation}\label{id:eq:global-intersections}
 \begin{aligned}
 W\cap H^1_{\mathcal L_{\rm ord}}(G_{K,S},M)&=0,\\
 W\cap H^1_{\mathcal L_{\rm ff}}(G_{K,S},M)&=0,\\
 W\cap H^1_{\mathcal L_{\rm qt}}(G_{K,S},M)&=\langle c_v\rangle.
 \end{aligned}
\end{equation}
Replacing the quartic condition by the pullback of the crystalline tangent over $L$ gives the same line. These are exact intersections in $W$, not dimensions of the full Selmer groups.

\end{theorem}

\begin{proof}
The away-from-five conditions leave exactly $\langle c_v\rangle$ by Proposition~\ref{id:prop:away}. Theorem~\ref{id:thm:obstruction} excludes its nonzero vectors from the ordinary tangent, since $\beta$ is linear. Proposition~\ref{id:prop:flat} gives the finite-flat assertion. Proposition~\ref{id:prop:quartic} gives the other two assertions. All these deductions concern the image of $W$ in the named local tangent quotients.
\end{proof}
The local obstruction map at five alone has rank one or two. If $\beta(d_1)=k\beta(d_3)$ then the kernel is $\langle d_1-kd_3\rangle$. The exclusions of $c_u,c_v,d_3$ leave only $k=0,2,3$; if the two obstruction columns are independent the kernel is zero. None of these possibilities changes \eqref{id:eq:global-intersections}. The positive-dimensional intersections give lower bounds for the respective full Selmer groups, while a zero intersection inside $W$ gives no upper bound on the full group. An original-field crystalline Barsotti--Tate tangent, a finite-flat torsion tangent, and a fixed nontrivial potentially crystalline tangent must not be identified without a separate argument.

\begin{corollary}\label{id:cor:constancy}

There is an infinite subprogression $\mathcal B'\subset\mathcal B$ containing $2$ on which the three intersections in \eqref{id:eq:global-intersections} are respectively $0,0,\langle c_{v,b}\rangle$, using the same specified places and unrestricted conditions at the additional places of $S_b$.

\end{corollary}

\begin{proof}

Let \(R=\mathbf F_5[u,v]/(u,v)^2\). Reduction of the geometric construction gives a finite locally constant, free rank-two \(R\)-module on the smooth parameter curve over \(K\). Fix one of the completions \(k=K_w\) with \(w\mid2,3,5,11\). Pull back its reference fibre as a constant family of \emph{finite étale \(k\)-group schemes with \(R\)-action}, retaining the local Galois action. Its scheme of \(R\)-linear isomorphisms to the variable family is finite étale over the parameter curve, since after étale trivialization it is a torsor under the finite group of frames. Over \(t_2\) it has the \(k\)-point given by the identity. The local inverse function theorem for étale maps gives a \(k\)-neighbourhood of \(t_2\) over which a \(k\)-point of the isomorphism scheme exists on each fibre. Thus the \emph{simultaneous} marked representation, with the same two coefficient variables, is locally constant up to \(R\)-linear conjugacy.

Reducing such an isomorphism identifies the residual representations and hence their adjoint cohomology. After choosing matching residual frames its linear \(u,v\) parts merely add coboundaries. The ordinary line is characterized by the residual inertia character, so the pullback obstruction is transported. A generic-fibre isomorphism transports existence of a finite-flat model and its coefficient action. Rigid class and restriction to inertia are functorial. Finally the framed deformation rings for the identified residual local modules and fixed determinant, weights and quartic type identify under residual change of frame. Conjugating a first-order point conjugates its deformation problem, so membership in the image of the tangent of the integral quotient is preserved. This argument transports the fixed-type \emph{tangent condition}; it gives no constancy assertion about the actual characteristic-zero reduction types at nearby parameters.

The rational map \(b\mapsto t_b\) is continuous at \(2\) in each of these local fields. Intersect its finitely many inverse neighbourhoods with the rational integers. For some positive integers \(m_q\) one may impose \(b\equiv2\bmod q^{m_q}\) for \(q=2,3,5,11\), together with the congruence of \eqref{id:eq:progression}. Their least common multiple gives an infinite subprogression and permits the same simultaneous local tests. Use the ramification set $S_b$ of Section~\ref{id:sec:plane}. Outside it the branch configuration has tame smooth reduction and 5-torsion is unramified; at additional finite primes in \(S_b\) the local condition is unrestricted. For a varying \(\ell\)-torsion representation include also the places over \(\ell\). No condition on generalized Fermat solutions enters these assertions.

\end{proof}

\part{Residual images and exceptional specializations}\label{part:images}

At the ramified prime the preceding analysis distinguishes lifts of the same residual representation. We now consider auxiliary coefficient primes. The integral reflection theorem makes the general image criteria for the minus pencil relevant to the axes, while the full common construction supplies additional marked constituents. We first study individual residual images and the restrictions imposed by stable lines and unordered pairs; the joint independence of the nine quintic constituents is a separate problem.

\section{Explicit criteria for maximal image}\label{sec:images}

A primitive parabolic place supplies an element that no Cartan normalizer can contain. A pole of suitable type rules out a stable line. The two tests together also exclude images defined over proper subfields, because the order of the pole rotation detects the coefficient residue degree.

\begin{theorem}[Two-place criterion]\label{thm:two}

Let \(\lambda\) be permitted, and let \(t\in U(\mathbf Q)\). Suppose there are rational primes \(q_0,q_\infty\nmid 2r\ell\) with \[
v_{q_0}(t)=m>0\quad\text{or}\quad v_{q_0}(1-t)=m>0,\qquad \ell\nmid m,
\qquad
v_{q_\infty}(t)=-n<0,\qquad r\nmid n .
\] They are necessarily distinct. In addition, require either \[
N\mathfrak q_\infty\equiv-1\pmod r\quad(\mathfrak q_\infty\mid q_\infty\text{ in }K_r),
\qquad\text{or}\qquad
\ell^f\equiv-1\pmod r .
\] Then, up to a \(k\)-basis change, \begin{equation}\label{eq:two-place-image}
\operatorname{Im}\bar\rho_{r,t,\lambda}
=\{M\in\operatorname{GL}_2(k):\det M\in\mathbf F_\ell^\times\}.
\end{equation} Its projective image is \(\operatorname{PGL}_2(k)\) if \(f\) is odd and \(\operatorname{PSL}_2(k)\) if \(f\) is even. No hypothesis on the full geometric endomorphism algebra is needed. The first residue condition depends only on \(q_\infty\) and holds exactly when its order in \((\mathbf Z/r)^\times\) is even. The second condition suffices by itself to test any ordinary pole of depth prime to \(r\) at the given \(\lambda\).

\end{theorem}

\begin{proof}

Let \(G\) be the linear image in \(\operatorname{GL}_2(k)\) and \(\overline G\) its projective image. The order-\(\ell\) element from the cusp is a nontrivial unipotent, so fixes exactly one geometric line, defined over \(k\). The order-\(r\) element from the pole is semisimple. The extra pole hypothesis in the theorem excludes a \(k\)-Borel; in the inversion case it excludes even a Borel over \(\bar k\). In the other case, the global presence of the transvection makes any invariant geometric line \(k\)-rational, so the global representation is also absolutely irreducible.

Apply Dickson's classification in the form for subgroups of \(\operatorname{PGL}_2(k)\) of odd characteristic, e.g. \cite[Thms. A--B and \S 8]{Faber}. Here is the exclusion argument, including its field issue.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Possibility for a projective image not containing \(\mathrm{PSL}_2(k)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Test
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Borel, including the semi-elementary case (a group with a common fixed point and a nontrivial group of unipotents) & The common line would be the rational fixed line of the transvection, ruled out at the pole. \\
Split or nonsplit Cartan normalizer, or its cyclic/dihedral subgroups & The order of the full normalizer is \(2(Q-1)\) or \(2(Q+1)\), prime to the odd \(\ell\). \\
\(A_4,S_4,A_5\) & None can contain order \(\ell\) if \(\ell\ge7\). For \(r\ge7\) none contains order \(r\), even when \(\ell=3,5\). The only other odd pair with \(r\ge5\) and \(\ell\ne r\) is \((r,\ell)=(5,3)\), discussed below. \\
A group of subfield type \(\mathrm{PSL}_2(\mathbf F_{\ell^d})\) or \(\mathrm{PGL}_2(\mathbf F_{\ell^d})\) for \(d\mid f\), \(d<f\) & Both orders divide \(\ell^d(\ell^{2d}-1)\). Divisibility by \(r\) would give \(\ell^d\equiv\pm1\pmod r\), contradicting the \textbf{minimal} residue degree \(f\). \\
\end{longtable}

In the last row \(f=\min\{i\ge1:\ell^i\equiv\pm1\bmod r\}\) by cyclotomic Frobenius. The subfield condition \(d\mid f\) follows from the finite-field classification; the order obstruction works even if only the abstract subfield type is retained. Neither multiplying linear representatives by scalars nor conjugating them changes the projective order used here. We work over \(G_{K_r}\), so there are \textbf{no semilinear} field automorphisms to add to the projective group.

It follows that \(\overline G\) contains \(\operatorname{PSL}_2(k)\). The commutator \(G'\) has determinant one and projects onto \(\operatorname{PSL}_2(k)\), because the latter is perfect for \(Q>3\) and the projective determinant quotient is abelian. Here \(Q>3\) even in the additional characteristic 3 with \(r\ge7\), since \(3\not\equiv\pm1\bmod r\). A determinant-one lift of a nonidentity projective involution has trace zero and squares to \(-I\): a non-scalar matrix with scalar square has trace zero by Cayley--Hamilton. Hence \(G'\) contains the entire central kernel \(\{\pm I\}\) of \(\operatorname{SL}_2(k)\to\operatorname{PSL}_2(k)\) and equals \(\operatorname{SL}_2(k)\). The cyclotomic determinant is surjective onto \(\mathbf F_\ell^\times\) by Section~\ref{sec:rm}. This gives \eqref{eq:maxgroup}. A unit of \(\mathbf F_\ell\) becomes a square in \(k\) independently of its prime-field square class if \(f\) is even; if \(f\) is odd its square class is unchanged. Indeed \((Q-1)/(\ell-1)=1+\ell+\cdots+\ell^{f-1}\) has parity \(f\). This proves the two asserted projective groups.

\end{proof}

\textbf{The small-characteristic exception.} In \((r,\ell)=(5,3)\) the determinant-compatible projective group is \(\operatorname{PSL}_2(\mathbf F_9)\). \cite[Prop. 3.1(1)]{DM} proves that the \emph{geometric} image of its minus curve \(C_1\) is \(A_5\) at this pair (the preceding change \(s=2t-1\) identifies the marked curves). It is self-normalizing in \(\operatorname{PSL}_2(\mathbf F_9)\): a larger normalizer would have index \(1,2,\) or \(3\) since the index of \(A_5\) is six, impossible by simplicity of the order-360 group and properness of the normal subgroup in the index-one case. Thus the generic arithmetic projective image over \(K_5\) is \(A_5\) and every smooth specialization has projective image inside it. When the two places give projective orders 3 and 5, the specialized image equals \(A_5\). A subgroup of order 30 would have index two; a subgroup of order 15 would have a normal Sylow 5 and its 3-element would centralize it (as \(3\nmid4\)), giving an element of order 15. Both are impossible. The linear image in this case is the inverse image of this \(A_5\) inside \(\det^{-1}(\mathbf F_3^\times)\): its commutator surjects onto the perfect \(A_5\) and contains \(-I\) by the same involution argument, and then use the surjective determinant. This explains why one cannot extend the maximality assertion even to all odd primes \(\ell\ne r\) with the named local hypotheses.

Nor is \(\ell=2\) a maximality case. By Lemma~\ref{lem:branch-permutation}, the action on two-torsion over \(K\) is the action of the affine permutations of the roots with cyclotomic sign and square-root sign both in \(\{\pm1\}\). The group of affine permutations of slope \(\pm1\) has order \(2r\); this also bounds the order on every coefficient factor. For \(Q=2^f\ge4\) and \(r\mid Q\pm1\), \(\lvert\operatorname{SL}_2(\mathbf F_Q)\rvert=Q(Q^2-1)>2r\). This is a check at level two only. The coefficient characteristic \(r\) is outside the nonramified coefficient argument and the prime-to-\(r\) order test.

\textbf{Examples.} Taking \(r=5,\ q_0=3,\ q_\infty=19,\ m=n=1\) gives the exponent-five case of Corollary~\ref{thm:two-place} in its range \(\ell\ge7,\ \ell\ne19\). At higher residue degree, \(r=13,\ \ell=7\) gives \(7,10,5,9,11,-1\) as successive powers modulo 13; hence \(f=6\). The proper subfields of \(k\) have degrees \(1,2,3\), and their projective groups have no element of order 13. For instance \(t=3/53\) satisfies Theorem~\ref{thm:two} at this coefficient prime by \textbf{nonsplit coefficient inertia} even though \(53\equiv+1\bmod13\). This illustrates both the subfield argument and the distinction between the two residue fields.

\subsection{Simultaneous maximality}\label{sec:density}

\begin{theorem}[An explicit density-one set]\label{thm:density}

Write \(t=A/C\) in lowest terms, \(C>0\), and \(B=C-A\). Suppose at least two distinct primes outside \(2r\) divide \(AB\) exactly once, and at least two distinct primes \(q\equiv-1\pmod r\) outside \(2r\) divide \(C\) exactly once. Then \(\operatorname{Im}\bar\rho_{t,\lambda}=G_{\max}(k)\) for every permitted \(\lambda\) at this \(t\). It suffices to use \(A\) in place of \(AB\). These sufficient conditions hold on a height-density-one set of \(U(\mathbf Q)\), and the number of parameters of height at most \(H\) failing the narrower condition with \(A\) is \(O_r(H^2/\log\log H)\). Here \(H(t)=\max(|A|,C)\). The conclusion concerns the individual residual projections, not their independence or adelic product surjectivity.

\end{theorem}

\begin{proof}

For a reduced fraction with the four valuation-one primes in the theorem, each coefficient characteristic excludes at most one candidate from each set of two. Choose one numerator and one denominator prime that remain. Coprimality makes them distinct; the denominator prime of residue \(-1\) has degree one over \(\mathbf Q\) in \(K_r\), so the first pole hypothesis holds. The tests \(m=n=1\) are valid for every permitted \(\ell\) with the indicated exclusions. This constructs a single set of rational parameters on which every permitted residual projection is maximal. The choices of local witnesses may vary with \(\ell\).

\textbf{Primitive-pair count and finite independence.} Take \(H\) a positive integer. The rectangular box \(-H\le A\le H,\ 1\le C\le H\) contains \[
N(H)=\frac{2}{\zeta(2)}H^2+O(H\log(2H))
\] primitive pairs, by summing \(\mu(d)(2\lfloor H/d\rfloor+1)\lfloor H/d\rfloor\) for \(d\le H\). Dropping \(t=0,1\) changes the count by \(O(1)\). For a fixed finite set of primes \(S\), put \(M=\prod_{p\in S}p^2\). Fix one pair of residues mod \(M\) for which \(A,C\) are not both zero mod \(p\) at any \(p\in S\). Möbius inversion then has only \(d\) coprime to \(M\). For each such \(d\), writing \((A,C)=d(A_0,C_0)\) gives a uniquely prescribed residue pair mod \(M\) and a box rescaled by \(d\). Its count is \(2H^2/(d^2 M^2)+O(H/(dM)+1)\). Summation gives the common main term for each allowed residue pair: \[
\frac{2H^2}{M^2\zeta(2)}
\prod_{p\in S}(1-p^{-2})^{-1},
\] with error \(O_M(H\log(2H))\). The ratio to \(N(H)\) tends to the reciprocal of \(\prod_{p\in S}(p^4-p^2)\). By CRT this is the product of the local uniform measures on primitive residue pairs. In particular finite local conditions at \textbf{different} primes are asymptotically independent. No independence is asserted between the numerator and denominator events at the same prime.

For a single \(q\), there are \(q^4-q^2\) allowed residue pairs mod \(q^2\). Exactly \((q-1)(q^2-q)\) have \(v_q(A)=1\) and \(q\nmid C\). Thus the required local probability is \[
\alpha_q=\frac{q-1}{q(q+1)}=\frac1q+O(q^{-2}),
\] and the same holds for \(C\). For any finite set of potential numerator primes, the limiting probability of at most one success is \[
\prod_q(1-\alpha_q)\left(1+\sum_q\frac{\alpha_q}{1-\alpha_q}\right)
\ \le\ e^{-\mu}(1+2\mu),\qquad \mu=\sum_q\alpha_q.
\] The same holds for the denominator primes in class \(-1\) modulo \(r\). Both sums \(\mu\) diverge along increasing finite sets: for the denominator this is the divergence of prime reciprocals in that reduced progression (also a consequence of \cite[Mertens for arithmetic progressions]{Williams}). For each fixed finite set, the limsup proportion of pairs failing the corresponding global condition is bounded by the finite probability above. Send the set to infinity \textbf{after} taking the limsup in \(H\); the bound tends to zero. A union bound for the two failures proves the density-one assertion, without an infinite independence assertion or an intersection of separate density-one sets indexed by \(\ell\).

\textbf{A quantitative bound with the same elementary counting.} For \(N\) uniform on \(1,\ldots,H\), take primes \(q\le X=\lfloor H^{1/4}\rfloor\) in the desired set and let \(Y(N)\) count those dividing \(N\) exactly once. Write the indicator as \(\mathbf 1_{q\mid N}-\mathbf 1_{q^2\mid N}\). Its expectation is \(q^{-1}-q^{-2}+O(H^{-1})\); for distinct \(q,q'\) the product expectation is \((q^{-1}-q^{-2})((q')^{-1}-(q')^{-2})+O(H^{-1})\), by the four floor counts. Thus \[
\mathbf E Y=\sum_{q\le X}(q^{-1}-q^{-2})+O(X/H),\qquad
\operatorname{Var}(Y)\le\mathbf E Y+O(X^2/H).
\] Mertens in the fixed progression gives \(\mathbf E Y\gg_r\log\log H\), and the unrestricted numerator sum is at least as large. Chebyshev bounds the probability \(Y<2\) by \(O_r(1/\log\log H)\) for large \(H\). Apply this to \(\lvert A\rvert\) or \(C\) in the full box (omit \(A=0\)). On primitive pairs no further condition on the other coordinate is needed to count these divisors. Multiplying the one-coordinate counts by the number of possible other coordinates gives \(O_r(H^2/\log\log H)\) failures, also for primitive pairs and hence for the residual-image assertion. This is an upper bound for failure of the \textbf{explicit sufficient condition}; it is not an asymptotic for the actual exceptional images. It only uses the elementary moments and the fixed-modulus Mertens theorem.

An explicit simultaneous infinite set can also be specified by fixed primes: choose two primes \(a_1,a_2\nmid2r\) and two distinct primes \(c_1,c_2\equiv-1\bmod r\) outside this set, and impose valuation one for \(A\) at the \(a_i\) and for \(C\) at the \(c_i\). These conditions are compatible on primitive pairs and give positive height density by the finite count. This supplies an infinite set described by finitely many local conditions even without using the theorem's density-one conclusion.

\end{proof}

\subsection{Earlier specialization results}\label{sec:densityprior}

The abstract density-one conclusion also follows from Zywina's general specialization theorem. Apply Zywina's theorem \cite[Thm.~1.1]{Zywina} to the abelian scheme over \(U/\mathbf Q\), before restricting the Galois action to \(K_r\). Counting \(K_r\)-rational points would not by itself give a density statement on the rational subfield. Write \(H\) for the full generic adelic image over \(\mathbf Q\) and \(H_t\) for the specialized image, considered up to conjugacy inside \(H\). On a density-one set \([H:H_t]\le c_r\). Replace the generic and specialized images by their images over \(K_r\), the latter having index at most \(g\) in \(H_t\). Their relative index is at most \(gc_r\). Each generic projective projection over \(K_r\) is the one in Section~\ref{sec:covers}. Thus in every such projection the specialized subgroup has index at most \(gc_r\). For sufficiently large \(Q\), an index-\(\le gc_r\) subgroup contains the simple normal \(\operatorname{PSL}_2(k)\): the coset permutation representation restricts to a homomorphism from this simple group to a symmetric group of bounded degree, which is trivial as soon as \(\lvert\operatorname{PSL}_2(k)\rvert>(\lfloor gc_r\rfloor)!\). The linear lift and determinant then give maximality for these levels.

For the finitely many remaining permitted primes, form the finite quotient of the generic Galois group over \(\mathbf Q\) using the full torsion at those rational characteristics together with the constant quotient \(\operatorname{Gal}(K_r/\mathbf Q)\). Hilbert irreducibility over \(\mathbf Q\), in its density formulation for rational points of bounded height, gives the full finite image outside a thin set of density zero (cf. \cite[\S 1.3]{Zywina} and the reference to Serre there). Including the constant quotient ensures the same conclusion for each of the required restrictions to \(K_r\). A finite intersection of density-one sets suffices here; the infinitely many other characteristics were handled together by bounded index. This proves the same abstract density statement from earlier results, without identifying the parameters via valuations. That implication neither produces the explicit set of Theorem~\ref{thm:density} nor gives the necessary valuation conditions of Section~\ref{sec:valuations}.

\begin{corollary}[An exponent-five two-place locus]\label{thm:two-place}
For $r=5$, the conditions $v_3(t)=1$ and $v_{19}(t)=-1$ imply maximal image for every coefficient characteristic $\ell\ge7$, $\ell\ne19$. In particular this holds for $t=3m/19$ with $\gcd(m,57)=1$.
\end{corollary}
\begin{proof}Apply Theorem~\ref{thm:two}, since the residue cardinality at 19 is $19\equiv-1\pmod5$.\end{proof}
\subsection{When the tests apply}\label{sec:criterion-range}

\textbf{Borels.} If a \(k\)-line is invariant, then \begin{equation}\label{eq:borel-depth}
r\mid v_q(C)\qquad
\text{for every }q\nmid2r\ell\text{ with }q^{f_q}\equiv-1\bmod r ,
\end{equation} where \(f_q\) is the residue degree in \(K_r\). A prime dividing \(C\) of depth prime to \(r\) here would supply a local absolutely irreducible group by the tame Frobenius relation. When \(Q\equiv-1\bmod r\), the same divisibility holds at all \(q\nmid2r\ell\), by nonsplit inertia. This stronger version concerns Borels over \(k\); the local group for residue cardinality \(+1\bmod r\) can still preserve eigenlines over \(\bar k\). In neither case does a transvection itself rule out a Borel.

\textbf{Exactly when the proved criterion is available.} For a fixed permitted \(\lambda\), let \[
\begin{aligned}
\mathcal P_\ell&=\{q\nmid2r\ell:\ v_q(AB)>0,\ \ell\nmid v_q(AB)\},\\
\mathcal D_\ell&=\{q\nmid2r\ell:\ v_q(C)>0,\ r\nmid v_q(C)\},\\
\mathcal D_\ell^-&=\{q\in\mathcal D_\ell:\ \operatorname{ord}_r(q)\text{ is even}\}.
\end{aligned}
\] Theorem~\ref{thm:two} applies if and only if \(\mathcal P_\ell\ne\varnothing\) and the relevant denominator set is nonempty: \(\mathcal D_\ell\) for \(Q\equiv-1\) and \(\mathcal D_\ell^-\) for \(Q\equiv+1\). The candidate primes are automatically disjoint. Failure of this criterion is only a necessary condition for failure of maximality. Normalizers in particular require \(\mathcal P_\ell=\varnothing\); Borels require the relevant denominator set to vanish. A proper subfield image requires \(\mathcal D_\ell=\varnothing\) even without any sign or cusp hypothesis. None of these conditions is sufficient for an exceptional image.

One important surviving region is the Fermat specialization \(t=a^p/c^r\) of a primitive solution of signature \((p,p,r)\) at a coefficient prime above \(p\): the ordinary cusp depths are multiples of \(p\), and pole depths are multiples of \(r\). The local tests can both be absent there. Likewise a density-zero set can contain infinitely many rational parameters. No use of the usual geometric endomorphism hypothesis, or of the disappearance of the smooth CM example \(t=1/2\), closes either gap.

\section{Small residual isogeny characters}\label{sec:isogeny}

A stable line gives two diagonal characters, and either one can carry the bounded factor. The first step is to force that factor to have zero inertia signature after the pole correction. The second is to convert this local restriction into a fixed ray class list to which one can apply finitely many Frobenius tests.

For a reducible marked representation write the character of a stable line as $\psi$ and the complementary character as $\chi\psi^{-1}$, where $\chi=\bar\chi_\ell$. A character on the quotient need not be afforded by a stable subline. At odd \(\ell\) a \(G_K\)-invariant line over \(\bar k\) is already defined over \(k\): complex conjugation has distinct eigenvalues $1,-1$ in $k$, by the cyclotomic determinant. Reducibility upon restricting the base field, in contrast, does not give a Borel structure over $K$.

\begin{proposition}[Bounded character and finite ray class list]\label{prop:bounded}
Let
\[
 \mathfrak m=c_g=\prod_{b\text{ prime},\ b-1\le 2g} b^{\max\{j\ge1:\varphi(b^j)\le2g\}},\quad
 h=\exp\operatorname{Cl}^+(K),\quad D=\mathfrak m h.
\]
For a reducible marked representation, outside an effective finite set depending only on $r$, one diagonal character $\xi$ satisfies $\xi^D=1$. The character $(\epsilon_C\xi)^r$ belongs to a fixed finite ray class list of exponent dividing $D$, unramified outside $2r$ at finite places. On
\[\mathcal D_r=\{t:r\mid v_q(C)\text{ for every }q\nmid2r\}\]
the same holds for $\epsilon_C\xi$ itself. In particular the condition includes the coefficient place. The order bound may be replaced by $c_g$ after additionally excluding the exceptional set of \cite[Corollary 5.18]{LV} (numbering in the arXiv version).
\end{proposition}
We first prove the local and global character restrictions, then the assertion about the finite list. The dimension-dependent power $\mathfrak m$ is from Larson--Vaintrob's general associated-character theorem. Here $2r\mid\mathfrak m$ and $\mathfrak m/r$ is even. At ordinary places the good, parabolic and pole models of Section~\ref{sec:local} show that the linear diagonal inertia characters have order dividing $2r$: the good and parabolic grades are unramified, and the pole has the scalar parity twist and the order-$r$ rotation. At $2,r$ one may use the general theorem \cite[Corollary 4.7 and Theorem 7.2]{LV}, which gives $\psi^{\mathfrak m}$ unramified at every finite $v\nmid\ell$. Each embedded rank-one factor is a degree-one associated character of the full torsion. Alternatively a coarse exponent is obtained by adjoining full 3-torsion at $2,r$, applying the semistability criterion and taking the degree of the local Galois extension, dividing $|\mathrm{GL}_{2g}(\mathbf F_3)|$.
\subsection{The coefficient-place signature}\label{sec:sigs}
Fix a residue embedding of \(k=k_\lambda\) into \(\overline{\mathbf F}_\ell\). Every \(F=K_v, v\mid\ell\), is unramified of degree \(f\), since \(K/\mathbf Q\) is Galois and \(\ell\ne r\). The \textbf{base place} \(v\) and the \textbf{coefficient prime} \(\lambda\) need not agree. Use the three reduction models of Section~\ref{sec:local} at \(v\), using semistability, not prime-to-\(\ell\) monodromy, in the parabolic case. At a pole of depth $n$, take $d=\ell^{n\bmod2}$ and $L=F$ if $r\mid n$, $L=F(\ell^{1/r})$ otherwise. At a good or parabolic specialization take $d=1$, $L=F$. In each case put $e=[L:F]\in\{1,r\}$. Let \(\delta_d\) denote the local scalar twist. The twisted variety over \(L\) is semistable and \(e(L/\mathbf Q_\ell)=e\in\{1,r\}\).

For precision take \(\ell-1>2\mathfrak m\) throughout the global proof. This generous cutoff avoids all digit ambiguities; it is not a necessary condition for Raynaud's theorem. Fix compatible fundamental characters \(\theta_{F,f},\theta_{L,f}\) using roots of uniformizers and a residue embedding, oriented so that \(\chi|_{I_F}=\theta_{F,f}^{1+\ell+\cdots+\ell^{f-1}}\). Reindexing by Frobenius rotates the digits. With the uniformizers just chosen,

\[
 \theta_{F,f}|_{I_L}=\theta_{L,f}^{e}.
\]

Indeed an \((\ell^f-1)\)-st root of the upstairs uniformizer to the power \(e\) is a root of the downstairs one. This is a statement on the chosen inertia subgroups, valid without assuming \(L/F\) normal.

Write \((\psi\delta_d)|_{I_F}=\theta_{F,f}^{b}\); its values lie in \(k^\times\), and wild inertia is trivial on this \textbf{character}, not necessarily on torsion. Raynaud \cite[Corollary 3.4.4]{Raynaud} in the finite flat case and Larson--Vaintrob \cite[Lemma 4.10]{LV} for the semistable case express the restricted character as \(\theta_{L,f}^{a}\) with

\[
                 a=\sum_{i=0}^{f-1} a_i\ell^i,\qquad 0\le a_i\le e .
\]

Here is why this applies at the stated niveau. The marked two-dimensional factor after a residue embedding is a summand of \(J^{(d)}[\ell]\otimes\overline{\mathbf F}_\ell\); an embedded diagonal character is an inertia composition factor. For semistable torsion the finite flat part has the indicated weights and the remaining quotient is unramified. A nonsplit extension does not change these factors. If the weight expression is initially obtained at niveau \(m\), pass to \(d'=\operatorname{lcm}(m,f)\). The change of niveau multiplies the exponent by \((\ell^{d'}-1)/(\ell^m-1)\), repeating its digit block. Since values lie in \(\mathbf F_{\ell^f}\), multiplication by \(\ell^f\) fixes the exponent modulo \(\ell^{d'}-1\). This is cyclic rotation by \(f\) digits. The representative with digits in \([0,e]\) is unique (no ambiguity between zero and the all-\(\ell-1\) string). Hence the block has period dividing \(f\); reading one length-\(f\) block proves the assertion. This argument does not replace a rank-one \(k\)-character by an \(f\)-dimensional determinant.

Now \(eb\equiv a\pmod{\ell^f-1}\). \textbf{Multiply by the integer \(\mathfrak m/e\); do not divide modulo \(\ell^f-1\).} Because \(\mathfrak m\) is even, the twist disappears, and on \(I_F\)

\[
 \psi^\mathfrak m=\prod_{i=0}^{f-1}(\theta_{F,f}^{\ell^i})^{s_i},
 \qquad s_i=(\mathfrak m/e)a_i .
\]

In particular the possible exponents are \(0,\mathfrak m/r,\ldots,\mathfrak m\), and only \(0,\mathfrak m\) if \(e=1\). This retains information lost by using a general even semistability index at a pole. The complementary character has digits \(\mathfrak m-s_i\): their product is \(\chi^\mathfrak m\), and the expression obtained by subtraction has digits in \([0,\mathfrak m]\) and is unique. There is no cyclic carry, no division ambiguity, and no new half-weight from the quadratic twist.

To index globally, set \(G=\operatorname{Gal}(K/\mathbf Q)\) and \(G_v^*=\{\tau\in G:\tau^{-1}\lambda=v\}\). The reductions of \(x\mapsto\tau(x)\bmod\lambda\) are exactly the \(f\) embeddings of the residue field at \(v\) into \(k\); the decomposition group is cyclic unramified and acts by the successive residue Frobenii. Index \(\theta_{\tau,v}\) by composing the residual tame character with these embeddings. This partitions all \(g\) signatures into labelled blocks and associates one well-defined \(s_\tau\) to each \(\tau\in G\). In particular ``constant'' means the same value at \textbf{all} embeddings, not merely constancy within each block.
\subsection{Reciprocity and the unit obstruction}\label{sec:units}
For \(\mathbf s=(s_\tau)\) define \(\mathcal N_{\mathbf s}(x)=\prod_{\tau\in G}\tau(x)^{s_\tau}\). For \textbf{every} unit \(u\in\mathcal O_K^\times\),

\[
                         \mathcal N_{\mathbf s}(u)\equiv1\pmod\lambda .
\]

Indeed use local reciprocity sending uniformizers to arithmetic Frobenius. On units the tame fundamental character at \(v\), pulled back by reciprocity, is the inverse residue character under the specified residue embedding (equivalently use tame reciprocity on roots of the uniformizer). Thus the factors above \(\ell\) in the principal-idèle relation are exactly the inverse reduced twisted norm. The other finite factors are 1 by the bounded-power ramification statement preceding Section~\ref{sec:sigs}. At infinity local reciprocity has order at most two, killed by even \(\mathfrak m\). The opposite Artin convention inverts every factor and gives the same unit equation. Cyclotomic corresponds to the sum of the embeddings, or the residue norm, with the same convention.

Here is a finite recipe. Compute a fundamental system of units \(u_1,\ldots,u_{g-1}\) and use their squares. For each nonconstant vector in \(\{j\mathfrak m/r:0\le j\le r\}^G\), choose the first \(i\) with \(\mathcal N_{\mathbf s}(u_i^2)\ne1\) and set

\[
 B_{\mathbf s}=\big|N_{K/\mathbf Q}(\mathcal N_{\mathbf s}(u_i^2)-1)\big|.
\]

Such an \(i\) exists: in the chosen real embedding the columns \((\log|\tau u_i^2|)_\tau\) span the trace-zero hyperplane by Dirichlet. Its orthogonal complement consists of constant vectors. Some dot product with a nonconstant vector is nonzero. All equality tests and norms in this recipe are exact number-field operations; numerical logarithms are unnecessary. Discard primes dividing the product of these nonzero integers. The unit congruence then forces \(\mathbf s\) to be constant. This is the unit argument of David and Freitas--Siksek \cite{David,FS}, with the above local signatures.

For a constant \(s\), \(\prod_{\tau\in G_v^*}\theta_{\tau,v}=\chi|_{I_v}\), so \(\psi^\mathfrak m\chi^{-s}\) is unramified at each finite place. It factors through the narrow class group by global class field theory; taking exponent \(h\) proves

\begin{equation}\label{eq:constant-signature}
                             \psi^{D}=\chi^{sh}.
\end{equation}

In fact every allowed \(s\) is even, so real inertia is trivial on the quotient as well and the ordinary class exponent suffices. It is the \textbf{character of the quotient after taking powers}, not \(\psi\) itself, which is unramified here.
\subsection{The endpoint signatures}\label{sec:ends}
Fix \(q_*=3\) (ordinary for every \(r\) considered), one \(v\mid3\), and write \(Q=Nv=3^{f_3}\), with \(f_3\) the least \(j>0\) such that \(3^j\equiv\pm1\bmod r\). At this auxiliary prime the possible weights are as follows.

\begin{itemize}
\tightlist
\item
  At a parabolic specialization a Frobenius eigenvalue for \(\psi\) is the reduction of \(\gamma=u_v\) or \(u_vQ\). These have respective weights 0 and 2, with the convention \(|\gamma|=Q^{w/2}\). This statement concerns a diagonal character even when the full representation is ramified.
\item
  At a good specialization use the good Jacobian; at a pole use the twisted good model over the totally ramified extension of Section~\ref{sec:local}. Take Frobenius over \textbf{that extension}; its residue cardinality is still \(Q\). Its value on the twisted character differs from its value on \(\psi\) by at most a sign, killed by \(D\). The embedded character value is the reduction of some root \(\gamma\) of the integral characteristic polynomial of Frobenius on the good Jacobian. Indeed it is a root of the reduced full torsion polynomial and reduction of its factorization in an algebraic closure lifts any such root. Thus \(\gamma\) is an algebraic integer of degree at most \(2g\) and all its complex conjugates have absolute value \(\sqrt Q\) (Weil). This uses a constituent of the actual torsion, not the presumption that an arbitrary eigenvalue occurs on a chosen marked lattice.
\end{itemize}

In both cases \eqref{eq:constant-signature} gives \(\gamma^D-Q^{sh}\equiv0\) at some prime over \(\ell\). If nonzero, its absolute norm is a nonzero integer divisible by \(\ell\) and at most \((2Q^D)^{2g}\), by the triangle inequality in each embedding and \(0\le sh\le D\). Discard \(\ell\le(2Q^D)^{2g}\). Now equality holds in characteristic zero. Absolute values force \(s=0,\mathfrak m\) in the toric case and \(s=\mathfrak m/2\) in the good or potentially good case. But \(\mathfrak m/2\) \textbf{is not} \(j\mathfrak m/r\) for an integer \(j\) because \(r\) is odd. Thus only the endpoints occur, and \(3\mid AB\). If \(s=\mathfrak m\), exchange characters using the determinant; in either case the chosen bounded character has \textbf{zero} signature and \(\xi^D=1\). This proves the bounded-order assertion with \(S_r\) the union of \(\{2,r,3\}\), the excluded small primes in Sections~\ref{sec:sigs} and \ref{sec:ends} and the prime divisors in Section~\ref{sec:units}. Equivalently an explicit threshold is the maximum of these bounds and the finitely many \(B_{\mathbf s}\). No GRH or uniform torsion conjecture enters.

\paragraph{The associated-character route.} The classification in \cite[Corollary 5.18]{LV} is unconditional. Its exceptional set is effective; the quantitative estimate of \cite[Theorem 7.9]{LV} assumes GRH (see Remark 7.8 there for the unconditional route with weaker bounds). Neither that estimate nor the identification of their exceptional set with the one above is used in our unconditional construction. Over a field containing no CM subfield, Larson--Vaintrob Cor. 5.18 applied with associated degree \textbf{one}, even for \(f>1\), gives \(\psi^{2w}=\chi^{aw}\) for \(a=0,1,2\) outside their effective set \(S_{K,g}\). Here \(2w=\operatorname{lcm}(c_g,N)\) with \(N\le2g\) in the stated corollary. Every such \(N\) divides \(c_g\) by Thm 7.2 (in fact \(\varphi(N)\le2g\) would suffice). Thus \(\psi^\mathfrak m\) is \(1,\chi^{\mathfrak m/2}\) or \(\chi^\mathfrak m\). On inertia at \textbf{one} coefficient place, compare with Section~\ref{sec:sigs}. The middle character has all digits \(\mathfrak m/2\); uniqueness at \(\ell-1>2\mathfrak m\) rules it out. This yields \(\xi^\mathfrak m=1\) with no class-number factor, on discarding also \(S_{K,g}\) and imposing the local digit cutoff. The unit, reciprocity and Frobenius argument above gives the explicit unconditional exclusions directly from the data of \(K\) and a single ordinary place. For example, at \(g=2\) their Corollary 5.20 explicitly includes the powers \(0,60,120\); the family-specific step is removing \(60\). Their semistable-at-\(\ell\) variant (Thm 5.17; see the qualification preceding introductory Cor. 5) cannot simply be applied to the original variety at a primitive pole. The family-specific input is the exclusion of the intermediate weight.
\subsection{Denominator correction and finite characters}\label{sec:ray}
Both choices of \(D\) are even. Fix any ordinary \(q\ne\ell\), \(v\mid q\), \(Q_v=q^{f_q}\). If \(q\nmid AB\), reduction is good or a pole. On the good (possibly twisted) model of Section~\ref{sec:local} over the field of residue size \(Q_v\), a \(D\)-th power of Frobenius has eigenvalue 1 on the marked residual factor. Indeed \(\xi^D=1\), the twist is quadratic, and the restriction is over a totally ramified extension in the pole case. A linear operator over \(k\) with this eigenvalue has an actual eigenvector, even if the global small character is a quotient only. The full \(k\)-line of fixed vectors consists of rational points of the special Jacobian over \(\mathbf F_{Q_v^D}\). Therefore

\begin{equation}\label{eq:bounded-Weil}
 q\nmid AB\quad\Longrightarrow\quad
       \ell^f\ \le\ \#J_{\mathrm{good}}(\mathbf F_{Q_v^D})
                 \ \le\ (1+Q_v^{D/2})^{2g}.
\end{equation}

In fact the finite group order in the middle is divisible by \(\ell^f\). For \textbf{every} ordinary \(q\ne\ell\) with \((1+q^{f_qD/2})^{2g}<\ell^f\), we must have \(q\mid AB\). In particular this holds simultaneously for \(q<X=(\ell^{1/(2g)}-1)^{2/(gD)}\), since \(f_q\le g\) and \(f\ge1\). This is a growing bound as \(\ell\) varies for fixed \(r\). Put \(P(X)=\prod_{q<X,\ q\nmid 2r\ell}q\). Then

\[
 P(X)\mid\operatorname{rad}|AB|,\qquad H(t)=\max(|A|,C)\ \ge\sqrt{P(X)/2}
\]

since \(|AB|\le2H(t)^2\). The finite product is an explicit lower bound without an analytic prime estimate. It gives no contradiction for unrestricted height. For instance \(C=1\) and a numerator multiple of any prescribed finite product meet the support condition; this example asserts nothing about reducibility.

One can distinguish the two orientations on the marked Borel cover. If the bounded character is on the \textbf{chosen stable line} and \(q\mid AB\) has depth \(m\) prime to \(\ell\), the unique inertia-stable line is the toric subline; Lemma~\ref{lem:toric-sign} gives Frobenius eigenvalue \(u_vQ_v\). Hence \(\ell\mid Q_v^D-1\). In particular if \(1<Q_v^D<\ell+1\), such a parabolic prime \textbf{must} have \(\ell\mid m\) in this orientation. If only the quotient is bounded, its toric-lattice eigenvalue \(u_v\) already has bounded order and this argument gives no depth divisibility. Independently the old pole obstruction persists: at an ordinary pole of depth not divisible by \(r\), the inertia eigenlines must be coefficient-rational and Frobenius must not interchange them; in particular \(|k|\equiv1\pmod r\) and \(Nv\equiv1\pmod r\). Failure of any necessary condition excludes that Borel; satisfying them does not construct one.

Let \(\epsilon_C\) cut out \(K(\sqrt C)/K\) and \(\xi_0=\xi\epsilon_C\). At an ordinary nonpole, \(C\) is a local unit so this twist is unramified. At a pole its valuation has exactly the parity used in Section~\ref{sec:local} because \(A,C\) are coprime, hence it differs from the local good-model twist by an unramified character. For \(v\nmid\ell,\,v\nmid2r\), inertia on \(\xi_0\) is trivial except possibly at a primitive pole, where its order divides \(r\). At \(v\mid\ell\) use the \textbf{zero signature}, not just the order bound: in Section~\ref{sec:sigs} every digit \((\mathfrak m/e)a_i\) is zero, so every \(a_i=0\) and the twisted character itself is trivial on \(I_L\). This remains true for the endpoint selected by the shorter proof. As \([I_F:I_L]=e\), its inertia order divides \(e\); it is trivial when \(e=1\). Thus:
\[
       \xi_0^r\text{ is unramified outside }S=\{v:v\mid 2r\}
       \text{ at finite places, and has order dividing }D .
\]

On $\mathcal D_r$ the same argument makes $\xi_0$ unramified outside $S$, including at the coefficient characteristic. The list is effective: for $v\in S$ of residue characteristic $b$, put $e_b=v(b)$ and take $n_v>e_b/(b-1)$. The local logarithm identifies $1+\mathfrak p_v^{n_v}$ with $\mathfrak p_v^{n_v}$, so $1+\mathfrak p_v^{n_v+v(D)}$ consists of $D$-th powers. The modulus $\prod_{v\in S}\mathfrak p_v^{n_v+v(D)}$ together with all real places therefore suffices for the ray class characters into $\mu_D$. Reduction of these roots of unity is injective away from $D$. This proves Proposition~\ref{prop:bounded}. Before taking the $r$-th power, the order-$r$ ramification at moving primitive poles need not be confined to a fixed finite list.

For $r=5$, $\mathfrak m=120$ and both class exponents are one. Writing $\varphi=(1+\sqrt5)/2$, the unit $\varphi^2$ tests a nonconstant signature $(s_0,s_1)$ by $\varphi^{2(s_0-s_1)}$. Its difference from one has absolute norm $L_{2|s_0-s_1|}-2$, where $L_n=\varphi^n+(-\varphi^{-1})^n$. Thus the prime divisors of $\prod_{j=1}^5(L_{48j}-2)$ suffice for the unit exclusions, in both residue degrees. For the explicit proof above one may additionally take $\ell>(2\cdot9^{120})^4$. These bounds are sufficient, not optimized. We will not use this large threshold in the Fermat application below.
\subsection{Sharp character reduction}\label{sec:sharp}
\begin{theorem}[Sharp bounds and quadratic sectors]\label{thm:sharp}
Outside an effective finite set depending only on $r$, in Proposition~\ref{prop:bounded} one has $\xi^{2r}=1$, and $\xi^2=1$ on $\mathcal D_r$. Moreover $\vartheta=(\epsilon_C\xi)^r$ is invariant under $\operatorname{Gal}(K/\mathbf Q)$, and
\[
 \vartheta=\chi_r\epsilon_d,\qquad d\in\begin{cases}\{1,-1,2,-2\},& r\equiv1\pmod4,\\\{1,-1,2,-2,r,-r,2r,-2r\},&r\equiv3\pmod4.\end{cases}
\]
These are necessary character types. If $r\equiv1\pmod4$, $\xi^r$ is nontrivial, and $\xi$ has order exactly two on $\mathcal D_r$.
\end{theorem}
\begin{proof}
The toric sign from Section~\ref{sec:toric} is denoted $u_v$: it equals $(\chi_r\chi_{-1})(\operatorname{Frob}_v)$ at $q\mid A$ and $\chi_r(\operatorname{Frob}_v)$ at $q\mid B$, with $\chi_{-1}=\epsilon_{-1}$. Write $\xi_\lambda=\xi$, $\xi_{0,\lambda}=\epsilon_C\xi_\lambda$ and $\vartheta_\lambda=\xi_{0,\lambda}^r$. Put $Q_v=Nv$ and choose $\ell-1>D$, $\ell\nmid D$, so that the small character is unique.\par
\emph{The fixed-place test.} Fix \(q\nmid 2r\) and \(v\mid q\). For all \(\ell\) outside an effectively bounded set depending on \(r\) and \(Q_v\), a reducible specialization must have \(q\mid AB\) and \begin{equation}\label{eq:fixed-place}
\xi_\lambda(\operatorname{Frob}_v)=u_v.
\end{equation} In fact exclude \(q\) and take \(\ell>\max\{(1+Q_v^{D/2})^{2g},Q_v^D-1\}\). If \(q\nmid AB\), Proposition~\ref{prop:bounded} applies in either good or potentially good reduction (after its scalar twist and total ramification of degree at most \(r\) at a pole). The small character, even if it comes from a quotient, gives an eigenvalue \(1\) of the \(D\)-th power of good-reduction Frobenius. This contradicts \(\ell^f\le(1+Q_v^{D/2})^{2g}\). Otherwise Lemma~\ref{lem:toric-sign} says \(\xi_\lambda(\operatorname{Frob}_v)\) is either \(u_v\) or \(u_vQ_v\); the second value would require \(\ell\mid Q_v^D-1\) since \(D\) is even. We used just the two possible eigenvalues, not a claim that the small factor is the selected subline. The same test works simultaneously at all places over a fixed rational \(q\) (same \(Q_v\)). At those parabolic places \(\epsilon_C\) is unramified since \(C\) is a \(q\)-adic unit.

\emph{A finite set of witnesses.} Use the ray class list from Proposition~\ref{prop:bounded} over characteristic zero, with its values in the abstract group \(\mu_D\). For each character in the list whose square is nontrivial, choose a place \(v\nmid2r\) on whose Frobenius it takes a value outside \(\{\pm1\}\). For each character \(\nu\) in the list and each \(\sigma\in G\) with \(\nu^\sigma/\nu\ne 1\), also choose such a place for \emph{nontriviality of this ratio} (value different from 1). Here \(\nu^\sigma(h)=\nu(\tilde\sigma^{-1}h\tilde\sigma)\) and \(\tilde\sigma\) is any lift. These are finite choices: apply Chebotarev to the finite extensions cut out by these characters, avoiding \(2r\). They are effective unconditionally. One can compute the ray group with the modulus of the preceding proposition, compute Frobenius by ideal classes, and enumerate primes until each witness is found; Chebotarev proves termination. No quantitative least-prime theorem or GRH is needed.

Exclude the rational characteristics of all these places, and impose the bound of \eqref{eq:fixed-place} at each. Add the single auxiliary prime used in the descent argument below if needed. Together with the preceding exclusions and \(\ell-1>D\), this specifies the enlarged effective set \(S_r'\); in particular its construction is uniform in \(t,\lambda\). For \(\ell\nmid D\) choose any injective identification \(\mu_D\hookrightarrow\overline{\mathbf F}_\ell^\times\) (for example by reduction at a prime over \(\ell\) of the corresponding cyclotomic ring). It preserves signs, multiplication, and equality of characters, so the witnesses remain witnesses modulo \(\ell\). The identification can be chosen separately for each \(\ell\).

\emph{Order and invariance.} At each witness \eqref{eq:fixed-place} gives \begin{equation}\label{eq:witness}
\vartheta_\lambda(\operatorname{Frob}_v)
=(\epsilon_C(\operatorname{Frob}_v)u_v)^r
=\epsilon_C(\operatorname{Frob}_v)u_v\in\{\pm1\}.
\end{equation} Consequently \(\vartheta_\lambda^2=1\), and since \(r\) is odd this gives \(\xi_\lambda^{2r}=1\). On \(\mathcal D_r\) apply the same test directly to \(\xi_{0,\lambda}\), giving \(\xi_{0,\lambda}^2=\xi_\lambda^2=1\). In that case \(\vartheta_\lambda=\xi_{0,\lambda}\).

At each ratio witness, \eqref{eq:witness} applies to every conjugate place above the same rational \(q\). The two alternatives for the toric sign depend only on \(q\); both \(\chi_r\) and \(\chi_{-1}\) are invariant under \(G\), and \(\epsilon_C\) is the restriction of a rational quadratic character. Hence the values in \eqref{eq:witness} agree at conjugate places. This eliminates every nontrivial ratio on the finite list and proves \[
\vartheta_\lambda^\sigma=\vartheta_\lambda\qquad(\sigma\in G).
\] It is important that this step uses the \emph{finite} list and \eqref{eq:fixed-place} only at a fixed finite set, not a choice of an auxiliary place depending on the representation. It does not assert invariance of the possibly nontrivial order-\(r\) part of \(\xi_{0,\lambda}\).

\par\medskip\noindent\emph{Descent of the invariant quadratic character.}\par

An invariant nontrivial quadratic character of \(G_K\) defines a field Galois over \(\mathbf Q\) with group an extension of \(C_g\) by \(C_2\). The extension is central and hence abelian, but can be nonsplit. For a lift \(a\in G_{\mathbf Q}\) of a generator of \(G\), a quadratic lift of \(\vartheta_\lambda\) to \(G_{\mathbf Q}\) requires its value at \(a\) to have \(g\)-th power \(\vartheta_\lambda(a^g)\). This is also sufficient: define values on \(h a^i\) for \(h\in G_K\) by the character on \(h\) and the chosen value to the power \(i\), using invariance for multiplication. This gives a continuous character. For odd \(g\) the value can always be chosen. For even \(g\) a lift exists exactly when \(\vartheta_\lambda(a^g)=1\). The sign is independent of the lift \(a\) in that case.

If \(g\) is even, fix a rational prime \(q_*\nmid2r\) whose class generates \((\mathbf Z/r)^\times\), and enlarge the finite exclusions by \eqref{eq:fixed-place} at \(q_*\); such a prime is found by Dirichlet and enumeration. The unique \(v_*\mid q_*\) has degree \(g\). A Frobenius lift \(a\) at \(q_*\) satisfies that \(a^g\) gives \(\operatorname{Frob}_{v_*}\) modulo inertia. All rational unit square classes, including \(C\) and \(-1\) at this parabolic place, are squares in the residue field of even degree (\(x\in\mathbf F_{q_*}^\times\) is a square over \(\mathbf F_{q_*^g}\)). Also \(q_*^g\equiv-1\bmod r\). Thus the toric sign and the witness test give \(\vartheta_\lambda(a^g)=-1\). In particular the trivial character and all descending quadratic characters are excluded in this even-\(g\) case. Since \(\chi_r(a^g)=-1\), the product \(\vartheta_\lambda\chi_r\) descends. The same sign separation works at any fixed ordinary \(q\) of even residue degree, once \eqref{eq:fixed-place} is imposed: \(q^{f_q}\equiv-1\bmod r\), as otherwise \(q^{f_q/2}\equiv-1\bmod r\) contradicts minimality of \(f_q\) (the order mod \(r\) would be \(f_q\)). For the \emph{descent proof} it suffices to use the chosen generator place.

If \(g\) is odd, both \(\vartheta_\lambda\) and \(\chi_r\) descend; there is no distinction between the two cosets. For instance \(\chi_r\) is the restriction of the rational character of \(\mathbf Q(\sqrt{-r})\), the quadratic subfield of \(M\) when \(r\equiv3\bmod4\).

In either case a quadratic lift of \(\vartheta_\lambda\chi_r\) is unramified outside \(2r\) at finite places. Indeed for \(q\nmid 2r\) the inertia over \(\mathbf Q_q\) is already contained in \(G_K\), so the unramifiedness of the restriction forces that of the lift. Such rational classes are generated by \(-1,2,r\). If \(g\) is even, \(K\) contains its unique quadratic subfield \(\mathbf Q(\sqrt r)\) (the quadratic subfield of \(M\) is real in this case), so \(r\) may be omitted among the representatives. If \(g\) is odd there is no kernel on restriction of rational quadratic characters. We have proved the necessary classification \begin{equation}\label{eq:quadratic-sector}
\boxed{\quad\vartheta_\lambda=\chi_r\epsilon_d,\qquad
d\in\begin{cases}
\{1,-1,2,-2\}, & g\text{ even},\\
\{1,-1,2,-2,r,-r,2r,-2r\}, & g\text{ odd}.
\end{cases}\quad}
\end{equation} For even \(g\) the cut-out extension is cyclic of degree \(2g\) over \(\mathbf Q\); it need not be \(M\) itself. Multiplying by the rational denominator character cannot change the non-descent of \(\vartheta_\lambda\), so \(\xi_\lambda^r\) is nontrivial in this case. In particular on \(\mathcal D_r\) the small character has order exactly two if such a reducible fibre occurs. The list gives necessary sectors, not a realization theorem.

For $r=5$, the quadratic characters over \(K=\mathbf Q(\sqrt5)\) unramified outside \(2,5\) at finite places are exactly the sixteen square classes generated by \(-1,2,\varphi=(1+\sqrt5)/2,\sqrt5\). Indeed the class group is trivial by Minkowski, \(2\) is inert and \(\sqrt5\) generates the prime above \(5\); removing the even valuations away from them leaves an \(S\)-unit. The ordinary units are generated by \(-1,\varphi\): there is no unit \(1<u<\varphi\) in the chosen real embedding, since each of \(u+u^{-1}\) (norm \(+1\)) and \(u-u^{-1}\) (norm \(-1\)) lies strictly between consecutive integers. These generators give independent square classes by valuations and units. Conjugation sends \(\varphi\mapsto-\varphi^{-1}\) and \(\sqrt5\mapsto-\sqrt5\). The invariant subgroup has eight elements, with the last two exponents equal modulo two. The Kummer class of \(\chi_5\) is \(-\varphi\sqrt5=(\zeta_5-\zeta_5^{-1})^2\) for the convention \(\zeta_5+\zeta_5^{-1}=(\sqrt5-1)/2\). At the unique place above \(3\), \(Q_v=9\), \(\chi_5(\operatorname{Frob}_v)=-1\), and the rational unit classes \(C,-1,2\) evaluate to \(+1\) in the parabolic case. So \eqref{eq:witness} selects exactly the four types in \eqref{eq:quadratic-sector} with \(g=2\). On \(\mathcal D_5\) this is a list for \(\xi_{0,\lambda}\) itself. No choice between the two split coefficient markings at \(\ell\) is made in this test.
\end{proof}

\section{Simultaneous torsion and the coefficient prime}\label{sec:torsion}

A bounded quotient character does not by itself give a rational point on the original Jacobian. Rationality of the parameter transports the small character across the markings, so one can use one twist and one kernel to realize its lines on a single variety. The distinction matters at a completely split coefficient prime: specialization of that one module constrains one relative Frobenius polynomial.

\begin{theorem}[Simultaneous real multiplication torsion]\label{thm:module}
Under the hypotheses of Theorem~\ref{thm:sharp}, reducibility at one coefficient prime implies reducibility at all conjugate coefficient primes. There is a common quadratic correction $\kappa=\epsilon_C\vartheta$ and an RM-equivariant isogeny of degree $1$ or $\ell^g$ from $J_t^{(\kappa)}$ to a principally polarized abelian variety $S$, with
\[
 W\subseteq S[\ell],\qquad W\simeq\mathcal O_K/\ell,
\]
on whose coefficient factors Galois acts by characters of order dividing $r$. On $\mathcal D_r$, or if $r\nmid |k_\lambda^\times|$, the module is rational over $K$. On this quadratic locus a rational scalar twist and an isogeny over $\mathbf Q$ also give the module over the fixed field $M_r$. At an ordinary potentially good place $v$ one has
\[
 \ell\le (1+(Nv)^{d_v/2})^2,
\]
where $d_v\mid r$ and $d_v=1$ in the quadratic case.
\end{theorem}
\begin{proof}
First consider the equivariance of the marking. The curve and the degree-two dihedral quotient map used in Section~\ref{sec:rm} are defined over \(\mathbf Q\). On the covering curve let \(a\) be rotation by \(\zeta_r\) as in Section~\ref{sec:rm}, and let \(\pi\) be the quotient. The endomorphism \(\pi_*a_*\pi^*\) represents \(\zeta_r+\zeta_r^{-1}\): its restriction, after pulling back to the invariant part, is \(a_*+a_*^{-1}\). Replacing \(\zeta_r\) by \(\zeta_r^j\) replaces that restriction by \(a_*^j+a_*^{-j}\), the \(j\)-th Dickson polynomial in \(a_*+a_*^{-1}\). These endomorphism identities hold integrally (equality on rational homology suffices for the actual endomorphisms). Thus conjugating the marking by \(\gamma\in G_{\mathbf Q}\) acts on it by \(\sigma=\gamma|_K\). It transports \(V_\lambda\) to \(V_{\sigma\lambda}\) and is semilinear for the residue isomorphism \(k_\lambda\longrightarrow k_{\sigma\lambda}\) induced by \(\sigma\). For \(h\in G_K\) the small character on the transported factor is \[
\xi_{\sigma\lambda}(h)=\bar\sigma\big(\xi_\lambda(\gamma^{-1}h\gamma)\big).
\] Indeed \(h\gamma=\gamma(\gamma^{-1}h\gamma)\), determinant is preserved, and uniqueness distinguishes the small factor. Thus reducibility at one mark implies it at every mark. In particular \(\vartheta_{\sigma\lambda}=\vartheta_\lambda=\vartheta\) by invariance and because \(\bar\sigma\) fixes signs. This also proves that the small characters themselves coincide when they are quadratic.

Define the quadratic or trivial character \(\kappa=\epsilon_C\vartheta=\xi_\lambda^r\) (independent of \(\lambda\)). On the twist \(J^{(\kappa)}/K\), the small character becomes \[
\rho_\lambda=\kappa\xi_\lambda,\qquad \rho_\lambda^r=1.
\] It is trivial on \(\mathcal D_r\); more generally it is trivial whenever \(r\nmid(|k_\lambda|-1)\), in particular if \(\ell^f\equiv-1\bmod r\). We do not assume that the \(\rho_\lambda\) have the same kernel on unrestricted denominators. By \eqref{eq:quadratic-sector} the common twist is the rational scalar twist by \(Cd\) followed by the fixed twist \(\chi_r\) over \(K\).

We construct the isogeny. If the original residual constituent has a stable line affording its small character, choose that line. It is unique: two distinct lines affording the same small character would give two small factors, contrary to the determinant. Otherwise there is a unique stable line, affording the other character; the small factor is the quotient. Both alternatives and the unique line they specify are transported under \(G_{\mathbf Q}\). Thus there is a common orientation at all markings. In the first alternative take \(\mathscr H=0\); in the second let \(\mathscr H\) be the direct sum of the indicated stable lines inside \(J[\ell]=\bigoplus_{\lambda\mid\ell}J[\lambda]\). This finite subgroup is \(\mathcal O_K\)-stable and \(G_{\mathbf Q}\)-stable on the underlying rational model. It remains so after a rational scalar twist, and is \(G_K\)-stable on \(J^{(\kappa)}\).

Let \(S_0=J^{(Cd)}/\mathscr H\) over \(\mathbf Q\) and \(S=S_0^{(\chi_r)}\) over \(K\). Equivalently \(S=J^{(\kappa)}/\mathscr H\) over \(K\). It is a single \(g\)-dimensional abelian variety with integral RM over \(K\). In the first orientation take the direct sum of the small sublines in \(S[\ell]\); in the second take the image of \(J^{(\kappa)}[\ell]\) in \(S[\ell]\). In both cases this gives a submodule \[
W=\bigoplus_{\lambda\mid\ell}W_\lambda\ \simeq\ \mathcal O_K/\ell
\] with \(G_K\) acting on each \(W_\lambda\) by \(\rho_\lambda\). In the quotient orientation, the construction is the exact sequence
\[
0\longrightarrow \mathscr H\longrightarrow J^{(\kappa)}[\ell]
 \longrightarrow W\longrightarrow 0,\qquad W\subseteq S[\ell].
\]
The last arrow is induced by the isogeny; it does not split the original representation. The summands remain independent in the quotient since the isogeny is RM-equivariant and their annihilator primes differ. No quotient character has been split back into the original representation. If \(\mathscr H\ne0\) it has order \(\ell^g\) and is maximal isotropic for the principal Weil pairing: distinct RM summands are orthogonal by self-adjointness, and a coefficient line is isotropic for its rank-two alternating form. The isotropic quotient construction descends \(\ell\) times the source polarization to a principal polarization of the quotient, still compatible with RM (and over \(\mathbf Q\) on \(S_0\)). This polarization statement is about the quotient as an abelian variety, not that it is the Jacobian of another member of the pencil.

On the quadratic locus this proves \(\#S(K)[\ell]\ge\ell^g\). The sum of nonzero generators of the \(W_\lambda\) is one point of annihilator exactly \(\ell\mathcal O_K\). Equivalently \(S_0\) has such a module over the \textbf{fixed field} \(M\); its small characters over \(K\) before the last twist are all \(\chi_r\). In particular at \(r=5\) the rational twist by \(Cd\) for \(d\in\{1,-1,2,-2\}\) suffices over \(\mathbf Q(\zeta_5)\), at both split markings or on the single degree-two marking. On unrestricted denominators \(W\) is rational on \(S\) over the compositum of the fields cut out by the \(\rho_\lambda\), of degree at most \(r^{g/f}\) over \(K\). The local bound below needs only one residue extension of degree dividing \(r\), not this global degree.

The reduction bound is obtained as follows.

Let \(v\mid q\) be ordinary and \(q\nmid AB\). At a good nonpole the character \(\kappa\) is unramified, so the twisted model is good over \(F=K_v\). At a pole of depth \(n=v_q(C)\) write a local twist representative of \(\kappa\) as \(\pi^\epsilon u\) with \(\epsilon\equiv n\bmod2\), \(u\) a unit, and \(\pi=q\). This is possible since \(\vartheta\) is unramified here. Use \(L=F\) if \(r\mid n\) and otherwise \(L=F(a)\), \(a^r=\pi\). This is totally ramified of degree \(r\) in the latter case, with no residue-degree change. Put \(b=\pi^{n/r}\) or \(b=a^n\), respectively. In the twisted equation set \(X=bx\) and \(Y=\pi^{(n-\epsilon)/2}y\). The special polynomial is \[
Y^2=\bar u\big(X^r-4\,\overline{\pi^nt}\big).
\] Its leading and constant coefficients are units and \(q\nmid2r\); the curve is smooth, also at infinity. This recovers Section~\ref{sec:local}'s parity-corrected reduction with the common twist, rather than assuming the untwisted representation is unramified. The isogeny quotient \(S\) is good over the same field by isogeny invariance of good reduction.

Over \(L\), all \(\rho_\lambda\) are unramified (they are characters on prime-to-\(q\) good torsion). Write \(d_v\) for the least common multiple of the orders of their Frobenius values over \(L\); \(d_v\mid r\). The unramified extension of \(L\) of degree \(d_v\) kills them all simultaneously. Prime-to-\(q\) reduction injects \(W\) into the special group over \(\mathbf F_{Q_v^{d_v}}\). Hence \begin{equation}\label{eq:simul-Weil}
\ell^g\ \big|\ \#\widetilde S(\mathbf F_{Q_v^{d_v}}),\qquad
\boxed{\;\ell\le (1+Q_v^{d_v/2})^2\;} .
\end{equation} In the quadratic case \(d_v=1\); in general \(d_v\le r\). The first of these bounds uses the common \(K\)-twist \(\kappa\). Merely using the rational twist by \(Cd\) over \(K\) when \(\chi_r(\operatorname{Frob}_v)=-1\) would require a further residue field or scalar correction. Equation \eqref{eq:simul-Weil} covers a pole as well as good reduction, and does not apply at \(q=\ell\).

Equivalently every ordinary rational prime \(q\) violating the applicable inequality~\eqref{eq:simul-Weil} must divide \(AB\). For example for any \(\ell\) in the proven range this holds simultaneously for all \(q<(\sqrt\ell-1)^{2/(rg)}\) outside \(2r\ell\), or \(q<(\sqrt\ell-1)^{2/g}\) in the quadratic case. For a fixed \(q\) use its actual \(f_q\) and the possibly better \(d_v\) in~\eqref{eq:simul-Weil}. If \(P\) is the product of those forced distinct rational primes, then \(P\mid\operatorname{rad}|AB|\) and \(H(t)=\max\{|A|,C\}\ge\sqrt{P/2}\), since \(|AB|\le2H(t)^2\). The height is unrestricted, so this is a necessary condition, not a contradiction.
\end{proof}

\subsection{Specialization and relative Frobenius}\label{sec:frobenius-tools}

We need to compare torsion in the residue characteristic. The first assertion concerns the kernel of specialization on rational points; the second controls Frobenius on the special fibre, using an auxiliary Tate module.

\begin{lemma}[Injectivity at small ramification]\label{lem:formal-specialization}
Let \(H/\mathbf Q_\ell\) be a finite extension of absolute ramification index \(e<\ell-1\). The formal identity neighbourhood of the Néron model of an abelian variety over \(H\) has no nonzero \(H\)-rational torsion. In particular, if an abelian variety has good reduction over \(H\), specialization is injective on its \(H\)-rational \(\ell\)-torsion.
\end{lemma}
\begin{proof}
In integral parameters at the origin the kernel on points is the formal group on the maximal ideal. Its logarithm has linear term the identity; the degree-\(j\) part has coefficients in \(j^{-1}\mathcal O_H\), by integrating the normalized invariant differentials on the radial segment. For a nonzero input with minimum coordinate valuation \(h\ge1\), normalized by \(v_H(\ell)=e\), each part of degree \(j\ge2\) has valuation at least \(jh-e v_\ell(j)>h\), since \(j-1\ge(\ell-1)v_\ell(j)\). These valuations tend to infinity. The logarithm is therefore defined and cannot vanish there; a torsion point would map to zero in characteristic zero. The proof also applies to the formal identity neighbourhood of a smooth Néron model.
\end{proof}

\begin{lemma}[Relative Frobenius in good reduction]\label{lem:relative-frobenius}
Let \(S_{k_v}\) be a good reduction over \(k_v=\mathbf F_{Q_v}\) of one of the \(g\)-dimensional varieties here with integral, self-adjoint RM by \(\mathcal O_K\), defined over the base. On an auxiliary Tate module each embedding of \(K\) has rank two. Let \(F\) be \(Q_v\)-power Frobenius and \(V\) its Verschiebung. There is \(a_v\in\mathcal O_K\) such that
\begin{equation}\label{eq:relative-frobenius}
 \begin{gathered}
 F+V=[a_v],\qquad F^2-[a_v]F+[Q_v]=0,\\
 P_{S_{k_v}}(X)=\prod_{\tau:K\hookrightarrow\mathbf R}(X^2-\tau(a_v)X+Q_v),\qquad |\tau(a_v)|\le2\sqrt{Q_v}.
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
Use an auxiliary rational prime \(h\ne\operatorname{char}(k_v)\), prime to \(2r\), on which good base change and the isogeny give a free rank-two module over \(K\otimes\mathbf Q_h\). Frobenius commutes with the marked action. By self-adjoint RM and the polarization, the symplectic form over \(\overline{\mathbf Q}_h\) decomposes into nondegenerate alternating forms on the two-dimensional embedding spaces: distinct embeddings are orthogonal. The multiplier is \(Q_v\), so the determinant on each is \(Q_v\). On each space \(F+Q_vF^{-1}\) is its scalar trace by Cayley--Hamilton. Also \(FV=[Q_v]\). Hence \(F+V\) acts as an element of \(K\otimes\mathbf Q_h\). The action of \(\operatorname{End}^0(S_{\overline{k_v}})\otimes\mathbf Q_h\) on the auxiliary Tate module is faithful (the usual Tate-module injection). Since \(F+V\) is a rational endomorphism and \(K\) is a rational subspace of that algebra, vanishing in the quotient by \(K\) after scalar extension implies vanishing before extension. Thus \(F+V=[a_v]\) with \(a_v\in K\), integral because \(F+V\) is an actual endomorphism, so \(a_v\in\mathcal O_K\). The embedding decomposition gives the displayed full polynomial, and Weil's theorem gives the real bounds. This proof does not require the reduction to have exactly the original endomorphism algebra.
\end{proof}

\subsection{An obstruction at a completely split prime}\label{sec:coeffob}
\begin{theorem}[Coefficient-prime obstruction]\label{thm:coeffob}
Under the hypotheses of Theorem~\ref{thm:sharp}, suppose that $\ell\equiv\pm1\pmod r$, $\ell\ge7$, $\ell-1>r$, and that $t\in\mathcal D_r$. Then reducibility implies $\ell\mid AB$. The denominator condition may be removed whenever all corrected characters of Theorem~\ref{thm:module} are trivial, in particular when $\ell\equiv-1\pmod r$.
\end{theorem}
\begin{proof}
Use $S,W,\kappa$ from Theorem~\ref{thm:module}; $W$ is rational over $K$ by hypothesis. Assume \(\ell\nmid AB\). Fix \textbf{one} place \(v\mid\ell\) of the base \(K\), and set \(F=K_v=\mathbf Q_\ell\), with uniformizer \(\pi=\ell\). If \(\ell\nmid C\), both \(t\) and \(1-t\) are units. The only finite critical values of the Dickson polynomial in this characteristic are among \(\{2,-2\}\): in the parametrization \(x=s+s^{-1}\) the roots above \(4t-2\ne\pm2\) have \(s^r\ne\pm1\) and the \(r\) values labelled in Lemma~\ref{lem:branch-permutation} are distinct. The polynomial is separable; the odd-degree hyperelliptic model, including its single point at infinity, is smooth after proper completion. The twist is by a unit square class because \(C\) is a unit and \(\vartheta\) is unramified here. Thus the twisted curve and its Jacobian have good reduction over \(F\).

Put \(F'=F\) in the smooth finite case. If \(n=v_\ell(C)>0\), then \(v(t)=-n\). Represent \(\kappa|_{G_F}\) by \(\pi^\epsilon u\), \(u\) a unit and \(\epsilon\in\{0,1\}\) congruent to \(n\bmod2\). This uses the denominator character; a good model for an uncorrected Jacobian cannot simply be asserted. If \(r\mid n\), set \(F'=F, b=\pi^{n/r}\). Otherwise let \(F'=F(\pi^{1/r})\), \(b=(\pi^{1/r})^n\). The latter extension is Eisenstein, totally tamely ramified of degree \(r\), not necessarily Galois, with \textbf{unchanged} residue field. In the twisted equation put \[
 X=bx,\qquad Y=\pi^{(n-\epsilon)/2}y.
\] Since \(b^r=\pi^n\), the new right-hand side is \(u(b^r D_r(X/b)+2\pi^n-4\pi^nt)\). All nonleading Dickson coefficients vanish modulo the maximal ideal; the reduction is \[
          Y^2=\bar u(X^r-4\overline{\pi^nt}).
\] The leading coefficient and constant are nonzero and \(\ell\nmid2r\); the affine curve and the point at infinity are smooth. For the latter use \(U=1/X, V=Y/X^{g+1}\): the reduced right side in \(V^2\) has a simple zero at \(U=0\). Thus we obtain proper good reduction over \(F'\), over \(F\) itself on \(\mathcal D_r\). The RM action extends on the abelian scheme by the Néron property. Good reduction passes to \(S\) by isogeny invariance: use an auxiliary Tate module of characteristic different from \(\ell\) and the Néron--Ogg--Shafarevich criterion. One need not assert the isogeny kernel is étale at \(v\).

Fix the single base place \(v\) chosen above. In either case \(S\) has good reduction over \(F'\) with residue field \(k_v=\mathbf F_\ell\); its absolute ramification index \(e\in\{1,r\}\) satisfies \(e<\ell-1\). Lemma~\ref{lem:formal-specialization} therefore gives an RM-equivariant injection of the rational \(\ell\)-torsion module \(W\) into \(\widetilde S(\mathbf F_\ell)[\ell]\), where \(\widetilde S\) is this good reduction. The image \(\widetilde W\) has dimension \(g\), the maximum possible geometric \(\ell\)-rank. Thus the reduction is ordinary, and \(\widetilde W\) exhausts its geometric étale \(\ell\)-torsion, one line at each coefficient idempotent. We only use these points killed by \(\ell\).

All these lines constrain the \emph{same} relative trace. On \(\widetilde S\) let \(F_v\) be \(\mathbf F_\ell\)-Frobenius and \(V_v\) its Verschiebung. Lemma~\ref{lem:relative-frobenius} gives \(F_v+V_v=[a_v]\) with \(a_v\in\mathcal O_K\). The rational points in \(\widetilde W\) are fixed by \(F_v\), and \(V_vF_v=[\ell]\), so \(V_v\) kills them. Consequently \([a_v-1]\) kills \(\widetilde W\). Since \(\widetilde W\simeq\mathcal O_K/\ell\mathcal O_K\) under the marked action, its annihilator is \(\ell\mathcal O_K\). In particular,
\begin{equation}\label{eq:trace-one}
 a_v\equiv1\pmod{\lambda'}\quad\text{for every coefficient prime }\lambda'\mid\ell,
 \qquad a_v-1\in\ell\mathcal O_K .
\end{equation}
These congruences all come from the reduction at \(v\).

If \(a_v-1\ne0\), its norm has absolute value at least \(\ell^g\); testing just one coefficient ideal would give only the lower bound \(\ell\). The upper bound uses the unchanged residue field: over \(\mathbf F_\ell\), the Weil bound gives \(|\tau(a_v)|\le 2\sqrt{\ell}\) for every embedding \(\tau\). Hence
\[
 \ell^g\le |N_{K/\mathbf Q}(a_v-1)|\le(1+2\sqrt\ell)^g<\ell^g
 \qquad(\ell\ge7).
\]
Thus \(a_v=1\), and Lemma~\ref{lem:relative-frobenius} gives the full Frobenius polynomial \((X^2-X+\ell)^g\).

At level two this polynomial would have roots of order three: its reduction is \((X^2+X+1)^g\). In the finite smooth model the Dickson branch labels have Frobenius multiplier \(\pm\ell\bmod r\) by Lemma~\ref{lem:branch-permutation}. In the binomial obtained from the good pole model the multiplier is \(\ell\bmod r\). Since \(\ell\equiv\pm1\bmod r\), each affine permutation is the identity, a translation or a reflection, so its order divides \(2r\). Lemma~\ref{lem:branch-permutation} gives the same order bound on two-torsion. Quadratic twists act trivially there, and the odd-degree isogeny identifies the two-torsion of the corrected Jacobian with that of \(S\). Since \(2\ne\ell\), good reduction identifies this geometric two-torsion with that of the special fibre, compatibly with Frobenius. Thus Frobenius on \(\widetilde S[2]\) is killed by \(X^{2r}-1\); this polynomial has no root of order three because \(r\ge5\) is prime. This is the required contradiction.
\end{proof}
\subsection{Limits of the coefficient-prime argument}\label{sec:coeff-limits}
\textbf{Unrestricted denominators.} If \(\ell\equiv-1\bmod r\), then \(k_\lambda=\mathbf F_\ell\) and \(r\nmid\ell-1\). The order-\(r\) part is trivial at every marking before we make any reduction extension. Thus \(W\) is already rational on the common twist and isogeny over \(K\). At a primitive pole the only extension needed for the proof is the degree-\(r\) totally ramified extension in the good reduction construction; it is not an unramified extension to define the torsion. Its absolute ramification index is strictly less than \(\ell-1\), and its residue field is still \(\mathbf F_\ell\). Both the small-ramification and norm arguments survive. For \(\ell\equiv1\bmod r\) with unrestricted denominators an order-\(r\) character can take values in \(\mathbf F_\ell^\times\); Theorem~\ref{thm:sharp} does not prove triviality. The conditional form of Theorem~\ref{thm:coeffob} applies if triviality of all corrected characters is known.

For a coefficient residue degree \(f>1\), the base residue degree is also \(f\), because \(K/\mathbf Q\) is Galois. Even when \(\ell^f\equiv-1\bmod r\) eliminates the order-\(r\) part, and specialization still yields \(a_v\equiv1\bmod\ell\mathcal O_K\), the upper bound becomes \((1+2\ell^{f/2})^g\). It is not less than \(\ell^g\) for any \(f\ge2\). The branch permutations over the residue field still have multiplier \(\pm1\); it is the integral equality \(a_v=1\) that no longer follows. Likewise passing to an unramified extension to kill a remaining character can lose exactly the residue-degree advantage even for split \(\ell\). No general conclusion for these cases is claimed.

\textbf{At the coefficient-parabolic divisor.} Suppose we are in Theorem~\ref{thm:coeffob} and \(\ell\mid AB\), with \(m=v_\ell(AB)\). The integral semistable Jacobian is totally toric. Its local uniformization has a torus with character lattice \(X\) and period lattice identified, by the polarization, with \(X\) as an arithmetic module. The generic-fibre multiplication-by-\(\ell\) sequence of this uniformization gives \[
 0\longrightarrow X^\vee\otimes\mu_\ell\longrightarrow
 J_t[\ell]\longrightarrow X/\ell X\longrightarrow0.
\] Indeed a torsion lift on the uniformizing torus has \(\ell\)-multiple a period, well defined modulo \(\ell\) times the period lattice. This description works also in mixed characteristic \((0,\ell)\); it is not the prime-to-residue-characteristic tame transvection formula. The character lattice has one dimension at each marking; its unramified character \(\nu_v\) has Frobenius sign \(u_v\) from the branches of the nodes (Section~\ref{sec:toric}). The node calculation works in residue characteristic prime to \(2r\), independently of which Tate module is inspected. Thus the two local characters on each marking, in the geometric order \emph{subline, quotient}, are \(\nu_v\bar\chi_\ell,\nu_v\). Here \(\bar\chi_\ell\) has order \(\ell-1\) on inertia over \(\mathbf Q_\ell\). The bounded quadratic character is unramified here (\(\ell\nmid C\)); it is \textbf{necessarily \(\nu_v\), on the canonical lattice quotient}. After twisting, that quotient has a rational generator. There is no permissible replacement of \(\bar\chi_\ell(\operatorname{Frob}_v)\) by \(Nv\bmod\ell\).

More explicitly, Theorem~\ref{thm:sharp} writes the common quadratic character as \(\kappa=\epsilon_C\chi_r\epsilon_d\), where \(\chi_r\) cuts out \(\mathbf Q(\zeta_r)/K\), \(d\) is in its finite rational list and \(\epsilon_b\) is the character of \(\sqrt b\). At this split place \(\nu_v\) is \(\chi_r\epsilon_{-1}\) for \(\ell\mid A\) and \(\chi_r\) for \(\ell\mid B\). Consequently a necessary \emph{coefficient-place} sign is \[
 \left(\frac{-Cd}{\ell}\right)=1\quad(\ell\mid A),\qquad
 \left(\frac{Cd}{\ell}\right)=1\quad(\ell\mid B).
\] These are unit symbols. At this place, on the common-quadratic locus, there is no alternate negative-sign Frobenius case.

The statement about the quotient concerns the \textbf{canonical local filtration}. A small stable subline of the original global representation would give a local splitting, since its projection to the weight-zero quotient must be nonzero. One must not declare such a splitting from semisimplification. At depths prime to \(\ell\) it cannot occur: on the corrected original Jacobian a rational torsion subline would inject into the Néron component group. The kernel of reduction has no rational \(\ell\)-torsion by the formal reduction argument and the identity special fibre is a torus whose finite-field point group has order prime to \(\ell\). The geometric component group is the cokernel of the graph monodromy pairing \(m I_g\) (one loop per node of thickness \(m\)), hence is \((\mathbf Z/m)^g\); an unramified scalar twist changes no geometric pairing. If \(\ell\nmid m\) this gives the assertion. For \(\ell\mid m\) it gives only a necessary condition, not a splitting criterion. In either depth the lattice quotient itself exists; after the sign correction its generator gives a local point of the quotient-vector refinement. For instance locally at the \(t=1\) boundary the sector \(Cd\) a square satisfies that sign. No local argument here excludes this orientation, and no such local point is asserted to globalize. In the Fermat specialization with \(p\mid ab\) the coefficient-parabolic depth is itself a multiple of \(p\).

\section{Cartan-normalizer characters}\label{sec:characters}

A stable unordered pair need not supply either a stable line or a small diagonal character as in Section~\ref{sec:isogeny}. It supplies a quadratic character, the sign of the action on its two orderings. The toric trace and pole rotation constrain that sign at ordinary places. The key point for uniformity is to constrain it also at the coefficient places.

\subsection{Necessary valuation conditions}\label{sec:valuations}

Fix a permitted \(\lambda\mid\ell\), and write \(t=A/C,\ B=C-A\) as before.

\textbf{Cartan normalizers.} If the projective image lies in either Cartan normalizer, then for every \(q\nmid2r\ell\), \begin{equation}\label{eq:cartan-depth}
\ell\mid v_q(AB).
\end{equation} Indeed, at a prime dividing \(A\) or \(B\) the corresponding thickness is its valuation, and a nontrivial residual transvection of order \(\ell\) cannot lie in the normalizer. An equivalent formulation uses \(S=\{2,r,\ell\}\). Put \[
s_A=\operatorname{sgn}(A)\prod_{q\in S}q^{\,v_q(A)\bmod\ell},\qquad
s_B=\operatorname{sgn}(B)\prod_{q\in S}q^{\,v_q(B)\bmod\ell},
\] where the exponents are in \([0,\ell-1]\). There are positive integers \(x,y\) with \[
A=s_Ax^\ell,\qquad B=s_By^\ell,\qquad s_Ax^\ell+s_By^\ell=C .
\] The products \(\lvert s_A\rvert x\) and \(\lvert s_B\rvert y\) and the integer \(C\) have pairwise coprime supports; no condition is imposed on common primes \emph{within} a single product. This is a precise generalized Fermat-type restriction with signed, \(\ell\)-power-free coefficients supported on \(S\). The coefficients may vary with \(\ell\). No solution classification is asserted.

At an ordinary pole of depth prime to \(r\), the order-\(r\) element has the Cartan type dictated by \(Q\bmod r\). Since it must belong to the rotation torus of any normalizer containing it, a \textbf{split} normalizer is then possible only if \(Q\equiv+1\bmod r\), and a \textbf{nonsplit} normalizer only if \(Q\equiv-1\bmod r\). In the absence of such a pole this test has no force.

\textbf{Ordinary-place ramification and pole signs.} If an image belongs to a projective Cartan normalizer \(N(T)\), its possible quotient character \(\eta:G_{K_r}\to N(T)/T\simeq\{\pm1\}\) is unramified away from the primes over \(2,r,\ell\). At good ordinary places inertia is trivial, at the cusps its projective order is \(1\) or \(\ell\), and at poles its projective order is \(1\) or \(r\). All are odd; hence their images in the quotient are trivial. At an ordinary pole of depth prime to \(r\), one moreover has \(\eta(\operatorname{Frob}_v)=+1\) for \(Nv\equiv+1\bmod r\) and \(-1\) for \(Nv\equiv-1\bmod r\). Indeed normalizer elements outside the torus invert its elements, and those inside centralize them; the inertia order \(r\) is greater than two. This uses only ordinary places, not the ramification of \(\eta\) at a coefficient place. If the image lies in the torus, the character is trivial and the inversion case is impossible.

\subsection{The coefficient-place bound}\label{sec:coeff}

\begin{theorem}[Uniform ramification of ordering characters]\label{thm:characters}

Suppose \(\ell\) is odd, \(\ell\ne r\), and the projective image at \(\lambda\mid\ell\) is contained in a Cartan normalizer \(N(T)\). Let \(\eta:G_K\to N(T)/T=\{\pm1\}\) be its quotient character. At each \(v\mid\ell\) use the index \(e_v(t)\) of \eqref{eq:odd-index}.  If \(\ell-1>2e_v(t)\) then \(\eta\) is unramified at \(v\). In particular for \(\ell>2r+1\) it belongs to the finite set \(\mathcal X_r\) of quadratic characters unramified at every finite place outside \(2r\). No extra-endomorphism hypothesis is required. The claim applies separately at every \(v\mid\ell\) and every \(\lambda\mid\ell\).

\end{theorem}

\begin{proof}

The good, semistable and pole models of Section~\ref{sec:local} give a scalar quadratic twist with semistable reduction after an extension \(L/K_v\) of odd ramification index \(e=e_v(t)\). The RM marking is preserved and restriction to inertia of odd index does not kill a nontrivial quadratic character.

Set \(Q=|k_\lambda|\). The two projective Cartan normalizer orders are \(2(Q-1)\) and \(2(Q+1)\), prime to \(\ell\). The scalar kernel of \(\operatorname{GL}_2(k_\lambda)\to\operatorname{PGL}_2(k_\lambda)\) also has order prime to \(\ell\). Wild inertia is therefore trivial on this linear constituent. Tame inertia has cyclic finite images. If \(\eta_{t,\lambda}|_{I_F}\) is nontrivial it remains so on \(I_L\). A generator of the cyclic projective inertia image over \(L\) then belongs to \(N(T)\setminus T\). Since it interchanges the two geometric Cartan lines, it has projective order two. Over \(\overline{\mathbf F}_\ell\) the linear inertia action is semisimple with two characters \(\psi_1,\psi_2\); their ratio is the nontrivial quadratic tame character. In particular the ratio has value \(-1\) on a tame generator.

\textbf{Inertia weights.} For an abelian variety with good reduction over an \(\ell\)-adic field of absolute ramification index \(e<\ell-1\), Raynaud's theorem \cite[Corollaire 3.4.4]{Raynaud} bounds the tame weights of the simple inertia constituents of its \(\ell\)-torsion between \(0\) and \(e\). The good-reduction torsion is finite flat over the valuation ring. For semistable reduction one uses the finite flat submodule of the \(\ell\)-torsion and the unramified quotient: the proof of \cite[\S 4.3, Lemma 4.10 in arXiv:1110.0255]{LV} gives this filtration, applies Raynaud on the finite flat part, and uses weight zero on the quotient. The argument only concerns Jordan--Hölder factors. There is no tame-action assumption on the full \(\ell\)-torsion (a Tate curve can have wild unipotent inertia). This is the interpretation of the weight statement in \cite[Theorem 6.4 and Remark 6.5]{LoV} used here.

Apply the weights to the actual good or semistable variety over \(L\) from Section~\ref{sec:local}. The \(\lambda\)-primary factor is a Galois-stable direct summand over \(\mathbf F_\ell\). After scalar extension to \(\overline{\mathbf F}_\ell\) any chosen embedding of \(k_\lambda\) cuts out a two-dimensional summand in it. Thus each \(\psi_i\) occurs among the inertia composition factors of the scalar-extended full torsion. In particular Raynaud's bound holds for both, irrespective of the residue degree of \(\lambda\) and regardless of wild action on other summands.

\textbf{Common niveau.} The fundamental character \(\theta_m\) of niveau \(m\) is obtained using an \((\ell^m-1)\)-st root of a uniformizer of \(L\) and reduction of the inertia action on that root. Fix compatible choices. For \(m\mid d\) one has \[
 \theta_m=\theta_d^{(\ell^d-1)/(\ell^m-1)}
\] up to Frobenius, which just rotates the exponents' base-\(\ell\) digits. By the weight bound each \(\psi_i\) is a power of a fundamental character with all digits in \([0,e]\). At a common niveau \(d\) divisible by their original niveaux, the multiplier \(1+\ell^m+\cdots+\ell^{d-m}\) repeats each length-\(m\) digit block without carry. Therefore \(\psi_1=\theta_d^a,\ \psi_2=\theta_d^b\) can be written with \[
0\le a,b\le e\,\frac{\ell^d-1}{\ell-1},\qquad
|a-b|\le e\,\frac{\ell^d-1}{\ell-1}.
\] Since \(\theta_d\) has order \(\ell^d-1\), a nontrivial quadratic ratio requires \(a-b\equiv(\ell^d-1)/2\bmod(\ell^d-1)\). Under \(\ell-1>2e\) the absolute difference is strictly less than this, a contradiction.

Here \(e=e_v(t)\in\{1,r\}\). This proves the coefficient-place claims. The weaker cutoff when \(e=1\) applies, for example, at all coefficient places of a parameter \(t=a^p/c^r\) with \(a,c\) coprime, since its pole depths are multiples of \(r\). The strict inequality is needed by this comparison alone: if \(\ell=2r+1\) is prime and \(e=r\), digits all \(0\) and all \(r\) give a permissible weight difference of exactly half the period. That numerical possibility does not establish a ramified quotient in an actual fibre. No claim is made that \(2r+1\) is the optimal uniform cutoff. At ordinary places the projective inertia orders are odd, as proved in Section~\ref{sec:valuations}, so the character is unramified there. This proves the global assertion.

\end{proof}

\textbf{The character group.} Let \(S_f=\{v:v\mid 2r\}\), and include all real places in the modulus \[
\mathfrak m=\prod_{v\mid 2}\mathfrak p_v^3
             \prod_{v\mid r}\mathfrak p_v
             \prod_{v\ {\rm real}}v .
\] By class field theory the full set \(\mathcal X_r\) of quadratic characters unramified at finite places outside \(S_f\), including the trivial character, is exactly \(\operatorname{Hom}(\operatorname{Cl}_{\mathfrak m}(K),\{\pm1\})\). At an odd place the principal units are squares, so the conductor exponent is at most one. At \(v\mid2\) the field is unramified over \(\mathbf Q_2\), and \(1+\mathfrak p_v^3\) consists of squares by Hensel since \(v(a-1)>2v(2)\) there. These bounds cover every such character, and reciprocity introduces no ramification outside the modulus. Real places are allowed to become complex.

Equivalently the group is identified by Kummer theory with \[
K(S_f,2)=\{d\in K^\times/K^{\times2}:\ v(d)\equiv0\bmod2\ \text{for all }v\notin S_f\text{ finite}\}.
\] Write \(\mathcal O_{K,S_f}\) for the ring of \(S_f\)-integers. Sending \(d\) to the ideal class with valuations \(v(d)/2\) outside \(S_f\) gives a surjection onto \(\operatorname{Cl}(\mathcal O_{K,S_f})[2]\): any such class has a representative whose square is principal in the \(S_f\)-integer ring. The kernel consists of the \(S_f\)-units modulo squares. The cardinality is \(2^{g+|S_f|}\,|\operatorname{Cl}(\mathcal O_{K,S_f})[2]|\). For \(r=5\), the Minkowski bound \(\sqrt5/2\) gives class number one; \(2\) is inert (the polynomial for \((1+\sqrt5)/2\) is irreducible mod \(2\)), and \(5\) is totally ramified. Thus there are exactly 16 allowable characters, represented by independent square classes \(-1,(1+\sqrt5)/2,2,\sqrt5\). Valuations at \(2\) and \(5\) detect the last two generators; the norm of the unit \((1+\sqrt5)/2\) is \(-1\) and distinguishes its class from those of \(1\) and \(-1\). This counts a superset of the realized normalizer characters.

Write \(t=A/C\) in lowest terms, \(C>0\), and let \(\chi_r\) be the quadratic character of \(\mathbf Q(\zeta_r)/K\). For each fixed \(\eta\in\mathcal X_r\) and each \(q\nmid2r\ell\) dividing \(C\) to depth not divisible by \(r\), all places of \(K\) over \(q\) must split in the quadratic extension of \(\eta\chi_r\); for a trivial product interpret this condition as vacuous. Indeed \(v(t)=-v_q(C)\) at every \(v\mid q\) and the sign just computed equals \(\chi_r(\operatorname{Frob}_v)\). If the condition fails at any such \(v\), then \(r\mid v_q(C)\) is necessary. There is no assumption that \(\eta\) extends to a character over \(\mathbf Q\). For \(\eta=1\), every ordinary pole with \(Nv\equiv-1\) must have depth divisible by \(r\); for \(\eta=\chi_r\) the sign imposes no extra denominator restriction. Depths divisible by \(r\) have trivial projective inertia here and supply no sign test. The calculation makes no sign assertion at \(q=\ell\).

\subsection{The parabolic sign restrictions}\label{sec:normalizer-parabolic}

\begin{proposition}[Parabolic restrictions in a normalizer]\label{prop:toricsign}

Let \(v\mid q\) be an ordinary parabolic specialization. If the image lies in a Cartan normalizer with quotient character \(\eta\), then \(\ell\mid v_q(AB)\) and \[\eta(\operatorname{Frob}_v)=-1\quad\Longrightarrow\quad Nv\equiv-1\pmod\ell.\] For the nonsplit normalizer one has the stronger equality \[Nv\equiv\eta(\operatorname{Frob}_v)\pmod\ell.\] These statements hold even when the depth is divisible by \(\ell\) and residual inertia is trivial.

\end{proposition}

\begin{proof}

By Lemma~\ref{lem:toric-sign} the two eigenvalues are \(u_v,Q_vu_v\). The integral monodromy pairing shows that if \(\ell\nmid m\) inertia contains a nontrivial unipotent of projective order \(\ell\) on each factor, while if \(\ell\mid m\) the linear mod-\(\lambda\) inertia is trivial. The projective normalizer orders \(2(Q\pm1)\) are prime to \(\ell\). Hence a normalizer point requires \(\ell\mid m\), and its Frobenius is well defined up to conjugacy in the specialized image. Put \(c=Nv\bmod\ell\in\mathbf F_\ell^\times\). An element outside the Cartan exchanges the two eigenlines of the Cartan over a splitting field; its linear trace is zero. But the trace here is \(u_v(1+c)\). In odd characteristic this proves \[
 \eta(\operatorname{Frob}_v)=-1\ \Longrightarrow\ c=-1.
\] In the nonsplit case an element \emph{in} the Cartan has its two eigenvalues in \(k\) only when it is projectively scalar: use the multiplication action of \(k_2^\times\) and its two conjugate eigenvalues. Thus sign \(+1\) forces \(c=1\). When \(c=1\) the matrix really is scalar in a normalizer, since a nonscalar repeated-eigenvalue matrix has projective order \(\ell\). When \(c=-1\) it has two distinct \(k\)-eigenvalues; in the nonsplit normalizer it must therefore be outside the Cartan. In particular, \[
 \boxed{Nv\equiv \eta(\operatorname{Frob}_v)\pmod\ell\quad\text{at an ordinary parabolic place on }X_{ns}.}
\] For a split normalizer, sign \(+1\) imposes no further restriction on \(c\) in this eigenvalue argument; it can include \(c=-1\) by a dihedral rotation of order two. In either normalizer \(c=1\) forces sign \(+1\) and the scalar conclusion. There are no further characteristic exceptions to these implications for odd \(\ell\ne r\), including \(3\) if one uses just the local calculation; characteristic \(2\) is outside the assertion. For a Borel the toric line is stable, but the normalizer sign conditions do not apply. If \(\ell\nmid m\), it is the unique inertia-fixed line; if \(\ell\mid m\), rational local Borel sheets are the lines fixed by the triangular Frobenius (two for \(c\ne1\), one for a nonscalar repeated-eigenvalue matrix, all for a scalar).

\end{proof}

\begin{corollary}[Restrictions on the support of the numerator]\label{cor:support}
Assume the hypotheses of Theorem~\ref{thm:characters} at every coefficient place, and fix $\eta\in\mathcal X_r$. If $t=A/C$ admits a normalizer structure with character $\eta$, every ordinary rational prime $q$ dividing $AB$ has depth divisible by $\ell$. If $\eta(\operatorname{Frob}_v)=-1$ for any $v\mid q$, then $\ell\mid Nv+1$. In the nonsplit case one has $\ell\mid Nv-\eta(\operatorname{Frob}_v)$ for all $v\mid q$, so all those signs agree. In particular any fixed ordinary prime $q$ of negative sign (or any ordinary numerator prime in the nonsplit case) gives $\ell\leq Nv+1$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:toricsign} at each place over $q$. The residue cardinality is independent of the place over $q$ because $K/\mathbf Q$ is Galois. The positive integers $Nv\pm1$ give the stated bound. The primes in the support may vary with $t$; no parameter-independent bound follows from this observation.
\end{proof}

The necessary conditions can be collected as follows. Here the numerator condition refers to $q\mid AB$ and the pole condition to $q\mid C$, always away from $2r\ell$.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Image type & Necessary conditions \\
\midrule
Borel & $r\mid v_q(C)$ if $Nv\equiv-1\bmod r$ or $Q\equiv-1\bmod r$. \\
Split normalizer & $\ell\mid v_q(AB)$; negative ordering sign at a numerator prime implies $Nv\equiv-1\bmod\ell$. At a pole of depth prime to $r$, the type requires $Q\equiv1\bmod r$. \\
Nonsplit normalizer & $\ell\mid v_q(AB)$ and $Nv\equiv\eta(\operatorname{Frob}_v)\bmod\ell$ at every numerator prime. At a pole of depth prime to $r$, the type requires $Q\equiv-1\bmod r$. \\
Either normalizer & At a pole of depth prime to $r$, $\eta(\operatorname{Frob}_v)=\chi_r(\operatorname{Frob}_v)$. For $\ell>2r+1$, $\eta\in\mathcal X_r$. \\
Proper subfield & $r\mid v_q(C)$ at every ordinary pole. \\
\bottomrule
\end{tabularx}
\end{center}

\section{Marked level structures and integral boundary charts}\label{sec:covers}

The subgroup conditions in Part~\ref{part:images} become rational-point conditions after the marking is fixed: a \(K\)-point above a smooth parameter is a sheet fixed by the specialized Galois action. To use specialization at the boundary, one needs the arithmetic action on these sheets and an integral model in which to take the reduction.

Put $V=A[\lambda]$ for the rank-two torsion local system on $U_K$; $T_s,T_{ns}$ denote the two projective Cartan tori. The finite étale schemes over \(U_K\) are obtained from the actual frame local system of \(V\) by taking its action on the following sets:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Compact cover
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Sheet over a geometric point of \(U\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Stabilizer in \(\mathrm{PGL}_2(k)\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(X_0\) & A \(k\)-line & Borel \\
\(X_s\) & An unordered pair of distinct \(k\)-lines & \(N(T_s)\) \\
\(X_{ns}\) & An unordered pair of conjugate non-\(k\)-lines in \(V\otimes_k k_2\), \(k_2=\mathbf F_{Q^2}\) & \(N(T_{ns})\) \\
\(X_{T_s},X_{T_{ns}}\) & The corresponding pair with an order & \(T_s,T_{ns}\) \\
\end{longtable}

Here coefficient conjugation on \(k_2/k\) defines a nonsplit pair. Over \(K\) the Galois action on the scalar extension is \(\rho\otimes 1\); it does not apply arithmetic Frobenius to the coefficient field \(k_2\). The compact curves are normalizations of the marked \(\mathbf P^1_K\). For \(t\in U(\mathbf Q)\) a point over \(t\) rational over \(K\) is a sheet fixed by \(G_K\) on the specialized torsion. Hence it gives exactly containment of the specialized projective image in the appropriate conjugate Borel or normalizer. This applies in both Cartan types, to each actual marked point, and also when the specialized group has more than one stable structure. For an ordered nonsplit point the two lines are each Galois-stable \textbf{after extending coefficient scalars}, not \(k\)-lines.

The generic geometric projective group is \(\mathrm{PSL}_2(k)\), as in \cite[Prop.~3.1]{DM}. For the present marking, one proof uses the primitive parabolics of Section~\ref{sec:local} of order \(\ell\) at \(0,1\) and pole order \(r\) at \(\infty\). The parabolics cannot have a common eigenline, since then their product would be projectively unipotent and could not be inverse to the order-$r$ meridian. A proper subfield is excluded by the order \(r\) and the minimality of \(f\) with \(\ell^f\equiv\pm1\bmod r\). The Cartan normalizers and the small exceptional groups are excluded by the orders (if \(\ell<7\) in the permitted range, \(r\ge7\)). Dickson's classification and the geometric determinant give the assertion; see Section~\ref{sec:images}, \cite[\S 1.3, Thm. 1.10 and Lemma 1.11]{Darmon}. The generic arithmetic projective group over \(K(t)\) is \(\mathrm{PGL}_2(k)\) for odd \(f\), \(\mathrm{PSL}_2(k)\) for even \(f\). The difference is the determinant square class: \(K\cap\mathbf Q(\zeta_\ell)=\mathbf Q\), and \(\mathbf F_\ell^\times\) consists of squares in \(k\) precisely when \(f\) is even. The constants of the projective frame splitting field in the odd case are \(K(\sqrt{\ell^*})\), \(\ell^*=(-1)^{(\ell-1)/2}\ell\), not the fields needed to define the line or pair schemes. None of these generic statements determines the arithmetic image of an individual specialization. Nor is a passport alone a model of any of these marked covers.

The projective linear group is transitive on the ordered split pairs and on the nonrational \(k_2\)-lines (the first line determines the ordering of a nonsplit pair). For the latter assertion the affine group sends any slope not in $k$ to any other by \(z\mapsto az+b\), \(a,b\in k,\ a\ne0\). Both ordered stabilizers meet the nonsquare determinant class: use a diagonal scaling for \(T_s\), and the surjective norm on \(k_2^\times\) for \(T_{ns}\) viewed as multiplication matrices. Hence the special linear projective group already acts transitively on both ordered sets and therefore on their unordered sets. The covers are geometrically connected, of unordered pair degrees \(Q(Q+1)/2,\ Q(Q-1)/2\), and twice these degrees for the ordered ones.

At a maximal-image parameter each of the finite étale line and pair fibres is irreducible over \(K\), of degree \(Q+1\), \(Q(Q+1)/2\) or \(Q(Q-1)/2\) respectively, by transitivity of the projective special linear group. In particular none has a \(K\)-rational point. For the converse use the actual torsion moduli interpretation, not an arbitrary cover with the same passport.

\subsection{Tame arithmetic charts}\label{sec:models}

\begin{theorem}[Integral local models]\label{thm:charts}

At every ordinary place the compact line, split and nonsplit pair covers, including the ordered covers, have smooth local boundary models. Over the unramified residue extension of a boundary point \(P\) of width \(d\) the completed local map, with \(s=t,1-t,1/t\) as appropriate, is \[s=\epsilon_P z^d,\qquad \epsilon_P\in\mathcal O_{F'}^\times.\] Here \(d\) is the length of the inertia orbit on the corresponding sheet set. A rational section with \(s=s_0\ne0\) reducing to the boundary requires a Frobenius-fixed orbit, \(d\mid v(s_0)\), and the corresponding residue-unit power condition. The same construction gives good reduction of the compact marked curves at ordinary places.

\end{theorem}

\begin{proof}

The following construction is local at every ordinary place; it does not follow from Riemann--Hurwitz in characteristic zero. Let \(F=K_v\), \(\mathcal O=\mathcal O_F\), and take \(s=t,\ 1-t,\ 1/t\) near \(0,1,\infty\), respectively. In \(R=\mathcal O[[s]]\) the projective torsion-cover schemes are finite étale over \(R[1/s]\). Indeed the hyperelliptic Jacobian there comes from a smooth proper curve, since the critical values of \(D_r\) are exactly \(\pm2\) away from \(2r\). At infinity \(t=1/s\) and \(1-t=(s-1)/s\) are units on that punctured ring. The auxiliary cyclic-quotient correspondence of Section~\ref{sec:rm} extends over the smooth open model, after the unramified adjunction of \(\zeta_r\) and descent by inversion. Its coefficient direct summands and all the line and pair functors on the prime-to-\(q\) torsion are thus étale on this \emph{integral} open. This also gives the corresponding open models for normalized marked intermediate covers after unramified extension splitting their constants.

Put \(e=\ell\) at a parabolic point and \(e=r\) at infinity. These are the horizontal projective inertia orders; at infinity this can be seen directly by twisting by \(s\) and putting \(s=w^r,\ X=wx,\ Y=y\) on the twisted curve. Its special equation in the \(w\)-direction is \[
 B_\infty:\qquad Y^2=X^r-4 .
\] The model is smooth over \(\mathcal O[[w]]\) (including infinity), and inertia rotates \(X\) by an \(r\)-th root of unity. The quotient of this rotation has genus zero, so \(1+h+\cdots+h^{r-1}=0\) on the Jacobian. This excludes eigenvalue \(1\) on every \(\lambda\)-factor. Inertia determinant one and oddness of \(r\) give projective order \(r\), as in Section~\ref{sec:local}. The preliminary quadratic twist has no effect on the projective action.

Pass to a finite unramified extension containing \(\mu_e\) and normalize after the root change \(s=w^e\). The root ring \(\mathcal O'[[w]]\) is regular and excellent. Horizontal ramification is killed by tame Abhyankar; every other codimension-one point (in particular the generic point of the special fibre) is on the already étale open. Purity makes the normalization finite étale everywhere over the root ring. Over a strict henselian unramified base it splits into sections, and it splits after a finite unramified extension since this finite étale algebra over a complete henselian local ring is determined by its residue algebra. Descending the components under \(\mu_e\) gives one formal chart per orbit of inertia on the sheets. For an orbit of length \(d\), the stabilizer has order \(e/d\), and the invariant parameter is \(z=w^{e/d}\); the chart is \(s=z^d\). This is the same root-and-purity argument as in the fixed Hecke case \cite[App. D, tame integral compactification]{TiwariTMC}, here applied to the marked minus pencil at arbitrary \(r\). See \cite[Exp. XIII, \S5]{SGA1} and \cite{Stacks}. Neither the whole frame group order nor the degree of a quotient needs to be prime to \(q\). This construction permits, for instance, \(q=3\) in the level-eleven example.

Before that final unramified splitting, an orbit corresponds to a boundary point over its unramified residue extension \(F'/F\). The completed local chart there is \(\mathcal O_{F'}[[z]]\) with \(s=\epsilon_P z^d\), \(\epsilon_P\in\mathcal O_{F'}^\times\). To see the unit form, after unramified splitting the horizontal ramification divisor is a section and the chart is smooth over the coefficient DVR. Both facts descend to the boundary point's unramified field. A parameter vanishing on that section divides \(s\) to exponent \(d\); the remaining function is a unit as checked after unramified extension. Replacing \(z\) by \(z\) times the \(d\)-th root of the unit divided by its constant term makes the unit constant; this root exists in the formal ring since \(q\nmid d\). The same model is obtained by completing the normalization of the integral punctured parameter chart at its boundary: normalization is finite for this excellent base, and the local normalized construction was checked on a finite cover with known tame descent.

In particular, a local rational sheet over \(s=s_0\in\mathfrak m_F\setminus\{0\}\) extends as a section of the finite model and reduces to a Frobenius-fixed orbit. Necessarily \(d\mid v(s_0)\) at its boundary point. For a given \(F\)-rational boundary disc the further test is that \(s_0/\epsilon_P\) have a \(d\)-th root of positive valuation in \(F\); after dividing out the valuation, it is a residue unit power test by Hensel. Divisibility of depths alone is not generally sufficient. The characteristic-zero points above the branch value are unramified at every such \(v\); locally the reduction of their orbit set has the same Frobenius permutation. A residue-rational point need not be rational over \(K\). The compact ordering double map also has finite étale local extensions at these discs, because the ordered and unordered widths agree (see Section~\ref{sec:ordering}); the fibres are exactly the two orderings of the orbit after lifting it to the ordered orbit set. Pulling back this finite étale model by a local section identifies its ordering Frobenius sign with the boundary sign. An unramified quadratic twist multiplies that sign by the twist character at Frobenius. Nothing here asserts these charts at places dividing \(2r\ell\) or for a ramified local twist there.

The compact marked level curves have good reduction at these ordinary places: the finite proper normalization of the integral parameter line is smooth on the étale open and at the just-checked boundary charts. This also applies to the two genus-four curves \(W_1,W_2\) at the marked level \((11,\alpha-3)\) for \(r=5\), where \(\alpha=(\sqrt5-1)/2\). They are the degree-eleven quotients over \(K'=K(\sqrt{-11})\) of the projective frame cover by the two exceptional \(A_5\) subgroups, with degree-six maps from the split-normalizer cover over \(K'\) \cite[\S\S1.7, 4.6--4.7 and Theorems 8.2, 9.2]{TiwariTMC}. At an ordinary place here \(K'/K\) is unramified, and the same normalization argument applies to these intermediate sheet sets. The order-two quotient over \(s=4t(1-t)\) has a smooth model as well: the involution extends on the normalization, and taking its invariants commutes with reduction since two is a unit. The flat quotient has smooth geometric curve fibres (the finite group quotient of a smooth curve is normal). Thus the ordinary parabolic discs and the Jacobians used for the point-to-Jacobian maps come from actual smooth models. This makes no good-reduction assertion from a passport alone.

\end{proof}

\subsection{Arithmetic boundary orbits}\label{sec:boundary}

\textbf{Parabolic points.}

Normalize the primitive unipotent \(U\) to \(z\mapsto z+1\) on projective slopes with fixed line \(\infty\). The cyclic inertia acting on sheets is the translation group by \(\mathbf F_\ell\), not the full translation group by \(k\) unless \(f=1\). Arithmetic action on inertia orbits comes from the affine action \(z\mapsto c z+b_0\). For a general arithmetic automorphism in the horizontal local system \(c=\bar\chi_\ell(\sigma)\), the mod-\(\ell\) cyclotomic character; at an ordinary place it is \(Nv\bmod\ell\) for Frobenius. This follows from tame conjugation of the primitive unipotent, or the ratio of the two toric characters in Lemma~\ref{lem:toric-sign}. Changing the lift shifts the translation term by an inertia translation; write \(\bar b_0\) for its class in \(k/\mathbf F_\ell\). Coordinates are for describing the action, not an identification of \(\bar b_0\) with zero at all residue degrees.

The Borel boundary has width one at the fixed line and width \(\ell\) at affine orbits. All split and nonsplit pair orbits have width \(\ell\): an odd-order unipotent cannot exchange two lines, and it has just one eigenline over any scalar extension. Write \(k_2=k(\omega_0)\) with \(\omega_0^Q=-\omega_0\ne0\). The complete description of cusps and their ordering actions is as follows:

\begin{longtable}[]{@{}
>{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Sheet type
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Orbit label
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Frobenius on the label
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Ordering at a fixed orbit
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Borel affine, or split mixed \(\{\infty,a\}\) & \(\bar a\in k/\mathbf F_\ell\) & \(c\bar a+\bar b_0\) & For a mixed pair, sign \(+1\): the distinguished fixed line cannot be exchanged \\
Split finite pair \(a\pm d\) & \((\bar a,[d])\), \(d\in k^\times\), \([d]=\{d,-d\}\) & \((c\bar a+\bar b_0,[cd])\) & Sign \(c\) (a fixed orbit has \(c=\pm1\)) \\
Nonsplit pair \(a\pm d\omega_0\) & \((\bar a,[d])\) with the same convention & \((c\bar a+\bar b_0,[cd])\) & Sign \(c\), again necessarily \(\pm1\) \\
\end{longtable}

For the width-one Borel point the orbit is intrinsically defined and has field \(K\). For the other entries the stabilizer of the indicated label in the arithmetic action gives its exact residue field; on ordered nonmixed pairs replace \([d]\) by \(d\). This description handles arbitrary \(f\) without presuming a single cyclotomic orbit. In particular, for \(\ell>3\) no nonmixed pair cusp is individually \(K\)-rational: the multiplier over \(K\) is surjective onto \(\mathbf F_\ell^\times\), and some multiplier is not \(\pm1\). For an ordinary Frobenius-fixed orbit, a power of the unipotent adjusts the translation so Frobenius fixes the chosen unordered pair. This adjustment does not affect the multiplier \(c\). It gives exactly the sign in the last column, recovering the parabolic theorem on the actual cusp orbits, independently of the toric trace argument. In particular:

\begin{itemize}
\tightlist
\item
  If \(c\notin\{\pm1\}\), there is no Frobenius-fixed nonmixed pair orbit and there is exactly one Frobenius-fixed mixed orbit, since \(c-1\) is invertible on \(k/\mathbf F_\ell\).
\item
  If \(c=-1\), there is one fixed middle-coordinate class for each difference class in each nonmixed type, all with ordering sign \(-1\). The mixed fixed orbit still has sign \(+1\).
\item
  If \(c=1\), affine middle-coordinate classes are fixed exactly when \(\bar b_0=0\), in which case all of them are fixed and all ordering signs are \(+1\). This extra translation condition at \(f>1\) is not encoded by the trace congruence alone.
\end{itemize}

When \(Q=\ell\), \(\bar b_0=0\) automatically. At each parabolic value both Borel cusps are rational over \(K\). The mixed split cusp is \(K\)-rational and has trivial ordering character. The other split cusps and all nonsplit cusps form one orbit of degree \((\ell-1)/2\) of each type, with residue field \(K(\zeta_\ell+\zeta_\ell^{-1})\); their ordered points have residue field \(K(\zeta_\ell)\). This is the action on the marked cusp divisors in \cite[\S\S8,18]{TiwariTMC}. At ordinary primes these cusps may become residue-rational in precisely the cases prescribed by the table. The condition \(\ell\mid m\) is accounted for by the width, including when a known characteristic-zero cusp is not individually \(K\)-rational.

\textbf{Elliptic boundary at \(t=\infty\).}

Over the horizontal punctured trait with \(s=1/t\), projective geometric inertia is generated by the rotation \(h\) on \(B_\infty\) of order \(r\). Its two eigenspaces on the actual factor are inverse primitive \(r\)-eigenspaces. Thus its unique fixed unordered pair is their pair: an order-\(r\) element cannot swap two lines and fixes just its two eigenlines. The pair is split for \(Q\equiv1\bmod r\), nonsplit for \(Q\equiv-1\bmod r\); these exhaust the cases by the coefficient residue degree. The order-\(r\) action on any other pair is free. On the Borel sheets it fixes two lines in the split case, none in the nonsplit case. All remaining line or pair orbit lengths are \(r\). Ordered widths agree with unordered widths; the width-one pair becomes two width-one sheets.

This produces a \textbf{\(K\)-rational point of width one} at infinity on the matching normalizer curve, since the unique singleton orbit is intrinsic and fixed by arithmetic Galois. There is no width-one point on the opposite normalizer type. The action on its orderings has character \(\chi_r\): the constant-field Galois action on the good model conjugates \(h\) to \(h^{\chi_r(\sigma)}\); the minus sign interchanges its two eigenspaces. Equivalently, choose the root of \(s\) fixed in a lift of a constant-field automorphism, and conjugate its inertia generator by the cyclotomic action modulo \(r\). Thus the two ordered points above that branch point have residue field \(\mathbf Q(\zeta_r)\) over \(K\); the twist by \(\chi_r\) has two \(K\)-points above it. In the split Borel case the two width-one points are likewise conjugate over \(\mathbf Q(\zeta_r)\) and neither is individually \(K\)-rational. These are statements about the horizontal characteristic-zero branch fibres. For width-\(r\) points the field is the stabilizer field of the cyclic orbit in the same constant-field action; it can be read from the projective action on the reduction \(B_\infty[\lambda]\) with its specialized RM. The cycle lengths alone do not fix these fields.

For an ordinary pole of depth \(n=-v(t)>0\) the specialized projective inertia is generated by an \(n\)-th power of this rotation (up to inverse); this also follows from the local parity twist and good-reduction model of Section~\ref{sec:local}. If \(r\nmid n\), every local rational normalizer structure is forced to the matching width-one sheet, which is indeed locally rational. The torsor sign is \[
 \eta(\operatorname{Frob}_v)=\chi_r(\operatorname{Frob}_v)
 \quad\bigl(=+1\text{ for }Nv\equiv1\bmod r,\ -1\text{ for }Nv\equiv-1\bmod r\bigr).
\] For Borel there is no local structure if the type is nonsplit, or if Frobenius interchanges the split eigenlines; otherwise there are precisely two fixed lines. The integral charts show that in the latter case the local section specializes to one of the two residue-rational width-one points. If \(r\mid n\), inertia is projectively trivial and no width-one condition or forced sign follows. A section reducing to the width-one pair still has its width-one sign; the other discs have \(s=\epsilon_P z^r\), and their residue orbit and unit power tests must be used instead. In terms of \(A/C\), for \(q\nmid2r\ell\) with \(r\nmid v_q(C)>0\), every \(v\mid q\) must have \((\eta\chi_r)(\operatorname{Frob}_v)=+1\) for a normalizer point, and the Cartan type is forced as above. This is the ordinary pole restriction of Section~\ref{sec:valuations} now attached to specific marked boundary sheets.

\section{Ordered covers, twists and descent}\label{sec:ordering}

At a rational normalizer point the two orderings form a torsor. Its field is governed by the character restricted in Section~\ref{sec:characters}; the ordered cover itself still has an arithmetic form which can depend on the coefficient marking. The two descent questions, lifting a point and descending the cover, have different answers.

\begin{theorem}[Ordering torsors]\label{thm:ordering}

For each permitted \(\lambda\) the forgetful maps from ordered split and nonsplit Cartan curves to their normalizer curves are geometrically connected étale double covers, including at the compact boundary. Their genera satisfy \(g(X_T)=2g(X_{N(T)})-1\). For a point \(P\) over \(t\in U(\mathbf Q)\) the character of the ordering torsor equals the normalizer quotient character of the corresponding residual image. For \(\ell>2r+1\) all such \(K\)-points of either normalizer curve are images of \(K\)-points on the twists \(X_T^{(\eta)}\), \(\eta\in\mathcal X_r\), above rational parameters. The indexing set is fixed for each \(r\), not for each level.

\end{theorem}

\begin{proof}

The distinction between ordered Cartan and normalizer structures has its classical modular analogue in \cite{RW}. The ordering involution \(\iota\) on \(X_T\) is defined over \(K\), for either Cartan type. On the smooth locus, the degree-two map \(p:X_T\to X_{N(T)}\) just forgets the order. For \(P\in X_{N(T)}(K)\) above \(t\in U(\mathbf Q)\), pick an order on its geometric pair. The action on the two orders is the permutation action of the actual residual image in the stabilizer \(N(T)\); its kernel on the full stabilizer is \(T\). Thus the quadratic character of this two-element \(K\)-scheme is \(\eta_{t,\lambda,P}\). It depends on the chosen normalizer point if more than one pair is stable. A stable unordered pair is not necessarily a pair of individually stable eigenlines.

The map extends to the compact curves by normalization. For any branch point, the subgroup of geometric inertia fixing an unordered sheet has odd order, because the ambient inertia orders are \(\ell,\ell,r\). It acts trivially on the two orders. Hence ordered and unordered widths are identical and the degree-two map is unramified at every boundary point. The base smooth locus was already étale. By transitivity in Section~\ref{sec:covers}, this is a geometrically connected étale double cover, and \[
             g(X_T)=2g(X_{N(T)})-1 .
\] This argument uses only odd projective branch inertia and transitivity on the ordered sheets. It would not by itself show étaleness for a Hecke quotient with even inertia.

For a quadratic character \(\eta\) of \(G_K\), define \(X_T^{(\eta)}\) by modifying Galois descent with \(\iota^{(1-\eta)/2}\). Equivalently use the quotient of the product of \(X_T\) and the two-element \(K\)-torsor of \(\eta\) by simultaneous involution. The map \(p_\eta:X_T^{(\eta)}\to X_{N(T)}\) is still étale and geometrically connected. For \textbf{any} \(P\in X_{N(T)}(K)\), the product character \(\eta_P\eta\) is the ordering character of the twisted fibre. It has a \(K\)-point exactly when \(\eta_P=\eta\), in which case it has two. The trivial twist detects genuinely ordered Galois-stable pairs. At boundary points this criterion uses the boundary character of Section~\ref{sec:boundary}, not a residual representation of a singular Jacobian; at a smooth CM point it applies without any change.

For \(\ell>2r+1\), Theorem~\ref{thm:characters} places all \(\eta_{t,\lambda,P}\) for smooth rational \(t\) in \[
 \mathcal X_r=\{\eta:G_K\to\{\pm1\}:\eta\text{ unramified at finite places outside }2r\}.
\] Infinite signs are allowed. Equivalently these are the quadratic characters of the ray class group of the modulus with exponent three at primes above \(2\), one at the prime above \(r\), and all real places. Thus the set of \(K\)-points of either normalizer curve over \(U(\mathbf Q)\) is the union, over this one finite indexing set, of images of the \(K\)-points above \(U(\mathbf Q)\) of the corresponding twisted ordered curves. The twists and the level curves still depend on \(\lambda\); having a fixed number of sectors gives no uniform bound on points. Below the uniform range the same conclusion holds for a parameter whenever the character theorem's coefficient-place inequalities hold at every \(v\mid\ell\). The twisting equivalence itself holds at any permitted level.

\end{proof}

\subsection{Descent over the fixed parameter}

\begin{theorem}[The nonsplit descent obstruction]\label{thm:descent}

Let \(D_\lambda\) be the decomposition group of \(\lambda\) in \(\operatorname{Gal}(K/\mathbf Q)\) and let \(H\le D_\lambda\) have order \(d\). The line, unordered pair and ordered split covers descend in their given forms to \(K^{D_\lambda}\), the field of moduli over the fixed base. The actual untwisted ordered nonsplit form descends to \(K^H\) if and only if \(d\) is odd. For a quadratic twist by \(\eta\), descent to \(K^H\) requires \(H\)-invariance of \(\eta\); for odd \(d\) this suffices, and for even \(d\) the further test is \(\eta(g^d)=+1\) (split) or \(-1\) (nonsplit), for a lift \(g\) of a generator of \(H\). In particular the \(\chi_r\)-twist of the nonsplit ordered form descends to \(K^{D_\lambda}\). These assertions are over the identity of the marked parameter line.

\end{theorem}

\begin{proof}

The constructions in Section~\ref{sec:covers} and Theorem~\ref{thm:ordering} give the actual arithmetic models over \(K\), without adjoining any projective-frame constants or eigenvalues from a number field to construct a nonsplit ordering. For precision one can also determine descent of these \textbf{fixed forms over the identity of the marked \(t\)-line} to subfields of \(K\). This is different from asking for abstract isomorphisms of compact curves, or changing the arithmetic form over \(K\).

Let \(D_\lambda\le\operatorname{Gal}(K/\mathbf Q)\) be the decomposition group of \(\lambda\); it is cyclic of order \(f\). The actual torsion ideal \(\lambda\) is preserved by this group. Over \(K^{D_\lambda}\) the resulting projective action on the \(k\)-lines is semilinear: the action on \(k\) is the residue-field action of \(D_\lambda\). Thus the Borel, both unordered covers and the ordered split cover descend to \(K^{D_\lambda}\). For the unordered nonsplit construction choose either extension of a coefficient automorphism of \(k\) to \(k_2\); the two choices differ by swapping the pair and give the same permutation on unordered pairs.

For the minimality of this subfield condition, the marked geometric covers at different conjugate primes are distinct over the fixed \(t\)-line. Here is a trace argument on the actual marking. In the pole chart at \(\infty\), write \(s=w^r\). On the double auxiliary curve of Section~\ref{sec:covers} use \(U_0=wu\); then \(X=U_0+w^2/U_0\). The two images under the push--pull correspondence with rotation \(\zeta_r\), for fixed \(Y\), have \(X\)-coordinates \[
 \zeta_r U_0+\zeta_r^{-1}w^2/U_0,\qquad
 \zeta_r^{-1}U_0+\zeta_r w^2/U_0 .
\] Their sum is \((\zeta_r+\zeta_r^{-1})X\) and their product is \(X^2+(\zeta_r-\zeta_r^{-1})^2w^2\). At \(w=0\), on the open \(X\ne0,\infty\), they tend to \(\zeta_r X,\zeta_r^{-1}X\). Specializing differences of points from this open in the smooth model proves that the marked RM endomorphism on \(J(B_\infty)\) is \(h+h^{-1}\). Here \(h\) is rotation by \(\zeta_r\), the action of one choice of geometric meridian (inversion does not affect its trace). In a rank-two constituent the determinant on geometric inertia is one, so the meridian's projective invariant \(\operatorname{tr}^2/\det\) is the reduction of \(\omega^2=2+\zeta_r^2+\zeta_r^{-2}\). This element generates \(\mathcal O_K\) since \(\zeta_r^2+\zeta_r^{-2}\) is a conjugate of \(\omega\).

Any isomorphism over the fixed base between two of the corresponding geometric covers would identify the kernels of the geometric permutation actions, and therefore their regular \(\mathrm{PSL}_2(k)\) closures. Indeed the sheet actions are faithful by simplicity. An automorphism of \(\mathrm{PSL}_2(k)\) is projective semilinear, so the invariant of the common meridian is preserved up to coefficient Frobenius (\cite[\S 7]{CV}). Distinct primes above \(\ell\) give different Frobenius orbits of the root \(\omega^2\bmod\lambda\), by \(\mathcal O_K=\mathbf Z[\omega^2]\) and unramifiedness at \(\ell\). This excludes such an isomorphism between conjugate primes. The coefficient-equivariance of the marking sends the actual indexed model to the conjugate indexed model. Thus any descent to \(K^H\subset K\) must have \(H\le D_\lambda\); \(K^{D_\lambda}\) is the field of moduli of these geometric covers with base fixed. The assertion concerns the specified marked base, not parameter changes or absolute fields of definition of abstract curves.

\textbf{Nonsplit orderings and the even-degree obstruction.} Put \(H\le D_\lambda\) and \(d=|H|\). A generator of \(H\) acts on \(k\) with order \(d\). Its lifts to \(\operatorname{Gal}(k_2/\mathbf F_\ell)\) lie in the cyclic extension of a group of order \(d\) by coefficient conjugation. If \(d\) is odd one of the lifts has order \(d\), and the semilinear action with this lift descends the ordered cover. If \(d\) is even, both lifts have \(d\)-th power equal to coefficient conjugation, which is the ordering involution on the ordered sheets. This defect cannot be altered using a different isomorphism of the same cover. In fact the geometric automorphism group over the base is \(N_G(T\cap G)/(T\cap G)=C_2\), where \(G=\mathrm{PSL}_2(k)\). To see this, \(T\cap G\) is cyclic of order \((Q\pm1)/2>2\); its eigenlines recover the pair, so its normalizer preserves that pair. A reflection is in \(G\) after multiplication by a torus element of suitable determinant. The deck group is thus exactly the swap, which commutes with the coefficient lifts. Multiplying a chosen lift by the swap does not alter its \(d\)-th power for even \(d\). In this power comparison the actual \(k\)-linear action of \(g^d\) for an arithmetic lift \(g\) is \emph{retained}: only the extra action on \(k_2\) differs from the original \(K\)-action. Hence the untwisted nonsplit ordered form over \(K\) descends to \(K^H\) precisely for odd \(d\). Its smallest field among subfields of \(K\) is \(K^{H_{\rm odd}}\), with \(H_{\rm odd}\) the maximal odd-order subgroup of \(D_\lambda\). This proves a descent obstruction for the actual form, not the nonexistence of some other model of the same geometric cover.

For completeness, the analogous test for \(X_T^{(\eta)}\) over \(K^H\) is the following. First \(\eta\) must be \(H\)-invariant since conjugating the twist conjugates its character, and the only possible change of an over-base isomorphism is the central swap. With invariance, choose \(g\in G_{K^H}\) mapping to a generator of \(H\), for instance use a splitting of the parameter arithmetic fundamental group by an interior rational base parameter. For odd \(d\) the comparison at \(g^d\) can always be adjusted by a swap. For even \(d\) the condition is \[
               \eta(g^d)=+1\quad\text{for the split type},\qquad
               \eta(g^d)=-1\quad\text{for the nonsplit type}.
\] Indeed the base semilinear action induces the correct conjugation action on the subgroup over \(K\), as does either deck modification. Extending it over the cyclic quotient then amounts to matching the \(d\)-th power to the twisted action at \(g^d\). The split coefficient action contributes no extra swap; the nonsplit coefficient lift contributes one when \(d\) is even. The test is independent of the chosen lift of \(g\) by invariance and evenness of \(d\). For \(\eta=\chi_r\), cyclicity of \(\mathbf Q(\zeta_r)/K^H\) of degree \(2d\) gives \(\eta(g^d)=-1\) whenever \(d\) is even. In particular this twist of the nonsplit ordered cover descends to \(K^{D_\lambda}\). This finer descent calculation is not needed for the finite twist reduction over \(K\).

\end{proof}

\subsection{The ordering Prym}

For the connected étale double cover \(p:X_T\to Y=X_{N(T)}\), let \(P_\lambda=(\ker p_*)^0\), using the connected component of the norm kernel. Then \(p_*p^*=[2]\) and \(p^*p_*=1+\iota\) on the Jacobians. The second identity shows that \(P_\lambda\) is the anti-invariant abelian subvariety and that \(\iota\) acts on it by \([-1]\). The addition map \((a,b)\mapsto p^*a+b\) gives a \(K\)-isogeny \[
        J(Y)\times P_\lambda\ \longrightarrow\ J(X_T),\qquad
        \dim P_\lambda=g(Y)-1 .
\] Its kernel is killed by \(2\), by taking norms and then restricting to the second component. Twisting leaves the invariant part unchanged and twists the anti-invariant part by its negation. The same maps with the twisted norm give \[
           J(X_T^{(\eta)})\ \sim_K\ J(Y)\times P_\lambda^{(\eta)} .
\] These are rational isogeny decompositions. They assert neither an integral direct product at \(2\) nor a product identity of principal polarizations. When a model descends with its ordering and quotient maps, the norm argument is valid over that field as well. The anti-invariant summand of \(p_*\mathcal O_{X_T}\) is a nontrivial \(K\)-defined line bundle of order two on \(Y\); the twist changes its square trivialization by the scalar square class, not its geometric line-bundle class. These are the usual étale Prym identities \cite{Prym}; in particular the \emph{ordering} Pryms are distinct constructions from the ramified Pryms of \(T\mapsto1-T\) in \cite[\S\S 5, 7, 21]{TiwariTMC}.

The anti-invariant compact part has the following representation-theoretic description. In the marked geometric regular cover, write \(H_T=T\cap G,\ H_N=N(T)\cap G\) and \(\varepsilon\) for the nontrivial character of \(H_N/H_T\). The ordered sheet module splits as \(\operatorname{Ind}_{H_N}^G1\oplus\operatorname{Ind}_{H_N}^G\varepsilon\). The first yields the normalizer compact part, and the second the anti-invariant compact part after taking cohomology on the regular cover. The compact-occurrence theorem \cite[Thm. 20.1]{TiwariTMC} applies within its stated bounds, and the integral detectors of \cite[Thm.~20.2 and Cor.~20.3]{TiwariTMC} act on their specified marked modules. A correspondence pulled up from the normalizer by norm and pullback acts through the invariant part and kills the ordering Prym. None of those detector theorems, or the present isogeny, determines Mordell--Weil rank or supplies a compact factor with a known finite Mordell--Weil image.

\subsection{Marked examples in degree two}\label{sec:examples}

\textbf{Level eleven.} Take the prime of \cite{TiwariTTV} \(\lambda=(11,\alpha-3)\), \(\alpha=(\sqrt5-1)/2\); its conjugate is a different marking. Here \(Q=11\equiv1\bmod5\). The projective geometric group is \(\mathrm{PSL}_2(\mathbf F_{11})\); arithmetic generic determinant constants are \(K'=K(\sqrt{-11})\). The line and pair actions of Section~\ref{sec:covers} and Section~\ref{sec:boundary} give the following without a coset enumeration.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1765}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2353}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1765}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1765}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2353}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Cover
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Degree over \(t\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Partition at each of \(0,1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Partition at \(\infty\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Genus
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(Y_B=X_0\) & 12 & \(11\,1\) & \(5^2 1^2\) & 3 \\
\(Y_s=X_s\) & 66 & \(11^6\) & \(5^{13}1\) & 21 \\
\(Y_{ns}=X_{ns}\) & 55 & \(11^5\) & \(5^{11}\) & 18 \\
\end{longtable}

For a three-point cover of degree \(D\), \(2g-2=D-\sum_b\#\text{cycles}_b\), which gives \(2g-2=4,40,34\) on these rows. The ordered split and nonsplit genera are \(41\) and \(35\), respectively, and their ordering Prym dimensions are \(20\) and \(17\). They are not the dimensions of the older Hecke Pryms. The split normalizer has one \(K\)-rational width-one point at infinity, with ordering character \(\chi_5\). The nonsplit normalizer has no width-one point there and no \(K\)-rational parabolic cusp. All cusp statements refer to the actual \(t\)-marking.

The unrestricted cutoff in Theorem~\ref{thm:characters} is strictly \(\ell>11\). At this level one can still use the 16-character list for a rational \(t\) integral at \(11\), or for a pole whose depth at \(11\) is divisible by five, by the local bound with \(e_v(t)=1\). Otherwise no such uniform confinement at \(11\) has been proved. The ordinary-place restrictions and the ordering construction do not require it.

\textbf{Level thirteen.} The prime of \(K\) above \(13\) is inert: \(13\not\equiv\pm1\bmod5\), but \(13^2\equiv-1\bmod5\). Hence \(k=\mathbf F_{169}\) and the generic arithmetic projective group is already \(\mathrm{PSL}_2(k)\). At every ordinary pole of depth prime to five there is no Borel sheet and no split-normalizer sheet, even when \(Nv\equiv+1\bmod5\). There is one nonsplit sheet, of local sign \(\chi_5(\operatorname{Frob}_v)\). This tests the field-of-coefficients obstruction rather than just the inversion test. The nonsplit sheet has two orders over \(k_2\) as in Section~\ref{sec:covers}. Its width-one point at infinity is rational over \(K\) and the ordering there is defined over \(M=\mathbf Q(\zeta_5)\). Both unordered curves and the split ordered curve descend over the marked parameter to \(\mathbf Q\); the actual nonsplit ordered \(K\)-form does not, since \(f=2\). Its \(\chi_5\)-twist does descend to \(\mathbf Q\) by Theorem~\ref{thm:descent}. As a check, \(M/\mathbf Q\) is cyclic of degree four, so the degree-two ordering fibre \(M/K\) at the rational width-one normalizer branch cannot be the base change of a quadratic fibre over \(\mathbf Q\). The twist neutralizes that fibre.

\textbf{Character labels and the smooth CM control.} In the 16-element list take generators \(-1,\varphi,2,\sqrt5\), where \(\varphi=(1+\sqrt5)/2\). The class for \(K(i)/K\) is \(-1\); the class for \(\chi_5\) is \[
 (\zeta_5-\zeta_5^{-1})^2=-\sqrt5\,\varphi .
\] The level-eleven determinant field \(K'\) should not be confused with either. At \(t=1/2\), \(H:(x,y)\mapsto(-x,iy)\) gives an endomorphism commuting with the RM action. Indeed it lifts at \(2-4t=0\) to \((u,z)\mapsto(-u,i(-1)^{g+1}z)\), commuting with the rotation and inversion in Section~\ref{sec:rm}. Its square is \([-1]\) and its two eigenvalues on each rank-two RM factor are \(+i,-i\) after scalar extension (the characteristic polynomial is \(X^2+1\) on the rank-two Betti module over the real field \(K\), where that polynomial is irreducible, and the roots remain distinct modulo odd \(\ell\)). Galois sends \(H\) to \(H\) or \(-H\) according to \(\chi_{-1}\). Thus the ordered eigenspaces give exactly the character of \(K(i)/K\); the unordered point is nonsplit at \(11\), split at \(13\), and lifts over \(K\) on the corresponding \(\chi_{-1}\)-twist. This is a known smooth extra-endomorphism specialization, not an identification of its full CM algebra with that of the elliptic boundary or with the exponent-five residual CM alternative in Section~\ref{sec:fermatapps}.

\textbf{Local exclusions on the locus not covered by the transvection criterion.} Take \(t=3^\ell/(3^\ell+1)\), so \(B=1\), and the prime \(v\mid3\) of \(K\), with \(Nv=9\). The only ordinary parabolic divisor is \(3\) with depth \(\ell\); the transvection test does not apply. For \(\ell=13\) a nonsplit-normalizer structure is ruled out by \(9\not\equiv\pm1\bmod13\), even though its type is compatible with the poles and the character \(\chi_5\) meets every pole sign. For \(\ell=11\), the \(\chi_5\) split sector is now excluded by its negative sign at \(v\) and \(9\not\equiv-1\bmod11\). Here \(t\) is integral at \(11\), so the refined coefficient-place bound applies. A split normalizer in a sector with positive sign at \(v\) must specialize to the unique mixed cusp of \(Y_s\) above \(0\), since \(9\not\equiv\pm1\bmod11\). This is an actual rational cusp in characteristic zero, giving a specified target for a local argument. These are exclusions of the named cover or sector for the indicated parameter, not a computation of its full residual image.

\subsection{Linear refinements of Borel levels}\label{sec:generators}
Use the finite étale marked torsion sheaf \(\mathscr V_\lambda\) of the actual pencil over \(U_K\) and the tautological line \(\mathscr L\) over its Borel cover. The \textbf{subline-generator} cover marks a nonzero vector of \(\mathscr L\); the \textbf{quotient-generator} cover marks a nonzero vector of \(\mathscr V_\lambda/\mathscr L\). For a Borel point \(P\) their fibres are \(k_\lambda^\times\)-torsors with the respective diagonal characters; geometrically they have the same structure after trivializing the determinant, but arithmetically the quotient has the cyclotomic factor in \(\mathscr V_\lambda/\mathscr L\simeq\mathscr L^\vee(1)\). A scalar twist multiplies both characters. It does not affect the projective line. Normalizing the marked compactification defines their compact covers. One can also take fibre products across the markings over \(U_K\).

For a \textbf{fixed} square class of \(C\) and \(d\) as in \eqref{eq:quadratic-sector}, use the scalar character \(\kappa=\epsilon_C\chi_r\epsilon_d\). On the quadratic locus membership in the corresponding small-character sector gives a \(K\)-rational generator in one of the two orientations after this twist. Equivalently, use the rational twist by \(Cd\) and work over \(M\); a generator in the quotient yields a point on the indicated isogenous variety, not necessarily on the original Jacobian. On the general locus use orbits of generators under \(\mu_r(k_\lambda)\) after the correction; a generator orbit is rational exactly when the relevant character has image in that subgroup. The indexing of \(\vartheta\) is finite, but \(\epsilon_C\) still varies with \(t\); these are not a fixed list of scalar twists of the uncorrected pencil as \(C\) varies. One may instead quotient generators by \(\{\pm1\}\) on the quadratic locus (by \(\mu_{2r}(k_\lambda)\) in general) to obtain a refinement insensitive to the varying sign. A moduli interpretation involving actual vectors, signed vectors or an isogeny must keep these distinctions. The marked projective unipotent levels in the geometric manuscript do not by themselves specify the linear torsion sheaf or its scalar twists.

\textbf{Frobenius sign.} Suppose \(q\mid AB\) is ordinary. Let \(i=1\) for \(q\mid A\) and \(i=0\) for \(q\mid B\), and set \begin{equation}\label{eq:generator-sign}
 s_v=\frac{\kappa(\operatorname{Frob}_v)}{u_v}=
 \epsilon_{(-1)^iCd}(\operatorname{Frob}_v)
 =\left(\frac{(-1)^i Cd}{q}\right)^{f_q}.
\end{equation} The Legendre symbol is on a rational unit class: \(C\) is coprime to \(q\) and \(d\) is supported on \(2r\). In the quadratic case \(\xi_\lambda=\kappa\). By Lemma~\ref{lem:toric-sign}, either \(s_v=+1\) or \(Q_v\equiv s_v\bmod\ell\). In particular a negative sign requires \(Q_v\equiv-1\bmod\ell\). For \(r=5\) and \(q\) split in \(K\), this gives the tests away from \(q\equiv-1\bmod\ell\): \begin{equation}\label{eq:legendre-tests}
q\mid A:\quad \left(\frac{-Cd}{q}\right)=1,\qquad
q\mid B:\quad \left(\frac{Cd}{q}\right)=1.
\end{equation} At an inert \(q\) the signs in \eqref{eq:generator-sign} are automatically positive. On unrestricted denominators the analogous necessary statement is: either the small character takes the weight-zero value \(u_v\) (so \(s_v=1\) and \(\rho_\lambda(\operatorname{Frob}_v)=1\)), or it takes the weight-two value \(u_vQ_v\) (so \(s_v\equiv Q_v^r\bmod\ell\) and \(\rho_\lambda(\operatorname{Frob}_v)=s_vQ_v\) in \(k_\lambda\)). Thus a negative sign there requires \(\ell\mid Q_v^r+1\). The sign alone need not identify the order-\(r\) character.

\textbf{Exact orientation and depth alternatives on the quadratic locus.} Here \(H\) is the chosen stable line on an actual Borel fibre, and \(T\) is the toric subline in the local representation. Equalities involving \(Q_v\) are in \(k_\lambda\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Local situation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Small factor on \(H\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Small factor on \(V_\lambda/H\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\ell\nmid m\); necessarily \(H=T\) & Requires \(s_v=Q_v\) & Requires \(s_v=1\) \\
\(\ell\mid m\), \(H=T\) & Requires \(s_v=Q_v\) & Requires \(s_v=1\) \\
\(\ell\mid m\), \(Q_v\ne1\), \(H\ne T\) (the other Frobenius eigenline locally) & Requires \(s_v=1\) & Requires \(s_v=Q_v\) \\
\(\ell\mid m\), \(Q_v=1\), any Frobenius-stable \(H\) & Requires \(s_v=1\) & Requires \(s_v=1\) \\
\end{longtable}

The first row follows from the unique invariant line of a nonzero transvection. In the next two rows inertia is trivial; when \(Q_v\ne1\) there are two distinct local eigenlines, one of which is toric. Passing to the quotient interchanges the two Frobenius values as indicated. If \(Q_v=1\) there may still be only one Frobenius-stable line (nontrivial unipotent Frobenius); the table does not assert scalarity. These are exact criteria for the specified \emph{local generator on an available line}, not guarantees of a global line. In particular when \eqref{eq:legendre-tests} fails, the only alternative is \(q\equiv-1\bmod\ell\): at primitive depth the small factor must then be on \(T\), and at depth divisible by \(\ell\) it can also be on the quotient by the other local eigenline. When \(s_v=1\) and \(Q_v\ne1\), a primitive parabolic place allows the quotient orientation only. The orientation transports with conjugate Borel points; Theorem~\ref{thm:module} makes a single choice for all markings. If the global representation is split, choosing the other stable line at a mark describes the small factor on the quotient rather than on the subline.

\textbf{Boundary interpretation.} Section~\ref{sec:models} gives the actual tame integral charts: the canonical parabolic cusp \(T\) has width one, the other cusp orbits width \(\ell\). On the linear torsion sheaf horizontal unipotent inertia acts trivially on both grades at \(T\), so both generator refinements are unramified over that cusp. The characters over \(K\) on their cusp generators are respectively \(\nu_i\bar\chi_\ell\) and \(\nu_i\), where \(\nu_i=\chi_r\chi_{-1}^{\,i}\); the graph and its branch action giving Lemma~\ref{lem:toric-sign} work also over the horizontal disc, and the toric grade has the Tate twist. This explains the sign condition at the width-one cusp in its ordinary integral model. At the other cusps geometric inertia is free on the lines in each orbit, so the refinements add no \emph{horizontal} ramification there either. A Frobenius-fixed affine orbit permits composing Frobenius by an inertia element to fix a representative line. It projects nontrivially to the toric lattice quotient, so the multiplier on that line is \(u_v\), and the complementary multiplier is \(u_vQ_v\) by determinant. The root-and-purity argument of Section~\ref{sec:models} applies to these generator schemes at the parabolics: the torsion sheaf extends on the smooth punctured integral disc, the horizontal order is \(\ell\) prime to \(q\), and the twist at the chosen parabolic specialization is unramified. The width-\(\ell\) disc also requires the actual root condition for its unit parameter, not just divisibility of the depth; this does not change the local linear calculation on a given fibre. For \(Q_v\equiv-1\bmod\ell\) and \(\ell\mid m\) the other eigenline of the actual specialized Frobenius already provides a local point. No extra possible reduction is claimed when \(Q_v=1\).

At an ordinary pole with \(r\nmid v_q(C)\) the parity correction gives projective and linear rotation inertia of order \(r\). The only possible Borel sheets are its two eigenlines, which must be coefficient-rational and not interchanged by Frobenius (requiring \(|k_\lambda|\equiv Q_v\equiv1\bmod r\), by Section~\ref{sec:local}). The corrected inertia on either eigenline and its quotient is primitive of order \(r\); a vector cannot be fixed before killing it, though a \(\mu_r(k_\lambda)\)-orbit can be. When \(r\mid v_q(C)\) use the good model of Theorem~\ref{thm:module} over \(K_v\): the residual representation of the corrected model is unramified, and the generator condition concerns its actual Frobenius eigenvalues, not merely the projective cusp width. The original uncorrected linear cover at a pole can also see the scalar sign. None of these boundary statements concerns the coefficient place itself.

\emph{Compatibility at finitely many ordinary places.} At primitive depth and for fixed \(C,d\), \(s_v=-1\) really obstructs the quotient generator, even when the projective Borel cusp poses no obstruction. But no finite collection of ordinary tests of this kind eliminates a sector on the free denominator-power parameter locus. To see this construct one rational parameter satisfying all the local quotient tests simultaneously: for any finite set of ordinary rational primes fix \(d\) in \eqref{eq:quadratic-sector}, choose a positive integer \(c\equiv d\bmod q\) for each such \(q\), and let \(C=c^r\), \(B=\prod_q q^{m_q}\) with positive prescribed depths \(m_q\). Take \(A=C-B\), choosing \(c\) large enough that \(A\ne0\). This is in lowest terms; every selected place is at \(1\), and \(Cd\) reduces to a square there. The toric line gives the local Borel sheet at every marking; after the common twist its lattice quotient has trivial Frobenius and inertia, so there is a genuine local generator. One may in particular choose all depths primitive. This is an existence statement about \textbf{local} lifts at finitely many places for a freely varying rational parameter. It gives neither a global point of a refined cover nor a Fermat solution.

\subsection{The marked Borel quotient at level eleven}\label{sec:belyi}
For $r=5$ the genus-three Borel curve at $\lambda=(11,\alpha-3)$, $\alpha=(\sqrt5-1)/2$, has an involution over $s=4t(1-t)$. The quotient has passport $(11\,1;2^6;5^2 1^2)$ and genus one. Its projective monodromy on the $t$-line is generated by $\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ and $\left(\begin{smallmatrix}1&0\\6&1\end{smallmatrix}\right)$. The determinant enlargement is $\mathrm{PGL}_2(\mathbf F_{11})$ over $K$. Jaswal \cite[Propositions 7.4, 7.7]{Jaswal11} gives the explicit marked quotient; we record the comparison with the conjugate model to keep track of the coefficient prime. In the temporary origin at the width-eleven cusp the equation is
\[
 E_{\mathrm{Bor}}:Y^2-(14+4\alpha)XY+(-9+14\alpha)Y=X^3-(47+32\alpha)X^2.
\]
Put $\varphi=1+\alpha$, and let $\sigma$ denote conjugation of $K$. Jaswal's model $E_J:y^2+y=x^3-\varphi x^2+(2-\varphi)x+\varphi$ corresponds to the other marking. The substitution
\[
 H(x,y)=(x-2+3\alpha,\ y+(7+2\alpha)x-3+4\alpha)
\]
is a $K$-isomorphism $E_J^\sigma\simeq E_{\mathrm{Bor}}$. The discriminant is $-1331$, and the conductor of $E_{\mathrm{Bor}}$ is $\lambda(\lambda^\sigma)^2$. The width-one cusp is $O=(47+32\alpha,795+494\alpha)$ in this origin. For the explicit map and the verification of equality over the marked parameter, see Appendix~\ref{app:mark}.
\begin{corollary}[Irreducibility at level eleven]\label{cor:level11}
At both coefficient primes above 11, the residual representation restricted to $G_{M_5}$ is irreducible over $\mathbf F_{11}$ for every $t\in U(\mathbf Q)$. If at some ordinary prime the parabolic depth is prime to 11, the residual image over $K$ is $\operatorname{GL}_2(\mathbf F_{11})$.
\end{corollary}
\begin{proof}
The rational values of the Belyi function on the elliptic quotient are exactly \(0\) over \(K\) and \(0,\infty\) over \(M_5=\mathbf Q(\zeta_5)\), by \cite[Propositions 7.9--7.10]{Jaswal11}. The two additional \(M_5\)-points giving rational values lie over \(\infty\). A Borel point above a smooth rational \(t\) would give \(s=4t(1-t)\), which is finite and nonzero. The same result holds for the conjugate marked quotient. The primitive parabolic transvection excludes Cartan normalizers and the exceptional groups; there is no proper subfield of $\mathbf F_{11}$. The special-linear containment and determinant argument of Section~\ref{sec:images} gives maximality.\end{proof}
This includes the integers $t\equiv3\pmod9$. For parameters satisfying the two-place criterion of Theorem~\ref{thm:two}, the specialized line, split-pair and nonsplit-pair fibres at level eleven are fields of degrees $12,66,55$, respectively, by transitivity of the projective action. The preceding irreducibility over $M_5$ also excludes split-normalizer structures whose ordering character is trivial or $\chi_5$, not arbitrary quadratic twists. The difference of the width-one and width-eleven cusps is nontorsion: it is eight times a generator of the torsion-free rank-one group by \cite[Proposition 7.8]{Jaswal11}. Hence reduction injectivity on its full Mordell--Weil group cannot yield a rational-point theorem. This example illustrates the need for arithmetic control beyond the cusp lattice.

\section{Joint residual images and endomorphism arithmetic}\label{id:sec:images}

We return to the full progression $\mathcal B$ to ask how independently the same systems vary at split auxiliary coefficient primes. The elliptic evaluation, the two cyclic quotients and the two axis quotients give the product
\[
 \mathcal A_b=E_{h_b}\times D_{1,b}\times D_{3,b}\times A_{u,b}\times A_{v,b},\qquad b\in\mathcal B.
\]
Give each factor the raw descent and the lattice of Sections~\ref{id:sec:integral} and \ref{id:sec:axes}. As the coefficient grid in Section~\ref{id:sec:axes} shows, at a split auxiliary prime the elliptic factor gives one rank-two constituent and each of four RM surfaces gives two, for a total of nine. All have the same cyclotomic determinant.

At coefficient eleven, the Frobenius table supplies individual irreducibility tests and separates the projective representations. The tame collision at the place over 3 provides a transvection on each constituent. These inputs give the joint image at eleven, the endomorphism ring over $K$ and the geometric ring by descent through the three-torsion field. The semisimplicity and endomorphism comparison gives eventual maximality for each fixed fibre, while local character constraints at fixed places give explicit uniform bounds on $\mathcal B$. We use $L_{5,b}$, the finite Galois field over $K$ cut out jointly by the two marked first-order representations of Theorem~\ref{id:thm:plane}, to ask how much of the joint image persists after adjoining the first-order torsion.

\begin{theorem}\label{id:thm:joint}

For every $b\in\mathcal B$ each of the nine representations at eleven has image $\GL_2(\F_{11})$. Their simultaneous image over $K$ is
\begin{equation}\label{id:eq:joint}
 \mathcal G(11)=\{(g_i)\in\GL_2(\F_{11})^9:\det g_1=\cdots=\det g_9\}.
\end{equation}
Over $K(\mu_{11})$ and over $L_{5,b}(\mu_{11})$ the simultaneous image is $\SL_2(\F_{11})^9$. In particular the joint eleven-torsion field intersects $L_{5,b}(\mu_{11})$ exactly in $K(\mu_{11})$.

\end{theorem}

\subsection{A common tame transvection}

For any auxiliary prime \(\ell\nmid 2\cdot3\cdot5\), work directly over \(\mathbf Z_\ell\). Double-cover projectors and the old projector \(\nu/5\) are integral. On the cyclic signed spine all \(-1-Z^a\) are units, so saturated pushforwards, old transfers and primitive reflection factors compute the actual connected lattices. After splitting the RM algebra, each reciprocal pair on signed periods has multiplicity one, as is seen before reflection from the five differences of opposite labels forming the regular module. This argument also works after an unramified coefficient extension containing the rotations and descends to the two real embeddings. At 3 the outer/inner exponents are \((-1,3),(1,5),(1,1),(3,7)\). Their normalizations are rational with ten seam edges of thickness one; the exponent-five side splits as in the endpoint calculation. In each case the signed quotient has valuation metric \((4,2,2)\), old vectors \((1,2,2),(1,1,1)\) and quotient period map \(2I_2\). Thus in the toric Tate sequence tame inertia has nonzero rank-one nilpotent on \emph{each} rank-two component mod \(\ell\). The elliptic factor has the primitive length two from the collision of two marked roots. A generator of tame \(\ell\)-inertia gives transvections simultaneously. The statement is made at residue characteristic three and at coefficient \(\ell\ne3\).

\subsection{Individual irreducibility at eleven}

Reduce the exact compatible traces of Section~\ref{id:sec:plane} at the two ordered coefficient embeddings $\delta_Z=1,5\bmod 11$. We obtain the following signatures, with an irreducibility witness for every constituent. A discriminant at a good place is $a_{\mathfrak p}^2-4p$ modulo 11. All discriminants in the witness column are nonsquares in $\F_{11}$.
\begin{center}
\small
\begin{tabular}{@{}lcccl@{}}\toprule
System & $29$ & $61$ & $19$ & Base prime and discriminant\\\midrule
$E$ &3&9&5&$29,\ 8$\\
$D_1@1$&9&9&9&$61,\ 7$\\
$D_1@5$&0&9&3&$61,\ 7$\\
$D_3@1$&9&5&1&$19,\ 2$\\
$D_3@5$&3&1&5&$29,\ 8$\\
$u@1$&3&1&4&$29,\ 8$\\
$u@5$&3&5&1&$29,\ 8$\\
$v@1$&1&3&9&$29,\ 6$\\
$v@5$&4&3&3&conjugate $29,\ 6$\\\bottomrule
\end{tabular}
\end{center}
The columns headed $29,61,19$ give squared traces at the specified base places of Section~\ref{id:sec:plane}, not absolute values of traces. The last witness uses the conjugate base place above 29, where $\sqrt5=11\bmod29$. The same character sum gives squared trace $1$ for $v@5$ there, hence discriminant $6$. This extra test is necessary if using only these finite certificates rather than a separate global stable-line classification. For clarity, the $v$-axis labels in this table refer to the ordered cyclic generator; switching to the TTV generator exchanges its two rows. All 36 unordered pairs of rows differ in at least one of the three columns.

A nonsquare discriminant excludes an invariant line over the prime field. An irreducible subgroup containing a transvection contains a conjugate with a distinct fixed line. In the basis of these two lines powers of the two elements give all elementary upper and lower matrices, hence \(\mathrm{SL}_2(\mathbf F_\ell)\). Self-adjoint RM and the polarization give determinant \(\bar\chi_\ell\) on both components. The unique quadratic field in \(\mathbf Q(\mu_\ell)\) has discriminant supported at \(\ell\); for odd \(\ell\ne5\) it differs from \(K\). The determinant is surjective. This proves every individual \(\mathrm{GL}_2(\mathbf F_{11})\) assertion, independently of the TMC stable-line theorem.

\subsection{From individual images to the product}

Let \(\Gamma=G_K\), \(N=\ker\bar\chi_\ell\) and \(S=\mathrm{PSL}_2(\mathbf F_\ell)\) for \(\ell\ge5\). Individual fullness gives projection of \(N\) onto every \(\mathrm{SL}_2\). A proper subdirect projection to \(S^2\) is a graph by simplicity and Goursat. Automorphisms of \(S\) over a prime field are effected by \(\mathrm{PGL}_2\), including the diagonal outer automorphism. Conjugate to make the pair agree on \(N\). Since \(N\) is normal, the two projective matrices at \emph{every} \(g\in\Gamma\) induce the same conjugation on \(S\). Its centralizer in \(\mathrm{PGL}_2\) is trivial: a projectively commuting matrix commutes linearly with opposite unipotents since their nonzero trace fixes the scalar. Hence the pair agrees on \(\Gamma\) and would have equal \(\operatorname{tr}^2/\det\) there. The table separates all 36 pairs at eleven using the common determinant at each test place. The same argument applies whenever the compatible trace squares separate the pairs at a different prime. A proper subdirect subgroup of \(S^{m+1}\) projecting onto \(S^m\) entails a surjection \(S^m\to S\) through one coordinate, as the images of the factors are commuting normal subgroups. Induction gives the full projective product. For the actual image \(H\) of \(N\) on \(m\) marked factors and \(U=\mathrm{SL}_2(\mathbf F_\ell)^m\) (with \(m=9\) at eleven), \(HZ(U)=U\). Perfectness gives \(U=[U,U]=[H,H]\subset H\). Cyclotomic surjectivity fills every common-determinant coset.

Finally \([L_{5,b}:K]\) has prime divisors only \(2,3,5\), since \(\mathrm{GL}_2(\mathbf F_5)\) has order 480 and each dual-number reduction kernel is a 5-group. The intersection of the joint \(\ell\)-field with \(L_{5,b}(\mu_\ell)\) over \(K(\mu_\ell)\) is Galois. Its group is a quotient of \(U\) of order prime to \(\ell\) when \(\ell>5\). Elementary matrices of order \(\ell\) generate \(U\), so this quotient is trivial. This proves Theorem~\ref{id:thm:joint}; the field-intersection argument also applies at larger primes.

\begin{corollary}\label{id:cor:cheb}

For each fibre $b\in\mathcal B$, any nine determinant-one conjugacy classes at eleven can be prescribed simultaneously at auxiliary Frobenius elements of primes of $K$ splitting completely in $L_{5,b}(\mu_{11})$.

\end{corollary}

\begin{proof}
By Theorem~\ref{id:thm:joint} and Galois disjointness over the common cyclotomic base, the composite Galois group has elements that are trivial on $L_{5,b}(\mu_{11})$ and arbitrary on the nine special-linear coordinates. Apply the Chebotarev density theorem to such an element. For an unframed Frobenius, the individual classes are $\mathrm{GL}_2(\mathbf F_{11})$-conjugacy classes of determinant-one matrices; the joint class is taken in the full equal-determinant group. A choice of prolongation realizes the prescribed determinant-one representatives. This yields infinitely many unramified primes. No determination of the mod-five global Selmer group is used.
\end{proof}

\subsection{Endomorphisms over the real field}

\begin{theorem}\label{id:thm:end}

For every $b\in\mathcal B$ the endomorphism ring of the marked product over $K$ is
\begin{equation}\label{id:eq:end}
 \End_K(\mathcal A_b)=\Z\times\cO_K^4,\qquad
 \End_K^0(\mathcal A_b)=\Q\times K^4 .
\end{equation}
In particular the five product factors have no nonzero cross-homomorphisms over $K$.

\end{theorem}

\begin{proof}

The nine natural modules for the independent factors of \(\mathrm{SL}_2(\mathbf F_{11})^9\) are absolutely irreducible and mutually nonisomorphic, with commuting algebra \(\mathbf F_{11}^9\). A \(K\)-endomorphism annihilating \(\mathcal A_b[11]\) factors over \(K\) through the quotient by that finite subgroup scheme, which is \([11]:\mathcal A_b\to \mathcal A_b\). Hence \(\operatorname{End}_K(\mathcal A_b)/11\) injects into this commuting algebra. The finite free abelian group of endomorphisms has rank at most nine. The product projections and four commuting RM fields already provide dimension \(1+4\cdot2=9\) over \(\mathbf Q\), proving the equality and the vanishing of all cross-Hom spaces over \(K\).

For the order, the symmetric rotation is integral: on a reflection double quotient with map \(q\), the correspondence \(q_* Z q^*\) acts upstairs on invariants by \(Z+Z^{-1}\). It preserves the connected elliptic image (rotation acts trivially on the old part) and the even part where present (it commutes with sign), so induces an actual endomorphism of the quotient. The conjugate representative \(Z^{-1}\) gives the same correspondence. It is defined over \(K\); a quadratic scalar twist commutes with it. On the intermediate quotient by \(\epsilon\iota\) the rotation itself descends, so the same construction applies on the axes. Replacing \(Z\) by \(Z^2\) gives the other primitive real generator where the marking requires it. Each generator has polynomial \(s^2+s-1\) and generates \(\mathcal O_K\). Along with the honest product projections this contains \(\mathbf Z\times\mathcal O_K^4\), the maximal order of the rational algebra. Endomorphisms are integral over \(\mathbf Z\) (act by multiplication on their finite free endomorphism ring); hence this is the entire order over \(K\). The rational assertion alone would suffice after discarding a finite order index. At split \(\ell\ne5\) the order has nine primitive factors; the rank of the corresponding actual torsion components is two by comparison with rational Tate modules and integral idempotents.

\end{proof}

\subsection{Varying split auxiliary primes}

\begin{corollary}\label{id:cor:large}

For each fixed $b\in\mathcal B$ there exists $B_b$ such that for every rational prime $\ell>B_b$ splitting in $K$, the nine constituents of $\mathcal A_b[\ell]$ have simultaneous image $\mathcal G(\ell)$ over $K$ and $\SL_2(\F_\ell)^9$ over both $K(\mu_\ell)$ and $L_{5,b}(\mu_\ell)$. The bound is allowed to depend on the individual fibre.

\end{corollary}

\begin{proof}

Apply the mod-\(\ell\) semisimplicity and endomorphism theorem to the \emph{whole} nine-dimensional abelian variety over \(K\). For all sufficiently large \(\ell\) depending on \(\mathcal A_b/K\), \(\mathcal A_b[\ell]\) is semisimple and its commutant is \(\operatorname{End}_K(\mathcal A_b)\otimes\mathbf F_\ell\). For split \(\ell\) this equals \(\mathbf F_\ell^9\). If one of the nine summands were reducible, semisimplicity would give a nonscalar projection in its one-dimensional corner. Thus each is irreducible and the transvections above give full individual images. The theorem used here is stated explicitly with both conclusions in Zywina, Theorem 2.4, citing Masser--Wüstholz, §1, Corollaries 1 and 2. \cite[Theorem 2.4]{Zyw}; \cite{MW}

To exclude projective identifications for varying \(\ell\), choose for each pair the first of \(29,61,19\) where the table distinguishes it. The corresponding \emph{exact} trace-square difference belongs to \(\mathcal O_K\) and is nonzero. Its norm is a nonzero integer. These are compatible traces: the signed fixed-point sums of Section~\ref{id:sec:plane} use geometric fixed-point numbers for \(Z^iF_*\) and \(\epsilon Z^iF_*\), independent of the coefficient prime by the smooth proper trace formula. Taking the signed projector and Fourier inversion in the cyclic deck group gives the ordered traces in every prime-to-\(10p\) realization. Inversion puts it in the real coefficient field with the ordered convention of the table. The actual quotient maps commute with these projectors and all twist signs have been included in the raw cover. This proves compatibility also for a split \(\ell\) at which the individual rotations require extending coefficients. The computation mod \(p\) and the two Weil bounds recovered these algebraic integers exactly. On the entire progression the marked special fibres at the test places agree.

The union of prime factors of the 36 first-witness norms is \(\{2,3,5,7,11,19,29,31\}\). Exclude these and the test characteristics when using this common sufficient separation test. Including 11 in this sufficient exclusion is consistent with its separate ordered proof: a norm also sees the opposite coefficient place. Outside the finite set every pair remains separated under either common choice of coefficient embedding. The group proof and field-intersection argument of Theorem~\ref{id:thm:joint} give the assertions. The semisimplicity bound in this proof is fibre-dependent, in particular through the height of the variety. Theorem~\ref{thm:uniform-product} gives uniform bounds on $\mathcal B$ by a separate argument. This argument computes endomorphisms over the named base \(K\) and makes no assumption about their field of geometric definition.

\end{proof}

\subsection{Explicit uniform bounds on the split progression}\label{sec:uniform-product}

A reducible constituent would give a character whose $120$th power has bounded exponents at the two base places over $\ell$. The toric place above $3$ supplies the first constraint on these exponents. The good places above $19,29,61$ test them against the same marked Frobenius polynomials throughout $\mathcal B$. The resulting finite test, together with the remaining irreducibility checks, excludes stable lines in the stated ranges. The transvections and separation by traces then give the joint image.

\begin{theorem}[Uniform joint residual images]\label{thm:uniform-product}
Let $b>0$, $b\equiv2\pmod{302499}$, with the five factors, raw markings and first-order field $L_{5,b}$ of Theorem~\ref{id:thm:joint}. For each rational prime $\ell$ splitting in $K=\Q(\sqrt5)$, the four marked constituents of $A_{u,b}\times A_{v,b}$ have joint image
\[
 \{(g_i)\in\GL_2(\F_\ell)^4:\det g_1=\cdots=\det g_4\}
\]
if $\ell>61$. All nine marked constituents of $\mathcal A_b$ have the corresponding full equal-determinant image with nine factors if $\ell>241$. Over either $K(\mu_\ell)$ or $L_{5,b}(\mu_\ell)$ the images are the full special-linear products with respectively four or nine factors. The bounds are sufficient and independent of $b$.
\end{theorem}

\begin{proof}
The local associated-character results of \cite[Corollary 4.7, Lemma 4.11 and Theorem 7.2, arXiv v4]{LV} give the following constraint for a one-dimensional subquotient $\psi$ of the torsion of an abelian variety of dimension $g=1$ or $2$. The power $\psi^{c_g}$ is unramified away from $\ell$, where $c_1=12$ and $c_2=120$. At $\ell\nmid c_g\Delta_K$ its action on units at a base place above the coefficient characteristic $\ell$ is the reduction of a negative algebraic character of degree at most $c_g$. In the split case the two completions of $K$ are $\Q_\ell$. Thus, for the common power 120, the two unit characters are of the form $x\mapsto x^{-i}$ and $x\mapsto x^{-j}$ with $0\le i,j\le120$. The even power also kills the infinite-place signs. This input is local, applying to the individual abelian varieties without a global exceptional set, a uniform isogeny bound, or GRH.

Suppose a marked factor at a split $\ell>61$ is reducible. At the place above 3 the primitive toric calculation in Section~\ref{id:sec:images} gives eigenvalues $u,9u$ with $u=\pm1$ on the two graded pieces. In the raw surface calculation Frobenius of cardinality nine fixes the seam inversion orbits and the sides. For the elliptic factor the sign comes from the rank-one torus. We choose as $\psi$ the diagonal character with weight-zero eigenvalue at this place, whether it occurs on a stable line or a quotient. In particular $\psi^{120}(\Frob_{(3)})=1$.

Fix one residue embedding into $\F_\ell$; conjugation of $K$ exchanges the two exponents. For a totally positive generator $\alpha$ of a prime ideal $\mathfrak p\nmid\ell$, the product formula in class field theory gives
\begin{equation}\label{eq:uniform-character}
 \psi^{120}(\Frob_{\mathfrak p})\equiv\alpha^i\bar\alpha^j\pmod\lambda.
\end{equation}
Here the uniformizer gives the arithmetic Frobenius factor, while the two unit contributions at $\ell$ give the negative powers; other units and the infinite places contribute trivially. Frobenius of the unramified power is well defined also at the toric place. The positive generator $3$ therefore gives $\ell\mid 3^{i+j}-1$, where divisibility by zero is allowed.

At the fixed good places of norms $p=19,29,61$ let $a_p$ be the algebraic-integer trace on the relevant raw factor from Section~\ref{id:sec:plane}. Write $\phi=(1+\sqrt5)/2$, so $\delta=\phi-3$. Totally positive generators of the marked base ideals are as follows:
\[
\begin{array}{c|ccc}
p&19&29&61\\\hline
\sqrt5\bmod p&10&18&26\\
\alpha_p&4+\phi&5+\phi&7+4\phi
\end{array}
\]
Their norms are $p$ and they vanish at the indicated primes. Define $s_0=2$, $s_1=a_p$ and $s_n=a_ps_{n-1}-ps_{n-2}$. The polynomial for the 120th powers of the eigenvalues is
\[
 F_p(X)=X^2-s_{120}X+p^{120}.
\]
For $x=\alpha_p^i\bar\alpha_p^j$, the congruence \eqref{eq:uniform-character} implies that $\ell$ divides
\[
 B_p(i,j)=\big|N_{K/\Q}(F_p(x))N_{K/\Q}(\overline{F_p}(x))\big|.
\]
The two norms deliberately allow either coefficient embedding independently at each test place. The necessary divisor for the putative character is
\begin{equation}\label{eq:uniform-gcd}
 \gcd(3^{i+j}-1,B_{19}(i,j),B_{29}(i,j),B_{61}(i,j)).
\end{equation}
It is symmetric in $i,j$ by conjugation. The exact integer computation in Appendix~\ref{app:uniform} enumerates all $121\cdot122/2=7381$ pairs $0\le j\le i\le120$ for each of the five varieties, including $(0,0)$. Each divisor is nonzero. The prime supports of the least common multiples are
\begin{center}
\begin{tabular}{@{}ll@{}}\toprule
Variety&Necessary prime support\\\midrule
$E_h$&$2,3,5,11,19,61,241$\\
$D_1$&$2,3,5,11,19,29,61,89$\\
$D_3$&$2,3,5,11,19,29,41,241$\\
$A_u$&$2,3,5,11,19,29,41,61,109,241$\\
$A_v$&$2,3,5,11,19,29,31,61,101$\\\bottomrule
\end{tabular}
\end{center}
All nine factors are therefore irreducible for split $\ell>241$. For the four axis factors the only remaining candidates above 61 are $109,241$ on the first axis and $101$ on the second. At the marked place over 19 their discriminants are
\[
\begin{array}{c|rrr}
& A_u&A_u&A_v\\\hline
\ell&109&241&101\\
\delta\bmod\ell&96&49&76\\
a_{19}^2-4\cdot19\bmod\ell&32&197&42
\end{array}
\]
and each is a nonsquare. Rationality of the literal minus parameters transports the irreducibility conclusion to the conjugate coefficient marking (equivalently use the conjugate base place); the scalar characters in Theorem~\ref{thm:reflection-general} do not change reducibility. The supports are outputs of a necessary test, not a classification of exceptional primes.

The primitive transvection at 3, proved on each actual auxiliary Tate lattice in Section~\ref{id:sec:images}, and irreducibility now imply special-linear containment by the two-root-group argument there. The cyclotomic determinant is onto. For joint independence, take the signed norms of differences of squares of the exact traces. For the four axes the six pairwise triples at $29,61,19$ are displayed below, with a star denoting the conjugate ordered embedding.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}\toprule
Pair&29&61&19&gcd\\\midrule
$u,u^*$&0&$-5120$&$-405$&5\\
$u,v$&405&$-1280$&$-155$&5\\
$u,v^*$&405&$-1280$&25&5\\
$u^*,v$&405&$-1280$&25&5\\
$u^*,v^*$&405&$-1280$&$-155$&5\\
$v,v^*$&$-405$&0&$-80$&5\\\bottomrule
\end{tabular}
\end{center}
For all 36 pairs of the nine constituents the prime support of the least common multiple of the corresponding gcds is $\{2,5,11,19\}$. Thus in the stated ranges each pair has a distinguishing trace-square at a good prime different from the coefficient prime. This single characteristic-zero table works for every permitted $b$ and $\ell$ in those ranges. The product argument in the proof of Theorem~\ref{id:thm:joint} applies with four or nine marked factors: the trace-square witnesses exclude every projective link over the cyclotomic kernel. It gives the full special-linear product over $K(\mu_\ell)$ and the full common-determinant image over $K$.

The first-order field is Galois of degree supported on $2,3,5$, hence prime to $\ell$ in both ranges. The same field-intersection argument in Theorem~\ref{id:thm:joint}, using generation by elements of order $\ell$, gives the full special-linear product over $L_{5,b}(\mu_\ell)$ as well.
\end{proof}

There is also a direct application of the general character and simultaneous-torsion theory to the four axes. For $h_b=-1/b^5$ and $h_b^{-1}=-b^5$, both minus parameters lie in $\mathcal D_5$. At the fixed base place over 19 their residues are respectively 16 and 6, both smooth. The scalar corrections of Theorem~\ref{thm:reflection-general} and Theorem~\ref{thm:module} are unramified there: the denominator $b^5$ or 1 is a unit, and the remaining quadratic classes are supported at 2 and 5. Outside the effective finite set of Theorem~\ref{thm:sharp}, a reducible marked constituent yields, on a single twisted isogenous surface, a rational $\mathcal O_K/\ell$ module of order $\ell^2$. For $\ell\ne19$ specialization and Weil give $\ell^2\le(1+\sqrt{19})^4$, hence $\ell<29$. This argument supplies qualitative parameter-uniform irreducibility on the axes outside the inherited effective exceptional set; it is not a bare bound 28. The explicit character sieve avoids that set and also treats the interior and elliptic factors. Neither proof requires the unrestricted level-eleven rational-value exclusion.

\subsection{Geometric endomorphisms of the product}\label{sec:geometric-product}

The field of definition of endomorphisms can be controlled without a varying-prime bound. In this application the separate factors of the product are important: their three-torsion fields have degrees prime to eleven.

\begin{theorem}[Exact geometric product ring]\label{thm:geometric-product}
For every $b\in\mathcal B$ of \eqref{id:eq:progression},
\[
 \End_{\overline K}(\mathcal A_b)=\End_K(\mathcal A_b)=\Z\times\mathcal O_K^4,
 \qquad \End^0_{\overline K}(\mathcal A_b)=\Q\times K^4.
\]
In particular all four surfaces are absolutely simple, the elliptic curve is non-CM, and there are no nonzero geometric cross-homomorphisms between different displayed factors. The four surfaces are pairwise geometrically nonisogenous.
\end{theorem}
\begin{proof}
Put $F_b=K(\mathcal A_b[3])$ and let $\Lambda=\End_{\overline K}(\mathcal A_b)$. This is a finite-rank free abelian group with finite arithmetic action, since a basis of endomorphisms is defined over a finite common extension. Killing all $n$-torsion is equivalent to factoring through multiplication by $n$ in characteristic zero; hence $\Lambda/n\Lambda$ injects into the endomorphisms of $\mathcal A_b[n]$. The action of $G_{F_b}$ on $\Lambda/3\Lambda$ is therefore trivial. The principal congruence subgroup at 3 of $\GL_m(\Z)$ is torsion-free. Indeed if $1+3^aB$, $a\ge1$, $B\not\equiv0\pmod3$, has prime order $p$, in its $p$-th power the first binomial term has valuation $a$ when $p\ne3$ and $a+1$ when $p=3$, strictly below all higher terms. A prime-order power of a nontrivial torsion element is thus impossible. It follows that every geometric endomorphism is defined over $F_b$.

Because each factor is defined over $K$, the mod-three image is a subgroup of $\GL_2(\F_3)\times\GL_4(\F_3)^4$. The orders $48$ and $24261120=2^9\cdot3^6\cdot5\cdot13$ are both prime to eleven. The degree $[F_b:K]$ is consequently prime to eleven. Put $C=K(\mu_{11})$ and $J=K(\mathcal A_b[11])$. Theorem~\ref{id:thm:joint} gives $\Gal(J/C)=\SL_2(\F_{11})^9$. The intersection $J\cap F_bC$ over $C$ gives a quotient of this product of order prime to eleven. Since elementary matrices of order eleven generate each factor, the quotient is trivial. Thus the joint image over $F_bC$ is unchanged. The same argument also allows adjunction of $L_{5,b}$, whose degree over $K$ is supported on $2,3,5$.

The commuting algebra on the nine rank-two summands is $\F_{11}^9$: distinct standard representations of the product are inequivalent, and commuting with the two root groups on a standard summand forces a scalar. All geometric endomorphisms, defined over $F_b$, inject modulo eleven into this algebra. This bounds the rank of $\Lambda$ by nine. The product projections and the integral symmetric rotation endomorphisms of Theorem~\ref{id:thm:end} already generate the order $\Z\times\mathcal O_K^4$ of rank nine. Equality of rational algebras follows. The order is maximal: every endomorphism is integral over $\Z$ by left multiplication on the finite free endomorphism ring, so it belongs to the integral closure $\Z\times\mathcal O_K^4$ in $\Q\times K^4$. This proves the integral equality and the vanishing of cross-homomorphisms. By Poincar\'e reducibility a proper positive-dimensional abelian subvariety over $\overline K$ would give a nontrivial idempotent in the rational endomorphism algebra of the corresponding factor; these algebras are fields. Absolute simplicity and the non-CM assertion follow.
\end{proof}

The geometric qualification for the individual surface factors is thereby established on the entire progression. The uniform theorem and the geometric ring theorem are logically separate: the latter uses only the mod-eleven product. The following specialization criterion uses instead irreducibility of a quintic and a potentially totally toric place; its applicability is not restricted to the progression.

\section{Geometric endomorphisms of quintic specializations}\label{sec:exactrm}

From now until Part~\ref{part:fields} we take $r=5$. Put
\[
\begin{gathered} K=\Q(\sqrt5),\quad M=M_5=\Q(\zeta_5),\quad\alpha=(\sqrt5-1)/2,\quad \phi=1+\alpha,\\f_t(X)=X^5-5X^3+5X+2-4t.\end{gathered}
\]
For a quintic specialization the Jacobian is a surface. Irreducibility gives a transitive action on its five roots and, through the two-torsion, constrains the geometric endomorphism algebra. At a potentially totally toric place the resulting endomorphism field acts on a lattice of rank two. Together these hypotheses force the geometric ring to be the prescribed copy of $\OO_K$, the endomorphism condition relevant to the uniform image question. Throughout, a rational parameter is smooth if it is finite and different from $0,1$. In a primitive signed triple the three entries are pairwise coprime and nonzero.

\begin{theorem}[Exact geometric RM]\label{thm:exactrm}

Suppose $f_t$ is irreducible over $K$ and $J_t$ has potentially totally toric reduction at a finite place. Then $J_t$ is absolutely simple and
\[
 \End_{\overline{\Q}}(J_t)=\End_K(J_t)=\OO_K.
\]
In particular the equality holds for $t=a^n/c^5$, where $a^n+b^n=c^5$ is a primitive signed triple, $n$ is positive and odd, and $c$ is even. It holds also for the scalar-twisted integral Frey Jacobian. The odd $5$-unit branch is included.
\end{theorem}

\subsection{Irreducibility from pole depth}\label{sec:irreducible-quintic}

We begin with the sufficient irreducibility test needed for the theorem. As in Section~\ref{sec:branches}, write $\delta=t(t-1)$, $B_0=M(\sqrt\delta)$ and $w_0=2t-1+2\sqrt\delta$. Then $w_0+w_0^{-1}=4t-2$. If $z^5=w_0$, the five distinct roots are $x_j=\zeta_5^j z+\zeta_5^{-j}z^{-1}$ for $j\in\F_5$. A nontrivial translation of these roots is a five-cycle.

If \(c\) is even, primitivity forces \(a,b\) odd. Set \(k=v_2(c)\ge1\). At any extension of the dyadic valuation with \(v(2)=1\), \[
v(t)=-5k,\qquad v(4t-2)=2-5k<0.
\] If \(v(w_0)=0\), then \(v(w_0+w_0^{-1})\ge0\). Otherwise \(v(w_0)\) and \(-v(w_0)\) are distinct, so their minimum equals \(v(w_0+w_0^{-1})\). Hence \(v(w_0)=\pm(5k-2)\). The integer-normalized valuation on \(B_0\) is \(ev\), where \(e\) is the ramification index at the chosen dyadic place. The field \(M\) is unramified at 2, and adjoining \(\sqrt\delta\) gives \(e\mid2\). Therefore \[
v_{B_0}(w_0)=\pm e(5k-2)\not\equiv0\pmod5.
\] In particular \(w_0\notin B_0^{\times5}\). Since \(B_0\) contains \(\mu_5\), the extension \(B_0(z)/B_0\) is Galois with group a nontrivial subgroup of \(\mu_5\) and hence is cyclic of degree five. A generator sends \(x_j\) to \(x_{j+1}\) after choosing the generator of the group accordingly. Thus \(f_t\) is irreducible over \(B_0\), over \(K\) and over \(\mathbf Q\).

A convenient sufficient condition for irreducibility is that for some rational prime \(p\), \[
 v_p(4t-2)<0,\qquad 5\nmid v_p(4t-2).
\] Indeed in \(B_0=M(\sqrt{t(t-1)})\) the ramification index at \(p\) is prime to five since this is a Galois extension of degree dividing eight. The calculation with \(w_0+w_0^{-1}=4t-2\) gives \(v(w_0)\in\{v_p(4t-2),-v_p(4t-2)\}\) when \(v(p)=1\). It follows that \(w_0\) has a valuation not divisible by five in the integer normalization and that the quintic is irreducible. At \(p=2\) the sufficient condition is a pole of depth \(d=-v_2(t)\ge3\) with \(d\not\equiv2\pmod5\). At odd \(p\) it is a pole of depth \(d\) with \(5\nmid d\). These are valuation tests and do not require a condition on the rational square class of \(t(t-1)\).

For the toric condition one can use any ordinary prime \(q\nmid 10\) with \(v_q(t)>0\) or \(v_q(1-t)>0\) by Section~\ref{sec:nodes}. In particular, if \(t=A/C\) is in lowest terms with \(C>0\) and \(B=C-A\), it suffices that \(AB\) have a prime divisor outside 10 and that one of the pole tests hold. For example \(t=3/8\) qualifies and has no representation \(a^n/c^5\) with \(\gcd(a,c)=1\). Its reduced denominator is not a fifth power.

\subsection{The toric character lattice}\label{sec:toric-endo}

\begin{proof}[Proof of the general assertion of Theorem~\ref{thm:exactrm}]
The classification of geometric endomorphism algebras for Jacobians of irreducible quintics \cite[Theorem 1.3]{Goodman} gives a field and absolute simplicity. The field contains $K$ by the prescribed integral RM; the only possibilities are a real quadratic field and a quartic CM field. Choose a finite extension defining every geometric endomorphism, and complete at a place where the reduction becomes totally toric. We may extend further to split the torus. Total toricity persists under extension: in the semistable case the invariant subspace of an auxiliary rational Tate module has codimension equal to the toric rank, and the fixed space of a unipotent element in characteristic zero equals the fixed space of every positive power. Thus restriction to a finite-index inertia subgroup does not change the rank.

Write \(E=\End^0_{\overline{\Q}}(J_t)\) and \(\mathcal J\) for the Néron model over the resulting valuation ring, \(T=\mathcal J_k^0\) for its special identity component and \(X=X^*(T)\cong\mathbf Z^2\) for the character lattice. Each generic-fibre endomorphism extends uniquely by the Néron mapping property. Uniqueness preserves addition, composition and identity. The induced special-fibre morphism preserves the identity component and therefore acts on \(T\). Pullback of characters is contravariant, giving a unital map \[
E^{\mathrm{op}}\longrightarrow
\operatorname{End}_{\mathbf Q}(X\otimes\mathbf Q)\cong M_2(\mathbf Q).
\] Here \(E^{\mathrm{op}}=E\) because the geometric rational endomorphism algebra is a field. The cocharacter lattice would give a covariant action. The kernel is an ideal of the field and the identity acts as the identity of a nonzero vector space. Thus the map is injective. The rank-two rational lattice is a nonzero \(E\)-vector space, so \([E:\mathbf Q]\mid2\). The prescribed inclusion of \(K\) now forces \(E=K\).

Every geometric integral endomorphism is integral over \(\mathbf Z\) by its action on integral homology and Cayley--Hamilton. The geometric order inside \(K\) is therefore contained in \(\mathcal O_K\), and the given \(K\)-defined action contains \(\mathcal O_K\). This gives equality of the actual embedded orders and descent of every endomorphism to \(K\).

\end{proof}

\subsection{Shallow and deep contact in characteristic five}\label{sec:five-contact}

For \(m=v_5(t)>0\), use \(x=-2+h\). The identity at the endpoint gives \[
f_t(-2+h)=h(h^2-5h+5)^2-4t.
\] For \(m=v_5(1-t)>0\), use \(x\mapsto-x\) and the identity \(f_t(-x)=-f_{1-t}(x)\). The latter is a quadratic twist, immaterial for geometric endomorphisms and potential reduction.

If \(m\ge3\), put \(\pi=\sqrt5\), \(h=\pi u\), and scale \(y\) by a square root of \(\pi^5\) in a finite extension. The equation becomes \[
Y^2=u(u^2-\pi u+1)^2-\frac{4t}{\pi^5}.
\] The rightmost term has strictly positive valuation. The reduction \(Y^2=u(u^2+1)^2\) has two ordinary double points at the two distinct nonzero roots of \(u^2+1\), with rational normalization \(Y_0^2=u\) and a smooth point at infinity. The monic odd-degree model and its chart at infinity give a proper nodal curve over the extended valuation ring. The special identity component of the Jacobian is therefore a torus of rank two. This is the local change of variables in \cite[Lemma 7.20]{CK}, with the numerical contact-depth hypothesis made explicit and applied directly to rational parameters.

The two shallow depths behave differently. If \(m=1\) or \(2\), the polynomial in \(h\) has successive nonconstant coefficients \(25,-50,35,-10,1\). The Newton polygon is the single segment from \((0,m)\) to \((5,0)\). Any root has valuation \(m/5\), forcing local degree divisible by five over \(\mathbf Q_5\) and also over \(K_{\mathfrak q_5}\), whose ramification index over \(\mathbf Q_5\) is two. Thus these depths provide an irreducibility test independent of a dyadic pole. At \(m\ge3\), the same endpoint instead always admits a root over \(\mathbf Q_5\): substituting \(h=5H\) gives \(H(1-5H+5H^2)^2=4t/125\), with a simple root modulo 5 that lifts by Hensel. The roles of shallow and deep contact at 5 are therefore different.

\begin{proof}[Proof of the Frey assertion of Theorem~\ref{thm:exactrm}]

The preceding dyadic irreducibility proof needs only \(2\mid c\) and \(a,b\) odd. If some \(q\nmid10\) divides \(ab\), it supplies the torus. Otherwise \(a,b\) are signed powers of 5, and coprimality and the exclusion of \(|a|=|b|=1\) imply that one is \(\pm 1\) and the other is \(\pm5^j\) with \(j\ge1\). The equation modulo 32 implies \(5^{jn}\equiv\pm1\bmod32\). The minus sign is impossible modulo 4, and 5 has order eight modulo 32. Hence the 5-adic contact depth \(jn\) is at least eight, so the preceding potential toric model applies. For the integral model, the substitution \(X=cx\), \(Y=c^2y'\) on \(y'^2=c f_t(x)\) gives the monic Frey quintic. Over \(\Q(\sqrt c)\) this twist is trivial, and its descent cocycle is the central sign. It does not change the geometric endomorphism algebra or its Galois action. For \(n\ge3\), the even-\(c\), \(5\mid ab\) subcase is already excluded diophantinely by \cite[Theorem 1.1]{CK}. The local proof of the endomorphism statement also applies when \(n=1\). 

\end{proof}

\subsection{The rational-root locus}\label{sec:quintic-root}

\begin{proposition}\label{prop:rootquintic}
The polynomial $f_t$ is reducible over $K$ if and only if it has a root in $\Q$, equivalently $w_0\in B_0^{\times5}$. On the branch $10\mid ab$, the rational-root condition for an odd exponent $n\ge3$ has the explicit power parametrization below.
\end{proposition}
\begin{proof}

For any such rational \(t\), let \(L=B_0(z)\) with \(z^5=w_0\). The field \(L\) is normal over \(\mathbf Q\): conjugation sends \(w_0\) to \(w_0^{\pm1}\), and all possible images of \(z\) are \(\zeta_5^b z^{\pm1}\) in \(L\). More precisely if \(g(\zeta_5)=\zeta_5^a\) and \(g(z)=\zeta_5^b z^\epsilon\), with \(\epsilon=\pm1\), the induced action on the five roots is \[
j\longmapsto\epsilon(aj+b).
\] The splitting-field group is therefore a subgroup of \(\operatorname{AGL}_1(\mathbf F_5)\). A nontrivial translation is a five-cycle. Conversely, if the action is intransitive, the subgroup has no nontrivial translation and injects under the multiplier map into \(\mathbf F_5^\times\). It has a common fixed point, for example by averaging the orbit of any point in \(\mathbf F_5\) over the subgroup, whose order is a unit in \(\mathbf F_5\). Hence reducibility over \(\mathbf Q\) implies a rational root. Transitivity in degree five is equivalent to the presence of a five-cycle here, and a subgroup of index at most two contains every element of order five. Thus irreducibility over \(\mathbf Q\) is equivalent to irreducibility over \(K\). Equivalently \(f_t\) is reducible over either field exactly when \(w_0\in B_0^{\times 5}\) and exactly when it has a root over \(\mathbf Q\). The rational-root criterion is also the degree-five case of Turnwald's general reducibility theorem. See \cite{Turnwald}.

On \(10\mid ab\) we have \(c\) odd and \(t\) dyadically integral. There is a root locally over \(\mathbf Q_2\): \(4t-2\) is integral and \(w_0\) is a unit in \(\mathbf Q_2(\sqrt\delta)\), since otherwise \(w_0+w_0^{-1}\) would have negative valuation. Fifth powering is bijective on the units of that local field by Hensel, as its residue field has size 2 or 4 and 5 is prime to the residue characteristic. The unique fifth root in the quadratic local field is sent to its reciprocal by the nontrivial quadratic automorphism, if present. Its sum with its reciprocal is fixed and gives the local root. In particular the dyadic place supplies no five-cycle on this branch. For all odd \(n\ge3\), the 5-adic contact depth is at least three and Section~\ref{sec:five-contact} gives a local root at 5 as well as a toric place.

Suppose a global rational root exists. Scaling by \(c\) gives a rational root \(X\) of the monic integral Frey quintic, and thus \(X\) is an integer. Factoring the Dickson polynomial gives \[
4a^n=(X+2c)(X^2-cX-c^2)^2,\qquad
4b^n=(2c-X)(X^2+cX-c^2)^2.
\] They follow by factoring \(c^5(D_5(X/c)\pm2)\) and using the root equation. They imply \(\gcd(X,c)=1\): at every odd prime dividing \(c\), \(X^5\equiv4a^n\bmod q\) is a unit. Since \(c\) is odd and the right-hand side of each formula would be odd for odd \(X\), \(X\) is even. Both quadratic factors are then odd, so \(4\mid X+2c\) and \(4\mid 2c-X\). Thus \(X\equiv2\bmod4\). Set \[
s=\frac{2c+X}{4},\qquad r=\frac{2c-X}{4},\qquad c=s+r,\quad X=2(s-r).
\] In this paragraph $s,r$ denote auxiliary integers, not the quotient parameter and the fixed signature. They are coprime, nonzero and of opposite parity. Write \[
Q_-=s^2-10sr+5r^2,\qquad Q_+=5s^2-10sr+r^2.
\] Then \(a^n=sQ_-^2\) and \(b^n=rQ_+^2\). The gcd identities are \[
\begin{gathered}
\gcd(s,Q_-)=\gcd(s,5),\qquad \gcd(r,Q_+)=\gcd(r,5),\\
\gcd(s,Q_+)=\gcd(r,Q_-)=\gcd(Q_-,Q_+)=1.
\end{gathered}
\] The first four follow by reducing modulo \(s\) or \(r\). For the last, an odd common prime in the original quadratic factors divides \(2cX\) by subtraction, and neither \(c\) nor \(X\) is possible because they are coprime. The two factors are odd.

Exchange \(a,b\) and replace \(X\) by \(-X\) if needed to make \(5\mid a\). Then \(5\mid s\) and \(5\nmid r\), as \(a^n\equiv s^5\bmod5\). Also \(v_5(Q_-)=1\), since \(Q_-/5\equiv r^2\bmod5\). Therefore \[
n v_5(a)=v_5(s)+2\ge3.
\] For every odd \(n\ge3\) the exact perfect-power conditions take the form \[
s=5^{n-2}S^n,\quad r=R^n,\quad Q_-=5U^n,\quad Q_+=V^n,\qquad
a=5SU^2,\quad b=RV^2
\] with signed integers \(S,R,U,V\), \(5\nmid RUV\). Indeed the valuations away from 5 can occur in only one factor of each product. Since \(n\) is odd, divisibility of twice a valuation by \(n\) gives divisibility of the valuation itself. At 5 the only correction in \(Q_-\) is one factor of 5, and \(v_5(s)\equiv-2\bmod n\). The signs lift because \(n\) is odd. These conditions are sufficient as a parametrization when \(s,r\) are coprime, opposite in parity with \(s+r\ne0\), and the displayed factors are nonzero: the identity \(sQ_-^2+rQ_+^2=(s+r)^5\) gives the Frey equation, the gcd identities give primitivity, and \(X=2(s-r)\) is a root.

For \(n=1\) the root case actually occurs. Take \((a,b,c)=(465125,-465124,1)\) and \(X=18\). The signed entries are coprime and their sum is 1. The formulas give \(s=5\), \(r=-4\), \(Q_-=305\), \(Q_+=341\), and \(10\mid ab\). Thus irreducibility is not automatic on this branch when \(n=1\). For \(n\ge3\) the resulting power system remains a necessary and sufficient description of the root case, not a nonexistence theorem.

\end{proof}

\subsection{Ordinary binomial reduction and geometric simplicity}\label{sec:binomial-endo}

\begin{proposition}\label{prop:ordinary-pole-endo}
Suppose $J_t$ has potentially totally toric reduction and there is a rational prime $p\equiv1\pmod5$ at which $v_p(t)<0$. Then the endomorphism equality of Theorem~\ref{thm:exactrm} holds without the irreducibility hypothesis.
\end{proposition}
\begin{proof}

Let \(d=-v_p(t)>0\). In a finite local extension choose \(h\) with \(v_p(h)=d/5\) and a square root of \(h^5\). Substitute \(x=X/h\), \(y=Y/\sqrt{h^5}\). The resulting integral model \[
Y^2=X^5-5h^2X^3+5h^4X+(2-4t)h^5
\] has smooth reduction \(Y^2=X^5+D\) with \(D\ne0\) in the residue field. This is the binomial reduction at a pole from Section~\ref{sec:poles}. For \(N=(p-1)/2\), the Hasse--Witt matrix has entries the coefficients of \(X^{pi-j}\) in \((X^5+D)^N\), for \(1\le i,j\le2\). As \(p\equiv1\bmod5\), it is diagonal, with entries \(\binom{N}{i(p-1)/5}D^{N-i(p-1)/5}\) for \(i=1,2\). Both entries are nonzero and the reduction is ordinary. The Cartier--Manin transpose convention makes no difference to invertibility. See \cite{HarveySutherland}.

The automorphism \(X\mapsto\zeta_5 X\) induces an automorphism of order five on the reduced Jacobian: it is nontrivial on the regular differentials \(dX/Y,X\,dX/Y\). Its polynomial algebra contains a copy of \(M=\mathbf Q(\zeta_5)\). For detail, its characteristic polynomial on an auxiliary rational Tate module with prime 2 is \(\Phi_5\) since 2 has order four modulo 5 and the action is faithful. Thus the minimal polynomial over \(\mathbf Q\) is \(\Phi_5\). Alternatively the quotient by the order-five group is rational, so the sum over the group acts as zero by push--pull.

The ordinary reduction is geometrically simple. If it were a product up to isogeny of two nonisogenous ordinary elliptic curves, its geometric endomorphism algebra would be a product of imaginary quadratic fields, into which the quartic field cannot embed unitally. If it were isogenous to the square of an ordinary elliptic curve, this algebra would be \(M_2(F)\) with \(F\) imaginary quadratic. Since the cyclic quartic field \(M\) has the unique quadratic subfield \(K\), one has \(M\cap F=\mathbf Q\). The central \(F\) and the copy of \(M\) would generate a field \(M\otimes_{\mathbf Q}F\) of degree four over \(F\). A unital action of such a field on \(F^2\) is impossible. Here we use the usual classification that an ordinary elliptic curve over an algebraic closure of a finite field has an imaginary quadratic geometric endomorphism algebra.

A geometrically simple good reduction forces generic geometric simplicity: geometric endomorphisms specialize injectively at a good place, after a finite extension over which they are defined. For example the Néron property gives specialization, and the prime-to-residue-characteristic Tate modules identify under good reduction. Their actions detect endomorphisms, giving injectivity and hence preserving nontrivial idempotents. Now \(E=\operatorname{End}^0_{\overline{\mathbf Q}}(J_t)\) is a division algebra. At the toric place the unital character action of \(E^{\mathrm{op}}\) is injective, and its action on the two-dimensional rational space forces \(\dim_{\mathbf Q}E\mid2\) by linear algebra over a division algebra. Since \(K\subset E\), one gets \(E=K\) and the integral equality as in Theorem~\ref{thm:exactrm}.

The toric place for Proposition~\ref{prop:ordinary-pole-endo} can be ordinary or the depth-at-least-three place at 5. In particular for \(10\mid ab\), \(n\ge3\), any prime divisor \(p\equiv1\bmod5\) of \(c\) suffices on its own in addition to the already automatic 5-adic contact. A concrete reducible example in the allowed \(n=1\) range is \((a,b,c)=(250,160801,11)\), with \(X=18\). Here \(s=10\), \(r=1\), \(Q_-=5\), \(Q_+=401\). The toric condition holds at 5, also at 401, and the ordinary binomial reduction occurs at 11. Thus this reducible quintic still gives exact RM. The two examples and all polynomial identities were checked symbolically over the integers. The proofs use the identities directly.

\end{proof}

For \(10\mid ab\) and odd \(n\ge3\), potential total toricity at 5 is automatic. Consequently the endomorphism equality holds as soon as the quintic is irreducible or \(c\) has a prime divisor congruent to 1 modulo 5. For \(n=1\) the same conclusion holds under the stated toric hypotheses. At the shallow 5-adic depths 1 and 2 there is irreducibility, so an ordinary toric prime suffices there too.

For any remaining parameter with a potentially totally toric place, an extra geometric endomorphism forces \(E=M_2(\mathbf Q)\) and geometric isogeny to the square of a non-CM elliptic curve. To see this, if \(J_t\) were geometrically simple, the division-algebra argument of Proposition~\ref{prop:ordinary-pole-endo} would already give \(E=K\). Otherwise write it up to isogeny as a product of elliptic curves, pass to a finite extension defining this isogeny and over which both elliptic curves are semistable, and take rational Tate modules at an auxiliary prime. The toric ranks add in the product and are invariant under isogeny, by the dimension formula for semistable inertia invariants. Thus both elliptic curves have toric rank one. Their geometric endomorphism algebras are \(\mathbf Q\), by the same unital action on a rank-one torus. If they were nonisogenous the endomorphism algebra would be \(\mathbf Q\times\mathbf Q\), incompatible with the unital embedding of \(K\). This proves the alternative. On the remaining \(n\ge3\), \(10\mid ab\) locus it can occur only among the rational-root parameters of Section~\ref{sec:quintic-root} for which \(c\) has no prime divisor congruent to 1 modulo 5.

The power system in Section~\ref{sec:quintic-root} has not been excluded for all odd \(n\ge3\). The geometric square alternative has not been excluded throughout that remaining locus. The two conclusions are logically distinct, as shown by the reducible exact-RM example. The stronger local criteria above are unconditional.

These assertions verify the endomorphism hypothesis of \cite[Conjecture 4.1]{Darmon} over $K$, and over $M$, on the covered loci. They do not exclude residual congruences with CM varieties: such congruences do not lift an endomorphism from one coefficient characteristic to characteristic zero.

\section{Coefficient-place arithmetic for split primes}\label{sec:coeff-quintic}

The general coefficient-place argument of Section~\ref{sec:coeff} concerns ordering characters. For the quintic pencil one can use the actual ordinary and connected torsion at a split coefficient prime to obtain a stronger restriction on the image itself. The following statement combines the two local cases that will be used at levels eleven and thirty-one.
\begin{theorem}[Local image restriction in the split progression]\label{thm:coeff-quintic}
Let $\ell\equiv1\pmod5$ be prime. For a smooth rational $t$ the projective residual image at either coefficient marking is not isomorphic to $A_4,S_4$ or $A_5$. If it is contained in a nonsplit Cartan normalizer, then $t,1-t$ are $\ell$-adic units and both marked $\ell$-divisible groups have connected special fibre. Conversely, at a good finite residue with both marked special fibres connected, the local image at each coefficient completion is the full nonsplit Cartan normalizer (linear order $2(\ell^2-1)$, projective order $2(\ell+1)$). The ordering character of its unique nonsplit pair is unramified and nontrivial on Frobenius.
\end{theorem}

Here and throughout, rationality of $t$ intertwines the two coefficient markings via conjugation of $K/\Q$. This follows from the integral push--pull construction of Section~\ref{sec:rm}; conjugation replaces $\alpha$ by $-1-\alpha$. Thus an exceptional group type at one marking occurs at the conjugate marking as well. At a fixed base place $v\mid\ell$ we have $K_v=\Q_\ell$. The cyclotomic determinants are surjective. In a nonsplit normalizer a nonidentity projectively split semisimple element has order two, because every nonscalar element of its Cartan has nonrational conjugate eigenlines and every element in the other coset is a projective involution.

\subsection{Parabolic and ordinary finite reductions}\label{sec:coeff-ordinary}

Suppose $t$ or $1-t$ has positive valuation. By Section~\ref{sec:nodes} the reduction is totally toric. Raynaud uniformization over an unramified torus-splitting extension gives on actual torsion the exact sequence
\[
 0\longrightarrow T[\ell](\overline K_v)\longrightarrow J_t[\ell](\overline K_v)
 \longrightarrow\Lambda/\ell\Lambda\longrightarrow0,
\]
where $T$ is the uniformizing torus and $\Lambda$ the period lattice. Taking the $\ell$th multiple of a torus lift gives the last map; the geometric torus is divisible. The sequence is equivariant and descends before splitting. Both grades have rank one at each marking, by the monodromy pairing, polarization and the rank-two marked space. Inertia has characters $\bar\chi_\ell,1$, so the projective eigenvalue ratio has order $\ell-1$ on a tame generator.

At good finite reduction the two integral idempotents give $\ell$-divisible groups of height two and dimension one. Indeed the differentials $dx/y$, $x\,dx/y$ pull back to multiples of $(u^3-u)du/z$, $(u^4-1)du/z$ on the cyclic cover $x=u+u^{-1}$, $y=z/u^3$, with respective eigenvalues $\alpha,-1-\alpha$ for the prescribed correspondence. The eigenvalues are distinct at every split $\ell\ne5$. Cartier preserves the decomposition. An ordinary marked piece has rank-one unramified \'{e}tale quotient, with connected character $\bar\chi_\ell$ on inertia by the perfect cyclotomic pairing. Again there is a projectively split element of order $\ell-1$. Since the only nontrivial split semisimple elements in a nonsplit normalizer have order two, and the element orders of the three polyhedral groups are at most five, these alternatives are excluded if either mark is ordinary. Rationality transfers the exclusion between the two markings.

\subsection{Ordinary reduction at a coefficient pole}\label{sec:coeff-pole-quintic}

The binomial good-reduction model determines the two ordinary marked pieces after a tame base change. To bound the projective inertia over the original field, we need the inertia character of each rank-one \'{e}tale quotient: if it is $e_i$, the cyclotomic determinant gives the ratio $\bar\chi_\ell/e_i^2$. We compute these characters from the descent action on the good model.

Let $n=-v(t)>0$, write $\pi=\ell$ and choose $\epsilon\equiv n\pmod2$ with $\epsilon\in\{0,1\}$. Twist by $\pi^\epsilon$. If $5\mid n$ take $a_0=\pi^{n/5}$; otherwise use $a_0=u^n$ where $u^5=\pi$. Since $\mu_5\subset K_v$, the latter is a cyclic tame extension of degree five. The substitution $X=a_0x$, $Y=\pi^{(n-\epsilon)/2}y$ gives
\[
Y^2=X^5-5a_0^2X^3+5a_0^4X+\pi^n(2-4t).
\]
The smooth reduction $Y^2=X^5+D$ is ordinary by the Hasse--Witt calculation of Proposition~\ref{prop:ordinary-pole-endo}. In particular both marked pieces are ordinary. When $5\mid n$ this model is over the original field, giving the preceding ordinary argument. Scalar twists do not affect the projective image.

Suppose \(5\nmid n\), and put $F=K_v$ and $L=F(u)$. Integral extension of the actual RM endomorphisms to the good abelian scheme over \(\mathcal O_L\) gives the two \(\ell\)-divisible group idempotents there. For \(\sigma\in G_F\) the semilinear isomorphisms on the Jacobian extend to the good model by uniqueness in the Néron property. They preserve the two RM summands because the RM is defined over \(F\). On geometric special fibres an inertia generator induces the rotation \[
h:(X,Y)\longmapsto(\xi^{\pm n}X,Y)
\] with \(\xi\) a primitive fifth root in \(\mathbf F_\ell\) and one common sign depending on the convention for descent. This formula follows directly from the change of variables, since \(\sigma(u)=\xi u\) and the scalar for \(Y\) is fixed.

The ordinary finite-flat connected--étale exact sequence over \(\mathcal O_L\) commutes with these isomorphisms, by its functoriality. The canonical identification of the generic and geometric special étale points is equivariant for the semilinear descent. In particular there is a \(G_F\)-stable one-dimensional étale quotient on each actual generic marked representation, whose restriction to \(I_F\) acts by the special-fibre descent on that quotient. Inertia fixes the geometric residue field pointwise. Thus there is no arithmetic residue Frobenius in this descent calculation.

On the two special regular differentials the rotation acts by \(\xi^{\pm n}\) and \(\xi^{\pm2n}\). These are the eigenvalues on the respective one-dimensional cotangent lines, in some order. The rotation commutes with the RM decomposition and these eigenvalues are distinct. On each ordinary mark its action on the connected multiplicative group killed by \(\ell\) is scalar with that same eigenvalue, as is seen on the tangent or cotangent of \(\mu_\ell\). Preservation of the canonical principal polarization identifies the étale quotient with its cyclotomic dual. Hence the inertia eigenvalues \(e_1,e_2\) on the geometric étale quotients are the inverses of the two respective scalars. In particular \(e_1^2\ne e_2^2\). This reasoning uses the finite-flat specialization and the actual marked étale torsion.

On a tame generator the projective ratio is $\bar\chi_\ell/e_i^2$, where $e_i^5=1$ and $e_1^2\ne e_2^2$ if $5\nmid n$. Its image in $\F_\ell^\times/\mu_5$ has order $(\ell-1)/5$. For $\ell\ge31$ the ratio has order at least six, excluding the three polyhedral groups and the nonsplit normalizer. At eleven the ratios are nonsquares, and are distinct on the two markings for $5\nmid n$. Thus at least one has order ten, since the only nonsquares in $\F_{11}^\times$ not of order ten have order two. Rationality gives the same exclusions at both markings. This proves the pole assertion without supposing that the semilinear reduction maps act as arithmetic Frobenius on the special fibre.

\subsection{Height-two formal groups}\label{sec:coeff-formal}

If both marked special fibres are connected, each is a one-dimensional height-two formal group over $\Z_\ell$. In a formal parameter the multiplication series begins with $\ell X$ and first has a unit coefficient in degree $\ell^2$. The Newton polygon of $[\ell](X)/X$ has a single negative side, of slope $-1/(\ell^2-1)$. Every nonzero torsion parameter has this positive valuation. Fix an element of valuation $1/(\ell^2-1)$ by choosing a root of the uniformizer. Taking the leading residue after division by this element gives an additive $\F_\ell$-linear injection on torsion: formal addition reduces to ordinary addition of leading terms, and every nonzero point has the prescribed valuation. The initial Newton equation has the form $z^{\ell^2-1}=c_0\ne0$. The image is a scalar multiple of $\F_{\ell^2}$, with inertia acting through the primitive level-two fundamental character. Thus the full linear Cartan is obtained. A Frobenius lift normalizes it and acts by raising to $\ell$; on the projective Cartan of order $\ell+1$ this is inversion. This gives the full local normalizer and the unramified ordering character. An element of projective order $\ell+1$ has only its own eigenpair as an invariant unordered pair. Its order excludes the polyhedral groups. These cases prove Theorem~\ref{thm:coeff-quintic}.

\subsection{The coefficient discs at eleven and thirty-one}\label{sec:coefficient-discs}

The Hasse--Witt matrix at a smooth finite residue is obtained from the coefficients $[X^{\ell i-j}]f_t(X)^{(\ell-1)/2}$ for $i,j=1,2$ \cite{HarveySutherland}. It is diagonal in the RM eigenbasis just described. Over $\F_\ell$ the number of nonzero diagonal entries gives the $\ell$-rank, and each entry identifies the ordinary or connected marked piece. At eleven the two entries are $9t^3+3t^2+t+10$ and $2t+10$. Explicitly:
\[
\begin{array}{c|ccccccccc}
 t\bmod11&2&3&4&5&6&7&8&9&10\\\hline
 H_{11,11}&8&8&0&5&0&6&0&3&3\\
 H_{11,22}&3&5&7&9&0&2&4&6&8
\end{array}
\]
At thirty-one the two diagonal entries have, separately, exactly one root among smooth residues, namely $16$. These finite computations are reproduced by coefficient extraction in the accompanying scripts. In either characteristic both entries vanish precisely at $t\equiv1/2\pmod\ell$.

\begin{corollary}\label{cor:coeff11-31}
At $\ell=11,31$, a nonsplit-normalizer specialization of the rational pencil necessarily belongs to $1/2+\ell\Z_\ell$. At each parameter in this disc the local image at every coefficient completion is the full nonsplit normalizer. At eleven, moreover, the parameter lies in $\mathcal D_5$.
\end{corollary}
\begin{proof}
The disc assertion is Theorem~\ref{thm:coeff-quintic} and the coefficient calculations. For eleven a pole of depth prime to five at any rational prime outside $2,5,11$ gives a projective order-five rotation by Section~\ref{sec:poles}; this cannot lie in the normalizer of projective order $24$. There is no pole at eleven. This is exactly the denominator condition.
\end{proof}

All completions of $M$ above thirty-one are $\Q_{31}$. In the indicated disc the nonsplit inertia of order $31^2-1$ has no invariant $\F_{31}$-line, even after restriction to $G_M$. It follows that the whole disc is excluded from the marked rational $M$-line locus. At $s=1$ in the folded line cover the involution is the order-two element in that Cartan (it commutes with inertia, since $i$ is unramified at thirty-one). The cyclic projective inertia of order $32$ acts transitively on the $16$ orbits of this involution, so the quotient fibre itself has no $M$-point.

\section{The exceptional projective representation at eleven}\label{sec:projective11}

Let $\mathcal E_{\rm ns}(\lambda)$ denote the smooth rational parameters with image in the marked nonsplit normalizer over $K$. We use the two markings $(11,\alpha-3)$ and $(11,\alpha-7)$; they have the same exceptional set by conjugation. Corollary~\ref{cor:level11} excludes Borel images, while the point theorem for the split-pair cover \cite{TiwariPoints} excludes split normalizers at every smooth rational parameter. Together with Theorem~\ref{thm:coeff-quintic}, Dickson's prime-field classification leaves the full projective group or the nonsplit normalizer. In the full case, raising a lift of a projective element of order eleven to a power removing its scalar gives a nonidentity unipotent; its conjugates give both elementary root groups. Hence the cyclotomic determinant gives $\GL_2(\F_{11})$. In the nonsplit case Corollary~\ref{cor:coeff11-31} already supplies the entire local linear normalizer of order $240$. Thus the two possible linear groups are $\GL_2(\F_{11})$ and the full nonsplit normalizer. This deduction imports the split point theorem; we do not reproduce its Prym and incidence arguments. The remaining question has two stages: identify the possible projective representation in the nonsplit normalizer, then determine which rational parameters can give it. The known exceptional half fibre provides a representation for comparison.

\subsection{The half fibre and the bounded parameter theorem}\label{sec:half-fibre}

\begin{proposition}\label{prop:half-endo}
The parameter $1/2$ belongs to $\mathcal E_{\rm ns}(\lambda)$, and
\[
 \End^0_{\overline{\Q}}(J_{1/2})\simeq M_2(\Q(\sqrt{-5})).
\]
\end{proposition}
\begin{proof}

At \(t=1/2\) the curve has \(f(x)=x^5-5x^3+5x\). The automorphism \(h:(x,y)\mapsto(-x,iy)\) commutes with RM, squares to \([-1]\) on the Jacobian and is sent by Galois to \(h\) or \(-h\). The corresponding eigenpair is nonsplit at 11 and is invariant as an unordered pair. Thus it gives the known exceptional point with ordering character \(\chi_{-1}\). Its local image at 11 is already the full normalizer by Corollary~\ref{cor:coeff11-31}. See Section~\ref{sec:examples}.

For the full characteristic-zero algebra put \(a=\sqrt5\) and scale \(x=\sqrt a\,u\), \(y=a^{5/4}z\) over \(\overline{\mathbf Q}\). The curve becomes \(z^2=u^5-a u^3+u\). The involution \(j:(u,z)\mapsto(u^{-1},z/u^3)\) has elliptic quotient. The invariant coordinates \(X=u+u^{-1}\) and \(Y=z(u+1)/u^2\) give \[
 E:\quad Y^2=(X+2)(X^2-2-\sqrt5).
\] The quotient has degree two since the original function field is at most quadratic over these coordinates and \(j\) is nontrivial. On the Jacobian \(h\) conjugates \(j\) to \(-j\), so it exchanges the two elliptic factors of the idempotent decomposition \((1\pm j)/2\). Hence \(J_{1/2}\) is geometrically isogenous to \(E^2\). The \(j\)-invariant of \(E\) is \(632000+282880\sqrt5\), a root of the Hilbert class polynomial \(X^2-1264000X-681472000\) of discriminant \(-20\). This identifies the CM field and proves the displayed matrix-algebra description. The quartic subfield \(K(i)\) furnished by the commuting operators embeds in this matrix algebra.

\end{proof}

\subsection{The ordering character and numerator support}\label{sec:ordering11}

\begin{proposition}\label{prop:ordering11}
Every parameter in $\mathcal E_{\rm ns}(\lambda)$ has ordering character $\chi_{-1}$, the character of $K(i)/K$. Its reduced numerator factors at ordinary primes satisfy
\[
 11\mid v_q(AB),\qquad q^{f_q}\equiv (-1/q)^{f_q}\pmod{11}
 \quad(q\nmid110,\ q\mid AB).
\]
It is congruent to $1/2$ modulo both eleven and thirty-one, and
\[
 \mathcal E_{\rm ns}(\lambda)\cap\{t:\max(|A|,|B|,C)<23^{11}\}=\{1/2\}.
\]
\end{proposition}
\begin{proof}

Corollary~\ref{cor:coeff11-31} gives \(t\in\mathcal D_5\) and more precisely good reduction at both places over 11. The argument of Theorem~\ref{thm:characters} with \(e=1\) and its ordinary-place calculation show that \(\eta\) is unramified at all finite places outside 2 and 5. Unramifiedness at 11 also follows directly from the full local inertia Cartan. The corresponding smaller character list thus applies. The class number of \(K\) is one, so the corresponding Kummer square classes are generated independently by \(-1,\phi,2,\sqrt5\), where \(\phi=(1+\sqrt5)/2\). The last two generators account for the primes over 2 and 5, the places left by the reduction and character arguments of Sections~\ref{sec:local} and \ref{sec:characters}.

At either real place, complex conjugation has square 1 and determinant \(-1\) on each marked constituent, by the cyclotomic determinant. Its eigenvalues are \(1,-1\). It is a split projective involution, and thus exchanges the nonsplit Cartan's two lines. The Kummer class must be negative at both real places. In the above basis precisely \[
-1,\quad -2,\quad -\phi\sqrt5,\quad -2\phi\sqrt5
\] have this sign pattern. The third is the square class of \((\zeta_5-\zeta_5^{-1})^2\) and gives \(M/K\). The four characters are \(\chi_{-1},\chi_{-2},\chi_5,\chi_5\epsilon_2\).

At either completion over 11, the Frobenius ordering sign is \(-1\), since Frobenius inverts the complete inertia Cartan of order twelve. The respective signs at 11 of the four characters above are \(-,+,+,-\): 11 splits completely in \(M\), while both \(-1\) and \(2\) are nonsquares in \(\mathbf F_{11}\). The surviving candidates are \(\chi_{-1}\) and \(\chi_5\epsilon_2\). Both are invariant under the nontrivial automorphism of \(K\), so if a rational parameter lies in one such sector at one marking it lies in the same sector at the other.

Suppose \(\eta=\chi_5\epsilon_2\). At either place above 61, \(\chi_5=+1\) and \(\epsilon_2=-1\), since \(61\equiv1\bmod5\) and \((2/61)=-1\). Thus Frobenius is outside the Cartan and has linear trace zero at each marking. For a good reduction over a field of size \(Q\) write its four-dimensional Frobenius polynomial as \[
X^4-A X^3+B X^2-Q A X+Q^2 .
\] The determinant of each actual marked constituent is \(Q\bmod11\). The simultaneous trace-zero test is exactly \(A\equiv0\) and \(B\equiv2Q\bmod11\). This tests both markings without an unmarked-to-marked assignment: their traces are the roots of \(z^2-Az+(B-2Q)\).

All three reduction cases at 61 give exclusions:

\begin{itemize}
\tightlist
\item
  A parabolic contact would require \(61\equiv-1\bmod11\) by Proposition~\ref{prop:toricsign}. In fact \(61\equiv6\).
\item
  An ordinary pole has depth divisible by five by Corollary~\ref{cor:coeff11-31}. The parity-corrected binomial model reduces to \(y^2=x^5+D\), \(D\in\mathbf F_{61}^{\times}\). The exact count over all 60 values of \(D\) gives \(B\equiv7\bmod11\) whenever \(A\equiv0\). The required value is \(2\cdot61\equiv1\bmod11\).
\item
  For good finite reduction, the 59 values \(t=2,\ldots,60\) give \(B\bmod11\in\{7,8\}\) whenever \(A\equiv0\). The finite-field calculation computes \(A,B\) by exact finite-field hyperelliptic Frobenius polynomials. An independent enumeration over \(\mathbf F_{61}\) and \(\mathbf F_{61^2}\) gives the same two sets of middle coefficients. A potential scalar parity sign at a pole preserves the simultaneous trace-zero test.
\end{itemize}

This excludes \(\chi_5\epsilon_2\) globally, and hence leaves only \(\chi_{-1}\). The known point \(t=1/2\) lies in that sector. The calculation is included in Appendix~\ref{app:certificates}.

Write \(t=A/C\) reduced, \(C>0\), and \(B=C-A\). For every rational \(q\nmid110\) dividing \(AB\), Proposition~\ref{prop:toricsign} gives \[
11\mid v_q(AB),\qquad q^{f_q}\equiv(-1/q)^{f_q}\pmod{11},
\] where \(f_q\) is the residue degree in \(K\). The Frobenius equality matters even when parabolic depth kills the residual unipotent. For split \(q\) this says \(q\equiv(-1/q)\bmod11\). For inert \(q\) it says \(q\equiv\pm1\bmod11\). The least such ordinary prime is 23. A pole away from 2 and 5 has depth divisible by five, and there are no poles at 11. These are conditions on the support of the reduced numerator and denominator, independent of sign choices.

For good finite fibres and the binomial pole models the finite-field calculation also tests the remaining \(\chi_{-1}\) sector. For sign \(-1\) it uses the trace pair above. For sign \(+1\) the characteristic polynomial of Frobenius on a mark has nonsquare or zero discriminant, since distinct rational eigenvalues are forbidden inside the nonsplit Cartan. A zero discriminant is retained as an unverified scalar possibility. If \(q\) is inert, the input curve is over \(\mathbf F_q\) and the Frobenius polynomial used is that of \(F_q^2\) acting on the same Tate module, over the actual residue field \(\mathbf F_{q^2}\).

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2353}}
  >{\centering\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2941}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1765}}
  >{\centering\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2941}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Rational prime \(q\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Sign
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Smooth finite residues of \(t\) surviving the necessary trace test
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Pole survives the trace test
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
3 & \(+\) & 2 & yes \\
7 & \(+\) & 3, 4, 5 & yes \\
19 & \(-\) & 10 & yes \\
29 & \(+\) & 3, 5, 7, 8, 11, 15, 19, 22, 23, 25, 27 & no \\
31 & \(-\) & 16 & no \\
59 & \(-\) & 30 & yes \\
61 & \(+\) & 5, 14, 16, 17, 21, 30, 31, 32, 41, 45, 46, 48, 57 & no \\
\end{longtable}

None of these primes meets the parabolic sign required in the table's sector. In particular \(t\equiv1/2\bmod31\) in addition to the coefficient congruence. Each possible ordinary pole must also lie on the actual width-five boundary and use the indicated parity-corrected reduction. The pole tests in the table are necessary Frobenius tests and use all possible nonzero constants. They do not assert that a survivor lifts to a global point.

Consequently, for \(s=4t(1-t)\), \(1-s=(1-2t)^2\) is zero or has valuation at least two at both 11 and 31. These restrictions can be used on the normalized marked quotient and the twist defined by \(K(i)\).

To prove the bounded statement, any ordinary prime in \(AB\) is at least 23 and occurs to power at least 11, so the strict bound forces \(A,B\) to be signed products of powers of 2 and 5. There are exactly 1136 such nonzero signed integers of the required size. Enumerate the pairs with \(\gcd(A,B)=1\), \(0<A+B<23^{11}\), \(11\nmid A+B\), and \(A\equiv B\bmod11\). The remaining denominator condition is that the positive integer \(\frac{A+B}{2^{v_2(A+B)}5^{v_5(A+B)}}\) be a fifth power, tested exactly. Only \((A,B,C)=(1,1,2)\) survives. The absolute threshold is \(23^{11}=952809757913927\). The enumeration uses an integer root test, as recorded in Appendix~\ref{app:certificates}. This proves the bounded assertion.

\end{proof}

\subsection{Ray class constraints over the ordering field}\label{sec:ray11}

The ordering character fixes the field $L=K(i)$ over which the projective representation becomes cyclic, but does not yet determine the Cartan character. The local order-twelve Cartan and the restrictions on ramification put that character in a finite ray class group. We will distinguish the possible characters by local reciprocity and marked Frobenius tests, independently of any global rational-point enumeration.
\begin{theorem}[Uniqueness of the projective representation]\label{thm:projective11}
At each marking, every $t\in\mathcal E_{\rm ns}(\lambda)$ has
\[
 \mathbb P\bar\rho_{t,\lambda}\simeq\mathbb P\bar\rho_{1/2,\lambda}.
\]
Over $L=K(i)$ the Cartan character is unique up to inversion. Its exact conductor is $\mathfrak p_2^2\prod_{w\mid5,11}\mathfrak p_w$, with the single prime $\mathfrak p_2$ over two and both primes over five and eleven.
\end{theorem}
\begin{proof}

Normalize the order-twelve Cartan \(C\) as \(\mathbf F_{121}^{\times}/\mathbf F_{11}^{\times}\) in the multiplication representation. The restriction \(\theta:G_L\to C\) of an actual exceptional representation is surjective. The involution \(\tau\) of \(L/K\) sends its values to their inverses. Its reduction to the order-two quotient of \(C\) equals the determinant square class, hence is the quadratic character of \(L(\sqrt{-11})/L\). A prime away from \(2,5,11\) has trivial projective inertia by the depth conditions of Corollary~\ref{cor:coeff11-31} and Proposition~\ref{prop:ordering11} and the reduction formulas of Section~\ref{sec:local}. At either prime over 5 the inertia conductor exponent is at most one, since the image has order prime to five. At 11 it is exactly one, by the full tame order-twelve inertia.

At 2 the extension \(L/\mathbf Q_2\) at its single dyadic prime has absolute ramification index two. The determinant square character is unramified there. Thus the projective inertia image in \(C\) is contained in its squares, of order six. On the pro-two units the character then has order at most two. The usual convergent 2-adic logarithm is an isomorphism on \(U^3\) for this ramification index and gives \((U^3)^2=U^5\). Therefore the dyadic conductor exponent is at most five. We may use the modulus \[
 \mathfrak m=\mathfrak p_2^5 \prod_{w\mid5,11}\mathfrak p_w .
\] This is a modulus for the enumeration, not the exact conductor of the character that will survive it. The restrictions used here concern the projective character and are unaffected by scalar twists (Sections~\ref{sec:local} and \ref{sec:characters}).

Use the defining field \(X^4+3X^2+1\) with generator \(x=i\phi\), \(\phi=(1+\sqrt5)/2\), and \(\tau(x)=-x\). Its discriminant is 400. Minkowski's bound is less than 4, and there are no primes of norm 2 or 3, so its ideal class group is trivial. The number-field data are certified by the accompanying exact class-field computation. PARI/GP gives the exponent-twelve ray quotient \[
 \mathrm{Cl}_{\mathfrak m}(L)/12
 \simeq C_{12}^2\times C_4^2\times C_2^3.
\] In the generator order of the accompanying computation, \(\tau\) has matrix \[
 \begin{pmatrix}
11&0&0&6&0&0&0\\
0&11&0&6&0&0&0\\
0&0&3&0&0&0&0\\
0&0&0&1&0&0&0\\
0&0&0&1&1&0&0\\
0&0&0&0&1&0&1\\
0&0&0&1&1&1&0
\end{pmatrix}.
\] The determinant signs on these generators are \((-1,-1,+1,+1,+1,+1,+1)\). A character is a row of exponents modulo 12. The test is \(a(\tau+1)=0\bmod12\), with the prescribed determinant parity and exponents of order dividing the successive cyclic-factor orders.

There is a stronger local constraint at 11 than primitivity alone. Choose the fixed identification of either residue field of \(L\) with \(\mathbf F_{121}\) through the residue of \(i\). The explicit formal-group specialization in Section~\ref{sec:coeff-formal} gives multiplication by the fundamental character. Under local reciprocity on residue units its projective value is the image in \(\mathbf F_{121}^\times/\mathbf F_{11}^\times\) of the residue unit, up to inversion. The two identifications of the geometric centralizer field with \(\mathbf F_{121}\) differ by coefficient Frobenius, hence by inversion on the Cartan. No arbitrary power automorphism of the order-twelve group enters this local condition. The element \(1+4i\) has order 120 in the residue field and image of order twelve in \(C\). We evaluate it at the two primes while setting the other CRT entries to 1. The corresponding classes in the exponent-twelve ray quotient are \(7e_1,7e_2\). Up to global inversion normalize the first value to exponent 1. The second must then be exponent 1 or 11. These tests leave 16 rows. See Appendix~\ref{app:certificates} and \cite{PARI}.

For a rational prime \(q\) outside the modulus, a place of \(K\) inert in \(L\) has projective Frobenius outside \(C\). All such elements are involutions. Hence its degree-two Frobenius in \(L\) has trivial \(\theta\) value. At a place split in \(L\), the character fixes the invariant \(\mathrm{tr}^2/\det\) of Frobenius in projective coordinates. For exponent \(e\) of the image of \(1+4i\) this invariant is \(2+r^e+r^{-e}\), where \(r=(1+4i)^{10}\) and inversion has no effect.

For rational primes that split in \(K\), the unordered pair of invariants at the two base places for one fixed coefficient marking is also the pair across the two markings at one base place, by rationality and conjugation. For rational primes inert in \(K\), the two invariants at the unique base place agree, since rational \(q\)-Frobenius exchanges the coefficient markings and intertwines their squared Frobenius matrices. Thus ordinary full genus-two Frobenius polynomials suffice to apply the necessary tests, without presuming a marking for an individual trace. For \(f=2\) the finite computation squares the eigenvalues of rational \(q\)-Frobenius before applying the test in the actual field of size \(q^2\).

At each prime the finite computation enumerates all good smooth finite Dickson residues, the binomial reductions of all ordinary poles of allowed depth, and the possible parabolic trace at the signed norm condition of Proposition~\ref{prop:toricsign}. The resulting transitions are \[
 16\xrightarrow{3}8\xrightarrow{29}4\xrightarrow{41}2\xrightarrow{61}1.
\] The intervening primes up to 61 leave the counts unchanged. The unique row in the chosen ray basis is \((7,5,6,6,0,0,0)\). The computation gives its exact relative conductor, with exponents \((2,1,1,1,1)\) in the order \(2,5_1,5_2,11_1,11_2\). Because the known half fibre satisfies the same necessary conditions, it realizes this row. All other rows are excluded independently of the global point problem.

Equality on \(G_L\) with the same ordering character gives equality on \(G_K\) up to projective conjugacy here. After matching the Cartan characters, choose a common reflection \(S\) and generator \(r_0\) of the order-twelve Cartan. An element lifting \(\tau\) has images \(r_0^a S\) and \(r_0^b S\). A primitive Cartan generator has nonsquare determinant, so equality of determinant square classes implies \(a-b\) even. Conjugating by a Cartan element changes the exponent of a reflection by an even residue and matches these two images while preserving the restriction. This proves the theorem. In particular the fixed projective frame twist using the half-fibre representation is an alternative target for the unbounded rational-value problem. The determinant components must be retained in that formulation. Equality of projective representations alone does not solve that point problem.

\end{proof}

\subsection{The place above five}\label{sec:ns-five}

\begin{lemma}\label{lem:ns-five}
For $t\in\mathcal E_{\rm ns}(\lambda)$, neither $t$ nor $1-t$ has positive valuation at five. If $t$ has a pole there its depth is divisible by five.
\end{lemma}
\begin{proof}

At the prime of \(K\) over 5 the extension \(L/K\) splits. The exact conductor of Theorem~\ref{thm:projective11} therefore implies nontrivial projective inertia, of order two, at this place. In particular a nonsplit-normalizer parameter has no contact with either endpoint at 5, and a pole at 5 has depth divisible by five.

Here is a proof including the shallow depths. Wild inertia at 5 acts trivially on the projective representation of order 24. A scalar wild image on the actual mod-11 representation would have square 1 because its determinant is unramified at 5, and is therefore trivial too. The congruence kernel from the 11-adic lattice is pro-11, so wild inertia is trivial on that Tate module. Grothendieck's criterion then gives semistable reduction over a tame extension: after wild inertia is killed, an open subgroup of tame inertia acts unipotently and can be attained by a finite tame base change. The same criterion at coefficient 2 shows that wild inertia is trivial on \(J_t[2]\). A unipotent mod-2 operator has 2-power order, whereas wild inertia here is pro-5. The action on the five branch roots embeds faithfully in the action on \(J_t[2]\). See \cite{SGA7}.

If there is a pole at 5 of depth \(d>0\), the original quintic has Newton polygon from \((0,-d)\) to \((5,0)\), so its roots have valuation \(-d/5\) with \(v_5(5)=1\). When \(5\nmid d\) the root field needs wild ramification, a contradiction. For contact \(m=v_5(t)>0\), shift \(x=-2+h\) to obtain \(h(h^2-5h+5)^2-4t\). If \(m=1\) or 2 the polygon is a single segment, forcing valuation \(m/5\) and the same contradiction. If \(m\ge3\), take \(\pi=\sqrt5\) and \(h=\pi u\). Up to the scalar quadratic twist \(\pi\), over \(K_5\) the normalized model is \[
 Y^2=u(u^2-\pi u+1)^2-4t/\pi^5 .
\] Its reduction is \(Y^2=u(u^2+1)^2\), with a rational normalization and two nodes. On coefficient-11 torsion its projective inertia is unipotent, hence trivial under nonsplit-normalizer containment. This contradicts the conductor. The comparison \(f_t(-x)=-f_{1-t}(x)\) gives the same argument for contact at the other endpoint. \cite[Lemma 7.20]{CK}.

\end{proof}

There are further necessary congruences modulo 25. For integral \(t\) with \(t,1-t\) units, choose \(a\in\{1,0,-1\}\) reducing to \(4t-2\) modulo 5. If \(f_t(a)\) has valuation one, the shifted polynomial has all lower coefficients divisible by 5 and Newton slope \(-1/5\), contradicting trivial wild inertia on the roots. Thus \(f_t(a)\equiv0\bmod25\). Since \(D_5(a)=a\) for these three \(a\), the allowed residues are \(t=7,13,19\bmod25\). At a pole of depth \(5k\) with \(k\ge1\), put \(x=5^{-k}U\) and multiply the quintic by \(5^{5k}\). The coefficients of \(U^3,U\) are divisible by 25. The same slope argument at the unique reduced branch root now requires \(4\cdot5^{5k}t\) to be a fifth power modulo 25. These are necessary tests.

\subsection{From the support restrictions to a finite list of coefficients}\label{sec:ns-shapes}

Together with Proposition~\ref{prop:ordering11} and Corollary~\ref{cor:coeff11-31} this gives, for a possible exceptional \(t=A/C\), \[
5\nmid AB,\qquad
 A=2^a u^{11},\quad B=2^b v^{11},\quad C=2^e z^5,\qquad A+B=C.
\] Here \(u,v\) are signed, \(z>0\), and at most one of \(a,b,e\) is positive; choose the factors \(u,v,z\) odd to record the exact valuations. After extracting powers of 2 into those variables one obtains the finitely many coefficient shapes \[
 x^{11}+y^{11}=2^j z^5\quad (0\le j<5),
 \qquad
 2^i x^{11}+y^{11}=z^5\quad (1\le i<11),
\] up to swapping the first two terms, with all inherited support, character and congruence conditions still imposed. The untwisted equation with coefficient 1 is excluded by Jaswal's theorem on nonzero coprime triples. The half fibre is in the \(j=1\) case. The remaining shapes will now be restricted at two auxiliary primes and at two. \cite{Jaswal11}.

For rational \(q=23,89\), use the character of Theorem~\ref{thm:projective11} to fix the unordered pair of projective invariants: respectively \((0,0)\) and \((1,1)\). For each coefficient shape write \(A=2^i x^{11}\), \(B=y^{11}\) and \(C=2^j z^5\), with \(i=0\) or \(j=0\). Enumerate the nonzero residues of \(A,B,C\) in their indicated power classes.

\begin{itemize}
\tightlist
\item
  For \(ABC\ne0\) modulo \(q\), use the actual finite residue \(t=A/C\) and retain only the required pair of invariants.
\item
  If \(A\) or \(B\) vanishes, test the parabolic sign and \(Q=q^f\) ratio, as well as whether the other term and \(C\) occupy compatible power classes.
\item
  If \(C\) vanishes, then \(A=-B\ne0\) and the depth is a multiple of five. The pole parameter \(D\) in the ordinary corrected binomial model is \(-4A/2^j\) up to a fifth power. Indeed the remaining unit from \(C=2^j z^5\) is a fifth power, and changing \(D\) by a fifth power rescales \(x\) and applies at most a scalar twist. The projective tests are therefore exact.
\end{itemize}

The tests in Appendix~\ref{app:certificates} leave the numerator-coefficient exponents \(i=0,5,6\) with \(j=0\) at 23 and eliminate the last two at 89. All the denominator-coefficient shapes pass these two tests. The untwisted shape is ruled out by \cite{Jaswal11}. In particular every exceptional rational parameter has a dyadic pole.

\section{Dyadic stable reduction and linear twists}\label{sec:dyadic11}

By Section~\ref{sec:projective11}, every exceptional parameter has a dyadic pole and the marked projective representations of the half fibre. Write $e=-v_2(t)$ for its actual depth. Over an odd completion the change $(x,y,z)\mapsto(2^e x,2^e y,2^{2e}z)$ takes the coefficient-one equation to the coefficient-$2^e$ equation and preserves the parameter; it does not preserve global primitivity at two. Inertia at two gives the missing distinction. For $e\ge4$ its projective action is incompatible with the prescribed conductor or the nonsplit normalizer. For $e=2,3$ the stable elliptic components force a factor of three in the inertia order on odd torsion which is absent for the half fibre. Only $e=1$ remains, and this depth cannot occur on the primitive untwisted Frey locus. These arguments apply at every height.
\begin{theorem}[The residual exceptional locus at eleven]\label{thm:ns11}
For either marking, if $t\in\mathcal E_{\rm ns}(\lambda)$, then
\[
 t=\frac{x^{11}}{2z^5},\qquad x^{11}+y^{11}=2z^5,
\]
with $x,y,z$ primitive nonzero odd signed integers, $z>0$, $5\nmid xy$, and the support, congruence and representation constraints of Section~\ref{sec:projective11}. In particular $v_2(t)=-1$. At all other smooth rational parameters the linear image is $\GL_2(\F_{11})$ at both markings. Every parameter in the exceptional set has the two projective representations of the half fibre, and $1/2$ occurs. No converse for the displayed Diophantine condition is asserted.
\end{theorem}

\subsection{Poles of depth at least four}\label{sec:deep-dyadic}

Let \(e=-v_2(t)>0\) at that pole and put \(b=2-4t\). If \(e\ge4\), one has \(v_2(b)=2-e\). Make the scalar twist \(y'^2=f_t(x)/b\). Choose \(\beta^5=4b\), set \(x=\beta U\) and \(y'=1+2V\). This gives the mixed-characteristic integral equation \[
 V^2+V=U^5-5\beta^{-2}U^3+5\beta^{-4}U .
\] Since \(v_2(\beta)=(4-e)/5\le0\), the affine reduction is smooth (the derivative with respect to \(V\) is 1), and infinity is smooth in the chart \(r=1/U,\ W=Vr^3\): the derivative in \(r\) there is a unit. The hyperelliptic compact model is thus good over the indicated field.

If \(5\mid(e-4)\), one can take \(\beta\) in an unramified extension of \(K_2\) by taking a fifth root of its unit part there. Then the projective inertia is trivial: the only omitted datum is a scalar quadratic twist. This contradicts the nontrivial dyadic restriction of the character, whose conductor exponent over \(L\) is two.

If \(5\nmid(e-4)\), then \(e>4\) and \(\beta\) generates a tame degree-five extension after an unramified adjunction of fifth roots of unity. The good special fibre is \(V^2+V=U^5\). An inertia generator acts by order-five rotation on \(U\) and fixes \(V\) in the corrected model. Its geometric quotient is rational, with parameter \(V\), so the sum of its five powers acts as zero on the Jacobian. On 11-torsion its eigenvalues are primitive fifth roots. On each invariant rank-two coefficient marking their product is 1 because the inertia determinant is unramified. They are reciprocal and distinct, giving projective order five. This is incompatible with order-24 nonsplit-normalizer containment. Thus \(e\ge4\) is impossible in either case.

Consequently the possible denominators are $2^e z^5$, with $e=1,2,3$ and $z$ odd. The numerator factors are odd eleventh powers. The next argument excludes depths two and three by using odd Tate modules on the actual stable components, rather than the ramification of the branch-root field alone.

\subsection{Depths two and three: the two elliptic components}\label{sec:shallow-dyadic}

Put \(b=2-4t\) and \(f(X)=X^5-5X^3+5X+b\). Normalize \(v(2)=1\) over the unramified quadratic completion \(K_2\) of \(K\). For depths 2 and 3 respectively, \(k=v(b)\) equals 0 and \(-1\). Let \(p_0=2+k\), so \(p_0=2\) or \(1\). Write \(f(X+H)=\sum_{j=0}^5 f_j(X)H^j\). We seek a centre \(c\) at which the constant, linear and quadratic terms of this expansion form a square, after adjoining a square root of \(f_0(c)\ne0\). The first term beyond this square is then cubic, which will give the elliptic component. The condition for the centre is expressed by the monodromy polynomial

\[M(X)=f_1(X)^2-4f_0(X)f_2(X),\qquad M'=-4f_0f_2'.\]

The coefficients of \(M\) are integral and its reduction is \((X^2+X+1)^4\). Choose a primitive cube root \(\zeta\) in \(K_2\). At \(\zeta\) and at its conjugate, \(f_0\) has valuation \(k\) since \(f(\zeta)-b=4\zeta-6\). Also \(f_1(\zeta)=20(\zeta+1)\), and \(f_2,f_2',f_3\) are units in each residue disc. Thus \(M(\zeta)\) has valuation \(p_0\). For the Taylor expansion of \(M\) at \(\zeta\), the linear coefficient has valuation \(p_0\), the quadratic and cubic coefficients have valuation at least \(p_0\), and the quartic coefficient is a unit. In checking the quadratic and cubic terms of \(f_1(X+H)^2\) the expressions are \(4f_2^2+6f_1f_3\) and \(8f_1f_4+12f_2f_3\). This gives four roots \(c\) in the disc, each with \(v(c-\zeta)=p_0/4\).

At any such root \(c\) we have \(v(f_0(c))=k\) and \(v(f_1(c))=p_0/2\) by \(M(c)=0\). The same coefficient estimates, with constant zero and linear coefficient of valuation \(p_0\), show that the other three roots above \(\zeta\) have distance \(v(c'-c)=p_0/3\). Let \(\delta^3=2^{p_0}\) and choose a square root of \(f_0(c)\). Use

\[X=c+\delta U,\qquad y/\sqrt{f_0(c)}=1+A\delta U+2V,\qquad A=f_1(c)/(2f_0(c)).\]

Since \(A^2=f_2(c)/f_0(c)\), the resulting model is

\[V^2+(1+A\delta U)V=\sum_{j=3}^5 \frac{f_j(c)\delta^j}{4f_0(c)}U^j.\]

Here \(v(A\delta)>0\), the cubic coefficient is a unit and the two higher coefficients have positive valuation. The geometric residue curve \(V^2+V=\bar aU^3\) has genus one and a unique point over infinity. Apply the same construction at the other root of \(X^2+X+1\). These are two distinct genus-one divisorial valuations. In detail, take a finite Galois extension containing the displayed coefficients and admitting stable reduction. On the line the Gauss discs are extracted by successive blow-ups. The reduced equation above is geometrically integral and separable over the generic point of each exceptional component. Its normalization gives the stated residue field and thus the positive-genus component on a semistable refinement. Positive-genus components persist on stabilization here, since there are two of them. By the arithmetic genus formula the two genus-one components exhaust the genus, with a tree as dual graph. Specialization for the Jacobian of this compact-type reduction identifies prime-to-2 Tate modules with those of the two elliptic components, equivariantly for descent.

Inertia preserves each of the two Gauss discs since it fixes the residue \(\bar\zeta\) and all four possible centres in that disc coincide modulo distance \(p_0/3\). Its action on the reduced \(U\)-coordinate is affine, with multiplier \(\overline{g(\delta)/\delta}\) or its inverse according to the direction of the coordinate comparison. The translation term is integral by the distance just computed. Since \(p_0=1\) or \(2\), an inertia element acts on \(\delta\) through a primitive cube root of unity. It fixes the unique point over \(U=\infty\) and acts on the elliptic component with order divisible by three. The action survives on 11-torsion. Indeed such an elliptic automorphism acts faithfully on the 11-adic Tate module, and reduction modulo 11 has pro-11 kernel. This proves divisibility by three for the linear inertia image of the genus-two Jacobian. The Taylor identities can be checked by polynomial expansion; the exact expansions are included in the companion certificate. See \cite{GehrungerPink} and Appendix~\ref{app:certificates}.

\subsection{Inertia of the half fibre}\label{sec:half-dyadic}

Over a Galois extension of 2-power degree of \(K_2\) take \(a^4=5\) and rescale \(x=aX\) and \(y=a^{5/2}Y\). The half fibre becomes \(Y^2=X(X^4-\sqrt5 X^2+1)\). Its two elliptic quotients by the reciprocal involution and its hyperelliptic partner are

\[V^2=(U\pm2)(U^2-2-\sqrt5),\qquad U=X+1/X,\quad V=Y(X\pm1)/X^2.\]

The quotients give an isogeny decomposition. For the fixed choice of \(\sqrt5\) they are quadratic twists of each other (replace \(U\) by \(-U\)); their common \(j\)-invariant is \(632000+282880\sqrt5\). The conjugate choice of \(\sqrt5\) gives the conjugate singular modulus. By Proposition~\ref{prop:half-endo} both elliptic curves have CM by \(\mathbf Q(\sqrt{-5})\). An additional quadratic extension suffices to define their endomorphisms. After it, use the 5-adic Tate module of each potentially good CM elliptic curve. Its finite inertia commutes with the CM field. The local centralizer there is the ramified quadratic \(\mathbf Q_5(\sqrt{-5})\) with residue \(\mathbf F_5\), whose unit group has no element of order three. The good reduction descent action on an elliptic curve is faithful on every prime-to-2 Tate module. Therefore its finite inertia image has order prime to three also on 11-torsion. The base changes used have degree a power of two, so they cannot erase a factor of three in the original inertia image of \(J_{1/2}[11]\).

In determinant-one inertia the kernel of projectivization at either marking is contained in \(\{\pm1\}\). Consequently Theorem~\ref{thm:projective11} would transfer absence of 3 in the inertia order to the whole \(J_t[11]\). This contradicts the elliptic component calculation. 

This excludes $e=2,3$. The preceding shape restrictions and the image dichotomy prove Theorem~\ref{thm:ns11}.

\begin{corollary}[Maximality on the untwisted Frey locus]\label{cor:frey11}
For every primitive nonzero signed triple $a^n+b^n=c^5$, with $n$ a positive odd integer, the normalized pencil and its scalar-twisted integral Frey Jacobian have full $\GL_2(\F_{11})$ image at both marks, over $K$ and over $M$.
\end{corollary}
\begin{proof}
For $t=a^n/c^5$, if $c$ is odd then $v_2(t)\ge0$; if $c$ is even, primitivity gives $v_2(t)=-5v_2(c)$. Neither is $-1$. A scalar twist preserves the full projective group and cyclotomic determinant. Restriction to $G_M$ has index at most two and hence contains $\SL_2(\F_{11})$, while the determinant remains surjective since $M\cap\Q(\zeta_{11})=\Q$.
\end{proof}

This finishes the maximal-image argument on the primitive untwisted Frey locus without a global point computation. For parameters in the remaining coefficient-two locus we can further compare the actual linear lifts.

\subsection{A common quadratic twist}\label{sec:twists11}

\begin{proposition}\label{prop:twists11}
For every $t\in\mathcal E_{\rm ns}(\lambda)$, the two marked linear representations are twists of the corresponding representations of the half fibre by one common quadratic character. The choice is unique modulo the self-twist $\chi_{-1}$. It belongs to the list
\[
 \chi_{z(-1)^a\phi^b2^c(\sqrt5)^d},\qquad a,b,c,d\in\{0,1\}.
\]
Thus at most eight classes occur modulo that self-twist.
\end{proposition}
\begin{proof}

Lift a conjugating element of \(\mathrm{PGL}_2(\mathbf F_{11})\) to \(\mathrm{GL}_2(\mathbf F_{11})\). After that conjugation, the two linear matrices differ by a unique scalar for each Galois element. Multiplication makes the scalars a character. Equal cyclotomic determinants force its square to be 1. The projective full normalizer and its cyclic Cartan imply that the self-twist group has order two. Indeed a self-twist intertwiner centralizes the projective image. The centralizer of the order-twelve Cartan is that Cartan, and centralizing a reflection leaves only its elements of order dividing two. The nontrivial element lifts to an endomorphism from the nonsplit centralizer algebra whose conjugate under the reflection is its negative. It realizes \(\chi_{-1}\).

\paragraph{Local restrictions.}

\begin{itemize}
\tightlist
\item
  At primes of odd residue characteristic other than 5 and 11 where \(z\) is a unit, the raw model is either good or semistable at an endpoint. Its residual inertia is unipotent at an endpoint. Projective unramifiedness and determinant one then give trivial linear inertia. At a pole of depth \(5v_q(z)\), the change of variables \(x=q^{-v_q(z)}X\) gives the binomial good model after the scalar parity twist \(q^{v_q(z)}\). This proves \(\epsilon|_{I_q}=\chi_z|_{I_q}\). The half fibre is good at all such primes.
\item
  At either prime over 11, good supersingular residual inertia has the unordered fundamental characters \((\omega_2,\omega_2^{11})\). A ramified quadratic twist multiplies them by \(\omega_2^{60}\), giving different characters. Thus \(\epsilon\) is unramified at 11. Since \(11\nmid z\), so is \(\epsilon\chi_z\).
\item
  At 5 the projective inertia of Theorem~\ref{thm:projective11} has order two. Wild inertia is trivial even linearly, since any scalar wild image has odd order and determinant one. The tame generator lifts to a determinant-one element of order four. It has the two eigenvalues \(\pm\sqrt{-1}\), which a ramified quadratic twist exchanges. Consequently this inertial eigenvalue set by itself leaves the choice \(d=0\) or \(1\). The character \(\chi_z\) is unramified at the prime of \(K\) over 5 because a rational valuation there is even. The exponent \(d\) determines ramification of the twist there.
\item
  At 2 the Kummer expression above gives the possible restrictions, with the self-twist identification. The inertia comparison in Sections~\ref{sec:deep-dyadic}--\ref{sec:half-dyadic} rejects both \(e=2\) and \(e=3\) before any choice of these scalar characters. For \(e=1\) the dyadic projective inertia image is the Klein four group and the linear inertia image is \(Q_8\) at each marking. Indeed the determinant-one normalizer has order 24, and the half fibre has no inertia factor of three by Section~\ref{sec:half-dyadic}. The conductor at 2 over \(L=K(i)\) supplies a nontrivial Cartan rotation. The ramified ordering character supplies a reflection. Thus the projective 2-group has order four and is a Klein four group. A determinant-one lift of any nontrivial involution squares to \(-I\), so its preimage is quaternion. The contribution \(\dim V-\dim V^I\) to the Artin conductor is two. A complete scalar-character comparison and the full linear Swan conductor for coefficient-two triples remain open.
\end{itemize}

Since \(K\) has class number one, the squareclasses unramified at all finite odd primes except possibly 5 are generated by \(-1,\phi,2,\sqrt5\). Thus the rows above give the stated list. The nontrivial automorphism of \(K/\mathbf Q\) conjugates the markings on the same rational pencil, including at the half fibre. It sends a twist character for the first comparison to one for the second. Under it \(z\) and 2 are fixed, \(\phi\mapsto-\phi^{-1}\), and \(\sqrt5\mapsto-\sqrt5\). Hence the two characters differ at most by \(\chi_{-1}\), which is a self-twist at either mark. This proves the simultaneous choice; arbitrary independently selected representatives need not be equal.

\end{proof}

For any of the three dyadic equations put \(A=x^{11}\), \(B=y^{11}\) and \(a=2z\). The monic integral model

\[Y^2=X^5-5a^2X^3+5a^4X+2^{6-e}(B-A)\]

is the twist of \(J_t\) by \(2z\). Indeed its polynomial is \(a^5 f_t(X/a)\). The marking descends along the twist since the hyperelliptic involution commutes with the integral RM. Relative to the half fibre the integral model has common twist \(\chi_{2z}\epsilon\), unramified at all finite places away from \(2,5\). The model keeps its scalar data through an ordinary-pole calculation or a modular comparison.

At primes dividing \(xy\) away from \(2,5,11\), the endpoint geometry gives semistability and the fixed residual representation makes inertia trivial. This is the local input for removing those primes if a suitable global modularity and level-lowering statement is applied. At coefficient eleven it has the finite-flat supersingular type and the twist is unramified. The comparator itself acquires its elliptic CM factors via the reciprocal involutions of Proposition~\ref{prop:half-endo}, over a 2-power extension including the splitting of their endomorphisms locally at 2. Its mod-11 representation over \(K\) is the original descended one, with both labelled coefficient actions. The elliptic models over the larger field do not identify its characteristic-zero isogeny class over \(K\) with a varying fibre.

For the remaining equation, $11\nmid z$, so $11\nmid x+y$. The two factors $x+y$ and $\Phi_{22}(x,y)=(x^{11}+y^{11})/(x+y)$ have gcd dividing eleven. The latter is positive and odd, and $x+y>0$ since $z>0$. Thus
\[
 x+y=2u^5,\qquad \Phi_{22}(x,y)=v_0^5,\qquad z=uv_0,
\]
with $u,v_0$ coprime positive odd integers. The full classification of this equation subject to the fixed marked representation is not established. In particular the projective representation theorem is not an isogeny theorem in characteristic zero, nor does it show uniqueness of the parameter $1/2$. The untwisted signature theorem of \cite{Jaswal11} does not directly apply to this coefficient-two equation. Corollary~\ref{cor:frey11} settles maximality for the original Frey locus; it is the classification of the remaining exceptional rational parameters that calls for the further arithmetic below.

\subsection{Reciprocal trace axes at level eleven}\label{sec:reciprocal-eleven}

The reflection comparison now transports the restrictions on exceptional parameters to the common arithmetic system. This gives a fixed-level consequence beyond the progression of Theorem~\ref{id:thm:joint}.

\begin{corollary}[Transfer of the level-eleven image criterion]\label{cor:reciprocal-eleven}
Let $r=5$ and $h\in\Q\setminus\{0,1\}$. With the imported marked Borel and split-normalizer exclusions and the level-eleven coefficient-place and dyadic conclusions of Theorems~\ref{thm:coeff-quintic} and \ref{thm:ns11}, at least one of the two connected axis surfaces has full $\GL_2(\F_{11})$ image at both markings over $K$ and $M=\Q(\zeta_5)$. If $v_2(h)\notin\{-1,1\}$, both surfaces have full images at both markings. In particular this holds for $h=-b^{-5}$ with every positive integer $b$.
\end{corollary}
\begin{proof}
The two literal minus parameters are $h,h^{-1}$. Theorem~\ref{thm:ns11} requires $v_2(T)=-1$ for any nonmaximal image. The two valuations are opposite, so they cannot both be $-1$, and neither is $-1$ under the second hypothesis. For the last assertion the two valuations are multiples of five. The integral comparison in Theorem~\ref{thm:reflection-general} gives the raw marked lattices up to quadratic scalar characters. A twist of a full $\GL_2(\F_{11})$ image is still full: the image of the kernel of the twisting character contains the commutator $\SL_2(\F_{11})$, and the determinants are unchanged. Restriction to $G_M$ retains the special-linear group by the same argument, and the cyclotomic determinant remains surjective since $M\cap\Q(\mu_{11})=\Q$.

For the at-least-one assertion and the integer family one can use the coefficient-eleven test alone together with the two imported marked point exclusions. A remaining exceptional parameter must be a unit reducing to $1/2=6$ modulo eleven. The reciprocal residues cannot both be 6, since $6^2\ne1$. For an eleven-adic unit $b$, $b^5\equiv\pm1\pmod{11}$, and for a nonunit one of the two parameters is a zero and the other a pole. None of these possibilities belongs to the exceptional residue disc. The more general criterion using $v_2(h)$ uses the dyadic theorem as above.
\end{proof}

These are statements about individual images. For example at $h=-1$ the two literal minus parameters coincide; individual fullness cannot imply projective independence. On the explicit progression the ninefold product theorem at eleven has a separate proof and does not use the exceptional-image classification.

\part{Arithmetic of marked level curves}\label{part:quotient-arithmetic}

The fixed-level image theorem does not require determining every rational parameter on the nonsplit cover. We now use the actual marked level curves as arithmetic objects in their own right. Their correspondence factors and local equations provide additional constraints on rational values; at thirty-one the line condition will also be used in the Fermat applications. The arithmetic surface $B_3$ of the fixed level-eleven quotient is not the varying surface $D_3$ of the integral construction.

\section{Elliptic arithmetic of the genus-five quotient}\label{sec:ns-elliptic}

The remaining rational-parameter problem at eleven asks for points on the nonsplit cover with the specified projective representation. To study it, we pass to the genus-five quotient and its actual marked Jacobian factors. We first identify an elliptic factor and determine its rank; the subsequent surface arithmetic supplies further constraints for the point problem. Throughout Sections~\ref{sec:ns-elliptic}--\ref{sec:ns-logs} fix the marking $\lambda=(11,\alpha-3)$. Write $Y_{\rm ns}$ for the degree-$55$ nonsplit cover of genus $18$, and $Z=Z_{\rm ns}$ for its genus-five Hecke quotient, with $s=4t(1-t)$. The original cover is its normalized quadratic pullback. All data at the other marking are obtained by conjugation. The geometric and descended compact correspondence algebras of \cite[\S\S18--21]{TiwariTMC} give a $K$-isogeny decomposition
\[
 J(Z)\sim_K B_{\rm pr}\times B_{\rm ell}\times B_3
\]
with dimensions $2,1,2$. We use the actual orbitals of that arithmetic model, not just the character decomposition of an abstract permutation module.
\begin{theorem}[The elliptic factor]\label{thm:ns-elliptic}
The factor $B_{\rm ell}$ is $K$-isogenous to $E_0:y^2+y=x^3-x^2-7x+10$. It has geometric CM by $\Q(\sqrt{-11})$, rank two over $K$ and trivial $K$-rational torsion. There is an effective normalized orbital correspondence inducing a nonconstant $K$-map from $Z$ to $B_{\rm ell}$.
\end{theorem}

\subsection{An integral projector}\label{sec:ell-projector}

Use the normalized arithmetic orbitals of \cite[\S19.1]{TiwariTMC}, indexed in the published order \[
(F_0,\ldots,F_5)=(A_0,A_1+A_7,A_2+A_6,A_3+A_5,A_4,A_8).
\] In particular \(F_5\) is the diagonal and these are normalized geometric components or their descent sums. Multiplying the five-by-six table (19.5) of \cite{TiwariTMC} by the vector \((1,0,5,4,3,9)^t\) gives \((0,0,33,0,0)^t\). Thus the effective correspondence \[
 \Theta=F_0+5F_2+4F_3+3F_4+9F_5
\] acts as \(33\) times the elliptic idempotent \(e_{\rm ell}\). For example the valencies of these terms are \(12,12,12,12,1\), giving valency 165 for the effective cycle. The table identity is exact.

Let \(P_0\) be the unique rational nonsplit point of \(Y_{\rm ns}\) at \(t=1/2\), and let \(Q_0\) be its image in \(Z(K)\) over \(s=1\). The local order-12 inertia at 11 proves uniqueness of this structure. As usual, the value of a normalized push--pull on a branch fibre uses the intersection multiplicities. Then \[
 \Phi:Z\longrightarrow B_{\rm ell}=\operatorname{im}(\Theta:J(Z)\to J(Z)),\qquad
 Q\longmapsto \Theta[Q-Q_0]
\] is a \(K\)-defined nonconstant morphism with \(\Phi(Q_0)=0\). Nonconstancy follows because the Abel--Jacobi image generates \(J(Z)\) and \(\Theta\) acts nontrivially on its elliptic block. This formula gives the divisor correspondence before choosing an isogeny from \(B_{\rm ell}\) to \(E_0\).

The geometric orbital algebra acting faithfully on compact homology has components \[
 \mathbf Q(\sqrt5)\times \mathbf Q(\sqrt{-11})\times M_2(\mathbf Q).
\] The middle field changes under arithmetic conjugation to its invariant subalgebra \(\mathbf Q\). It is therefore the elliptic block of the descended \(\mathbf Q(\sqrt5)\times\mathbf Q\times\mathbf Q(\sqrt3)\) algebra. Over the geometric field it supplies the CM action on \(B_{\rm ell}\). \cite[\S19.1--2 and Appendix E]{TiwariTMC}.

\subsection{The twist of the elliptic factor}\label{sec:ell-twist}

Let \(F_{\rm CM}=\mathbf Q(\sqrt{-11})\). The CM elliptic curve is \(K\)-isogenous to one with maximal order of this field. For example represent it over \(\mathbf C\) by a lattice \(\Lambda\) and let \(f\) be the conductor of its endomorphism order. The subgroup \((\mathcal O_{F_{\rm CM}}\Lambda)/\Lambda\) is generated by the images of the \(f\)-torsion under the endomorphisms in \(f\mathcal O_{F_{\rm CM}}\). Those endomorphisms are permuted by Galois and the subgroup descends, so the quotient is defined over \(K\). The maximal order has class number one and \(j=-32768\). The displayed \(E_0\) has that \(j\) and discriminant \(-11^3\). Thus \(B_{\rm ell}\) is \(K\)-isogenous to a quadratic twist \(E_0^{(d)}\). Both factors have good reduction outside 2, 5 and 11. For \(B_{\rm ell}\) use the compact good models of \cite[Appendix D]{TiwariTMC}; good reduction passes to the factor by the prime-to-residue-characteristic Tate-module criterion. A ramified twist at a place outside this set would have nontrivial scalar inertia, impossible for two curves with good reduction. \href{https://www.lmfdb.org/EllipticCurve/Q/121/b/}{LMFDB 121.b, the model with coefficients \([0,-1,1,-7,10]\)}; \cite[Appendix D]{TiwariTMC}.

Set \(\pi_1=\alpha-3\), \(\pi_2=-4-\alpha\). Each has norm 11 and \(\pi_1\pi_2=11\). Since \(K\) has class number one, the possible twist classes are generated by \(-1,\phi,2,\sqrt5,\pi_1,\pi_2\). Twisting by \(-11\) preserves the \(K\)-isogeny class of \(E_0\): the endomorphism \(\sqrt{-11}\) is conjugated to its negative over \(K(\sqrt{-11})/K\) and gives the descended isogeny to the twist. It therefore suffices to identify \(d\) modulo this self-twist.

\subsection{Labelled Frobenius traces}\label{sec:hecke-traces}

For the square-determinant places used below, the sum \(\psi\) of the two dimension-five half-discrete-series characters of \(\mathrm{PSL}_2(\mathbf F_{11})\) singles out the geometric \(\mathbf Q(\sqrt{-11})\) block. Both have stabilizer invariant dimension one, and compact multiplicity one. For the latter, their invariant dimensions at the three inertia groups are \(0,3,1\) on each half-degree character, so the compact Euler formula gives \(5-0-3-1=1\). Their sum has the following values at the classes used in the computation:

\Needspace{9\baselineskip}
\begin{longtable}[]{@{}lr@{}}
\toprule\noalign{}
Projective class & \(\psi\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Scalar & 10 \\
Nontrivial unipotent & \(-1\) \\
Nonidentity split semisimple & 0 \\
Nonsplit projective orders \(2,3,6\) & \(2,-2,2\), respectively \\
\end{longtable}

The two halves sum to the quadratic discrete-series character. Its value on a nonsplit torus element is \(-2\) times the quadratic character of the order-six torus in \(\mathrm{PSL}_2\). Thus on a nonsplit class the three values correspond respectively to \(a^2/Q=0,1,3\bmod11\), where \(a\) is the marked trace. The elliptic trace is the negative sum of the stalk traces over the actual residue \(s\)-line. At the three branch values the stalk uses the average over the inertia coset. This is the trace formula of \cite[Appendix D]{TiwariTMC} with a different character. At the places used below Frobenius belongs to \(\mathrm{PSL}_2\), so the two geometric characters are evaluated in the actual labelled projective frame group. \cite[\S20.1 and Appendix D]{TiwariTMC}.

We call a stalk smooth here when \(s\ne0,1,\infty\), without an assumption on the \(p\)-rank. Use the actual Hecke model of \cite[(18.1)]{TiwariTMC} \[
 C_v:y^2=f_v(x)=v^2x^5-5vx^3+5x+2,\qquad v=1-s .
\] For a residue place of size \(Q\), with the actual residue of \(\alpha\) in \(\mathbf F_Q\), the RM push--pull has equation \[
 x'^2+x^2-\alpha xx'=(4-\alpha^2)/v,\quad y'=y.
\] Write \(A\) for the total Frobenius trace and \(W\) for the trace after multiplying by this RM correspondence. The graph count from \cite[(D.2)]{TiwariTMC} is \[
 W=2Q-\deg\gcd(g,f_v)-2\deg\gcd(g,f_v^{(Q-1)/2}-1),\qquad
 g=x^{2Q}+x^2-\alpha x^{Q+1}-(4-\alpha^2)/v .
\] The first term starts from the two degree-two projections in the trace formula and subtracts the two intersections at infinity. The finite gcds correspond to \(y=0\) and to the two choices with \(y\in\mathbf F_Q^\times\). Each contributes once for each such ordinate. For transversality, the degree-two cyclic-cover projection has its finite critical abscissas at \(\pm2/\sqrt v\). The other abscissa in the correspondence would be \(\pm\alpha/\sqrt v\). Frobenius cannot exchange a critical abscissa and its partner, since \(\alpha\ne\pm2\) and \(\sqrt v\) is sent to itself or its negative. Thus both projections are unramified at the finite graph intersections, and at infinity the two branches are unramified as well. In characteristic different from 2 and 5 this also gives the same count for the \(t=1/2\) normalized model by using \(v=1\) in the quadratic equation of the correspondence and changing \(f\) to \(x^5-5x^3+5x\). The trace of the specified mark modulo 11 is \((W-7A)/(3-7)\) since the two eigenvalues of the integral RM operator reduce to 3 and 7.

At \(s=0\) the coset average of \(\psi\) is zero. With nontrivial toric split ratio \(Q\) its elements are split semisimple. If \(Q=1\bmod11\), averaging the identity and ten unipotents again gives zero. At \(s=\infty\) the rotation of order five is split. For \(Q=1\bmod5\) the Frobenius coset is that split torus's order-five subgroup in \(\mathrm{PSL}_2\), giving average two. For \(Q=-1\bmod5\) the coset consists of projective nonsplit involutions, with the same average. At \(s=1\) inertia is the projective involution induced by \(h:(x,y)\mapsto(-x,iy)\) on the normalized smooth \(t=1/2\) fibre. Passing to the quadratic root coordinate \(w^2=1-s\) identifies the Frobenius coset with that of the model at \(t=1/2\) modulo \(h\). Scalar twists are projectively invisible. For \(Q=-1\bmod4\), this Frobenius anticommutes linearly with \(h\) and both elements of the coset are projective nonsplit involutions, giving average two. For \(Q=1\bmod4\) Frobenius commutes linearly with \(h\). The average is six if this coset contains the identity, which is detected by projective identity or trace zero at \(t=1/2\), and zero otherwise. The normalized branch averages use the same \(s\)-marking as the quotient morphism.

A repeated root in a smooth stalk can be scalar or nontrivial unipotent. The finite computation starts with unipotent for each such ambiguity. Each replacement subtracts 11 from the resulting elliptic trace. Filtering by \(|a_Q|\le 2\sqrt Q\) at the listed places gives:

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1579}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Rational prime \(p\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(Q\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Residue of \(\alpha\) at split places
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Smooth stalks with scalar ambiguity
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Elliptic trace options
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
3 & 9 & inert & 1 & \(-5\) \\
7 & 49 & inert & 4 & \(-14\) \\
13 & 169 & inert & 27 & \(-15,-26\) \\
31 & 31 & 12 & 9 & \(-5\) \\
31 & 31 & 18 & 5 & \(-5\) \\
59 & 59 & 25 & 7 & \(-15\) \\
59 & 59 & 33 & 12 & \(-4,-15\) \\
\end{longtable}

The reference \(E_0\) has prime-field traces \(-1,0,0,-5,-15\) at \(3,7,13,31,59\). At the first three actual residue fields its traces are \(-5,-14,-26\). A twist preserves the absolute trace. Thus the ambiguity at 13 resolves to \(-26\), and the ambiguity at the second prime over 59 resolves to \(-15\).

It follows that \(d\) is a square locally at the named places. At \(3,7,13\) in the residue fields of degree two the evaluation on a \(K\)-class is the Legendre symbol of its norm. The norm values for \(\phi,\sqrt5,\pi_1,\pi_2\) are \(-1,-5,11,11\). At 7 this forces the exponent of \(\phi\) to be zero, at 3 it then forces the exponents of \(\pi_1,\pi_2\) to agree, and at 13 it forces the exponent of \(\sqrt5\) to be zero. Thus \(d\) is represented by a rational element of the subgroup generated by \(-1,2,11\). Modulo the self-twist by \(-11\) use \(d\in\{1,-1,2,-2\}\). At 31 the symbols of \(-1,2\) are \(-,+\), and at 59 they are \(-,-\). Since the two traces agree with the reference, \(d=1\) modulo the self-twist. This proves the \(K\)-isogeny identification for the actual marked quotient; conjugation gives it for the other marking.

\subsection{Mordell--Weil group}\label{sec:ell-mw}

The rank of \(E_0(K)\) is the sum of the two ranks over \(\mathbf Q\) of \(E_0\) and its twist by 5. The exact descent in PARI/GP 2.17.2 gives the unconditional 2-descent bounds \([1,1]\) for each. On \(E_0\) the displayed point is \((5/4,7/8)\) and on the PARI twist with coefficients \([0,-5,-5,-175,1275]\) it is \((9,8)\). Their images in \(E_0(K)\) span the invariant and anti-invariant rational directions. The rank bounds hold for the actual \(K\)-isogenous elliptic factor.

The groups in good reduction over \(\mathbf F_9\) and \(\mathbf F_{49}\) have orders 15 and 64, respectively, for both the model and the isogenous factor. Prime-to-residue-characteristic injection at these two places kills every possible torsion prime, including 3 and 7. Thus the rank is exactly two and the torsion subgroup is zero. This argument makes no claim that the two displayed points generate the full integral \(E_0(K)\) lattice. The rank-four cusp sublattice in \cite{TiwariTMC} is on a different factor and over \(K(\zeta_{11}+\zeta_{11}^{-1})\). It gives no rank lower bound for that factor over \(K\). The calculation is included in Appendix~\ref{app:certificates} (using \cite{PARI}).

This proves Theorem~\ref{thm:ns-elliptic}.

\section{A surface factor and its isogeny descent}\label{sec:ns-surface}

The rank-two elliptic factor gives no simultaneous logarithmic annihilator by dimension alone. The surface factor $B_3$ gives four local coordinates over $\Q_{31}$ across the two completions used in Section~\ref{sec:ns-logs}. A rank of two would give annihilating linear forms, with a relation over $\Q_{31}(\sqrt3)$ using the surface endomorphisms. To bound the rank we identify $B_3$ up to $K$-isogeny with the Weil restriction of a marked elliptic curve over $K'=K(\sqrt{-11})$, the projective frame constant field. A degree-three isogeny between the elliptic curve and its conjugate gives access to the rank by isogeny descent. Here $L=K(i)$ is the ordering field and $M=\Q(\zeta_5)$ is the cyclotomic field used for the line condition.
\begin{theorem}[Arithmetic of the surface factor]\label{thm:surface}
There is a prime-to-eleven $K$-isogeny $\operatorname{Res}_{K'/K}E_1\to B_3$, where $E_1=J(\overline W_1)$ for a marked genus-one $A_5$ quotient over $K'$. Its conjugate $E_2$ is linked to $E_1$ by a degree-three isogeny whose conjugate is its dual. We have
\[
 \End_{\overline K}^0(B_3)=M_2(\Q),\qquad
 \End_K^0(B_3)=\Q(\sqrt3),\qquad B_3(K)_{\rm tors}=0,
\]
so $B_3$ is $K$-simple. Moreover
\[
 \operatorname{rank} B_3(K)=\operatorname{rank} E_1(K')\in\{2,4\}.
\]
If there is bad dyadic reduction, or split multiplicative reduction at a prime above five, the rank is two. The rank-four possibility requires good dyadic reduction and nonsplit multiplicative reduction above five.
\end{theorem}

\subsection{The arithmetic Weil restriction}\label{sec:surface-res}

Let \(Z_s\) denote the \emph{split} genus-six Hecke quotient. For the fixed coefficient marking use the same regular frame and subgroups of \cite[\S4.7 and Proposition 21.2]{TiwariTMC}. Over \(K'\) the normalizations corresponding to the two nonconjugate geometric \(A_5\) subgroups give the degree-eleven covers \(\bar W_i\). Their partitions \((11;1^3 2^4;5^2 1)\) give genus one. Over \(s=0\) the unique geometric point has width eleven. It is \(K'\)-rational since it is the entire geometric support of that fibre. The nonsquare arithmetic coset exchanges the two subgroups, so \(E_2=E_1^\tau\) with \(\tau\) the nontrivial automorphism of \(K'/K\).

Write \(\bar f_i:Z_{s,K'}\to\bar W_i\) for the degree-six projections and put \(\bar B=\sum_i\bar f_i^*E_i\). Their pullbacks under \(q_s:Y_s\to Z_s\) give the invariant summands in the two full degree-six images upstairs. The map \(q_s^*\) is injective because the double cover ramifies at the odd-width points over the order-five value, and a nontrivial kernel for a quadratic pullback on the Jacobian would give an étale quadratic factor. Each double cover \(W_i\to\bar W_i\) also ramifies, by the genera four and one. Thus the embedding assertions upstairs imply that the two \(\bar f_i^*\) are embeddings. If their images meet, the corresponding point upstairs belongs to the order-eleven gluing subgroup of Theorem 8.2 of \cite{TiwariTMC}. This subgroup is anti-invariant, whereas pullback from \(Z_s\) is invariant. The intersection is therefore trivial. The addition map on the two elliptic curves descends from these conjugate embeddings to \(\operatorname{Res}_{K'/K} E_1\simeq_K\bar B\). Proposition 21.2 of \cite{TiwariTMC} gives the indicated isogeny to \(B_3\), with kernel prime to eleven.

The mixed correspondence \(n=\bar f_{1*}\bar f_2^*:E_2\to E_1\) is Galois conjugate to \(n^t\). Its pullback to the two invariant elliptic subvarieties upstairs agrees with the mixed push--pull of Theorem 8.2 of \cite{TiwariTMC}: the normalized quadratic pullback has the indicated commutative square on the étale locus, and push--pull base change there extends to divisor classes. The identity \(n^tn=[3]\) follows by restriction and injectivity of the quadratic pullbacks. Hence \(\deg n=3\). This realizes the square-root-of-three action without any numerical isogeny identification. 

\subsection{Integral correspondence and relative traces}\label{sec:surface-traces}

Use the normalized orbitals \(F_0,\ldots,F_5\) in \cite[(19.2)]{TiwariTMC}, with \(F_5\) the diagonal. Multiplying the exact compact action matrix \cite[(19.5)]{TiwariTMC} gives \[
 \Xi=6F_0+4F_1+5F_2+4F_4+16F_5,\qquad
 \Upsilon=4F_0+2F_2+3F_3+2F_5.
\] The compact coordinate vectors are \((0,0,0,33,0)^t\) and \((0,0,0,0,11)^t\), respectively. Thus \(\Xi=33e_3\) on the Jacobian, and \(\Upsilon\) acts as \(11\sqrt3\) on \(B_3\) and zero on the complementary factors, with the sign convention of that table. The coefficient vectors are effective representatives, obtained by using the triviality on the Jacobian of the sum of all orbitals. The inverse of the first five columns of that matrix has denominator 33 on the fourth unit vector and 11 on the fifth. Since the only integral relation is the all-ones cycle, these are the least positive multipliers in this normalized arithmetic orbital order. The denominator computation says nothing about multipliers in the full integral endomorphism ring.

For the known \(Q_0\in Z_{\rm ns}(K)\) above \(s=1\), the map \(Q\mapsto \Xi[Q-Q_0]\) takes values in \(B_3\). It induces a surjective homomorphism on the Jacobian. This is an arithmetic divisor map on the marked model even in the absence of an affine genus-two equation. \cite[Appendix E]{TiwariTMC}.

On the geometric group \(G=\mathrm{PSL}_2(\mathbf F_{11})\), let \(\psi\) denote the sum of the two half-discrete-series characters used for the elliptic block in Section~\ref{sec:hecke-traces}. The \(M_2(\mathbf Q)\) block is the discrete-series character \(\xi\) of dimension ten attached to the exponent-one character of the nonsplit subgroup of order six. To identify it, the nonsplit stabilizer is dihedral of order twelve. The order-six torus contributes 12 to the character sum including the identity, and its six reflections add \(-12(-1)^k\) for torus exponent \(k=1,2\). The invariant dimension is consequently two for exponent one and zero for exponent two. The inertia-invariant dimensions for \(\xi\) at \(0,1,\infty\) are \(0,6,2\). The compact multiplicity is two, so the trace on the character multiplicity space is the elliptic trace of \(E_1\) when the residue determinant is square.

The two characters agree on scalars (10), nonidentity unipotents (\(-1\)) and nonidentity split semisimple elements (0). For nonsplit orders \(2,3,6\), their values are \[
\psi=(2,-2,2),\qquad \xi=(2,1,-1).
\] The branch averages also agree. At the parabolic cusp they are zero. At the order-five cusp the coset is either the split order-five subgroup or consists of nonsplit involutions, giving two in both cases. At the order-two cusp \(s=1\) a coset in the nonsplit order-six torus either contains the identity or contains one element each of orders three and six. The averages in the two cases are six and zero for both characters. A determinant-square coset outside that torus consists of nonsplit involutions and gives two. These computations use the actual marked branch Frobenius described in Section~\ref{sec:hecke-traces}. In particular, any scalar-versus-unipotent ambiguities on the smooth locus disappear in the character difference.

For a residue field of size \(Q\) where the determinant is square, let \(N_i\) count smooth finite stalks of projective order \(i\), for \(i=3,6\). Then \[
 a(E_1)=a(E_0)+3(N_6-N_3).
\] On the actual \(v=1-s\) Hecke family the labelled trace modulo eleven is \((W-7A)/(3-7)\), with \(W\) the RM--Frobenius trace from the polynomial gcd formula in Section~\ref{sec:hecke-traces}. For nonsplit stalks \(a^2/Q\bmod11\) is \(0,1,3\) for orders \(2,3,6\), respectively. This implements the formula without deciding any repeated-root cases. At a place split in \(K'/K\) the surface polynomial is the square of \(X^2-a(E_1)X+Q\) by the geometric isogeny over \(K'\). At a place inert in \(K'/K\), arithmetic Frobenius interchanges the two summands of the Weil restriction. Use the trace over the quadratic residue extension to obtain \(X^4-a(E_1)X^2+Q^2\) over the original residue field. See \cite[\S\S19--21 and Appendix D]{TiwariTMC} and Appendix~\ref{app:certificates}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1429}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1905}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1905}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1429}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1905}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1429}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Place of \(K\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(Q\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Size used on \(E_1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\((N_3,N_6)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Trace on \(E_1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Polynomial on \(B_3\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Above 3 & 9 & 9 & \((0,1)\) & \(-2\) & \((X^2+2X+9)^2\) \\
Above 7 & 49 & 49 & \((8,11)\) & \(-5\) & \((X^2+5X+49)^2\) \\
Above 13 & 169 & 169 & \((29,31)\) & \(-20\) & \((X^2+20X+169)^2\) \\
\((19,\alpha-4)\) & 19 & 361 & \((64,64)\) & \(-38\) & \(X^4+38X^2+361\) \\
\((19,\alpha-14)\) & 19 & 361 & \((46,50)\) & \(-26\) & \(X^4+26X^2+361\) \\
\((31,\alpha-12)\) & 31 & 31 & \((1,6)\) & \(10\) & \((X^2-10X+31)^2\) \\
\((31,\alpha-18)\) & 31 & 31 & \((6,6)\) & \(-5\) & \((X^2+5X+31)^2\) \\
\((59,\alpha-25)\) & 59 & 59 & \((7,13)\) & \(3\) & \((X^2-3X+59)^2\) \\
\((59,\alpha-33)\) & 59 & 59 & \((10,13)\) & \(-6\) & \((X^2+6X+59)^2\) \\
\end{longtable}

The use of \(E_0\) in this calculation is its arithmetic identification in Theorem~\ref{thm:ns-elliptic}. These are polynomials for the existing geometric comparison, so finite Frobenius matching is not used to infer an isogeny. At 31 the distinct surface traces also rule out descent up to isogeny as a base change of a surface over \(\mathbf Q\).

\subsection{Torsion and the endomorphism algebra}\label{sec:surface-end}

The orders in good reduction at the places over 3 and 7 are \(144\) and \(3025=55^2\). Combining prime-to-residue-characteristic injection at the two places kills all possible torsion, both for \(B_3(K)\) and, using the unsquared orders 12 and 55, for \(E_1(K')\). The reductions of \(E_1\) at those places of \(K'\) are ordinary. Their geometric rational endomorphism fields are \(\mathbf Q(\sqrt{-2})\) and \(\mathbf Q(\sqrt{-19})\), calculated from the trace discriminants. A characteristic-zero CM field would embed into both by good specialization, which is impossible. This gives \(\operatorname{End}^0_{\overline K}(B_3)=M_2(\mathbf Q)\).

All rational geometric endomorphisms are defined over \(K'\) because the factors are non-CM and the isogeny \(n\) is defined there. In coordinates given by \(n\), Galois descent conjugates matrices by a rational matrix with square 3, represented up to choice of basis by \(\left(\begin{smallmatrix}0&3\\1&0\end{smallmatrix}\right)\). Its centralizer is the quadratic field \(\mathbf Q(\sqrt3)\). This also follows by comparing the invariant and anti-invariant diagonal and off-diagonal maps of the product. Thus the actual arithmetic factor has even Mordell--Weil rank.

We next bound the Mordell--Weil rank using the two conjugate isogenies, even without a small affine equation for $E_1$.

\subsection{Kernel fields of the three-isogenies}\label{sec:surface-kernels}

\begin{proposition}\label{prop:kernel3}
Write $F=K'$, $s_0^2=-11$ and $r_0=(1+s_0)/2$. Up to exchanging the conjugate quotients the nonzero kernel points of the two isogenies are defined over $F(\sqrt d)$ and $F(\sqrt{\tau d})$, where $d=-s_0r_0$ and $d\tau(d)=33$. Both characters are nontrivial, with product $\chi_{-3}$ over $F$. Also $E_1(F)$ has a nontorsion divisor class supported on two cusps.
\end{proposition}
\begin{proof}

Use the smooth genus-one quotient \(\bar W_1\) of the actual frame from \cite[Theorem 8.2 and Proposition 21.2]{TiwariTMC}. The passport over \((0,1,\infty)\) is \((11;1^3 2^4;5^2 1)\). The unique point over \(0\) is the origin \(O\). The unique width-one point over \(\infty\) is also defined over \(F\), since Galois preserves the ramification index. Denote it by \(P\). These points lie over different parameter values, so \([P-O]\ne0\) under \(\bar W_1\simeq E_1\). The trivial torsion established above makes \([P-O]\) nontorsion. Its image in \(B_3(K)\) under the Weil-restriction isogeny is a specific nontorsion class. This supplies the nonzero point required for a rank-two logarithm calculation.

For either isogeny let \(b\in F^\times/F^{\times2}\) be its kernel character. Cartier duality and \(n^\tau=n^\vee\) give \(b\tau(b)=-3\) in \(F^\times/F^{\times2}\). The norm of a representative is totally positive in \(K\), while the kernel of restriction from \(K\) on squareclasses is generated by \(-11\). Hence \(N_{F/K}b=33\) modulo \(K\)-squares. The element \(s_0r_0\) has exact norm 33. If \(N(u)=a^2\in K^{\times2}\), Hilbert 90 gives \(u/a=v/\tau(v)\), so the class of \(u\) is represented by \(aN(v)\in K\). Thus write \(b=s_0r_0\,c\) with \(c\in K^\times\).

The curves have good reduction away from \(2,5,11\) by the good compact models and the isogeny of Theorem~\ref{thm:surface}. This implies that the kernel is unramified outside \(2,3,5,11\). At the two primes over 3 the elliptic trace is \(-2\) in residue cardinality 9, so the reduction is ordinary with Frobenius 1 on the order-three geometric étale subgroup. A degree-three isogeny is connected or étale there, and its dual has the opposite type. At its étale prime the kernel is trivial as a character. At the other it is \(\chi_{-3}\) locally, by conjugate duality. Choose the sign of \(s_0\) so that \(r_0\) is a unit at the étale prime. The unit part of \(s_0r_0\) there has residue in \(\mathbf F_3^\times\), which is square in \(\mathbf F_9\). The valuations used here fix \(v_3(c)\) to be even. At all primes away from \(2,5,11\) it is even. In the class-number-one field \(K\) this leaves the generators

\[-1,\quad \phi=1+\alpha,\quad 2,\quad \sqrt5,\quad \alpha-3,\quad -\alpha-4.\]

For a good prime with \(Q\equiv1\bmod3\), the trace on \(E_1\) is congruent to \((1+Q)\chi_b(\mathrm{Frob})\) by the exact sequence for its order-three subgroup. Both conjugate kernels have the same sign at those primes. The additional trace calculation is at 181.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2143}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2143}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2857}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2857}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Rational prime
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Marked eigenvalue or norm field
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Trace on \(E_1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Kernel sign
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
7 & \(Q=49\) & \(-5\) & \(-1\) \\
13 & \(Q=169\) & \(-20\) & \(-1\) \\
19 & \(\alpha=4,14\), \(Q=361\) & \(-38,-26\) & \(-1,-1\) \\
31 & \(\alpha=12,18\) & \(10,-5\) & \(-1,-1\) \\
59 & \(\alpha=25,33\) & \(3,-6\) & trace test vacuous \\
181 & \(\alpha=13,167\) & \(-25,5\) & \(+1,+1\) \\
\end{longtable}

The labelled nonsplit counts \((N_3,N_6)\) at 181 are \((26,26)\) and \((25,35)\). The trace formula of Section~\ref{sec:surface-traces} gives the two traces from these counts. Over the inert places in the table the signs of the base generators are obtained by norms to the rational residue field. At split places they are Legendre symbols of the actual residues. The tests at 3, 7, 13 and 31 leave the two distinct classes \(-s_0r_0\) and \(-2s_0r_0\) over \(F\). The two written representatives \(-1\) and \((\alpha-3)(-\alpha-4)=11\) for the factor \(c\) differ by a square over \(F\). At 181, \(\sqrt{-11}=52\) is a valid residue. The sign is \(+1\) on \(-s_0r_0\) and \(-1\) on \(-2s_0r_0\), since 2 is nonsquare. This proves the claimed identification by elimination on an already known kernel, without identifying an elliptic isogeny class by finite traces.

\end{proof}

\subsection{Constraints on the modular parameter}\label{sec:surface-x03}

Twist the source curve by its kernel character to make its point of order three rational. Its Tate normal form is \(Y^2+a_1XY+a_3Y=X^3\). Since \(j\ne0\), one can take \(a_1=1\) and \(a_3=(m+27)^{-1}\). The ordered \(X_0(3)\) parameter has

\[j(E_1)=\frac{(m+27)(m+3)^3}{m},\qquad j(E_2)=\frac{(m+27)(m+243)^3}{m^3},\qquad \tau(m)=729/m.\]

The first two formulae follow from the Tate normal form and Vélu's quotient. The last identity follows because \(X_0(3)\) classifies the ordered subgroup and conjugation sends the subgroup to the dual. The model in this family is the quadratic twist back by the identified source kernel character. At each prime over 3 there is good ordinary reduction and \(j\) is a unit. In residue characteristic 3 the first formula forces \(v(m)=0\) or \(6\) with the valuation normalized by \(v(3)=1\). The norm relation gives one of each. At primes away from 3 an integral \(j\) forces \(v(m)=0\). At either prime over 11, \(\tau\) fixes the prime, so \(m\) is a unit and \(j\) is integral there. Accordingly the only remaining possible support of \(m\) is over 2 and 5.

Here the ordered parameter $m$ is attached to the actual isogeny. Its value is not determined by the above constraints; in particular the argument does not infer an affine model solely from the finite Frobenius table. An alternative Riemann--Roch construction would use the pole divisor $11(O)$ of $1/s$, together with the marked degree-eleven action. We need neither equation in order to bound the rank as follows.

\subsection{Selmer bounds}\label{sec:surface-selmer}

We bound the two isogeny Selmer groups using an anti-invariant $S$-unit space. The conditions above three and the joint dyadic valuation condition constrain this space; additional reduction conditions at two and five can sharpen the rank bound.

Write \(F=K'\) and set \(s_0^2=-11\), \(d=-s_0(1+s_0)/2\). Choose the orientation in which the Cartier dual of the chosen kernel has character \(d\). Denote the isogeny with this orientation by \(\varphi\). Its kernel then has character \(\chi_{-3d}\). With \(H=F(\sqrt d)\) and relative involution \(\sigma\), Kummer theory identifies \(H^1(F,E[\varphi])\) with the anti-invariant subspace of \(H^\times/H^{\times3}\). This follows by restricting to \(H\), identifying the module with \(\mu_3\), and descending via the extra sign. The other isogeny is the conjugate and has the same dimension bounds.

The certified class groups of \(F\) and \(H\) both have order two. A polynomial for \(H\) is

\[X^8-16X^6-22X^5+195X^4+66X^3+338X^2-1606X+4139.\]

Its discriminant is \(9965030625\) and its torsion unit subgroup has order two. In \(H/F\) both dyadic primes split, one prime over 3 splits and the other ramifies, one prime over 5 splits and the other is inert, and both primes over 11 ramify. Away from \(2,3,5,11\), the good prime-to-3 local condition is unramified. In Kummer coordinates this means unit valuation modulo 3 at every prime. At a nonsplit prime of \(F\) the norm condition already implies the valuation restriction. Because the class group has no 3-torsion, classes with the required valuations are represented by \(S\)-units.

At the prime of \(F\) splitting in \(H\), the isogeny is connected over the ordinary good model. Its kernel extends as \(\mu_3\), since its Cartier dual extends as the constant étale group. The connecting classes are units by the finite-flat Kummer sequence over the local integers. At the other prime it is étale with constant kernel. Its connecting classes are unramified by smooth good reduction and étaleness. The local Kummer field is the ramified quadratic \(F_v(\sqrt{-3})\). Put \(\pi=\sqrt{-3}\). The unramified Kummer line consists of classes represented by \(1+\pi^3 b\). Indeed the cube of \(1+\pi Z\) gives the equation \(Z^3-Z-\pi Z^2=b\), whose residue is separable. Choosing a residue \(b\) of nonzero trace to \(\mathbf F_3\) produces the cubic unramified extension, so this describes the full line. The condition for a unit class is that it be a cube modulo \(\pi^3\).

We may now take \(S\) to be the primes of \(H\) over \(2,5,11\). The anti-invariant \(S\)-unit dimension is \(5\). Two dimensions come from global units and three from the split primes over \(2,2,5\). The exact computation obtains the full \(S\)-unit basis by \texttt{bnfunits}, projects by \(u\mapsto u/\sigma(u)\), and takes exact logarithms modulo cubes at the ramified prime above 3. The resulting matrix has rank two. The remaining vector space has dimension three.

At each dyadic place the local Kummer field splits, so the cohomology has dimension two, with coordinates valuation modulo 3 and residue unit modulo cubes in \(\mathbf F_4^\times\). Both kernels are rational there. Identify their local scalar cohomologies by evaluation at one prime of \(H\) over each completion. The choice of the other prime negates both its coordinates. On the 3-dimensional space from the preceding step the joint evaluation into these four coordinates is injective. The computation checks this by the increase in row rank from 2 to 5. Each individual projection is surjective. The hyperplane image has equation \(v_1+v_2=0\) in the choices used by the computation. In particular its defining equation involves both valuation coordinates and neither unit coordinate. The primes chosen by the computation are over distinct primes of \(F\), as witnessed by the rank rise to 5.

The sum of the two local Kummer dimensions for \(\varphi\) at the conjugate dyadic places is two. To see this, conjugate one local condition to the dual at the other place. The two dimensions for an isogeny and its dual over the local field sum to two by local duality, or by the ratio of component-group orders. The latter formula for split kernels and residue characteristic different from 3 gives \(1+\operatorname{ord}_3(c(E')/c(E))\) for \(\varphi\), since the isogeny has unit derivative on the formal group. Thus the product of the dyadic conditions cuts the space to dimension at most two. Torsion is zero over \(F\), and the two Mordell--Weil quotients inject into these Selmer groups. The exact sequence for multiplication by three adds their dimensions, giving rank at most four. The nontorsion divisor in Proposition~\ref{prop:kernel3} and the parity from the endomorphism calculation in Section~\ref{sec:surface-end} give the lower bound two.

If the dyadic reduction is bad, the bound improves by one more per isogeny. In the split multiplicative case the two dimensions are 0 and 2, and neither coordinate plane lies in the hyperplane image. Nonsplit multiplicative reduction over residue field \(\mathbf F_4\) cannot give rational 3-torsion since the torus has order 5 and the component group has order at most two. In the additive case both curves have component groups of order three, because the connected special fibre is additive and each kernel is rational. The map on the geometric component groups kills their entire order-three group. The local Kummer line is therefore ramified: a nonidentity component class cannot acquire a preimage over the maximal unramified extension. Two such lines give a product that is not contained in the valuation hyperplane. The bound is then one per Selmer group, proving rank two.

At 11 the Kummer field ramifies, with residue field \(\mathbf F_{11}\). Its unit group has no cubic residue quotient and principal units are 11-primary. The norm condition discards its valuation. Thus the local cohomology has dimension zero there. At 5 the Kummer fields give a split local factor over one completion, with valuation as the Kummer coordinate, and an unramified quadratic factor over the other, with unit coordinate in \(\mathbf F_{25}^\times/\mathbf F_{25}^{\times3}\).

The curves cannot have potentially good reduction both above 2 and above 5. Otherwise the \(X_0(3)\) parameter of Section~\ref{sec:surface-x03} has support only above 3 (including that it is a unit above 11). Then, with $r_0=(1+s_0)/2$, \(m/r_0^6\) or \(m/\tau(r_0)^6\) is a norm-one unit of \(F/K\). The certified unit generator of \(F\) is in \(K\) and its torsion units are \(\{\pm1\}\), so this ratio is \(\pm1\). Consequently \(j\) belongs to \(\mathbf Q(\sqrt{-11})\). The two places at 31 with a fixed residue of \(s_0\) would then have models with the same \(j\) over \(\mathbf Q_{31}\). The models have good reduction and are quadratic twists of each other, so their Frobenius traces have equal absolute values. The actual values \(10,-5\) disprove this.

If dyadic reduction is good, the reduction above 5 is potentially multiplicative and is in fact multiplicative. In a ramified twist of a multiplicative curve the component group has order prime to three and the connected group is additive. This is incompatible with the locally rational kernel of one of the two isogenies at each prime above 5. In the split multiplicative case the local condition at the inert Kummer prime is zero: the source kernel is constant and the Tate quotient is the étale isogeny, induced by the identity on multiplicative parameters and hence surjective on local points. The corresponding inert unit row increases the rank from 3 to 4 after the two dyadic good conditions are imposed. This proves rank two in this case as well. In the nonsplit multiplicative case the zero condition is instead on the split Kummer valuation. In the exact computation its valuation row gives no additional rank after the other tests. This identifies the residual rank ambiguity without assigning a reduction type that has not been computed on the actual marked curve.

For the local isogeny-descent formalism see \cite{BKLOS,SchaeferStoll}; the exact computations are in Appendix~\ref{app:certificates}.

This completes the proof of Theorem~\ref{thm:surface}.

\section{Normalized residue discs and logarithmic constraints}\label{sec:ns-logs}

The arithmetic of the two factors provides nonconstant maps from $Z$. To use them for rational parameters, one must keep the two completions above a split prime and the two branches of the quadratic normalization distinct. We illustrate this at the auxiliary prime thirty-one, with coefficient characteristic still eleven. The point counts below describe the remaining local problem; they do not constitute a global exclusion.

\subsection{The simultaneous sheet frame at thirty-one}\label{sec:ns-discs}

Write $v_1=(31,\alpha-12)$ and $v_2=(31,\alpha-18)$. By Proposition~\ref{prop:ordering11}, at both completions $t\equiv16\pmod{31}$ and the ordering sign is $-1$. The cover is good at this auxiliary prime. There are six admissible normalized residue discs on $Y_{\rm ns}$ per completion. Their images on $Z$ are four discs, as we now compute.

At the reduced parameter \(t=16=1/2\), write \(h:(x,y)\mapsto(-x,iy)\) and let \(F\) be arithmetic Frobenius on the marked constituent. This curve is smooth. On a linear marked representation \(h^2=-1\) and \(FhF^{-1}=-h\), since \(31\equiv3\bmod4\). Hence \(\operatorname{tr}F=0\). The determinant is \(31\bmod11=9\), so \(F^2=-9\) and \(F/3\) squares to \(-1\). Their projectivizations thus give a commuting pair of distinct nonsplit involutions: \(h\) cannot be a scalar multiple of \(F/3\) because they anticommute linearly.

Over \(\mathbf F_{11}\) there is a joint frame in which \[
 F/3=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 h=\begin{pmatrix}1&3\\3&-1\end{pmatrix}.
\] First take the indicated normal form of \(F/3\) by its irreducible characteristic polynomial. Matrices anticommuting with it have shape \(\left(\begin{smallmatrix}a&b\\b&-a\end{smallmatrix}\right)\). The condition \(h^2=-1\) is \(a^2+b^2=-1\). Multiplication by the norm-one subgroup, obtained by conjugation in the centralizer of \(F/3\), acts transitively on this norm fibre, so \((1,3)\) is available. This supplies simultaneous coordinates on the actual marked sheets, independently at each completion. Replacing \(i\) by its other sign is immaterial projectively. Conjugation of the rational family over $K/\mathbf Q$ exchanges both base places and both coefficient markings. Transporting the frame by this conjugation gives the description at the second marking with conjugated labels.

On nonrational projective lines the two actions are \[
 z\longmapsto -1/z,\qquad
 z\longmapsto (z+3)/(3z-1),
\] respectively. The nonsplit pairs are \(\{z,\bar z\}\) with \(\bar z=z^{11}\). The first action exchanges the pair exactly when \(z^{12}=-1\), giving twelve nonrational solutions by the norm map from \(\mathbf F_{121}^\times\). The only additional pair fixed by Frobenius is its eigenpair \(\{i,-i\}\). Its ordering sign is \(+1\).

Write \([a,b]=\{a+bi,a-bi\}\) with \(1\le b\le5\), where \(i^2=-1\) in the coefficient field of lines. The signed coordinate on the \(t\)-line will be \(w=1-2t\). The six admissible discs reduce to the following marked sheets.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Upstairs labels in one fold orbit
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Fold action on the upstairs sheets
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Local quotient and reference
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\([4,4]\) & Fixed, and each of its two ordered lines is fixed by \(h\) & The \(h\) eigenpair and known global half point. Downstairs uniformizer \(d=1-s=w^2\) \\
\([8,1]\) & Fixed, and its lines are exchanged by \(h\) & The \(hF\) eigenpair. Downstairs uniformizer \(d=1-s=w^2\) \\
\([1,3], [3,1]\) & The two sheets are exchanged & Unramified quadratic-quotient branches. Choose local \(r\) with \(1-s=r^2\) and \(w=+r\) or \(-r\) on the two lifts \\
\([7,4], [10,3]\) & The two sheets are exchanged & The same local shape, on a separate disc \\
\end{longtable}

Here the fold above the fixed base point \(t=1/2\) acts by \(h\), by the marked comparison between the Hecke family and its normalized quadratic pullback. The good reduction of this comparison at 31 comes from the smooth TTV family and the tame order-two chart downstairs. The \(t\)-cover is étale above the half fibre. On a fixed upstairs sheet its complete local coordinate is \(w\), and the fold sends \(w\) to \(-w\) exactly. Taking invariants gives the first two charts. On two disjoint exchanged discs, restricting the quotient to either one is a local isomorphism, giving the other two charts with the indicated sign. This describes the complete local rings, including the unit in the normalized square-root comparison.

For completeness the downstairs residue fibre above \(s=1\) has seven rational sheets. Besides the four in the table, \([0,1]\) has a rational lift with the wrong ordering sign. The two fold orbits \(\{[1,4],[9,3]\}\) and \(\{[5,1],[7,3]\}\) are rational downstairs because Frobenius swaps their two upstairs sheets. They have no rational normalized lift over the entire corresponding downstairs discs. In the ramified-base-index-two chart the leading unit in \(w^2\) divided by the square of a uniformizer is then nonsquare in the residue field. Equivalently their étale quadratic normalized lifts have nonsplit residue algebra. These exclusions hold even at the special parameter, with the normalized lift understood. See \cite[\S4.8 and Appendix D]{TiwariTMC} for the charts and Appendix~\ref{app:certificates} for this calculation.

On the \(\chi_{-1}\)-twisted ordered cover, geometric Frobenius on orders is followed by interchange of the two lines. Thus there are twelve rational ordered sheets, two over each admissible unordered sheet. Exactly the two above \([4,4]\) are fixed by the fold on the twisted ordered model. The other ten are exchanged in five pairs, including the two orders above \([8,1]\). No rational twisted ordered sheet lies above the wrong-sign eigenpair.

For \(t\) rational the two copies of \(w\) agree in \(\mathbf Q_{31}\). Conversely every value of \(w\in31\mathbf Z_{31}\) has a unique local point in each chosen upstairs disc, by the finite étale coordinate at the half fibre. Thus the 36 pairs of admissible upstairs discs each produce a copy of \(31\mathbf Z_{31}\) on the simultaneous local curve. Rational-parameter compatibility is enforced by using this common coordinate. It does not, on its own, remove any of these 36 pairs. Downstairs one must remember the distinction between \(w^2=d\) and the two individual branches \(w=\pm r\).

Theorem~\ref{thm:projective11} also does not cut these discs at 31. In the joint frame the centralizer of projective Frobenius has order 24 and is transitive on the six admissible pairs. Enumeration of the sheets verifies this orbit. For any \(t\) in the specified local residue, good unramified reduction gives the same Frobenius class as the half fibre, so the local framed twist admits a frame sending its reference pair to each of the six sheets. Such local frames do not imply any global rational point in the disc.

The argument uses tame good reduction at 31. At the primes of \(K\) over 11 only the numerical condition \(v_{11}(1-s)\ge2\) for a noncentral parameter follows from Proposition~\ref{prop:ordering11}. No integral chart at 11 is used.

\subsection{Independence on the rational-parameter curve}\label{sec:ns-differentials}

\begin{proposition}\label{prop:pullback-logs}
On the normalized simultaneous rational-parameter curve at thirty-one, pullback is injective on the direct sum of the spaces of regular differentials of the two marked covers. In particular independent annihilators from the combined elliptic and surface factors remain independent on every simultaneous admissible disc.
\end{proposition}
\begin{proof}

Work over \(\mathbf Q_{31}\), using the two models obtained from one marked \(Y_{\rm ns}/K\) at the two embeddings. They are the two distinct coefficient markings after conjugation. Write them \(Y_1,Y_2\) over the same \(t\)-line. One can form a rational-parameter curve by equating the two parameter functions on the restriction of scalars. Its base change to \(\mathbf Q_{31}\) has the simultaneous discs described by the normalization of \(Y_1\times_{\mathbf P^1_t}Y_2\). The corresponding argument also applies on the common \(s\)-line using the two \(Z\) models, before enforcing the normalized square-root condition.

The two marked geometric regular covers have group \(\mathrm{PSL}_2(\mathbf F_{11})\). Their kernels are distinct over the geometric \(t\)-line. Indeed an equality of kernels would identify their marked representations up to an automorphism of this group. Its automorphisms come from \(\mathrm{PGL}_2(\mathbf F_{11})\), which preserves the projective invariant \(\operatorname{tr}^2/\det\). The actual two order-five monodromies have different values of that invariant (the conjugate classes in the marked integral system). The same distinction survives downstairs, with the two classes exchanged by the quadratic fold. Simplicity and Goursat's lemma now give product geometric group for the joint frame. In particular the two curve function fields are geometrically linearly disjoint over the parameter line. This is where the arithmetic markings from the TTV source are used. \cite[\S\S4.6--4.8]{TiwariTTV}; \cite[\S\S4.6--4.8]{TiwariTMC}.

Let \(\pi_i:X\to Y_i\) be the projections from the simultaneous normalization and \(t_i:Y_i\to\mathbf P^1_t\). If \[
 \pi_1^*\omega_1+\pi_2^*\omega_2=0
\] for regular differentials on the two \(Y_i\), trace along \(\pi_1\). On the unramified open the trace of the second term is \(t_1^*(t_{2*}\omega_2)\) by linearly disjoint base change. This differential vanishes because trace takes regular differentials to regular differentials and \(H^0(\mathbf P^1,\Omega^1)=0\). Therefore \(\deg(\pi_1)\omega_1=0\), so \(\omega_1=0\), and then \(\omega_2=0\). The same trace identity holds on the smooth compactification. This proves injectivity of the direct-sum restriction. Any identity of such differentials on a nonempty residue disc would be an identity on the geometrically connected curve.

The individual pullback from \(B_3\) is injective on regular differentials, as \(Q\mapsto\Xi[Q-Q_0]\) induces a surjection on Jacobians and the Abel image generates the Jacobian. The same reasoning applies simultaneously to \(B_{\rm ell}\times B_3\), using the complementary projectors and the finite map from \(Y\) to \(Z\). Thus neither individual projection nor the common parameter can kill or make dependent the annihilators of the combined global logarithm space. These are geometric statements independent of knowing the rank.

\end{proof}

\subsection{The remaining rank and logarithm obstruction}\label{sec:ns-remaining}

By Theorem~\ref{thm:surface}, the arithmetic endomorphism field of \(B_3\) is \(\mathbf Q(\sqrt3)\). Since \((3/31)=-1\), put \(F=\mathbf Q_{31}(\sqrt3)\). The Lie algebra of \(B_3\) at either place is a one-dimensional \(F\)-space, with the two embeddings of the action compared using the globally defined \(\Upsilon/11\) of Section~\ref{sec:surface-traces}. The four-dimensional simultaneous Lie algebra is \(F\oplus F\). Its logarithmic subgroup is stable under \(F\) after taking the \(\mathbf Q_{31}\)-span, by functoriality and the \(\mathbf Q(\sqrt3)\)-action.

The rank is two or four. If the rank is two, the class of any nontorsion point \(D\in B_3(K)\) spans \(B_3(K)\otimes\mathbf Q\) over \(\mathbf Q(\sqrt3)\). Its local logarithm is nonzero at each good completion, since the kernel of the local logarithm on the compact local group is torsion. In chosen \(F\)-coordinates \(z_i\) on the Lie algebras put \[
 c=\log_{v_2}(D)/\log_{v_1}(D)\in F^\times .
\] Then \(z_2-cz_1\) is an \(F\)-valued annihilator, and its two \(\mathbf Q_{31}\) coordinates give independent forms. This prescription identifies the missing numerical datum precisely in rank two. The cusp class of Proposition~\ref{prop:kernel3} supplies a nonzero point. One needs that point up to the real-multiplication field and sufficiently precise values of its two logarithms. It does not need a saturated integral basis for this linear step. A subsequent reduction sieve would require control of the finite-index ambiguity.

Combining \(B_{\rm ell}\) does not give an extra annihilator on its own: the rank-two elliptic group has independent invariant and anti-invariant lines over \(\mathbf Q\), which have nonzero and independent simultaneous local logarithms at the two split completions. Rational Mordell--Weil spaces of the isogeny factors split. For a classical Chabauty computation the combined elliptic factor can provide independent reduction constraints, but the needed linear relation still comes from the surface or a further factor. The composite from the nonsplit matching through the Borel incidence vanishes (\cite{TiwariTMC}). Its Borel annihilator therefore supplies no such relation. See \cite{Siksek,TiwariPoints}.

In each admissible pair of discs use \(w=1-2t\) at both completions, with \(w\in31\mathbf Z_{31}\). For an integral choice of forms at 31, write the two local pullbacks as \(a_i(w)\,dw\), where \(a_i(w)=\sum_{j\ge0}a_{ij} w^j\) with \(a_{ij}\in\mathbf Z_{31}\). The forms can be scaled to be integral on these smooth models. The normalized orbital cycles extend there by the good marked models. The relevant logarithmic equation takes the form \[
 C+\sum_{n\ge1}(a_{1,n-1}+a_{2,n-1})\,w^n/n=0 .
\] The constant \(C\) is the combined logarithm from the fixed global reference to the two \emph{local} sections at \(w=0\). It is zero for the pair of known half-point sheets. The other centres need not be global rational points, and their constants cannot be set to zero. If a local sheet is fixed by the fold, the individual primitive relative to its local section is an even power series, by pullback through \(d=w^2\).

When \(w=31u\), the \(n\)-th positive-degree coefficient has valuation at least \(n-v_{31}(n)\). This gives an explicit uniform tail bound once low-order coefficients and constants are certified. For example, on the pair of known half-point sheets a verified unit coefficient of \(w^2\) in an even equation would force \(w=0\) throughout that disc: factor \(w^2\) and use the higher-term bounds. This is a sufficient test only. The actual coefficient was not computed, and a dimension count cannot certify its being a unit. Likewise, on any pair the geometric nonvanishing proved above would make a nonzero annihilator an analytic function with finitely many local zeros. It does not give the exact roots, their number, or their global origin.

The remaining inputs for a simultaneous completeness proof are a certified arithmetic logarithm relation and the values on the normalized discs, including their constant terms. A Mordell--Weil sieve on the two factors could then constrain disc pairs whose local equations still have several roots. Alternatively a proof using projective equality alone would need the rational-parameter theorem on its fixed marked frame twist. The exact ray-class result neither supplies that theorem nor removes the 36 disc pairs locally. Quadratic Chabauty would additionally require the relevant height pairings and their local constraints on this arithmetic model. No logarithm ratio or root count is asserted here. See \cite{BBBM,BruinStoll} for the respective methods.

The rank-four possibility of Theorem~\ref{thm:surface} would allow two independent vectors over the real-multiplication field to span the entire simultaneous Lie algebra. Even in rank two, the constants on the other local centres and the low-order logarithmic coefficients must still be computed. Thus neither the rank bounds nor the isolation of one known disc, if obtained, would by themselves classify the rational parameters.

\section{The marked genus-four quotients at thirty-one}\label{sec:line31}

We now take coefficient characteristic thirty-one. Let $\lambda_1=(31,\alpha-12)$ and $\lambda_2=(31,\alpha-18)$. The residual line locus over $M$ is of particular interest for the two modular comparisons of Section~\ref{sec:fermat-comparisons}. The coefficient-place theorem excludes stable lines over $M$ in the nonsplit disc. Outside it, the prime-field subgroup classification leaves only the full group, a Borel or a split normalizer. The remaining line structures are not settled. Their marked geometry gives smaller curves on which to seek arithmetic exclusions.
\begin{theorem}[Marked quotients at level thirty-one]\label{thm:line31}
The actual marked line cover $X_\lambda$ has degree $32$ and genus $11$; its quotient $Z_\lambda$ over $s=4t(1-t)$ has degree $32$ and genus four. Both are geometrically connected over $K$, and the two Jacobians $J(Z_{\lambda_i})$ are not isogenous over $M$. Neither descends up to $K$-isogeny to $\Q$. Above infinity the two width-one points are conjugate over $M/K$, and the six width-five points form a single orbit over $M$ with dihedral action of order $12$ over $K$.
\end{theorem}

\subsection{Arithmetic descent of the fold}\label{sec:line31-fold}

Put \(v=1-s=w^2\) with \(w=1-2t\). On the open Hecke line use

\[H_v:\quad Y^2=v^2X^5-5vX^3+5X+2.\]

Substitute \(x=wX\) in \(f_t\), giving \(f_t(wX)=w(v^2X^5-5vX^3+5X+2)\). Thus \(C_t\) and \(H_v\) after pullback differ by the twist by \(w\). The projective comparison is over \(K(w)\), because the sign of \(\sqrt w\) acts as a scalar. The double-cover involution is \((x,y)\mapsto(-x,iy)\) on the original pencil and has scalar square and scalar Galois ambiguity. The two induced RM actions match under \(x=wX\). In the Hecke model the relation for the correspondence at fixed \(Y\) is

\[X'^2-\alpha XX'+X^2=(4-\alpha^2)/v.\]

It is obtained from the cyclic auxiliary cover \(Y^2=v^2 z^5+2+v^{-3}z^{-5}\), taking the involution \(z\mapsto(vz)^{-1}\), line coordinate \(X=z+(vz)^{-1}\), and rotation \(z\mapsto\zeta_5 z\). Rotation and inverse induce the same correspondence, so it is defined over \(K\). Replacing \(\zeta_5\) by \(\zeta_5^2\) exchanges the indicated markings. This comparison uses the actual integral endomorphisms and is compatible with finite projective torsion.

\subsection{Monodromy and compact normalization}\label{sec:line31-monodromy}

Use the basis of \cite[Proposition 1.2]{TiwariTTV} with \(\mu=2+\alpha\). The two parabolics on the pullback have matrices

\[A=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad B=\begin{pmatrix}1&0\\-\mu&1\end{pmatrix}.\]

Their reductions at either mark generate \(\mathrm{SL}_2(\mathbf F_{31})\), by the full upper and lower elementary root subgroups. Both \(A\) and \(B\) act as \((31,1)\) on the projective line. The third cycle \((AB)^{-1}\) has order five and its two eigenlines split over \(\mathbf F_{31}\). Hence the third partition is \((5^6,1^2)\) and \(2g(X_\lambda)-2=-64+30+30+24=20\).

The folded projective middle matrix interchanges the two marked parabolics. In this basis it is represented by \(J=\left(\begin{smallmatrix}0&1\\-\mu&0\end{smallmatrix}\right)\), up to scalar and the choice of peripheral paths giving \(A,B\). This representative is fixed by the conjugation equations, since the centralizers of the two distinct unipotent groups intersect projectively in the identity. It has determinant \(\mu=(1+\alpha)^2\) and scales to a determinant-one matrix squaring to \(-I\). It has no fixed line. The folded infinity cycle is \((AJ)^{-1}\) with \((AJ)^2\) projectively \(AB\). Its order is five. In particular an element of order ten is impossible in \(\mathrm{PSL}_2(\mathbf F_{31})\), whose two maximal torus orders are 15 and 16. Equivalently the descent using \(v^{-1/5}\) in Section~\ref{sec:line31-counts} directly gives inertia of order five there. The result is

\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
Parameter value & \(s=0\) & \(s=1\) & \(s=\infty\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(Z_\lambda\) widths & \(31,1\) & \(2^{16}\) & \(5^6,1^2\) \\
\end{longtable}

Thus \(2g(Z_\lambda)-2=-64+30+16+24=6\). The two degree-32 covers over the same \(K\) are conjugate. Their third-cycle values of \(\operatorname{tr}^2/\det\) are distinct with a fixed branch convention. The field of constants of the full regular projective frame is \(K(\sqrt{-31})\), from the cyclotomic determinant squareclass and the geometric group. The line cover itself is defined over \(K\) and geometrically integral. The coefficient frame field is different from \(M\), the field used to test lines.

The normalized pullback of \(Z_\lambda\) by \(w^2=1-s\) is \(X_\lambda\). Away from \(s=1,\infty\) a rational choice of \(w\) gives the required lift over the same point field. At \(s=0\) the choices are \(\pm1\), with each width yielding a \(K\)-point. At \(s=1\) a width-two uniformizer gives \(1-s=u z^2\) with unit \(u\). The specialization of the normalized lift is decided by the squareclass of the leading unit on that sheet, rather than by \(w=0\) as an equation on the singular fibre product. At infinity all widths are odd, so the ramified quadratic base change preserves their individual widths on the upstairs cover. The two points at infinity of width one and the six of width five are described in Section~\ref{sec:line31-cusps}.

For \(t\) rational, \(G_M\) is normal in \(G_K\). If a line over \(M\) is not \(K\)-rational, its orbit is exactly two, giving a \(K\)-rational unordered split pair, and its ordering character is \(\chi_{M/K}\). Conversely a stable pair with that ordering yields two lines over \(M\). The ordered-pair double cover must be twisted by this specific character to produce a \(K\)-point. Equivalently the pair gives a degree-two effective divisor on the marked genus-four curve with both points over the same \(s\), with the normalized lift condition away from the branch values. This is a descent of the point condition, with no immediate reduction of Jacobian rank. The direct split-pair curve has degree 496 and genus 183 upstairs, genus 63 after folding. At \(s=1\) it has 16 fixed pairs and 240 transpositions. Its ordered version has genus 365 upstairs and genus 133 downstairs, and twisting preserves those geometric genera. In particular this route is best stated through degree-two points or incidence, since these pair covers have greater genus than the line cover.

The marked monodromy and integral charts are as in \cite[Proposition 1.2]{TiwariTTV}, \cite[\S4.8 and Appendix D]{TiwariTMC}; see also \cite{CV} and Appendix~\ref{app:certificates}.

\subsection{The marked fixed field and Frobenius counts}\label{sec:line31-counts}

Over \(K(v)\) use \(H_v\) and its prescribed RM in Section~\ref{sec:line31-fold}. Let \(\mathcal P\) be the field of the projective frame of \(H_v[\lambda]\) and \(B\) the stabilizer of one projective line. The fixed field \(\mathcal P^B\) with \(s=1-v\) is the model. A concrete coordinate algebra can be formed by imposing \([31]D=0\), \((\alpha-\bar\alpha_\lambda)D=0\), and \(D\ne0\) on the generic Jacobian using divisor classes, then taking invariants for \(D\mapsto uD\) with \(u\in\mathbf F_{31}^\times\). One must use all Mumford charts, including their reduced exceptional loci, to turn this description into a small polynomial. We avoid that elimination by counting through the torsion functor. The double transitivity of the projective-line action gives trivial automorphism group over the parameter and only the trivial and Steinberg constituents in its permutation representation. The latter has compact multiplicity eight. Its scalar correspondence algebra on the line sheets does not identify an elliptic factor or determine the full Jacobian endomorphism ring.

Away from \(2,5,31\), the smooth auxiliary cover and its relative Jacobian provide the finite étale line functor on the open base. Near each branch section, after strict henselization take the root of the parameter of degree \(31,2\), or 5 respectively. Its degree is prime to the residue characteristic. Abhyankar's lemma kills horizontal branch inertia, and the model is already étale at other codimension-one points. Purity on the regular root ring then gives the smooth orbit charts after descent. This is the level-31 application of \cite[Appendix D.1]{TiwariTMC}. The group order itself need not be prime to the residue characteristic.

To count points we extract the marked Frobenius traces on the smooth locus, test for scalars when the residual eigenvalues coincide, and add the fixed orbits on the normalized boundary fibres. At a smooth Hecke value let \(q\) be the residue cardinality at the auxiliary base place, \(a\) the residue of \(\alpha\), \(T\) the total trace of \(H_v\), and \(W\) the trace of Frobenius composed with the RM correspondence. Then the relative trace at the first coefficient mark is \((W-18T)/(12-18)\) mod 31. The correspondence intersects the Frobenius graph at the roots of

\[X^{2q}+X^2-aX^{q+1}-(4-a^2)/v.\]

The finite polynomial has simple roots. A common root with its derivative would satisfy \(X^q/X=2/a\) and \(X^2=a^2/v\). The second relation makes the ratio \(X^q/X\) equal to \(1\) or \(-1\), while \(a^2\ne4\). The polynomial gcds give \(W\) by counting the positive and zero values of \(f_v\) on that intersection, together with the single infinity contribution as in \cite[Appendix D]{TiwariTMC}. For the Frobenius fixed-line count a split regular matrix has 2 fixed lines, a nonsplit one 0, a nonidentity unipotent 1, and a scalar 32. For repeated eigenvalues the computation checks whether a scalar is impossible from the divisibility of the relative discriminant by \(31^2\). A scalar mod 31 would force that divisibility because its lift has the form \(uI+31B\). Distinct roots of the trace polynomial lift uniquely to mod \(31^2\). When both relative traces coincide modulo 31 at a repeated-eigenvalue stalk, the resultant test modulo $31^2$ leaves the stalk unresolved. Only rows without unresolved stalks are tabulated.

At \(s=0\) the two widths are distinct and contribute 2. At \(s=1\) the average of the fixed-line counts of \(F\) and \(Fh\) uses the actual half-fibre operator \(h\), then its fold. If \(q\equiv3\pmod4\) the operators anticommute linearly and both traces are zero. If \(q\equiv1\pmod4\) Frobenius is in the centralizer torus of \(h\), which is nonsplit in coefficient characteristic 31. The two traces of the permutation average give 16 points precisely when projective Frobenius lies in \(\langle h\rangle\). At infinity use the orbit calculation below.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.4000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Base rational prime and residue of \(\alpha\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Base size
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Points in degrees 1, 2, 3 over that field
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
3, unique place & 9 & \(9,93\), third count unresolved \\
11, \(\alpha=3\) & 11 & \(16,142,1264\) \\
11, \(\alpha=7\) & 11 & \(10,124,1300\) \\
\end{longtable}

The table fixes the coefficient marking \(\lambda_1\). The conjugate marking exchanges the last two rows. In particular the first three Frobenius power sums are \((-4,-20,68)\) and \((2,-2,32)\) at the two places above 11. The different first traces prove that \(J(Z_{\lambda_1})\) and \(J(Z_{\lambda_2})\) are not isogenous over \(K\) or \(M\), since 11 splits completely in \(M\). They also preclude descent of either Jacobian up to \(K\)-isogeny to \(\mathbf Q\). The exact genus-four Frobenius polynomials require one further power sum at each prime. The third count above three is not asserted: thirteen scalar ambiguities remain before applying further global constraints. The counts over 11 are independently repeatable with the extended switch in the GP certificate.

\subsection{Boundary orbits and divisor classes}\label{sec:line31-cusps}

With \(u=v^{-1/5}\) at infinity, \(X=u^2U\) gives the smooth special model \(Y^2=U^5+2\) with tame order-five rotation on \(U\). Its two eigenlines yield exactly two width-one points, both over \(M\) and interchanged over \(K\). The six other orbits form a torsor for the quotient of the split coefficient Cartan of order 30 by the inertia subgroup of order five. Over \(M\) its Galois action acts by translations of this cyclic quotient. Over \(K\), conjugation outside \(M\) inverts that quotient. At the place above 11 with \(\alpha=7\) the fixed-orbit counts from the computation are \(2,2,2\) in degrees 1, 2 and 3. These are only the two fixed-line points, so the quotient of the CM Frobenius has order six. Both markings therefore have one sextic orbit of width-five points over \(M\), and the action on the six points over \(K\) is the full dihedral group of order 12. In the computation, when \(q\equiv1\pmod5\) the labelled binomial trace uses the two rotations composing with Frobenius. Their fixed loci are evaluated by \(X^{q-1}=\zeta^{\mp k}\). Testing the torus element modulo its order-five subgroup gives 2 or 8 points. When \(q\equiv-1\pmod5\) the five Frobenius coset representatives are reflections of determinant class \(q\), giving 0 or 2.

The two widths at \(s=0\) give two distinct \(K\)-rational points \(P,Q\). Hence \([P-Q]\) is a nonzero divisor class. The two width-one points at infinity also give a nonzero \(M/K\)-anti-invariant class. Their torsion status remains open. Good reduction provides the prime-to-residue-characteristic torsion bounds \((1+\sqrt q)^8\) at the listed places, with \(q=81\) above 3 over \(M\). The calculations give no Mordell--Weil rank bound adequate for Chabauty and no Jacobian decomposition. Hyperellipticity and the canonical equations are also undetermined. A small affine model and the resulting evaluation on same-fibre degree-two divisors remain to be obtained.

The boundary and trace computations use the marked correspondence formulas of \cite[Appendix D]{TiwariTMC}; the exact calculations are recorded in Appendix~\ref{app:certificates}.

This proves Theorem~\ref{thm:line31}. The coefficient-place result gives a separate parameter restriction at thirty-one. For the ordinary auxiliary primes three and seven, a direct necessary line test is also available.
\begin{proposition}\label{prop:line31-filters}
If a smooth rational parameter admits a marked line over $M$ at coefficient characteristic thirty-one, then $t\notin1/2+31\Z_{31}$. Its smooth finite residues at three and seven cannot be $2\pmod3$ or $2,4,6\pmod7$, respectively. If a line over $M$ is not defined over $K$, every parabolic contact away from $2,5,31$ has depth divisible by thirty-one.
\end{proposition}
\begin{proof}
The first exclusion is Corollary~\ref{cor:coeff11-31} and the discussion following it.

For an \(M\)-line which is not a \(K\)-line, every ordinary parabolic contact has depth divisible by 31: if the depth were prime to 31, the transvection of Section~\ref{sec:nodes} would lie in \(G_M\) and have a unique invariant line, which normality would force to be \(K\)-stable. The other residue exclusions are \(t\bmod3\ne2\) and \(t\bmod7\notin\{2,4,6\}\) for smooth finite residues. At an inert rational prime \(q\) in \(K\), the characteristic polynomial at that rational base is \(X^4+B X^2+q^2\) from RM exchange. Over \(\mathbf F_{q^2}\) each mark has trace \(h=-B\), and at the place of \(M\), with residue degree four for \(q=3,7\), the trace is \(h^2-2q^2\), determinant \(q^4\). The excluded residues have nonsquare discriminant mod 31. These statements apply at both markings by conjugation.

\end{proof}

The degree-two divisor formulation in Section~\ref{sec:line31-monodromy} reduces the point condition to a problem over $K$ but does not give a rank bound for its Jacobian. No complete rational-value theorem is deduced.

\part{Division fields and Fermat-type equations}\label{part:fields}

We return to the primitive Fermat locus and study the restrictions imposed by its two residual modular comparisons. The marked line curves from Part~\ref{part:quotient-arithmetic} describe one of the resulting structures at thirty-one. Auxiliary division fields give a second test by specifying Frobenius classes at which the required trace congruence can be checked. The detecting-field and coefficient-prime arguments below do not require the rational-value problem on the marked curves to be settled.

\section{Two-division fields and the five-cycle test}\label{sec:twofields}

We now take \(r=5\), \(K=\mathbf Q(\sqrt5)\), \(M=M_5\) and \(\alpha=(\sqrt5-1)/2\). The residual CM comparisons on the odd \(5\)-unit branch of the generalized Fermat equation require vanishing modulo \(p\) of the full trace at primes inert in \(M/K\) (Section~\ref{cm-comparison-and-trace-divisibility}). We seek a Frobenius permutation that forces the integral trace to be nonzero. A five-cycle is a simple test: its four-dimensional two-torsion polynomial is \(\Phi_5\bmod2\), which has trace \(1\). The question is whether such a cycle can occur on the CM-inert coset. This is a joint field problem, not a choice of two independent congruences.

Write \(f_t(X)=D_5(X)+2-4t\), or \(f(X)\) when \(t\) is fixed. We first work at a general smooth rational parameter.

\subsection{Kummer parametrization}
For general smooth $t\in\Q\setminus\{0,1\}$ put
\begin{equation}\label{eq:kummer-def}
 \del=t(t-1),\quad D_0=K(\sqrt\del),\quad B_0=MD_0,\quad
 w=2t-1+2\sqrt\del,\quad z^5=w,\quad F=B_0(z).
\end{equation}
Then $w^{-1}=2t-1-2\sqrt\del$ and $w+w^{-1}=4t-2$.  For related explicit local branch-field generators see \cite[Theorem 4.20]{ACIKM} and \cite[Propositions 4.1, 4.7]{CGVT}. Lemma~\ref{lem:branch-permutation} labels the five finite roots by
\begin{equation}\label{eq:weierstrass-roots}
 x_j=\zeta_5^jz+\zeta_5^{-j}z^{-1},\qquad j\in\F_5.
\end{equation}
Let $E=K(x_0,\ldots,x_4)$ be the quintic splitting field. By faithfulness in Lemma~\ref{lem:branch-permutation}, \(E=K(J_t[2])\). Every rational conjugate of $z$ is among $\zeta_5^j z^{\pm1}$; thus $F/\Q$ is Galois.  The tower $K\subset B_0\subset F$ contains the fifth roots of unity and satisfies $[F:B_0]\in\{1,5\}$.  For rational $\del$, a nontrivial quadratic extension $D_0/K$ is always disjoint from $M/K$: otherwise $\Q(\sqrt\del)$ would be a quadratic subfield of the cyclic quartic field $M/\Q$, whose unique quadratic subfield is $K$.

\begin{theorem}[Simultaneous five-cycle and CM-inertness]\label{thm:kummer-criterion}
There exists an element in the joint two-torsion and CM Galois group acting as a five-cycle on the finite Weierstrass points and nontrivially on \(M/K\) if and only if
\begin{equation}\label{eq:two-conditions}
 D_0\ne K\qquad\text{and}\qquad w\notin B_0^{\times5}.
\end{equation}
For $D_0\ne K$ and $[F:B_0]=5$, the group $\Gal(F/K)$ has order $20$, the desired elements number four, and the corresponding union of Frobenius classes has density $1/5$ among primes of $K$.
\end{theorem}
\begin{proof}
An element $g\in\Gal(F/K)$ has signs $\eps,\eta\in\{\pm1\}$ given by $g(\zeta_5)=\zeta_5^\eps$ and $g(\sqrt\del)=\eta\sqrt\del$.  As $g(w)=w^\eta$, it sends $z$ to $\zeta_5^b z^\eta$ for a label \(b\in\F_5\). By Lemma~\ref{lem:branch-permutation} its root permutation is
\begin{equation}\label{eq:affine-action}
 j\longmapsto\eps\eta j+\eta b.
\end{equation}
For an individual element, the two properties hold precisely when \(\varepsilon=\eta=-1\) and \(b\ne0\): a five-cycle is a nonzero translation, and nontriviality on \(M/K\) gives \(\epsilon=-1\).  Such a double inversion is available exactly when $D_0\ne K$.  A \emph{nonzero} translation can then be added if and only if the Kummer extension $F/B_0$ has degree five.  The four nonidentity translations composed with double inversion are the desired elements.  If $D_0=K$, every CM-inert element has slope $-1$ and is a reflection; if $w$ is a fifth power in $B_0$, there is no order-five translation.  The kernel on the root labels consists of the available simultaneous inversions with translation zero; it intersects the subgroup fixing $M$ trivially, so $F=EM$. The group order and density follow from $[B_0:K]=4$ and $[F:B_0]=5$.
\end{proof}

\begin{remark}[Field entanglement]\label{rem:field-entanglement}
The kernel of the action on the five roots can include the double-inversion involution, which fixes the roots but acts nontrivially on $M$.  Thus the joint field $F=EM$ and the quintic splitting field $E$ need not coincide.  In the nondegenerate case $\Gal(F/K)\simeq D_{10}\times C_2$ and $\Gal(E/K)\simeq D_{10}$, with $E\cap M=K$; the five-cycle plus CM-inertness lives in a nontrivial lift over $E$.  This explains why the two Frobenius conditions cannot be imposed independently without a field-intersection calculation.
\end{remark}

\subsection{The Kummer degree on the primitive Fermat locus}
From here through Section~\ref{sec:auxiliary}, in statements about this odd \(5\)-unit branch, assume a pairwise coprime triple of nonzero signed integers satisfying
\begin{equation}\label{eq:fermat}a^p+b^p=c^5,\quad (ab,10)=1,\quad p\ge11\text{ prime},\quad p\ne19.\end{equation}
Since $a,b$ are odd, $2\mid c$. For the Fermat parameter $t=a^p/c^5$ one has
\begin{equation}\label{eq:delta-fermat}
 \del=-\frac{(ab)^p}{c^{10}},\qquad
 \Q(\sqrt\del)=\Q(\sqrt{-ab}).
\end{equation}
Since $a,b$ are odd and $c$ even, let $k=v_2(c)\ge1$.  Then $v_2(t)=-5k$ and $v_2(4t-2)=2-5k<0$.  At a place of $B_0$ above $2$, normalized by $v(2)=1$, the equation $w+w^{-1}=4t-2$ gives
\begin{equation}\label{eq:dyadic-w}
 |v(w)|=5k-2.
\end{equation}
The absolute ramification index at $2$ in the $2$-power-degree field $B_0/\Q$ is a power of two.  With integer-normalized valuation, $v_B(w)=\pm e(5k-2)$ is therefore prime to five.  Hence $w$ cannot be a fifth power in $B_0$; $F/B_0$ is a degree-five Kummer extension, with tame ramification at $2$.

Because $5\nmid ab$, the rational square class of $-ab$ cannot be $5$ times a rational square.  The only possibility for $\del$ to become a square in $K$ is thus $-ab\in\Q^{\times2}$.  The criterion \eqref{eq:two-conditions} simplifies to the following.

\begin{corollary}[Exact square-class dichotomy]\label{cor:square-class}
On the primitive Fermat locus \eqref{eq:fermat}, a CM-inert five-cycle exists if and only if
\begin{equation}\label{eq:nonexceptional}
 -ab\notin\Q^{\times2}.
\end{equation}
The failure case is precisely $ab<0$ with $|a|$ and $|b|$ both squares.  In particular the simultaneous class exists when $a,b$ have the same sign.
\end{corollary}
\begin{proof}
The Kummer extension never collapses by \eqref{eq:dyadic-w}; only $D_0=K$ can fail.  Since $a,b$ are coprime, $-ab$ is a positive rational square exactly when the signs are opposite and both absolute values are squares.
\end{proof}

At a good prime of odd residue characteristic with a five-cycle, the full trace is odd by Lemma~\ref{lem:branch-permutation}. This is the integral trace on the four-dimensional Tate module, not the trace at just one RM embedding. The same branch permutation applies to the integral Frey equation, since its scalar twist is invisible on two-torsion.

\subsection{The square-class support}
On the nonexceptional primitive locus define
\begin{equation}\label{eq:R0}
 R_0=10\prod_{\substack{q\nmid10\\v_q(ab)\text{ odd}}}q.
\end{equation}
The joint field $F/\Q$ of Theorem~\ref{thm:kummer-criterion} is Galois of degree $40$. Its ramification support is exactly the rational primes dividing $R_0$: at $2$ there is the dyadic fifth-root ramification, at $5$ there is cyclotomic ramification, and each odd prime away from $5$ with odd valuation in $ab$ ramifies already in $\Q(\sqrt{-ab})$. At an odd prime outside $5abc$, the quadratic and cyclotomic base is unramified, and $w,w^{-1}$ are units by their monic quadratic equation, so the fifth-root extension is unramified by the étale unit equation. At an odd prime away from $5$ dividing $ab$, $w\equiv\pm1$ and the fifth-root step splits locally by Hensel. Thus no other primes dividing $ab$ introduce ramification.    A prime dividing $c$ to arbitrary order does not introduce ramification in $F$ outside $2,5$; its local fifth-root valuations are multiples of five and its residual units yield unramified Kummer extensions.

For the desired class one also needs \emph{good reduction} of the Frey curve.  The field calculation supplies the relevant compatibility: at odd $q\mid ab$, $q\ne5$, the fifth-root Kummer extension splits locally by Hensel at $w\equiv\pm1$; at an unramified prime the decomposition group therefore injects into the quadratic/cyclotomic group, so a simultaneous five-cycle cannot occur there; at $q\mid c$ the element $\del=t^2(1-1/t)$ is a local square, so the sign corresponding to $\sqrt\del$ is trivial, again excluding the class.  Thus an unramified rational prime of the chosen conjugacy type automatically avoids the bad primes dividing $ab$ and the primes dividing $c$.  The coefficient characteristic $p$ remains an independent exclusion.

The four witnesses are $\tau^j d$ ($1\le j\le4$), where $\tau$ is translation and $d$ simultaneous inversion. They have order ten. Rational conjugation by an element acting on $\zeta_5$ as its square has translation multiplier $\pm2$, which fuses all four. The rational density is $1/10$. Each witness fixes $K$ and has cyclotomic slope $-1$, so its rational prime is $-1$ modulo five and splits in $K$.

On the signed-square branch of the Fermat locus \eqref{eq:fermat}, \(\delta\) is a rational square. In the affine action \eqref{eq:affine-action} the \(\sqrt\delta\) sign is therefore \(+1\); CM-inertness supplies the sign \(-1\) on \(\zeta_5\). So the multiplier on the five labels is \(-1\). Such a reflection fixes one label, and the trace on two-torsion is \(1-1=0\bmod2\) after removing the all-ones line from the permutation module of Lemma~\ref{lem:branch-permutation}. Every such good odd prime therefore has even full trace. To prove nonvanishing on this coset we need a test that separates the two even classes modulo four.

\section{Derivative fields and trace modulo four}\label{derivative-radicals-and-the-trace-test}

The reflection leaves a single rational root \(x_*\) of the monic separable reduced quintic \(f\), with the other roots in two irreducible quadratic factors. By Lemma~\ref{lem:reflection-trace},
\[
 A\equiv1-\chi\bigl(f'(x_*)\bigr)\pmod4 ,
\]
where \(A\) is the full trace and \(\chi\) is the residue-field quadratic character. At these good odd primes the derivative at the fixed root is a unit. Frobenius negates a square root of the fixed derivative precisely when \(A\equiv2\pmod4\). Since the fixed root can vary with Frobenius, we adjoin the derivative radicals at all five labels over the root field. This gives the field whose degree and admissible Frobenius classes are computed below.

\subsection{A trace congruence for quintics}\label{a-reflection-trace-lemma}

\begin{lemma}[Trace of a reflection]\label{lem:reflection-trace}
Let \(Q\) be an odd prime power and \(f=(X-r)g_1g_2\) a monic separable quintic over $\F_Q$, with $r\in\F_Q$ and the $g_i$ distinct irreducible quadratics. If $C$ denotes the smooth projective model of $y^2=f(x)$ and $\chi$ the quadratic character, then
\[
Q+1-\#C(\F_Q)\equiv 1-\chi(f'(r))\pmod4.
\]
\end{lemma}
\begin{proof}
There is one point at infinity. If $m$ counts the nonroot arguments at which $f$ has nonsquare value, the full trace is $A=Q+1-\#C(\F_Q)=2m-(Q-1)$. For a root \(\beta_i\) of \(g_i\), the product of its values over the whole base field is \(-(\beta_i-\beta_i^Q)^2\), by evaluating \(X^Q-X\). The product for the two quadratics is a base-field square: the product of the two differences is Frobenius-fixed. Remove their values at \(r\) (product \(f'(r)\)); the linear factor over the remaining arguments contributes \(-1\). Hence \((-1)^m=\chi(-1)\chi(f'(r))\). Since \(\chi(-1)=(-1)^{(Q-1)/2}\), this proves \[
 A\equiv 1-\chi(f'(r))\pmod4 .
\]\end{proof}
For leading coefficient \(a_0\ne0\) use \(f'(r)/a_0\): the scalar twist multiplies the monic trace by \(\chi(a_0)\), which leaves its even residue unchanged modulo four. The count is the trace formula for the curve; it equals the Tate-module trace on its Jacobian and reduces to the trace on four-torsion.

\subsection{The two-division field on the square locus}\label{sec:square-division}
\begin{theorem}[Division fields and signed reflections on the square locus]\label{thm:exceptional}
Under \eqref{eq:fermat}, if $-ab\in\Q^{\times2}$, the two-division field is $E=M(\sqrt[5]2)$. The derivative field $L=E(\sqrt{f_t'(r_j)}:j\in\F_5)$ has degree $320$ over $\Q$, with group $C_2^4\rtimes\operatorname{AGL}_1(\F_5)$. It is a proper subfield of the full four-division field. Exactly forty signed reflections negate the radical at their unique fixed label; they form one rational conjugacy class, and have order four. Every unramified rational prime in this class avoids $10abc$, is $-1$ modulo five, and gives full trace $2\pmod4$ at either prime of $K$ above it. The proof is given below; Section~\ref{sec:derivative-local} supplies the automatic exclusions for the Frobenius class.
\end{theorem}

Recall the Fermat hypotheses \eqref{eq:fermat}: \[
 a^p+b^p=c^5,\quad (ab,10)=1,\quad p\ge11\text{ prime},\quad p\ne19.
\] Primitivity implies pairwise coprimality; both inputs are odd, so \(k=v_2(c)\ge1\). Put \(K=\mathbf Q(\sqrt5), M=\mathbf Q(\zeta_5), t=a^p/c^5,\ \delta=t(t-1)=-(ab)^p/c^{10}\), and \(f(X)=X^5-5X^3+5X+2-4t\). These parameters are smooth. The full trace below refers to the integral Frey Jacobian unless otherwise stated. Its monic polynomial is \[
 P(X)=c^5 f(X/c)=X^5-5c^2X^3+5c^4X+2(b^p-a^p).
\] Over the normalized coordinate the curve is the scalar twist \(y^2=c f(x)\); the branch loci are related by \(X=cx\).

On the square branch \(-ab\in\mathbf Q^{\times2}\), the inputs have opposite signs and absolute values \(u^2,v^2\), with \(u,v\) positive coprime odd 5-units. Now \(\sqrt\delta\in\mathbf Q\). The rational numbers \(w=2t-1+2\sqrt\delta\) and \(w^{-1}=2t-1-2\sqrt\delta\) satisfy \[
 w+w^{-1}=4t-2,\qquad w-w^{-1}=4\sqrt\delta .
\] For any prime where the first right side is integral, both roots are integral units by the monic quadratic with constant 1. At an odd prime dividing \(c\), the right side has valuation \(-5v_\ell(c)\); unequal valuations of the reciprocal roots give \(|v_\ell(w)|=5v_\ell(c)\). This includes 5 if necessary. At 2 the valuation is \(2-5k<0\), so \(|v_2(w)|=5k-2\). In \(\mathbf Q^\times/\mathbf Q^{\times5}\), the sign is immaterial and \([w]=[2]^m\), \(m=v_2(w)\not\equiv0\pmod5\). This generates the same subgroup, not necessarily the same class, as 2. Thus with \(z^5=w\), \(M(z)=M(\pi)\), \(\pi^5=2\) (Bézout modulo 5). This is degree five over \(M\), by the valuation at the unramified prime over 2.

Choose the real fifth root $z$ of $w$ and set \(s_j=\zeta_5^j z,\ r_j=s_j+s_j^{-1}\). These are the five roots of \eqref{eq:weierstrass-roots} with the choice of the real fifth root. The 20 automorphisms obtained from \(z\mapsto\zeta^b z,\ \zeta\mapsto\zeta^m\) act by \(j\mapsto mj+b\); these are all distinct permutations. Consequently the root splitting field over \(\mathbf Q\) is the full field \(M(z)\). By Lemma~\ref{lem:branch-permutation} this is also the two-division field. The twist by \(c\) acts trivially at level two. We have proved \[
 \mathbf Q(J_t[2])=\mathbf Q(\operatorname{Jac}(P)[2])=E=\mathbf Q(\zeta_5,\sqrt[5]2);
 \quad \Gal(E/\mathbf Q)=\mathrm{AGL}_1(\mathbf F_5),\quad \Gal(E/K)=D_{10}.
\] Here and below \(\operatorname{Jac}(P)\) denotes the Jacobian of \(Y^2=P(X)\), and \(D_{10}\) has order ten. The fixed field of even root permutations is \(K\): translations and slope \(-1\) are even, slopes 2 and 3 are odd. The Fermat hypothesis is essential to the constancy of the field. For general rational parameters with $\delta$ square, the field may be smaller: take \(w=32,\ t=(w+1)^2/(4w)=1089/128\); the fifth root is rational.

At good primes outside \(10abc\), \(P'(cr_j)=c^4 f'(r_j)\), so the derivative sign agrees for the two monic equations. Put \(d_j=f'(r_j)\) and write \(L=E(h_j:j\in\mathbf F_5)\), \(h_j^2=d_j\). Differentiation gives the following three forms, each useful in a different local calculation: \[
 d_j=5s_j^{-4}\frac{s_j^{10}-1}{s_j^2-1}
     =5s_j^{-4}\sum_{i=0}^4s_j^{2i}
     =5r_j^4(1-3r_j^{-2}+r_j^{-4}).
\] Use the polynomial \(5(r_j^4-3r_j^2+1)\) when a root might be zero. The product of the derivatives is $\Delta^2$, where $\Delta=\prod_{i<j}(r_i-r_j)$, since $(-1)^{10}=1$. In fact \(\mathrm{disc}(f)=5^5 2^8\delta^2\), by multiplying the quotient expressions and using \(w-w^{-1}=4\sqrt\delta\). The discriminant of \(P\) is \(c^{20}\mathrm{disc}(f)=5^5 2^8(ab)^{2p}\). Neither polynomial discriminant is a number-field discriminant.

\subsection{Nonzero derivative square classes}\label{nonzero-derivative-square-classes}

If some prime divides \(uv\) oddly, it is away from \(10c\). In the unramified completion of \(E\), four derivatives then have odd valuation (Section~\ref{sec:derivative-local}). Translation carries any label to any other, so none of their global classes is zero. To see that such a prime exists, suppose both \(u,v\) were squares (equivalent to \(uv\) square). Taking the larger and smaller fourth roots of the absolute inputs, each raised to \(p\), gives coprime positive odd \(X>Y\) with \(X^4-Y^4=|c|^5\). Put \(U=(X+Y)/2,\ V=(X-Y)/2\); they are coprime, of opposite parity. Then \[
 8UV(U^2+V^2)=|c|^5 .
\] The odd one of \(U,V\) is \(s^5\), and \(U^2+V^2=h^5\), by pairwise coprimality of the three factors and oddness of the latter. If \(T\) is the even one, then \(h^5+(-s^2)^5=T^2\). Its signed inputs are coprime and nonzero; \(T\ge2\) makes the product different from \(\pm1\). This contradicts Poonen \cite[Theorem 1]{Poonen}, the exponent-five case of the theorem on $x^n+y^n=z^2$ (see also \cite{DarmonMerel}).  This excludes simultaneous fourth powers, not all opposite-sign squares.

The map \(\mathbf F_2^5/\langle\mathbf1\rangle\to\langle[d_j]\rangle\) is a surjection from a simple $\F_2[C_5]$-module onto a nonzero module: it is the factor \(\mathbf F_2[T]/(\Phi_5)\) of the regular cyclic module, and \(\mathrm{ord}_5(2)=4\). Hence the only square relation is the Vandermonde one, the Kummer rank is four, and \([L:E]=16,\ [L:\mathbf Q]=320\). Galois stability is clear from permutation of the radicands. The same group computation applies more generally whenever \(\delta\) is a rational square, \(w\notin M^{\times5}\), and some derivative is nonsquare. For example \(w=8,t=81/32\) is smooth, with \(E=M(\pi)\) by the dyadic valuation and four odd derivative valuations at 7 by the derivative formula and \(v_7(8^2-1)=1\). The example does not require a Fermat solution.

Normalize the five radicals by \(\prod h_j=\Delta\). For the sign coordinates, write \(g(h_j)=(-1)^{e_{\sigma j}}h_{\sigma j}\). The resulting faithful embedding has image in \[
 \{(e,\sigma):\sigma\in\mathrm{AGL}_1(\mathbf F_5),\quad \textstyle\sum e_j=\operatorname{par}(\sigma)\}.
\] This set has 320 elements, so equality follows. Its law is \((e,\sigma)(e',\tau)=(e+\sigma e',\sigma\tau)\). A homomorphic section is \(\sigma\mapsto(\operatorname{par}(\sigma)\mathbf1,\sigma)\): the constant vector is invariant and has odd weight. Over \(K\) the zero-sign section works. With \(V=\ker(\sum:\mathbf F_2^5\to\mathbf F_2)\) the groups are \(V\rtimes\mathrm{AGL}_1\) and \(V\rtimes D_{10}\), respectively. For an odd permutation the section changes the signs of all five radicals.

\subsection{Rational witness classes}\label{rational-witness-classes}

Take \(\rho:j\mapsto-j\). Among its lifts, the witnesses have \(e_0=1\). The two pair sums on \(\{1,4\},\{2,3\}\) are unequal, so squaring gives the nonzero vector \(e+\rho e\), and the order is precisely four. Conjugation by \(V\) adds \((1+\rho)V\), freely varying the two common sign changes on the moved pairs. There are four lifts for each ordered choice of pair sums. The centralizer of \(\rho\) in $D_{10}$ has order two and does not swap the pairs. Five conjugate reflections therefore give two classes of 20. Slope 2 interchanges the pairs; conjugation by its rational section fuses the classes. There is one conjugacy class of size $40$ in $\Gal(L/\Q)$, of density \(1/8\) over \(\mathbf Q\), and its union has density \(1/4\) over \(K\). The order is computed in $\Gal(L/\Q)$.

\subsection{Relation to the four-division field}\label{relation-to-the-four-division-field}

For a monic separable odd-degree model in characteristic different from two, over the field of the ordered roots, the halves of the branch divisor \([(r_i,0)-\infty]\) are in Galois-equivariant bijection with the independent choices of square roots of \(r_i-r_j\) for \(j\ne i\). See Zarhin \cite[Theorem 3.2, Remark 3.6 and Example 3.7]{Zarhin}. Thus an automorphism fixing all four-torsion fixes these choices; the square roots, and therefore their product \(\sqrt{f'(r_i)}\), lie in the four-division field. The converse generation by \emph{all ordered differences} follows by the same formulas since the branch divisors generate two-torsion. Compare also Yelton \cite[Proposition 3.1]{Yelton}, which gives the generic formula under its constant-field hypotheses. The argument applies to \(P\) as well, using its own branch differences. In fact the containment for each monic Jacobian here is proper: \(V\) has zero coinvariants under a translation of order five, and translations of the affine group are commutators with a nontrivial dilation. Thus \(\Gal(L/\mathbf Q)^{\rm ab}=C_4\), with unique quadratic subfield \(K\). But the full four-division field of a principally polarized Jacobian contains \(\mu_4\) by the Weil pairing, so it contains \(i\notin L\).

\subsection{Ramification and admissibility on the square branch}\label{sec:derivative-local}\label{ramification-and-admissibility-on-the-square-branch}

Normalize \(v_\ell(\ell)=1\) except where a uniformizer is explicitly specified. On the square branch define \[
 R_4=10\prod_{\ell\nmid 10,\ 4\nmid v_\ell(ab)}\ell .
\] We prove that the exact finite ramification support of \(L/\mathbf Q\) is the support of this squarefree integer. In the next paragraphs the prime above a rational prime is fixed, so statements about which sign Frobenius takes refer to a decomposition group at a specified place.

\textbf{At 2 and 5}, ramification already occurs in \(E\) (respectively a tame fifth root and the fifth cyclotomic extension). These primes cannot be unramified witnesses.

\textbf{At \(\ell\mid ab,\ \ell\nmid10\)}, \(w\equiv\varepsilon=\pm1\pmod\ell\). Hensel at \(\varepsilon\), with derivative 5, gives a fifth root \(z_*\in\mathbf Q_\ell\) reducing to \(\varepsilon\). All five roots lie in the local cyclotomic field, so the completion of \(E\) is precisely the unramified completion of \(M\). The five reductions of \(s_j^2\) are all fifth roots of unity, once each. At the unique label with reduction 1 the geometric sum gives \(d_*\equiv25\). At the other four the derivative denominator is a unit and \[
 v_\ell(d_j)=v_\ell(w^2-1)=v_\ell(4w\sqrt\delta)=p v_\ell(uv).
\] The normalization is integral because \(E\) is unramified here. A quadratic extension defined by an even valuation splits or is unramified, by removing a square and considering the residue of the unit. An odd valuation gives tame index two. All the ratios between odd-valuation radicands have even valuation, so the compositum has exactly index two if \(v_\ell(ab)\equiv2\pmod4\), and is unramified if \(4\mid v_\ell(ab)\).

To exclude these unramified primes from the specified Frobenius class, we use the derivative at the fixed root. The individual root \(r_*=z_*+z_*^{-1}\) lies in \(\mathbf Q_\ell\); any reflection in the decomposition group must fix \emph{this} label, since it fixes just one. Its derivative has reduction 25 and therefore both square roots belong to \(\mathbf Q_\ell\). Every element of the local group fixes them. Thus a witness is impossible even when \(4\mid v_\ell(ab)\).

\textbf{At \(\ell\mid c,\ \ell\nmid10\)}, all \(s_j\) have valuation \(v_\ell(w)/5=\pm v_\ell(c)\); hence \(v_\ell(r_j)=-v_\ell(c)\). The field \(E=M(\sqrt[5]2)\) is unramified: the prime is away from the discriminants of \(X^5-2\) and the cyclotomic field. The identity \[
 d_j=(\sqrt5\,r_j^2)^2(1-3r_j^{-2}+r_j^{-4})
\] makes each derivative a square in each completion of \(E\): the last unit is 1 modulo the maximal ideal in odd residue characteristic. Thus \(L/E\) splits completely there. In particular an unramified lift of a reflection here would have order two, not four. There is also a direct verification of the sign: a rational witness has cyclotomic slope \(-1\), so \(\ell\equiv-1\pmod5\) and \(\sqrt5\in\mathbf Q_\ell\). The unramified decomposition group of \(E/\mathbf Q\) is generated by Frobenius; its unique fixed label \(r_*\) belongs to \(\mathbf Q_\ell\). The displayed identity now makes \(d_*\) a square in \(\mathbf Q_\ell\).  On the integral model \(X_*=cr_*\) is a unit, and the reduced polynomial \(X^5+2(b^p-a^p)\) has nonzero constant and unique rational root since \(5\nmid\ell-1\). Its derivative there is \(5X_*^4\), a square; the scaling changes the derivative by \(c^4\). The integral model has good reduction here, although the normalized model has a pole.

\textbf{At every remaining \(\ell\nmid10abc\)}, \(E\) is unramified and the roots are integral with unit discriminant; each derivative is a unit, so the radical extensions are unramified. This finishes the support proof.

Every unramified rational prime in the 40-element class avoids $10abc$, and splits in $K$ with both primes CM-inert in $M/K$. At such a prime the reduced quintic has five distinct branch roots and Frobenius acts as a reflection, of factorization type $(1,2,2)$. The fixed derivative is a unit; its radical is negated precisely when the reduced derivative is a nonsquare in $\F_q$. Lemma~\ref{lem:reflection-trace} therefore gives $A_{\mathfrak q}\equiv2\pmod4$ for the integral Frey Jacobian. Conversely this congruence on the CM-inert coset away from the finite excluded set forces the negative sign. Chebotarev gives the claimed exact densities; this completes the proof of Theorem~\ref{thm:exceptional}. Only \(q=p\) still needs independent exclusion.

\subsection{Exact absolute discriminant}\label{exact-absolute-discriminant}
\begin{proposition}[Absolute discriminant of the derivative field]\label{prop:derivative-discriminant}
On the square branch the absolute field discriminant is
\[|d_L|=2^{\nu(k)}5^{368}(R_4/10)^{160},\qquad \nu(1)=376,\quad \nu(k\ge2)=256.\]
\end{proposition}
\begin{proof}

For a degree-\(n\) Galois field, if \(d\) is the different exponent in local top-field uniformizer units and \(e\) is the ramification index, the rational discriminant exponent is \((n/e)d\): it is the sum of \(f d\) over the primes. In particular away from 2 and 5 the ramified primes in Section~\ref{sec:derivative-local} contribute 160 each; all remaining exponents are zero.

\textbf{At 5.} Put $N=\Q_5(\pi)$. Over \(\mathbf Q_5\), \(\pi-2\) is a uniformizer: \((T+2)^5-2\) is Eisenstein. The different of the resulting totally ramified degree-five extension has exponent \(v_N(5\pi^4)=5\). The cyclotomic degree-four extension is totally ramified, so in the compositum \(20\mid e\) by coprimality and hence \(e=20\). The relative step of degree four over \(N\) is tame, and the different exponent in \(E\) is \(4\cdot5+3=23\). If \(5\mid c\), the local derivative formula at poles in Section \ref{sec:derivative-local} applies also in odd residue characteristic 5 as \(\sqrt5\in E\). If \(5\nmid c\), both \(\sqrt\delta\) and \(w\) are units, so \(w^2-1=4w\sqrt\delta\) is a unit. Thus \(s_j^2-1\) is a unit and \(\sum_{i=0}^4s_j^{2i}\equiv(s_j^2-1)^4\) mod the maximal ideal. This nonzero square lifts; \(5s_j^{-4}\) is already a square. In both cases \(L/E\) splits locally: the rational exponent is \(16\cdot23=368\).

\textbf{At 2, base field.} Write \(T=\mathbf Q_2(\zeta_5,\pi)\), \(T_0=\mathbf Q_2(\zeta_5)\). The residue degree is four, \(2=\pi^5\), the tame index is five, and the different exponent is four. For \(k\ge2\), \(v_2(r_j)=-k+2/5\). The unit correction to \(5r_j^4\) differs from 1 by valuation \(2k-4/5>2v_2(2)\); it is a square by Hensel. The relative step splits and the rational exponent is \((320/5)4=256\).

\textbf{At 2, \(k=1\).} Invert \(w\) if necessary; now \(v_2(w)=3\). Up to labelling, \(s=s_j=\gamma_j\pi^3\), \(\gamma_j=h\zeta^j\) with \(h\) a rational 2-adic unit. Use \(v_\pi(\pi)=1\). Remove the square \(5s^{-4}\). The remaining unit is \(U=1+s^2+s^4+s^6+s^8\). Modulo \(\pi^{11}\), \[
 U/(1+s)^2\equiv1-2s=1-\gamma_j\pi^8 .
\] Indeed the discarded \(s^4\) has depth 12, and multiplying the depth-eight difference by the correction from the inverse denominator does not affect the assertion. Pick \(\beta_j\in\mathcal O_{T_0}\) with \(\bar\beta_j^2=-\bar\gamma_j\); the error is divisible by \(2=\pi^5\) since \(T_0\) is unramified. Dividing by \((1+\beta_j\pi^4)^2=1+\beta_j^2\pi^8+\beta_j\pi^9\) gives a class representative \(b_j\equiv1-\beta_j\pi^9\pmod{\pi^{10}}\). In \(\mathbf F_{16}\), \(\bar\beta_j=\bar\beta_0\bar\zeta^{3j}\); only the full sum of these five nonzero residues vanishes, by \(\Phi_5\). Every nonempty proper subset product therefore has a representative \(b\) of exact depth nine.

For each such \(b\), the polynomial of \((\sqrt b-1)/\pi^4\) is \[
 X^2+\pi X-(b-1)/\pi^8 .
\] It is Eisenstein. Thus exact depth nine really gives a nonsquare, even after allowing arbitrary square factors. The derivative in the quadratic extension has valuation \(\min(11,2)=2\), and an Eisenstein uniformizer generates the integer ring. This proves rank four locally, with each of the 15 distinct quadratic subextensions ramified and having relative discriminant ideal \((\pi)^2\). Since the nontrivial cyclic unramified quotient of an elementary 2-group would have a quadratic quotient, the local degree-16 extension is totally ramified.

Apply the abelian conductor--discriminant formula over \(T\) (see \cite{SerreLocal}). The 15 nontrivial characters factor through those 15 quadratics; their local Artin conductors all have exponent two (the quadratic discriminant--conductor identity). Their product gives relative discriminant exponent \(15\cdot2=30\) in \(T\). Relative residue degree one makes this also the relative different exponent upstairs. Transitivity gives \(30+16\cdot4=94\) for the full local different; \(e=80\). Hence the absolute exponent is \((320/80)94=376\). Equivalently the discriminant tower gives \(16\cdot16+4\cdot30=376\) in rational units.

Consequently \[
 |d_L|=2^{\nu(k)}5^{368}(R_4/10)^{160}.
\]
\end{proof}

\section{Effective selection of Frobenius primes}\label{sec:effective}

The preceding fields provide a class with nonzero trace on each square-class branch, and their local analysis ensures that unramified primes in the class avoid \(10abc\). The modular comparison contributes the separate congruence modulo \(p\). When using a least-prime bound we must still arrange that the prime selected is not \(p\).

Put \(R_0\) as in \eqref{eq:R0} and \(R_4=10\prod_{q\nmid10,\,4\nmid v_q(ab)}q\) on both branches; $R_0\mid R_4$. Write \(A_{\mathfrak q}\) for the full integral trace on the Jacobian of \(Y^2=P(X)\); the relative trace at one marking is a different quantity.
\begin{theorem}[Unified effective obstruction]\label{thm:effective}
Let \(a,b,c\) be pairwise coprime nonzero signed integers with \(a^p+b^p=c^5\), \((ab,10)=1\), and \(p\ge11\) prime, \(p\ne19\). Let \(H=F\) if \(-ab\) is nonsquare in \(\mathbf Q\), and \(H=L\) if it is square. There is a specified rational conjugacy class in $H/\Q$ such that each unramified prime $q\ne p$ in it avoids $10abc$, satisfies $q\equiv-1\pmod5$, and at either prime $\mathfrak q\mid q$ of $K$ satisfies $N\mathfrak q=q$. The precise trace tests and densities are
\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
Square class of $-ab$ & $[H:\Q]$ & Trace congruence & Density ($K$, $\Q$)\\\midrule
Nonsquare & 40 & $A_{\mathfrak q}\equiv p\pmod{2p}$ & $1/5,\ 1/10$\\
Square & 320 & $A_{\mathfrak q}\equiv2p\pmod{4p}$ & $1/4,\ 1/8$\\\bottomrule
\end{tabular}\end{center}
In particular $p\le4\sqrt q$ or $p\le2\sqrt q$, respectively. There are absolute effective constants $C_i$ such that unconditionally $p\le(2R_4)^{C_0}$ and an admissible $q\le(2R_4)^{C_1}$ exists. Under GRH for $\zeta_H$ and, if needed for avoidance, $\zeta_{H(\sqrt p)}$, there is an admissible $q\le C_2\log^2(2R_4)$ and $p\le C_3\log(2R_4)$. Densities refer to the indicated tests for each fixed specialization; no solution-independent bound is asserted.
\end{theorem}

The local exclusions and densities are those proved in Sections~\ref{sec:twofields} and \ref{derivative-radicals-and-the-trace-test}. We give the trace comparison and the prime selection separately.
\subsection{CM comparison and trace divisibility}\label{cm-comparison-and-trace-divisibility}
\begin{proof}[Trace assertion in Theorem~\ref{thm:effective}]

Chen--Koutsianas \cite[Lemma 5.5, Remark 5.7]{CK} identify the minus model and cyclotomic comparator. The required modularity, irreducibility and residual comparison are given in \cite[Theorems 6.6, 8.7 and \S\S9.3--10]{CK}, in particular the final case analysis in \S10 of version 2. Normalize by swapping the two inputs and/or negating the triple to take \(2\mid c,\ a\equiv-1\pmod4\). Such changes only permute branch labels or give scalar twists of the Jacobian: e.g.~swapping changes the constant term and the substitution \(X\mapsto-X\) changes the overall sign; all tests and trace congruences here are invariant. Although Theorem 1.2 of \cite{CK} is stated asymptotically, its proof on this branch takes \(p\ge11\); the earlier levels exclude only \(2,3,5,7\), the extra levels only \(2,3,5,19\) apart from four CM forms. They come from the trivial-input models with magnitudes \(1,4,16,8\), the last with a quadratic twist. The comparison is for any coefficient prime over \(p\).

The subsequent comparison of Jaswal \cite[Theorem 6.7]{Jaswal11} restricts the surviving odd $5$-unit branch to the two CM Jacobians of $y^2=x^5+D$ with $D=4,16$ in the indicated normalization, at both coefficient markings. We keep the original range $p\ne19$ in the effective trace statement, and use the stronger comparison in Section~\ref{sec:fermatapps}. At a fixed good base prime \(\mathfrak q\nmid p\) inert in \(M/K\), Frobenius interchanges the two order-five character lines of each comparator constituent, since it acts on the fifth roots of unity by inversion. Thus its rank-two trace is zero, also after a scalar quadratic twist. Even if a comparison twist is ramified, vanishing holds on every lift in the CM-inert coset, and the good Frey trace is independent of the lift. The normalization and the possibly different twists at different coefficient primes do not change zero. For split \(p\), sum both coefficient traces at this same base prime. For inert \(p\), take the residue trace \(\mathbf F_{p^2}/\mathbf F_p\) of the rank-two trace. This proves \(p\mid A\); the two congruences in the theorem follow by CRT with parity or residue 2 mod 4. The Weil bound for dimension two gives the inequalities. The twists at the two coefficient primes need not agree.

\end{proof}

\subsection{Explicit prime bounds}\label{explicit-effectivity}
\begin{proof}[Effective bounds in Theorem~\ref{thm:effective}]

Set \((n,R)=(40,R_0)\) or \((320,R_4)\), \(H=F\) or \(L\) accordingly, \(D_*=n\log(nR)\). All logarithms are natural. One can replace \(D_*\) by the exact \(\log|d_L|\) on the square branch. The elementary bound \(\log|d_H|\le D_*\) follows from \(d_{\rm loc}\le e-1+e v_q(e)\) in uniformizer units over the unramified part (Eisenstein derivative), summation, and \(e\mid n\); compare \cite[Proposition 6]{SerreCheb}. Ahn--Kwon \cite[Theorem 1.1]{AhnKwon}, applied to the specified rational conjugacy class, gives an unramified prime \(q_1\le U_1=\exp(12577D_*)\). Bach--Sorenson \cite[Theorem 5.1]{BachSorenson} gives \(q_1\le B_1=(4D_*+2.5n+5)^2\) under GRH for \(\zeta_H\). Both estimates use the absolute degree and discriminant of $H$ and apply to a prescribed conjugacy class. In the cyclic reduction of the GRH proof the relevant Hecke factors occur in that top zeta function. No general Artin holomorphy conjecture is needed.

If \(q_1\ne p\) the first prime is admissible and \(p\le\gamma\sqrt{q_1}\) with \(\gamma=4,2\), respectively. If \(q_1=p\), there is no such trace inequality at \(q_1\). Instead \(p=q_1\le U_1\) (or \(B_1\)), and \(H'=H(\sqrt p)\) has exact degree \(2n\) over \(\mathbf Q\), since \(p\) was unramified in \(H\) and ramifies in the quadratic field. Its ramification is supported on \(Rp\) since \(2\mid R\); its log discriminant is at most \(2D_*+n\log(4p)\), by the order generated by \(\sqrt p\) over \(H\). Prescribe any conjugacy class above the original class. A prime unramified in \(H'\) in this class cannot be \(p\), and the preceding local calculations now give all other exclusions. Explicit bounds valid in both cases are \[
 U_2=\exp\{12577[2D_*+n\log(4U_1)]\},\qquad
 B_2=[8D_*+4n\log(4B_1)+5n+5]^2 .
\] Unconditionally \(p\le U_1\) (also \(4\sqrt{U_1}\le U_1\) for these fields), and an admissible \(q\le U_2\) exists. Under GRH for \(\zeta_H\) and, if the first prime is \(p\), also for \(\zeta_{H'}\), an admissible \(q\le B_2\) exists. Thus \(q\ll\log^2(2R_4)\) and \(p\ll\log(2R_4)\) with absolute effective constants. On the square branch \(B_1=(1280\log(320R_4)+805)^2\) with $D_*=n\log(nR)$. Unconditionally the displayed \(U_1,U_2\) are bounded by fixed effective powers of \(2R_4\). When \(q_1=p\), GRH for the first field alone gives only the preliminary bound \(p\le B_1\) by this argument.

The variable-prime theorem includes \(p=29\). The combined fixed-prime result \(29\mid c,\ v_{29}(a+b)=5v_{29}(c),\ 19\mid(a-b)c\) in Theorem \ref{thm:fermat-div} assumes \(p\notin\{19,29\}\). The bounds use the ramified support of the particular specialization.
\end{proof}

\section{Fermat comparisons and fixed auxiliary primes}\label{sec:auxiliary}

\subsection{Integral models and the two comparisons}\label{sec:fermat-comparisons}

We now allow both branches. Let \(a,b,c\) be pairwise coprime nonzero signed integers with \(a^p+b^p=c^5\) and \(p\ge11\) prime. The condition \((ab,10)=1\) and the exclusions of particular coefficient primes apply only where stated. The integral minus Frey equation is
\begin{equation}\label{eq:integralfrey}
 Y^2=X^5-5c^2X^3+5c^4X-2(a^p-b^p).
\end{equation}
Write $J^-$ for its Jacobian. It is the scalar twist by $c$ of the normalized pencil, via $X=cx$, $Y=c^2y$. When $p\nmid ab$ this model has good reduction at $p$, including the pole case $p\mid c$, where it reduces to $Y^2=X^5-4a^p$. The mixed $2,5$ cases are excluded by Chen--Koutsianas \cite[Theorem 1.1]{CK}. We treat separately the two remaining cases $10\mid ab$ and $(ab,10)=1$. The former uses the reducible comparison, the latter a CM comparison that need not be reducible over $K$.
 The difference between the comparisons dictates which local argument to use:
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lXX@{}}
\toprule
Branch & Prior input on \(J^-\) & Input at the coefficient prime \\
\midrule
\(10\mid ab\) & A quadratic factor at each mark \cite[Proposition 2.4]{JaswalClass} & Compare the two signs of a single good relative trace, also at a pole when \(p\mid c\).\\
\((ab,10)=1\) & One specified residual CM model at both marks in the stated normalization \cite[Theorem 6.7]{Jaswal11} & At split \(p\mid ab\), compare the toric lattice quotient with the ordinary CM étale character.\\
\bottomrule
\end{tabularx}
\end{center}
The fixed-prime tests below use the second row at good auxiliary primes, together with its trace consequence from Section~\ref{cm-comparison-and-trace-divisibility}.

\subsection{Tests on the odd \(5\)-unit branch}\label{sec:fixed-trace}

\begin{theorem}[Necessary divisibilities]\label{thm:fermat-div}
Let \(a,b,c\) be pairwise coprime nonzero signed integers with \(a^p+b^p=c^5\), \((ab,10)=1\), and \(p\ge11\) prime, \(p\notin\{19,29\}\). Then
\begin{equation}\label{eq:divisibility}
 29\mid c,\qquad v_{29}(a+b)=5v_{29}(c),
 \qquad 19\mid(a-b)c.
\end{equation}
In particular $29^5\mid a+b$.  This is a necessary condition, not a nonexistence theorem.
\end{theorem}

\subsection{CM traces at 19 and 29}\label{sec:cm-fixed-traces}
For $q=19,29$ one has $q\equiv-1\pmod5$, and the places of $K$ above $q$ have residue field $\F_q$ and are inert in $M/K$.  In the CM comparison representation, Frobenius exchanges the two CM eigenspaces and has trace zero.  The twist does not affect that vanishing.  The congruence \emph{at every coefficient prime above $p$}, at one fixed base place above $q$, implies that the full four-dimensional Frobenius trace is zero modulo $p$.  At an inert coefficient prime this uses the field trace from $\F_{p^2}$ to $\F_p$; at split coefficient primes it uses the two separate traces.

At a smooth unit residue $t\in\F_q\setminus\{0,1\}$ put
\[
 A_q(t)=-\sum_{x\in\F_q}\chi_q\bigl(x^5-5x^3+5x+2-4t\bigr).
\]
For the integral Frey model, the trace differs by at most a quadratic-twist sign, which does not affect its vanishing; the square-trace is twist-invariant.  Exact finite-field calculations show that the \emph{only} smooth unit value giving $A_q(t)=0$ is $t=1/2$: $t=10$ at $q=19$ and $t=15$ at $q=29$.  The nonzero traces at these primes are not divisible by an allowed $p$, including the smaller $p=11,13,17,23$; for larger $p$ this follows directly from the Weil bounds.

At $q=29$ the remaining smooth residue is eliminated by a second trace.  Using $\F_{29^2}=\F_{29}[u]/(u^2-2)$, the character of a nonzero value $v$ equals the character of its norm $v^{30}$ in $\F_{29}$; summing over the $29^2$ arguments gives
\begin{equation}\label{eq:29-square}
 \#C^-_{1/2}(\F_{29^2})=798,
 \qquad \Tr(\Frob_{29}^{2}\mid H^1)=29^2+1-798=44.
\end{equation}
If both RM coefficient traces vanish modulo $p$ and their determinants are $29$, the full square-trace is $-4\cdot29=-116$ modulo $p$.  The discrepancy is
\[
 44-(-116)=160,
\]
which is nonzero modulo every permitted $p$.  This argument is stronger than total-trace vanishing, which alone would leave the $t=1/2$ residue possible.

\subsection{The bad-residue cases}
The cases $q\mid ab$, $q\mid c$, and $q\nmid abc$ are exhaustive.  If $q\mid ab$, the integral Frey model has semistable toric reduction.  Its two-dimensional RM constituents have graded Frobenius eigenvalues $\eps,\eps q$, $\eps\in\{\pm1\}$, so their traces are $\eps(q+1)$, nonzero modulo the permitted $p$ at $q=19,29$.  If $q\mid c$, the \emph{integral} Frey curve has good reduction of the CM shape $y^2=x^5+d$, $d\ne0$; the pole of the normalized parameter is not a singularity of this integral model.  The trace test does not eliminate this case.

At $q=29$ both the smooth unit case and $q\mid ab$ are excluded, hence $29\mid c$.  Similarly at $q=19$ the surviving possibilities are $19\mid c$ or the unit residue $t=1/2$, the latter giving $a\equiv b\pmod{19}$ since the $p$-power map on $\F_{19}^\times$ is an automorphism for the permitted exponents.  This gives $19\mid(a-b)c$.  Since $29\mid c$ and $29\nmid abp$, factoring $a^p+b^p$ by $a+b$ gives
\[
 v_{29}(a^p+b^p)=v_{29}(a+b),
\]
so the equation yields $v_{29}(a+b)=5v_{29}(c)$.

The ordered trace lists and a direct counted-value check are given in Appendix~\ref{app:counts}.

\section{The coefficient prime on the two Fermat branches}\label{sec:fermatapps}

Keep the primitive signed equation \(a^p+b^p=c^5\), \(abc\ne0\), and the integral Frey model \eqref{eq:integralfrey}. In the progression \(p\ge31\), \(p\equiv1\bmod5\), the prime \(p\) splits in \(K=\mathbf Q(\sqrt5)\), so both coefficient markings can be compared at one base place. The comparisons in Section~\ref{sec:fermat-comparisons} tell us which reduction to test.

If \(10\mid ab\) and \(p\nmid ab\), the integral model is good at \(p\). The quadratic factors prescribe signs, possibly different, for one relative trace. The prior smooth-fibre comparison concerns \(p\nmid abc\) \cite[Proposition 3.10, Steps 1--3]{JaswalClass}. Here the integral model stays good even when \(p\mid c\), with reduction \(Y^2=X^5-4a^p\). Theorem~\ref{thm:evenbranch} excludes both good cases and forces \(p\mid ab\).

If \((ab,10)=1\) and \(p\mid ab\), the integral model is totally toric. Its lattice quotient has the same unramified sign at both markings. The prior comparison is now with one specified ordinary CM model at both markings \cite[Theorem 6.7]{Jaswal11}, whose étale character prescribes the two reductions of a nonrational relative trace. Theorem~\ref{thm:oddbranch} excludes this toric case and forces \(p\nmid ab\). The two arguments use their respective Fermat comparisons; the general exceptional-set threshold of Section~\ref{sec:isogeny} is not needed.

\subsection{The reducible branch}
\begin{theorem}[The reducible branch]\label{thm:evenbranch}
Let \(a,b,c\) be pairwise coprime nonzero signed integers satisfying \(a^p+b^p=c^5\) and \(10\mid ab\). If \(p\ge31\) is prime and \(p\equiv1\pmod5\), then \(p\mid ab\). Combined with \cite[Theorem 3.8 and Propositions 3.9--3.10]{JaswalClass}, one obtains $10p\mid ab$ for every prime $p\ge13$ on this branch.
\end{theorem}
\begin{proof}
In this congruence class after 11 the first prime is 31. Let \(p\ge31\) and assume \(p\nmid ab\). At a fixed base place \(v\mid p\) let \(h\in\mathcal O_K\) be the relative trace of the good \emph{untwisted integral Frey model} \(J^-\). For the two coefficient primes \(\mathfrak p_i\mid p\) we have \[
                    h\equiv s_i\pmod{\mathfrak p_i},\qquad s_i\in\{1,-1\}.
\] The two signs need not arise from the same small character. Apply the comparison of Jaswal \cite[Proposition 2.4]{JaswalClass} separately at each marking. Its quadratic character \(\eta_i\) is unramified at \(v\). Make that unit twist and, if necessary, the isogeny at that one marking: the new good variety has a rational point of annihilator \(\mathfrak p_i\). It injects into the special fibre by Lemma~\ref{lem:formal-specialization}. The twist changes the relative trace to \(s_i h\), with \(s_i=\eta_i(\operatorname{Frob}_v)\), as follows on any auxiliary prime-to-\(p\) Tate module; the marked isogeny does not change it. Equation \eqref{eq:relative-frobenius} on this single reduced point gives the congruence. Both congruences concern the same relative trace on $J^-$.

\begin{itemize}
\tightlist
\item
  If \(s_1=s_2=s\), the split-prime norm bound of Section~\ref{sec:coeffob} applied to \(h-s\) gives \(h=s\). Modulo two this forces \((X^2+X+1)^2\), contradicted by the permutation orders in Lemma~\ref{lem:branch-permutation}. When \(p\nmid abc\), remove the unit twist by \(c\) for the branch calculation; when \(p\mid c\), use the actual binomial above.
\item
  If \(s_1=-s_2\), then \(\operatorname{Tr}_{K/\mathbf Q}h\equiv0\bmod p\) because \(p\) splits. The Weil bound gives \(|\operatorname{Tr}h|\le4\sqrt p<p\), so \(h=k\sqrt5\) with \(k\in\mathbf Z\) (use \(\mathcal O_K=\mathbf Z[(1+\sqrt5)/2]\) and trace zero). The two residues imply \(p\mid 5k^2-1\), in particular \(k\ne0\). Also \(5k^2\le4p\). Hence \(5k^2-1=mp\) with \(m=1,2\) or \(3\). But \(5k^2-1\equiv4\bmod5\) and \(p\equiv1\bmod5\); none of those three multiples is \(4\bmod5\). This excludes opposite signs without a common global twist, a point search, or a class-number assumption.
\end{itemize}

This proves \(p\mid ab\) in the stated split progression. The trace alternatives of \cite[Proposition 3.10, Steps 1--3]{JaswalClass} concern the smooth case \(p\nmid abc\); the permutation argument above also applies to the good pole fibre when \(p\mid c\).

For $p\equiv-1\pmod5$, $p\ge19$, the remaining cases are excluded in \cite[Propositions 2.3, 3.9--3.10]{JaswalClass}; for $p\equiv\pm2\pmod5$, $p\ge13$, use \cite[Theorem 3.8]{JaswalClass}. Together the residue progressions give the asserted necessary condition \(10p\mid ab\).
\end{proof}
The Fermat-specific quadratic characters give a further restriction with a small numerical cutoff. Suppose \(10\mid ab\) and \(p>144\). By \cite[Proposition 2.4]{JaswalClass}, the small character \(\eta_\lambda\) on \(J^-\) is quadratic or trivial and unramified at finite places outside \(2,5\). At an ordinary \(q\nmid ab\) the integral model is good, including \(q\mid c\) where its reduction is \(Y^2=X^5-4a^p\). The square of Frobenius has a fixed line on every marked factor. These fixed spaces on the full \(p\)-torsion give \(p^2\mid\#\widetilde J^-(\mathbf F_{Q_v^2})\), and the Weil bound gives \(p\le(1+Q_v)^2\). For \(q=11\) and \(3\), the values \(Q_v=11\) and \(9\) force parabolic reduction.

The sixteen square classes unramified outside \(2,5\) are generated by \(-1,2,\varphi,\sqrt5\), where \(\varphi=(1+\sqrt5)/2\) (see Section~\ref{sec:coeff}). Conjugation fixes the classes of \(-1\) and \(2\) and multiplies each of the last two by \(-1\), since \(\varphi^\sigma=-\varphi^{-1}\) and \((\sqrt5)^\sigma=-\sqrt5\). Thus the ratio of a character to its conjugate is \(1\) or \(\chi_{-1}\). At either place above \(11\), the two toric eigenvalues on \(J^-\) are the sign \(\epsilon_c(\Frob_v)u_v\) and that sign times \(11\). Since \(11\not\equiv\pm1\pmod p\), the quadratic character takes the first value at both places. These values agree by \eqref{eq:toric-sign}: the signs come from rational scalar classes and the cyclotomic extension. The character \(\chi_{-1}\) is negative at a split place over \(11\), so the ratio must be trivial. The eight invariant classes consist of the subgroup generated by \(-1,2\) and its coset by \(\chi_5\): this latter character is invariant, and it is not in the subgroup, as evaluation at the place above \(3\) shows.

Indeed at \(3\) the rational units \(c\) and \(-1\) are squares in \(\mathbf F_9^\times\). Also \(9\equiv-1\pmod5\), so \eqref{eq:toric-sign} gives \(u_v=-1\) at either parabolic value. The other toric eigenvalue cannot be a sign since \(9\not\equiv\pm1\pmod p\). Thus \(\eta_\lambda(\Frob_v)=-1\). Only the coset \(\chi_5\epsilon_d\), \(d\in\{1,-1,2,-2\}\), remains. This argument does not invoke the general exceptional set of Theorem~\ref{thm:sharp}. The small factor is unique by the determinant, and equivariance of the marking and conjugation invariance make the sign character common to all marks. The twist and quotient construction in the proof of Theorem~\ref{thm:module} therefore gives \(p^2\) rational torsion points on one variety over \(K\); twisting by \(d\) alone gives them over \(M_5\), where \(\chi_5\) is trivial. Thus every \(q\nmid10p\) with \((1+\sqrt{q^{f_q}})^2<p\) divides \(ab\). The sign rules \eqref{eq:legendre-tests} apply with \(C d_{\mathrm{norm}}\) on the normalized pencil, \(d_{\mathrm{norm}}=\operatorname{sgn}(c)d\): this is the class of \(cd\) since \(C=|c|^5\) in the primitive specialization. The argument treats \(p\) as a coefficient prime and never uses it as an auxiliary good prime.

The split-prime comparison at \(11\) and threshold \(144\) are \textbf{already present} in Jaswal \cite[Proposition 3.10, Step 5]{JaswalClass}, in his analysis for split \(p\) with \(p\nmid abc\); that step by itself does not need \(p\nmid abc\). The argument here records its reach on the entire \(10\mid ab\) branch using the actual full torsion, the additional selection at \(3\), and the resulting single common twist and quotient bound. For inert \(p\), a single full coefficient line already has \(p^2\) elements, so the torsion count alone is no strengthening in that case. These are refinements or consequences of the prior Fermat result, not a new Fermat character classification replacing Prop. 2.4. Chen--Koutsianas, v2, Sections 6--10, supply the conductor, local and modular inputs underlying the prior result; no comparison of the two Frey signs is needed here.

\subsection{The odd $5$-unit branch}
For the normalized ordering of the inputs with $a\equiv-1\pmod4$, the comparison of \cite[Theorem 6.7]{Jaswal11} identifies the two marked residual representations of the integral Frey Jacobian with those of  $J_D=\operatorname{Jac}(H_D)$, where $H_D:y^2=x^5+D$ for $D=4$ or $16$. In the following theorem both coefficient markings are compared with the same specified CM model. In this ordering, $2\mid c$, $v_2(a+b)=5v_2(c)$ and $b\equiv-a\pmod{32}$. The comparison gives $ab\equiv-1\pmod5$ and conductor exponent three at the prime over 5. The common $D$ is selected by the local Kummer label of the unit $\beta_5=(\sqrt{a^p}+\sqrt{-b^p})^2$ in the 5-adic calculation of \cite[Sections 3--6]{Jaswal11}; the label is the residue of $(\beta_5/\widehat\beta_5-1)/5$, where $\widehat\beta_5$ is the Teichm\"uller unit. This label is distinct from the global square class of $-ab$. On $J_D$ the automorphism $x\mapsto\zeta_5x$ gives inverse primitive fifth-root eigenvalues on each rank-two marking, and $G_K\setminus G_M$ interchanges the two eigenlines. Thus the relevant normalizer character is exactly $\chi_5$; for $p\equiv1\pmod5$ it is a split coefficient Cartan. This uses the CM comparison at both marks, not merely containment in some normalizer.
\begin{theorem}[The residual CM branch]\label{thm:oddbranch}
Let \(a,b,c\) be pairwise coprime nonzero signed integers satisfying \(a^p+b^p=c^5\) and \((ab,10)=1\), with \(p\ge31\) prime and \(p\equiv1\pmod5\). Then \(p\nmid ab\). For every $q\mid ab$ with $q\not\equiv1\pmod5$, $p\mid q^{f_q}+1$, where $f_q$ is the residue degree in $K$. If $q\equiv1\pmod5$, then $q\ge5p^2/16$, and if also $q\equiv1\pmod p$, then $q\ge(p-1)^2$. In particular $p\equiv11\pmod{20}$ forces $5\mid c$. At $p=31$ one has $310\mid c$; in the ordering $a\equiv-1\pmod4$, the remaining residues of $a$ modulo 31 are $6,26,30$ for $D=4$ and $11,24,27$ for $D=16$.
\end{theorem}
\begin{proof}
We record two facts used at the \textbf{same base place} \(v\mid p\) for both coefficient primes. First, if a rational prime \(q\equiv1\bmod5\), \(q\nmid 2\cdot5\), the reduction of \(J_D\) has a Frobenius \(\pi_D\in \mathcal O_M\): the full \(\mathcal O_M\)-action is rational over \(\mathbb F_q\) and commutes with Frobenius. The centralizer of the multiplication field $M$ in the rational endomorphism algebra over $\mathbf F_q$ is $M$. To see this, on a prime-to-\(q\) rational Tate module the full \(M\)-action has rank one over \(M\otimes\mathbb Q_\ell\) (calculate the four distinct characters in characteristic zero and specialize); the centralizer has dimension four, and contains \(M\). Faithfulness of the endomorphism action on the Tate module gives the assertion. Every conjugate of \(\pi_D\) has absolute value \(\sqrt q\); hence \(\pi_D\overline{\pi_D}=q\). For the two marked rank-two factors the relative characteristic polynomial is \begin{equation}\label{eq:CM-frob}
 T^2-A_D T+q,\qquad A_D=\pi_D+\overline{\pi_D}\in\mathcal O_K,
\end{equation} read in the two embeddings of \(K\). Crucially \(A_D\notin\mathbb Q\). A rational \(A_D\) would make \(\pi_D\) of degree at most two. The only quadratic subfield of \(M\) is real, so this would give \(\pi_D^2=q\) in \(K\), impossible for \(q\ne5\).

Second, \(J_D\) has good \textbf{ordinary} reduction at \(q=p\) in the progression considered. In \(H_D\)'s Hasse--Witt matrix in characteristic \(p\), the coefficients of \(x^{ip-j}\), \(1\le i,j\le2\), in \((x^5+D)^{(p-1)/2}\) vanish off the diagonal and are nonzero on it: \(5\mid p-1\), the two diagonal binomial indices \(i(p-1)/5\) are in range and \(D\) is a unit. Since the \(K\)-factor determinants in \eqref{eq:CM-frob} are \(p\), the ordinary étale part has rank one in each coefficient factor. Its Frobenius eigenvalue on residual torsion is the unit root of \eqref{eq:CM-frob} reduced modulo \(\mathfrak p\), namely \(A_D\bmod\mathfrak p\). One can read this from the slope-zero Tate module of the reduction; the polynomial on it consists of the unit roots, compatibly with the RM idempotents. The other composition factor of the local representation is ramified because the determinant is the mod-\(p\) cyclotomic character, nontrivial on inertia of \(K_v=\mathbb Q_p\). Thus there is a unique unramified composition character at each mark, with the indicated eigenvalue.

Suppose \(p\mid ab\), so \(c\) is a unit at \(p\). This is a totally toric semistable specialization of the integral equation \eqref{eq:integralfrey}, since \(t\) or \(1-t\) has strictly positive valuation. Here the uniformization works \textbf{at the residue characteristic}: for a geometrically totally toric principally polarized Jacobian, over the unramified torus-splitting extension the Raynaud uniformization gives on actual \(p\)-torsion \begin{equation}\label{eq:toric-p}
 0\longrightarrow T[p]\longrightarrow J^-[p]
    \longrightarrow \Lambda/p\Lambda\longrightarrow 0 ,
\end{equation} where \(T\) is the torus and \(\Lambda\) the period lattice. The data descend, and the polarization identifies the lattice action with that of the character lattice of \(T\). This exact sequence is the \(p\)-torsion sequence in characteristic zero of the torus/period uniformization, with grading functorial for the integral RM endomorphisms; it is not an application of a prime-to-residue-characteristic Tate-module formula to \(p\). The geometric lattice is generated by the two loops of the nodal fibre, oriented by the branches. Each lattice and toric grade has rank one in each coefficient factor by the RM action and the polarization.

In this instance Frobenius has the \textbf{same sign on both loops}. Since \(p\equiv1\bmod5\), the two nodes and the fifth roots involved in the branch formulas are rational over \(\mathbb F_p\). At \(t=0\) the nodes are at \(x=-(\zeta^j+\zeta^{-j})\), \(j=1,2\), and the slopes have squares in the classes \(c(2-\zeta^j-\zeta^{-j})\). At \(t=1\) the nodes are at \(x=\zeta^j+\zeta^{-j}\) and the slope classes are \(c(\zeta^j+\zeta^{-j}-2)\). These follow by factoring \(D_5\pm2\) and discarding a square from the derivative of its monic double-root factor. In the first case the two classes are \(-c\) times squares, in the second \(c\) times squares, because \((\zeta^{j/2}-\zeta^{-j/2})^2=\zeta^j+\zeta^{-j}-2\), with the half exponent taken modulo five. The common sign \(u=\pm1\) on the graph is the quadratic character of \(-c\) or \(c\) at \(p\), including the actual twist in \eqref{eq:integralfrey}. It is the value of the unramified character in the quotient of \eqref{eq:toric-p} at \textbf{both} coefficient marks. On the toric grade one has the same sign times the mod-\(p\) cyclotomic character; its inertia is nontrivial. This proves the uniqueness of the unramified composition character on the Frey side regardless of whether the extension \eqref{eq:toric-p} splits.

Now the CM comparison at each \(\mathfrak p\mid p\), evaluated on the same decomposition group at \(v\), equates the unramified characters: \[
 A_D\equiv u\pmod{\mathfrak p}\qquad
               \text{for both }\mathfrak p\mid p .
\] Thus \(A_D-u\in p\mathcal O_K\). If nonzero, the norm has absolute value at least \(p^2\); on the other hand \(|N_{K/\mathbb Q}(A_D-u)|\le(2\sqrt p+1)^2<p^2\) for \(p\ge31\). So \(A_D=u\), contradicting the nonrationality from the CM Frobenius polynomial \eqref{eq:CM-frob}. This proves the first assertion. The use of both marks is essential to this proof: one congruence at a single split \(\mathfrak p\) would give only divisibility by a prime of norm \(p\).

We now examine the parabolic support.

For \(q\mid ab,\ q\ne p\), in the notation of Section~\ref{sec:toric} the depth is a positive multiple of \(p\), so residual inertia is trivial and both Frobenius eigenvalues on a marked factor are \(u_v,\,(Nv)u_v\). The sign \(u_v\) may depend on the model or place; for the nonsplit geometric torus it is not legitimate to arbitrarily set it to 1. When \(Nv\equiv-1\bmod5\), the Frobenius is off the Cartan for the CM comparison, so \begin{equation}\label{eq:CM-toric}
 0=\operatorname{tr}\bar\rho_{J^-,\mathfrak p}(\operatorname{Frob}_v)
   =(1+Nv)u_v
 \quad\text{in }\mathbb F_p .
\end{equation} Here \(f_v=1\) for \(q\equiv\pm1\bmod5\), \(f_v=2\) for \(q\equiv\pm2\bmod5\). Thus \(Nv\equiv-1\bmod5\) is equivalent to \(q\not\equiv1\bmod5\). For \(q\equiv-1\bmod5\), oddness of \(q\) combines with \(q\equiv-1\bmod p\) to give the stated congruence modulo \(10p\). For \(q\equiv\pm2\bmod5\), \eqref{eq:CM-toric} says \(q^2\equiv-1\bmod p\). In the progression chosen here only the split-coefficient Cartan occurs. More generally the Section~\ref{sec:toric} nonsplit-coefficient formula \(Nv\equiv\chi(\operatorname{Frob}_v)\bmod p\) would also constrain the \textbf{positive} sign when the eigenpair is nonsplit. It must not be imposed on the split Cartan here.

For \(q\equiv1\bmod5\) the preceding branch calculation now applies over \(\mathbb F_q\), giving a common sign \(u\in\{\pm1\}\) on both marked toric constituents. The CM comparison and \eqref{eq:CM-frob} give \begin{equation}\label{eq:CM-split}
 A_D\equiv (1+q)u \pmod{p\mathcal O_K}.
\end{equation} Write \(A_D=x+y\alpha\) in \(\mathcal O_K\). Equations \eqref{eq:CM-frob} and \eqref{eq:CM-split} give \(y\ne0,\ p\mid y\). The Weil bound on both embeddings is \(|y|\sqrt5=|A_D-A_D^\sigma|\le4\sqrt q\), yielding \(q\ge5p^2/16\). If \(q\equiv1\bmod p\) as well, \eqref{eq:CM-split} and \eqref{eq:CM-frob} imply \(\pi_D\equiv u\) at all four primes over \(p\) in \(M\), as \eqref{eq:CM-frob} becomes \((T-u)^2\) there. The norm of the nonzero \(\pi_D-u\) is then divisible by \(p^4\); it is at most \((\sqrt q+1)^4\), giving the refinement.

Now let \(p\equiv11\bmod20\). There are no prime divisors \(q\equiv\pm2\bmod5\) of \(ab\) by \eqref{eq:CM-toric} (and \(p\) itself is excluded by the first assertion). Hence \(a,b\) individually have residues in \(\{1,-1\}\bmod5\), even for negative \(a\) or \(b\); all their prime factors have those residues and \(-1\) is in the set. By \(ab\equiv-1\bmod5\) they have opposite residues. Since \(p\) is odd this forces \(5\mid c\). This is a class-number-free counterpart, on this progression, of Jaswal \cite[Proposition 4.4]{JaswalClass}, which excludes \(p\equiv1\bmod5\) from its hypotheses.

Finally consider good reduction at the coefficient prime.

Suppose \(p\nmid ab\). The integral model \eqref{eq:integralfrey} has good reduction at \(p\) (its branch discriminant is a unit, also when \(p\mid c\); cf.~\cite{CK}). Both the Frey surface and \(J_D\) are then abelian schemes over the local valuation ring of \(K_v=\mathbb Q_p\). By \cite{Raynaud}, the generic-fibre functor is fully faithful for the relevant finite flat group schemes (\(e=1<p-1\)). The two identifications in the CM comparison extend to the good \(p\)-torsion models, respecting both integral \(K\)-markings. Reducing, the étale parts carry the same residual Frobenius eigenvalues. In particular the reduction of \(J^-\) is ordinary, and its two marked factors have one unit root each. This step uses good reduction of the \textbf{integral} model, not an assertion that the normalized rational pencil has a smooth fibre at a pole.

Call its marked trace \(A\in\mathcal O_K\). Lemma~\ref{lem:relative-frobenius} gives the polynomial \(T^2-A T+p\) on the rank-two RM factors using an auxiliary prime-to-\(p\) Tate module. Coefficients are compatible (e.g.~use the rational traces of \(b\pi\), \(b\in K\), and the trace pairing), integral by the Weil eigenvalues; the determinant is \(p\) by the polarization with self-adjoint RM. The same polynomial on the \(p\)-divisible group has unit root reducing to \(A\bmod\mathfrak p\), as in \eqref{eq:CM-frob}. Thus \(A-A_D\in p\mathcal O_K\). Its norm, if nonzero, is at least \(p^2\), but is at most \(16p\) by the two Weil bounds. Since \(p>16\), \(A=A_D\). This proves the marked equality even when \(p\mid c\), provided \(p\nmid ab\).

If \(p\nmid abc\), reduction of the integral equation \eqref{eq:integralfrey} is the twist by the \(p\)-adic unit \(c\) of the smooth pencil at \(t_0\equiv a^p/c^5\bmod p\), with \(t_0\ne0,1\). It suffices to disprove equality of the ordinary degree-four polynomials even after allowing either sign of the trace. At \(p=31\), the script computes \[
  A_j=31^j+1-\#C(\mathbb F_{31^j}),\ j=1,2,\qquad
  (A_1,B_2)=\left(A_1,\frac{A_1^2-A_2}{2}\right).
\] There is one point at infinity. The polynomial is \(T^4-A_1 T^3+B_2T^2-31 A_1 T+31^2\). The two CM pairs are \((-1,-39)\) and \((19,151)\). For the \(29\) smooth \(t_0\) the full set of middle coefficients is \[
 \{18,26,37,46,51,57,58,62,71,81,82,98,107\}.
\] Neither CM middle coefficient occurs, so a quadratic twist cannot change the conclusion. This uses the coefficient prime's étale comparison, not a residual Frobenius test for an auxiliary prime at \(31\). By the first assertion the option \(31\mid ab\) is already excluded. Therefore \(31\mid c\). Together with \(2\mid c\) and the conclusion for \(p\equiv11\bmod20\), this gives \(310\mid c\). In this remaining case \eqref{eq:integralfrey} reduces to \(y^2=x^5-4a\) in characteristic 31; direct exact counts give the residues in the theorem. The explicit check in Appendix~\ref{app:counts} leaves residues for both CM alternatives.

\end{proof}
The new coefficient-prime argument uses the ordinary CM étale character and the toric lattice quotient, rather than the quadratic isogeny character of Theorem~\ref{thm:evenbranch}. Jaswal's auxiliary comparisons \cite[Proposition 4.3]{Jaswal11} and coefficient-place comparisons \cite[Propositions 3.9--3.10]{JaswalClass} are the antecedents of these arguments. The conclusions here concern the surviving CM models in the split progression. Combining the result for 31 with the auxiliary restriction $29\mid c$ of Section~\ref{sec:auxiliary} gives $8990\mid c$ in the odd $5$-unit branch at that exponent.

\subsection{The class-number condition on the split progression}\label{sec:class-number}
For \(p\equiv1\bmod5\) the class-number hypothesis of \cite{JaswalClass} always fails. Indeed, write \(5^s\Vert p-1\), \(s\ge1\), let \(F/\mathbb Q\) be the degree \(5^s\) subfield of \(\mathbb Q(\zeta_p)\), and set \(N=MF\), \(N^+=KF\). The extensions \(N/M\) and \(N^+/K\) have the same cyclic group \(G\), ramified with index \(5^s\) at four and two primes over \(p\), respectively, and nowhere else. The ambiguous class number formula gives the ratio of their ambiguous class numbers as \[
 \frac{h(M)}{h(K)}\; 5^{2s}\frac{I_K}{I_M},
 \qquad I_B=[\mathcal O_B^\times:\mathcal O_B^\times\cap N_{N_B/B}N_B^\times],
 \quad N_M=N,\ N_K=N^+ .
\] The 5-part of the ratio is the minus ambiguous class group by extension and norm for \(N/N^+\) of degree two. A real unit in the CM norm subgroup has square a norm from the real extension, so (odd norm quotient exponent) is already such a norm. Also \(\mathcal O_M^\times/(\mu_M\mathcal O_K^\times)\) is killed by two, since \(u/\bar u\) is a root of unity. Thus \(v_5(I_M/I_K)\le v_5(|\mu_M|)=1\). Both base class numbers are one, e.g.~by Minkowski. The minus 5-part has order at least \(5^{2s-1}\) and injects by extension into the minus class group of \(\mathbb Q(\zeta_{5p})\), as the remaining degree is prime to 5.

The relative-class-number criterion in \cite[Theorem 1.1]{JaswalClass} requires \(p\not\equiv1\pmod5\) and relative class number prime to \(5\). The calculation above explains why it cannot remove the progression considered here. The results for exponents 11 and 13 are already known \cite{Jaswal11,BDF,BCDFI}; the low-division field statements apply irrespective of whether such solutions exist. We do not use the stronger announced general classifications in \cite{Zhou}.

\section{Further arithmetic at exponent thirty-one}\label{sec:fermat31}

At exponent thirty-one the two comparisons of Theorems~\ref{thm:evenbranch} and \ref{thm:oddbranch} give different marked residual data. On $10\mid ab$ the reducible comparison gives a small quadratic constituent at each marking; the refinement below identifies a common character. On $(ab,10)=1$ both marks are compared with the same CM Jacobian $J_4$ or $J_{16}$. Its fifth-root eigenvalues lie in $\F_{31}$, and the two corresponding lines are stable over $M$. Both branches therefore supply points on the actual marked line covers of Section~\ref{sec:line31}, with rational quotient value $s=4a^{31}b^{31}/c^{10}$ and $1-s$ a rational square. The coefficient-place and auxiliary comparisons give the following necessary restrictions independently of the global rational-value problem.
\begin{theorem}[The two branches at exponent thirty-one]\label{thm:fermat31}
For a primitive nonzero signed triple $a^{31}+b^{31}=c^5$ the mixed divisibility cases are excluded by \cite[Theorem 1.1]{CK}. The remaining possibilities satisfy
\[
 \begin{array}{ll}
 10\mid ab:&71610=2\cdot3\cdot5\cdot7\cdot11\cdot31\mid ab,\\
 (ab,10)=1:&2076690=3\cdot7\cdot11\cdot8990\mid c.
 \end{array}
\]
In the first case the integral Frey model has the same small quadratic character $\chi_5\chi_d$, $d\in\{1,-1,2,-2\}$, at both markings. In the second the two pairs of $M$-lines arise from the same prescribed CM comparator $J_4$ or $J_{16}$, with ordering character $\chi_5$. Both cases give $M$-points on the actual line covers of Theorem~\ref{thm:line31} above rational parameters.
\end{theorem}

\subsection{The marked modular implication}\label{sec:fermat31-mod}

For $t=a^{31}/c^5$ the monic integral model is
\[
 Y^2=X^5-5c^2X^3+5c^4X-2(a^{31}-b^{31}).
\]
It is the scalar twist by $c$ of $J_t$, by the substitution $X=cx$, $Y=c^2y'$ in $y'^2=c f_t(x)$. Thus the line structures are unaffected, with their prescribed RM markings. On the branch $10\mid ab$, \cite[Propositions 2.3--2.4]{JaswalClass} gives a small quadratic constituent on the integral representation, unramified at odd finite places after correction by one of $1,\chi_5$. Theorem~\ref{thm:evenbranch} gives $31\mid ab$, and the line itself is defined over $K$. The small character need not initially be the character of that subline. The construction of Section~\ref{sec:torsion} handles the quotient case.

On the odd $5$-unit branch, after swapping the entries to make $a\equiv-1\pmod4$, \cite[Theorem 6.7]{Jaswal11} gives the same marked comparator $J_D=\operatorname{Jac}(y^2=x^5+D)$, $D=4$ or $16$, at both primes. The fifth-root eigenvalues split in $\F_{31}$ and the two eigenlines are stable over $M$. Conjugation outside $G_M$ exchanges them. Theorems~\ref{thm:oddbranch} and the auxiliary tests of Section~\ref{sec:auxiliary} give $31\nmid ab$, $8990\mid c$ and $19\mid(a-b)c$. The residues of $a$ modulo thirty-one are $6,26,30$ for $D=4$ and $11,24,27$ for $D=16$, as in Appendix~\ref{app:counts}. In fact these are exactly the residues where $-4a/D$ is a tenth power; the substitution $(X,Y)=(u^2x,u^5y)$ when $-4a=Du^{10}$ respects the marked fifth-root rotation. No extra identification of the two coefficient embeddings is needed.

It follows that both branches give line points over $M$, over the rational values $s=4a^{31}b^{31}/c^{10}$ with $1-s=(a^{31}-b^{31})^2/c^{10}$. The lift is the normalized one with $w=1-2t\in\Q$. This is a necessary condition, not a converse; the primitive power conditions on the reduced numerator and denominator still apply. The case $s=1$ would give $a=b=\pm1$ and $c^5=\pm2$, which is impossible.

\subsection{Common small character and the reducible branch}\label{sec:fermat31-reducible}

If \(q=3\) or 7 does not divide \(ab\), the integral model is good there. Whether \(q\mid c\) or \(q\nmid c\), the possible marked traces over \(\mathbf F_{q^2}\) belong to \(\{-4,0\}\) or \(\{-6,-2,0,4\}\) respectively. A unit scalar twist over \(\mathbf Q_q\) leaves the squared Frobenius trace unchanged. In the good pole case count \(Y^2=X^5+D\) with \(D\ne0\). Neither set meets the allowed \(\pm(1+q^2)\) modulo 31 from the reducible comparison. Thus \(3\cdot7\mid ab\).

Write the squareclass of \(\eta_i\) on the integral model as \((-1)^e2^f\phi^g(\sqrt5)^h\), with \(\phi=(1+\sqrt5)/2\). At the prime above 3, now parabolic, the toric sign of Lemma~\ref{lem:toric-sign} is \(-1\) at either endpoint, including the rational scalar \(c\). The other eigenvalue is \(-9\) and cannot be the sign character. Evaluation via norms of \(\phi\) and \(\sqrt5\) to \(\mathbf F_3\) gives \(g=1\). At 5 put \(\pi=\sqrt5\) and assume contact with \(t=0\) by the fold. The integral model normalized from the pencil is, up to the scalar twist by \(\pi\),

\[Y^2=U(U^2-\pi U+1)^2-4t/\pi^5.\]

Here \(v_5(t)\ge31\). Its nodal reduction has a rank-two torus. Since the twist by the rational unit \(c\) is inertia-trivial, both semisimplified characters at 5 restrict to \(\chi_\pi\) there. At the other endpoint the additional \(-1\) is a unit and does not change inertia. This gives \(h=1\). The class for \(\chi_{M/K}\) is \(-\phi\sqrt5\). Thus each \(\eta_i\) is in \(\chi_{M/K}\{1,\chi_{-1},\chi_2,\chi_{-2}\}\). Such characters are fixed by conjugation of \(K/\mathbf Q\). The two small characters are conjugate because the rational integral model exchanges the markings, and they are distinguished from their cyclotomic partners at 31. This proves a single common character \(\eta=\chi_{M/K}\chi_d\), \(d\in\{1,-1,2,-2\}\), at exponent 31. It sharpens the large-prime threshold of the comparable argument in Section~\ref{sec:fermatapps}.

At 11 the small signs agree at the two primes of \(K\), because 11 splits completely in \(M\) and \(d\) is rational. Good reduction at 11 would make the same relative trace \(h_0\) congruent to either \(12\) or \(-12\) at both coefficient places above 31, comparing at a fixed base place over 11 via conjugation of the two markings. The norm bound \((12+2\sqrt{11})^2<31^2\) forces \(h_0=12\) or \(-12\), violating the Weil bound. Therefore \(11\mid ab\). At \(q=11,31\) the toric sign further implies

\[\left(\frac{dc}{q}\right)=(-1)^{[q\mid a]}.\]

At 31 use unramified period-quotient Frobenius, and at 11 use the prime-to-coefficient toric formula. Both \(q\) are \(3\bmod4\), while the evaluations of 2 are opposite. Thus the two congruences determine \(d\) for an ordered triple's corresponding local residues. Combining the common small character and conjugation of lines gives a rational scalar twist and, when necessary, an RM-equivariant quotient over \(\mathbf Q\) with a rank-one \(\mathcal O_K/31\) module fixed over \(M\). The kernel of the quotient is the sum of the two transported stable lines when the small characters are quotients. If a small-character subline exists it is unique, even in the split case, since the two characters are distinct.

\subsection{The prescribed CM branch}\label{sec:fermat31-CM}

At \(q=3,7\) the CM comparison gives relative trace zero over \(\mathbf F_{q^2}\) because Frobenius exchanges the two eigenlines. The parabolic trace \(\pm(q^2+1)\) is nonzero mod 31 and the smooth finite traces in the preceding finite-field calculation are all nonzero. Thus only the pole survives. At 11 the CM support bound from Theorem~\ref{thm:oddbranch} already excludes \(11\mid ab\). For smooth finite reduction the middle coefficients mod 31 are \(2,18,22,23\), while for \(J_4,J_{16}\) they are 20 and 21. A scalar twist preserves the middle coefficient, so only the pole remains there too. Combining the reductions gives

\[2076690=3\cdot7\cdot11\cdot8990\mid c.\]

These restrictions complement Theorem~\ref{thm:oddbranch} without extending a search over a long list of primes. At either completion above 31 the decomposition group lies in $G_M$, since 31 splits completely in $M$. The residual CM comparison of Section~\ref{sec:fermat31-mod} supplies the two eigenlines at each marking. Ordinary good reduction identifies their connected and étale characters as in the proof of Theorem~\ref{thm:oddbranch}. On the reducible branch there is the canonical toric line; an additional local stable line requires splitting of the Raynaud extension. No good integral covering chart for the degree-32 map at 31 is presumed. At an auxiliary good prime the two endpoint widths are normalized as in Section~\ref{sec:line31-monodromy}, and at a pole the actual rotation and leading constants are those of Sections~\ref{sec:fermat31-mod} and \ref{sec:line31-cusps}.

This proves Theorem~\ref{thm:fermat31}.

\subsection{The cyclotomic class-number obstruction}\label{sec:class155}

The relative-class-number method in \cite{JaswalClass} does not apply in the split progression. At thirty-one we can identify the precise class-group obstruction, strengthening the general observation in Section~\ref{sec:class-number}.
\begin{proposition}\label{prop:class155}
For $C=\Q(\zeta_{155})$ the minus $5$-primary class group is $C_5\times C_5$. Let $F_5'$ be the degree-five subfield of $\Q(\zeta_{31})$ and $N=MF_5'$. Extension identifies the minus $5$-parts of $N$ and $C$; on this group $\operatorname{Gal}(N/M)$ acts with a single nontrivial unipotent block. The minus $5$-part is zero in $K(\zeta_{31})$ and is the full group in $\Q(\zeta_5,\zeta_{31}+\zeta_{31}^{-1})$.
\end{proposition}
\begin{proof}

Write \(C=\mathbf Q(\zeta_{155})\). Let \(F_5'\) be the degree-five subfield of \(\mathbf Q(\zeta_{31})\) and \(N=MF_5'\). The primitive odd Bernoulli product gives \(v_5h^-(C)=2\) and \(v_5h^-(N)=2\). The computed values of \(w\prod_{\chi\text{ odd}}(-B_{1,\chi}/2)\), with each Bernoulli number taken at its conductor, are \(42236821958400\) and \(400\) respectively. The Hasse unit factor is a power of 2. This calculation needs no GRH.

The minus 5-primary group of \(N\) is \(C_5\times C_5\), with a single nontrivial unipotent block under \(G=\operatorname{Gal}(N/M)\). In the ambiguous-class ratio of Section~\ref{sec:class-number}, the minus ambiguous order has 5-part exactly 5. Indeed the possible additional loss of a factor 5 is realized because \(\zeta_5\) is not a norm from \(N/M\) at any prime over 31. The extension is totally ramified of degree five there, so a unit norm reduces to a fifth power in \(\mathbf F_{31}^\times\), whereas the residue of \(\zeta_5\) has order five. The real-unit comparison of Section~\ref{sec:class-number} shows this accounts for the entire ratio of unit indices at 5. The full minus group has order 25 and its norm operator to \(M\) vanishes since \(h(M)=1\). On a cyclic group of order 25, for an action by \(1+5a\) the norm operator is multiplication by 5, a contradiction. Extension gives an isomorphism of minus 5-parts from \(N\) to \(C\) since \([C:N]=6\) and both have order 25.

In the notation of \cite[\S5.1]{JaswalClass} this puts the full minus 5-part in \(M'=\mathbf Q(\zeta_5,\zeta_{31}+\zeta_{31}^{-1})\), while the minus 5-part of \(L=K(\zeta_{31})\) is zero. In fact \(\sigma_m\) fixes \(N\) and \(\sigma_m c\) acts as complex conjugation there. Norm and extension across the quadratic subfields take invariants at 5. Thus the class-group term corresponding to the diagonal characters has no 5-part, while the group entering the reflection term has dimension two modulo 5. The exact Selmer formulae of \cite{JaswalClass} require separate verification in the split progression. At 31 one must also replace the induction step at the exponent prime that uses \(5\nmid p-1\). Moreover \(\operatorname{ord}_{31}(5)=3\), and Theorem 4.6(b) there uses \(-1\in\langle p\bmod5\rangle\), which fails. Thus the class-number obstruction is nonzero; the vanishing argument cannot be extended without a new arithmetic input. See \cite[\S\S4--8 and Remark 11.3]{JaswalClass} and Appendix~\ref{app:certificates}.

\end{proof}

\subsection{The remaining Diophantine problem}\label{sec:fermat31-remaining}

On \(10\mid ab\) we require \(71610=2\cdot3\cdot5\cdot7\cdot11\cdot31\mid ab\), with the common-sign restrictions above. Since \(31\nmid c\), the coprime elementary factors satisfy \(a+b=u^5\), \(\Phi_{62}(a,b)=v_0^5\), \(c=uv_0\) with \(v_0>0\). On the CM branch \(31\mid c\), so \(a+b=31^4u^5\), \(\Phi_{62}(a,b)=31v_0^5\), \(c=31uv_0\), again with signed \(u\) and positive \(v_0\). This follows from LTE, \(v_{31}(\Phi_{62})=1\), and the gcd of the two factors dividing 31. The reduced rational parameter still requires \(A=a^{31}\) and \(C=c^5\) up to the joint sign convention, not merely \(1-s\in\mathbf Q^2\). Neither branch has been eliminated for all heights. The unresolved arithmetic is a global exclusion on the respective rational-value loci with their primitive power and marked line conditions.

See Appendix~\ref{app:certificates} for the exact tests.

The two broad announced classifications in \cite{Zhou,Mihailescu} are not used. We make no claim here to an independent nonexistence theorem for the signature $(31,31,5)$, nor to an exhaustive account of all the proposed proofs of that equation. The exact marked line implications and arithmetic restrictions above do not depend on those announcements.

\section{Arithmetic conclusions and remaining questions}\label{sec:conclusion}

The integral system refines the residual comparison of \cite[Theorem 4.1]{Dar99} and \cite[Theorem 2.6]{Darmon} for the odd minus families. On the trace axes, Theorem~\ref{thm:reflection-general} identifies the connected quotient lattices with the scalar descent needed to read their torsion arithmetically. At the place above five this permits the ordinary lifting test on the $v$-axis: independent unrestricted classes need not lie in a common ordinary deformation family, although the fixed quartic tangent retains the line selected by the conditions away from five. At split auxiliary primes the tame period maps supply transvections, and the compatible traces distinguish the marked constituents. The fixed level curves address the arithmetic of exceptional images; the Fermat comparisons add trace and coefficient-prime restrictions on the primitive locus from their own modular inputs.

Theorems~\ref{id:thm:joint} and \ref{thm:uniform-product} establish joint images on $\mathcal B$ at eleven and in the stated split-prime ranges. For the uniformity questions of Section~\ref{intro:question}, the remaining issue is control across other rational parameters and coefficient ideals. The fixed-level studies \cite{TiwariTTV,TiwariDG,TiwariTMC,CV,BCDFI} give information about exceptional structures at specified levels. No arithmetic elimination of generalized Fermat solutions follows just from the displayed rational parameters, and no new modularity or level-lowering theorem has been used.

The use of the quartic type in Theorem~\ref{id:thm:intersection} concerns a special-point tangent space. The existence of a characteristic-zero point lifting the distinguished tangent vector with all the local conditions is a further problem. In particular the two actual points used to prove tangent inclusion do not have the same characteristic-zero type as the interior wild surface. The modularity lifting question in \cite[Conjecture 1.1]{Dar99} would require an appropriate deformation problem and modularity input beyond the present results. The common integral system is not a construction of the full universal deformation ring or a new rigidity theorem. The two-plane intersection does not determine either a full adjoint Selmer group or a common minimal Hilbert Hecke algebra.

\begin{question}\label{id:q:rank}

Is the rank of the original-field ordinary obstruction map $\beta\circ\Res_F$ on $W$ equal to one or two at the reference fibre? In the rank-one case, which of the three remaining proportionality constants $k=0,2,3$ occurs?

\end{question}

\begin{question}\label{id:q:lifting}

For which smooth arithmetic fibres does the distinguished potential tangent vector lift to characteristic zero with the specified away-from-five restrictions?

\end{question}

\begin{question}\label{id:q:mixed}

Can the connected-quotient integral construction be extended to independent tame orders and coefficient primes, in a form that refines the corresponding mixed-signature congruences of \cite{Dar99,Darmon}?

\end{question}

The first question asks for the relative marked obstruction columns in a two-dimensional local quotient, not another nonvanishing test. The second and third ask for stronger results of a different kind. They are not needed for the theorems of this paper.

A reducible image now gives more than a rational point on a line cover. The small constituent determines a quadratic correction and a rank-one module for the full residual real multiplication ring on one isogenous variety. At completely split coefficient primes the good finite and good pole fibres in Theorem~\ref{thm:coeffob} cannot carry that module over \(K\). At a coefficient-parabolic place, however, the canonical lattice quotient already has a local generator after the sign correction. Moreover, at higher base residue degree the Weil bound does not force the relative trace from its congruence, and an order-\(r\) character on unrestricted denominators can force a residue extension before the torsion is rational. These are separate obstacles to using the same argument at every coefficient prime.

For normalizer images, Theorem~\ref{thm:ordering} leaves finitely many ordering characters, but the corresponding twisted level curves still vary. A global argument on these curves, or on the generator refinements of the Borel level, is needed to turn the local restrictions into uniform nonexistence. For example, a primitive specialization can force a line point into the disc of a width-one cusp. A morphism to an abelian variety can then exclude the point if the cusp is separated in that disc and the rational image has trivial reduction kernel; formal immersion addresses the separation, not the rational kernel. The known genus-one quotient at level eleven has positive rank. Its rational-value theorem, rather than injectivity on its full rational group, supplies the exclusion in Corollary~\ref{cor:level11}.

The fixed-curve correspondences of \cite{TiwariTMC} provide candidate quotients for such an argument. Their prime-square saturation theorem \cite[Theorem 15.1]{TiwariTMC} and their compact correspondence and descent results \cite[Theorems 20.1--20.2 and Corollary 20.3]{TiwariTMC} have different hypotheses and purposes. A prime-level point need not lift rationally to prime-square level, and a complete pullback divisor is killed by a new quotient that kills the old Jacobian. Neither those congruences nor geometric torsion over function fields \cite{BT} controls the required rational points on number-field fibres. Growing gonality and arithmetic height-counting estimates on varying Hilbert modular levels \cite{Mem} also do not give emptiness in these sectors.

At eleven Corollary~\ref{cor:frey11} proves maximality at both markings on the entire primitive untwisted Frey locus. For arbitrary smooth rational parameters, Theorems~\ref{thm:projective11} and \ref{thm:ns11} identify the exceptional projective representation and restrict its parameters to the coefficient-two locus. They do not classify every parameter on that locus. The rank-four alternative and the unevaluated logarithms in Section~\ref{sec:ns-remaining} concern this separate point problem. At thirty-one Theorems~\ref{thm:line31} and \ref{thm:fermat31} give a marked arithmetic model and sharper restrictions on the two modular branches, rather than a nonexistence theorem for the signature. Neither fixed-level argument supplies uniform exclusion as the coefficient prime varies.

For $a^p+b^p=c^5$, the detecting fields bound $p$ in terms of ramification support, and the two residual comparisons restrict different local behaviours at $p$. The support can still grow with a hypothetical solution; a finite collection of auxiliary tests can allow parameters arbitrarily close to the CM pole. Global Diophantine information is needed on those loci. For the qualified problem of \cite[Conjecture 4.3]{Darmon}, the corresponding remaining step is to exclude the surviving Borel and normalizer structures uniformly among fibres with the prescribed geometric endomorphism algebra. The present results describe those structures for the minus pencil. A corresponding theory for the plus pencil would require its own local and arithmetic arguments.

\subsection*{Acknowledgments and statement on AI use}
The author organized the year-long program \href{https://sites.google.com/view/bms2021/home}{\emph{Triangle Groups, Belyi Uniformization, and Modularity}} at Bhaskaracharya Pratishthana, Pune, in 2021--22. The lectures and discussions helped shape the questions pursued here. The author is grateful to the several experts for discussions who participated in the program. Recently ChatGPT assisted in the verification of the mathematical arguments, the development of computational verifications. The author takes responsibility for the mathematical claims, computations and presentation.

\bookmarksetup{startatroot}
\appendix

\section{The interior characteristic-zero local type}\label{id:app:wild}

For completeness we give the explicit good-reduction field and conductor calculation for the reference interior surface $D_1$. This supports the distinction between characteristic-zero inertial types and the tangent-space statement of Proposition~\ref{id:prop:quartic}. It is not necessary for the principal ordinary obstruction proof. In this appendix $\lambda=\zeta_5-1$ denotes a cyclotomic uniformizer, distinct from any varying auxiliary coefficient prime.

\begin{proposition}\label{id:prop:wild}

At the reference fibre the raw elliptic, interior and endpoint rank-two compatible systems have Weil--Deligne Artin conductor exponents $0,3,2$ at $F$, respectively. The interior system has zero monodromy logarithm, with wild upper break $1/2$. A finite extension over which the interior Jacobian has good reduction is described in the proof. The entire localized plane satisfies the pullback of the crystalline Barsotti--Tate tangent from that extension.

\end{proposition}

\subsection{Critical discs and a good-reduction field}

View \(X^-_1\) as \(y^5=e_0\) on the good elliptic curve \(E:w^2=H\), with \(e_0=Gw\), \(e_0^2=f=h^2(x-1)^3/[x(x-h)^3]\). All four branch sections are distinct in residue characteristic five. The critical numerator of \(d\log f\) is \(-x^2+(4-2h)x-h\), with denominator \(x(x-1)(x-h)\). Modulo 5 it is \(-x^2-2\). Its two roots are distinct, away from the branch sections, giving four simple critical points of \(e_0\) on \(E\). Lift these actual critical points \(P_i\) over an unramified extension by Hensel. Choose the following fixed finite extension \(B/F\): take the compositum of \(L\), the fields of all \(P_i\), \(\mu_5\), a square root of \(\lambda^5\) with \(\lambda=\zeta_5-1\), and fifth roots of all \(e_0(P_i)\). One may take its Galois closure. The definition uses the fibre, not its unknown deformation tangent space.

Here is a genus check proving good Jacobian reduction over \(B\). On the elliptic special component the Gauss valuation on the cyclic cover has residue equation \(y^5=\bar e_0\). This is a purely inseparable degree-five extension because \(d\bar e_0\ne0\). Over a perfect residue field the normalization is the inverse Frobenius twist of the elliptic curve, of genus one. For each critical point take a local parameter \(s=x-x(P_i)\); write \(e_0/e_0(P_i)=1+b_i s^2+O(s^3)\) with \(b_i\) a unit. On the closed disc \(s=(\lambda^5)^{1/2}X\), substitute \(y=e_0(P_i)^{1/5}(1+\lambda Y)\). Dividing by \(\lambda^5\) gives the smooth affine reduction \(Y^5-Y=\bar b_i X^2\); indeed \(5/\lambda^4\equiv-1\). This curve is geometrically integral with a unique point above infinity and genus two by Artin--Schreier Riemann--Hurwitz. These are distinct divisorial valuations of the cover: their restrictions are four disjoint positive-radius discs and the central valuation. Their residue fields do not change genus after further extensions of constants, by the geometrically integral Gauss reductions just computed.

Over a finite semistable extension, all five positive-genus components occur in the stable fibre. To see this, dominate models realizing the finitely many vertical valuations and a semistable regular model by a common regular refinement. A valuation centered at a closed point on the regular model has geometric genus zero if it is divisorial, since successive point blowups create rational exceptional components. Thus the five positive-genus valuations persist; rational contractions to the stable model preserve them. Their genera sum to \(1+4\cdot2=9=g(X_1^-)\), so the graph is a tree and every other component is rational. The potentially good Jacobian has its auxiliary prime Tate cohomology identified with the direct sum of these five normalized component cohomologies. Inertia over \(B\) fixes the residue functions defining each of these explicit valuations, so acts trivially on this whole sum. The good-reduction criterion proves good reduction over \(B\) itself and hence for the connected quotient \(D_1\). The genus accounting avoids assuming that a Taylor expansion on one disc alone gives the complete stable fibre. The construction uses the cyclic-cover reduction method of \cite{LM}.

The tail coordinates contain arithmetic information: modulo 25 at a critical abscissa, \(f\equiv1+5x\) with \(x^2=3\bmod5\), so this fifth-root base change cannot simply be discarded as unramified. This calculation provides a good-reduction field and local models for the cyclic source. It does not give the marked \(\epsilon\)-extension class of \(D_1[5]\) over \(F\).

Over \(B\) both actual \(O\)-lattices are crystalline of weights \(\{0,1\}\) at each embedding, determinant cyclotomic and trivial WD type. Thus both \(A\)-points factor through the integral framed crystalline quotient with that type, defined over \(\mathbf Z_5\) (parallel weight and rational type). To justify reduction, use each characteristic-zero map into \(O\): every generator of the defining ideal vanishes in its fraction field and thus in \(O\). Reducing yields a tangent point at the residual marking. The augmented lift also belongs. The unframed image of the framed relative tangent is linear, so all of \(W\) satisfies the pullback of this local tangent condition over the specified \(B\). The same holds for the finite-flat torsion condition there: actual good models give the two tangent points, and finite-flat generic fibres are closed under finite products and subquotients by schematic closure, allowing Baer sums with a possibly nonunique model. No low-ramification uniqueness is used over \(B\). \cite{Kisin}

\subsection{Wild descent and conductor}

The critical discs also distinguish the characteristic-zero types. Work over the completed maximal unramified base and take the tame extension \(T\) of index four over \(F^{\rm nr}\) (absolute ramification index eight). It contains the tame constants of the construction. The four critical points are interchanged by elliptic sign and \(\tau\): their abscissas are reciprocal under \(x\mapsto h/x\), and the two lifts above each abscissa have opposite \(w\). The four critical values of \(e_0\) are thus \(a,-a,a^{-1},-a^{-1}\). A single fifth root suffices. After multiplying by a sign, \(a\equiv1\bmod5\) and \(v_T(a-1)=8\), by the exact critical calculation \(a^2\equiv1+5x\bmod25\). All coefficient valuation statements survive unramified extension.

In \(M'=T(a^{1/5})\) put \(t'=a^{1/5}-1\). The Newton polygon of \((1+t')^5-a\) has a single slope \(-8/5\) for the \(T\)-valuation, so \(M'/T\) is cyclic totally ramified of order 5 and \(v_{M'}(t')=8\). For a generator, \(g(t')-t'=(\zeta_5-1)(1+t')\) of valuation 10. With \(\varpi_T\) a uniformizer of \(T\), \(t'^2/\varpi_T^3\) has valuation one; the valuation of \(g(t'^2)/t'^2-1\) is two. This gives lower and upper break 2 over \(T\), hence upper break \(1/2\) over \(F\) by tame base change of the upper numbering. On \textbf{each} critical component the generator translates the Artin--Schreier coordinate by a nonzero element of \(\mathbf F_5\). Its quotient is rational. Thus the invariant part of auxiliary prime \(H^1\) consists only of the elliptic component, already of dimension two and supplied by the old elliptic curve. Taking subquotients in characteristic zero is exact for the finite inertia group. The interior connected quotient therefore has no wild invariants. Each rank-two RM constituent has Swan conductor \(2(1/2)=1\), Artin exponent 3, and zero monodromy logarithm. This also follows on the potentially crystalline WD module by good reduction and the same component action. The endpoint has exponent 2, tame quartic type, and the augmentation has exponent 0. These calculations distinguish characteristic-zero types using the explicit descent field; they do not identify the relative ordinary obstruction columns.

The raw elliptic factor has good reduction at 5. The tame endpoint has the reciprocal quartic type of Section~\ref{id:sec:obstruction}. Thus the displayed Artin exponents are proved. No exact comparison of the integral self-extensions on the critical-disc field is inferred from the conductor.

\section{Exact arithmetic certificates}\label{id:app:cert}

The computations in Sections~\ref{id:sec:plane} and \ref{id:sec:images} and the finite identities in the logarithm and monodromy calculations require only exact arithmetic. We describe a reproducible certificate, independent of a database of Frobenius polynomials. The companion Python program \texttt{verify\_darmon\_dv1.py} uses SymPy and no external data files; it implements the polynomial quotient method of Section~\ref{id:sec:plane} and the checks below. The program is supplementary to the geometric and local analytic proofs, not a substitute for them.

For each $p=29,61,19$ and the specified residue $s_5$ of $\sqrt5$, use $h=-32^{-1}$ in $\F_p$, and put $n=p-1$ for $p\equiv1\pmod5$, $n=p+1$ otherwise. Compute in $\F_p[x]/M(x)$ with the square-free polynomial $M$ of Section~\ref{id:sec:plane}. For each exponent pair in \eqref{id:eq:exp-pairs}, perform the following steps:
\begin{enumerate}
\item Form $H,G$ using polynomial inversion modulo $M$. Set $f=H^i G^j$.
\item Compute $R_1=-[x^{\deg M-1}](M'f^{3n/10}\bmod M)$ and $R_2=-[x^{\deg M-1}](M'f^{n/10}\bmod M)$.
\item Put $d_+=(s_5-5)/2$ and $d_-=(-s_5-5)/2$ in $\F_p$. Solve $a+c d_+=R_1$, $a+c d_-=R_2$ modulo $p$.
\item Choose the unique integers $a,c$ satisfying both congruences and $|a+c\delta|,|a+c\delta'|\le2\sqrt p$. To test the inequalities integrally, put $t=|2a-5c|$, $m=16p-t^2-5c^2$; require $m\ge0$ and $m^2\ge20t^2c^2$.
\end{enumerate}
At the conjugate base prime above 29 take $s_5=11$. The nine mod-eleven discriminants follow by reducing $a+c\delta$ at $\delta=1,5$. For the two arithmetic mod-five derivatives take the linear terms from the actual $D_1,D_3$ traces and apply the inverse marking $c_u=2(d_3-d_1)$, $c_v=2(d_1+d_3)$. For pairwise separation outside a finite set of auxiliary primes, for each of the 36 pairs select the first differing squared trace in the ordered columns $(29,61,19)$. The norm of an element $a+c\delta$ is $a^2-5ac+5c^2$. The union of prime divisors of the selected nonzero norms is $\{2,3,5,7,11,19,29,31\}$.

The separate direct-count check uses $\F_{p^2}=\F_p[e]/(e^2-2)$ at these primes. For a genus-two quintic $f$ its number of points over a finite field $k$ of odd characteristic is $1+\sum_{x\in k}(1+\chi_k(f(x)))$, with $\chi_k(0)=0$. The two TTV models in \eqref{id:eq:axis-models} and the Kraus quintic yield the counts recorded in Section~\ref{id:sec:plane}. This method does not label the two RM factors and is used only to check the unordered polynomial and the scalar sign.

For the local logarithm residue take $b_0^2=26$, $b_1=1/(2b_0)$, $b_2=-1/(8b_0^3)$. Polynomial division gives
\[
 x^5+5(26+x-x^3)-5(b_0+b_1x+b_2x^2)^2
 =x^3(x^2-5b_2^2x-5(1+2b_1b_2)).
\]
Here $1+2b_1b_2\equiv4\bmod5$. The residual $s$-quadratic has constant 1, and the sum of the squared roots is $3$ modulo 5, giving the residue in \eqref{id:eq:logres}. The four exceptional components have negative Cartan matrix $-A_4$; the Smith invariants of $A_4$ are $1,1,1,5$ and five times its inverse applied to the first end vector is $(4,3,2,1)^t$. For the normalized period logs at 11 the two residue vectors are $(4,4)$ and $(1,3)$, and their first coefficients after normalizing the primitive valuation are 0 and 4. The quotient polarization matrix is checked by $(I_d+2J_d)(rI_d-2J_d)=rI_d$. These identities are finite certificates; the validity of the logarithm calculation also uses the model, the differential comparison and the infinite denominator estimate in Section~\ref{id:sec:obstruction}.

\section{Comparison of the two marked level-eleven equations}\label{app:mark}
Set $\Psi=\tau_{-O}\circ H$, using the origin correction of Section~\ref{sec:belyi}. Put $B_2=47+32\alpha$ and $B_3=9-14\alpha$. In the temporary width-eleven origin write $b$ for the reciprocal Belyi function. In coordinates \((X,Y)=H(x,y)\), \[
\begin{gathered}
 b=1+\frac{Y F^2}{G_0(X-B_2)},\qquad G_0=833600+515200\alpha,\\
 F=A_0+A_1X+A_2Y+A_3X^2+XY+A_5(Y-B_3)/X.
 \end{gathered}
\] where \(A_0=-11752-7024\alpha,\ A_1=-2584-1552\alpha,\ A_2=205+120\alpha,\ A_3=-27-14\alpha,\ A_5=1368+832\alpha\). The recentered function is \(\beta=(1/b)\circ\tau_O\). Write Jaswal's reciprocal function \(u=(P(x)+Q(x)y)/(8000(x-49+29\varphi))\), with \(P,Q\) the following numerator polynomials, in descending order. Each entry lists the constant and \(\varphi\) coefficients.

\begin{center}
\begin{tabular}{c rr rr}\toprule
Degree & \multicolumn{2}{c}{$P$} & \multicolumn{2}{c}{$Q$}\\
& $1$ & $\varphi$ & $1$ & $\varphi$\\\midrule
6&-517&-836&--&--\\
5&654&1137&-199&-322\\
4&4042&1736&-452&-741\\
3&78434&-55853&2219&3552\\
2&167790&-100380&-19434&12013\\
1&107025&-61795&-172353&101136\\
0&-32172&17124&-30319&21933\\\bottomrule
\end{tabular}
\end{center}

On substituting \(H\), \(X-B_2=x-49+29\varphi^\sigma\). If \(F_{\rm num}=XF\), the following polynomial has \textbf{zero} remainder modulo the monic-in-\(y\) equation of \(E_J^\sigma\): \[
 G_0 X^2(P^\sigma+Q^\sigma y)
 -8000\bigl(G_0(X-B_2)X^2+Y F_{\rm num}^2\bigr).
\] This is checked by exact polynomial division over \(K\) in the accompanying map script. It proves \(b\circ H=u^\sigma\) and \(\beta\circ\Psi=(v_E)^\sigma\) for \(v_E=1/u\); the equality of rational maps extends on the smooth complete curves. In particular the base coordinate remains \(s=4t(1-t)\). Both normalized pullbacks use the same equation \(w^2=1-s\) and \(t=(1-w)/2\). Using the same \(w\) lifts the isomorphism over the fixed \(t\)-line; replacing \(w\) by \(-w\) would exchange the two parabolic parameters.

The ordered passport is \((11\,1;2^6;5^2 1^2)\) over \(s=(0,1,\infty)\). Above 0, Jaswal's \((\infty,8G)\) correspond in that order to the width-eleven and width-one points. At \(\infty\) the two simple points are over \(M=\mathbb Q(\zeta_5)\); the two ramified points have the quadratic field in \cite[Proposition 7.4]{Jaswal11}. Conjugation does not change that field as an extension of \(K\), since \((2+\varphi)(2+\varphi^\sigma)=5\) is a square in \(K\). These agreements follow from the function identity and Proposition 7.4, whose norm/coprimality certificate A13 accounts for all the ramification, not just three identified fibres.

For the marked \(\lambda\) cover the two projective meridians on \(t\) are \(U_0=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\) and \(V_0=\left(\begin{smallmatrix}1&0\\6&1\end{smallmatrix}\right)\). Their elementary subgroups generate \(\mathrm{PSL}_2(\mathbb F_{11})\); the generic arithmetic image over \(K\) is \(\mathrm{PGL}_2(\mathbb F_{11})\) by the cyclotomic determinant and \(K\cap\mathbb Q(\zeta_{11})=\mathbb Q\). This determinant enlargement does not force a field extension for the marked line quotient or for a fibre point. The extra involution used for the \(s\)-cover is induced by \((x,y)\mapsto(-x,iy)\), whose sign ambiguity is scalar on projective torsion. In \cite[Proposition 7.7]{Jaswal11}, \(E_J\) is attached to one of the two markings using the two Nielsen classes and a monodromy test. The identity just proved and the marked monodromy comparison retained in the accompanying reconstruction label it: \(E_J\) corresponds to \(\lambda^\sigma\), \(E_J^\sigma\) to \(\lambda\). Over the fixed base an automorphism of the natural line cover centralizes its doubly transitive permutation group, hence is trivial. This explains uniqueness of descent \textbf{once the marked comparison is made}; it would not justify exchanging dessins with the same passport. The exact calculation makes the marking explicit without repeating either search for a Belyi map.

The origin correction is $\Psi=\tau_{-O}\circ H$. For $G=(6-3\varphi,16-11\varphi)$ on $E_J$, one has $H(8G^\sigma)=O$, and $-O=(47+32\alpha,0)$. Thus the comparison respects the fixed base and the coefficient marking, not merely the passport. The detailed independent reconstruction and the exact polynomial identity are retained separately with the verification programs. The arithmetic rank and rational-value theorems are those of \cite{Jaswal11}; the supplementary derivative enclosures $1<L'(E_J,1)<2$, $4<L'(E_J^{\chi_5},1)<5$ are recorded in the supporting rank certificate. The rank bounds use the modularity and rank theorem inputs of the cited work, not BSD.\par

\section{Finite-field trace calculations}\label{app:counts}

For \(q=19,29\), for each smooth unit residue \(t\) let \(A_q(t)\) be the full trace of \(C_t^-\), as in Section~\ref{sec:cm-fixed-traces}. The point at infinity contributes one to the count.
The character sum of Section~\ref{sec:cm-fixed-traces} gives the following full trace lists, ordered by \(t=2,\ldots,q-1\):
\begin{align*}
q=19:&\quad (5,-8,-3,2,-2,12,1,-7,0,7,-1,-12,2,-2,\\ &\quad 3,8,-5)\\
q=29:&\quad (-15,6,3,4,-6,-6,8,-7,9,12,2,-7,-1,0,\\ &\quad -1,-7,2,12,9,-7,8,-6,-6,4,3,6,-15)
\end{align*}

At \(q=29\) the test at \(t=1/2\) uses the quadratic character in \(\mathbf F_{29^2}\); for \(u^2=2\) it is obtained from the ordinary character by the norm \(x+yu\mapsto x^2-2y^2\). The count of 798 points gives \eqref{eq:29-square} before the CM congruence is imposed.

For \(p=31\) a compatible good finite reduction would have the same integral polynomial as its CM comparator, up to the prescribed unit-twist convention. The signed trace and middle coefficient are recovered from the counts over \(\mathbf F_{31},\mathbf F_{31^2}\) by the formula in the proof of Theorem~\ref{thm:oddbranch}. The smooth Dickson residues and the pole binomials are counted separately.
For the pole check use the integral equation, with no further twist. Over $\mathbf F_{31^2}=\mathbf F_{31}[z]/(z^2-3)$ (3 is a nonsquare modulo 31), for each $a\in\mathbf F_{31}^{\times}$ take the sums
\[ A_i=-\sum_{x\in\mathbf F_{31^i}}\chi_{31^i}(x^5-4a),\qquad i=1,2, \]
and form the pair $(A_1,(A_1^2-A_2)/2)$. The preimages of $(-1,-39)$ and $(19,151)$ are respectively $\{6,26,30\}$ and $\{11,24,27\}$. The same character sum on \(D_5(x)+2-4t\) gives the set of smooth middle coefficients in the proof of Theorem~\ref{thm:oddbranch}. The accompanying finite-field certificates reproduce these counts and the fixed-prime trace lists.

\section{Computational certificates for the quintic specializations}\label{app:certificates}

The finite calculations in Sections~\ref{sec:exactrm}--\ref{sec:line31} and \ref{sec:fermat31} are separated from the structural proofs. In particular, the bounded parameter search is not an unrestricted rational-point theorem. The ray class calculation enumerates characters of a bounded conductor, not possible rational parameters. The rank argument is an isogeny descent; the logarithmic relations and root counts not evaluated in Section~\ref{sec:ns-remaining} are not assumed. The supplementary files use integer arithmetic, finite-field operations and exact number-field and class-field routines in \cite{PARI}. The script groups are indexed below; the companion archive retains their original filenames and the details of the calculations.

\begin{center}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Certificate group & Calculations \\
\midrule
Eleven, I & Hasse--Witt entries, marked trace tests, character exclusion, bounded parameter search, elliptic factor. \\
Eleven, II & Ray class quotient and character elimination, residue tests, arithmetic surface traces and normalized sheet orbits. \\
Eleven, III & Dyadic Taylor and squareclass identities; three-isogeny kernel and descent calculations. \\
Thirty-one & Coefficient-place and auxiliary trace tests, Bernoulli products and class-number obstruction, Hecke counts and monodromy. \\
\bottomrule
\end{tabularx}
\end{center}
The tables of marked Frobenius data distinguish actual coefficient labels, rather than just the full rational characteristic polynomial. Neither a numerical rank prediction nor a conjectural class-number vanishing is used to assert a global exclusion.

\section{Exact signature sieve for uniform images}\label{app:uniform}
All arithmetic in the sieve of Theorem~\ref{thm:uniform-product} takes place in the ring of integer pairs $(a,b)$ representing $a+b\phi$, with $\phi^2=\phi+1$. Multiplication and conjugation are
\[
 (a,b)(c,d)=(ac+bd,ad+bc+bd),\qquad \overline{(a,b)}=(a+b,-b).
\]
The norm is the first coordinate of the product with the conjugate. Use the exact signed trace table in Section~\ref{id:sec:plane}, replacing $a+b\delta$ by $(a-3b,b)$. The following algorithm specifies the complete finite computation; the accompanying Python certificate uses exact integers, with no numerical approximation.
\begin{enumerate}
\item For each of the five varieties and each $p=19,29,61$, form $s_{120}$ by the recurrence in the proof and precompute the powers through 120 of the indicated principal generator and its conjugate. Verify their norm and residue marking.
\item Start $L=1$. For every $0\le j\le i\le120$ put $n=3^{i+j}-1$. For each of the three primes form $x=\alpha_p^i\bar\alpha_p^j$, evaluate $F_p(x)$ and $\overline{F_p}(x)$, take their absolute norm product $B_p(i,j)$, and replace $n$ by $\gcd(n,B_p(i,j))$. Check $n>0$; replace $L$ by $\operatorname{lcm}(L,n)$. Factor the resulting $L$ by trial division. This gives exactly the five supports stated in the proof.
\item Check the three extra axis discriminants at 19 by the root equation $\delta^2+5\delta+5=0\pmod\ell$ and Euler's criterion. For the 36 unordered pairs of rows of the nine-factor trace table take the gcd of the three signed norms of differences of squares. All gcds are positive and the least common multiple has prime support $\{2,5,11,19\}$.
\end{enumerate}
This procedure tests necessary divisibilities for hypothetical characters and projective links, not the existence of a stable line at the primes surviving the divisibility test. The separate marked level-eleven certificates and the exact trace and monodromy proofs in the text are still needed for their respective results.

\end{document}